\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}

\theoremstyle{definition}
\newtheorem{example}{Example}
\theoremstyle{plain}
\hypersetup{pdftitle={The Chow Rank of the Permanent and Rigidity of First-Derivative Covers in Large Orders},pdfauthor={Rongyu Xu},bookmarksnumbered=true}
\DeclareMathOperator{\den}{den}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}

\newcommand{\Exp}{\mathbb{E}}
\newcommand{\Cplx}{\mathbb{C}}
\newcommand{\Sample}{a_{\rm sam}}
\newcommand{\Op}{\mathcal{D}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\JJ}{J_{\mathrm{phys}}}
\newcommand{\DD}{\mathsf{D}}
\newcommand{\XX}{\mathsf{X}}
\newcommand{\VV}{\mathsf{V}}
\newcommand{\CC}{\mathsf{C}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\Et}{E_{\rm tr}}
\newcommand{\Lc}{L_n^{\rm cost}}
\newcommand{\Sub}{\mathrm{Sub}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Full}{\operatorname{Full}}
\newcommand{\Same}{\operatorname{Same}}
\newcommand{\First}{\operatorname{First}}
\newcommand{\Line}{\operatorname{Line}}
\newcommand{\Complete}{\operatorname{Complete}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title[Chow Rank of the Permanent in Large Orders]{The Chow Rank of the Permanent and Rigidity of First-Derivative Covers in Large Orders}
\author{Rongyu Xu}
\address{Johns Hopkins University, Baltimore, MD 21218, USA}
\email{rxu37@jh.edu}
\date{23 December 2026}

\begin{document}
\raggedbottom
\begin{abstract}
Over every field of characteristic zero, the unrestricted exact
Chow rank of $\operatorname{perm}_n$ is $2^{n-1}$ for all sufficiently
large $n$, uniformly in the field. Linear factors may mix all entries,
repeat or be dependent. Every shortest expansion then has Glynn's
sign form up to transposition, shared row scaling, permutations of
products and slots, and individual factor units. The coefficients
are unique for the given products. In fact,
if the first-derivative space of $\operatorname{perm}_n$ lies in
the sum of those of $m$ products of $n$ linear forms, then
$m\ge2^{n-1}$ in this range. At equality the products are nonzero,
have the same sign form, and the tangent and diagonal-action
summation kernels both have dimension $n-1$. We pair complementary
middle degrees and use an adaptive coordinate-query tree to prove
two-step growth in each product's labeled factor algebra.
\end{abstract}

\maketitle

\section{Introduction and Proof Overview}\label{sec:intro}

A sum over permutations can be written as an inclusion--exclusion sum
over subsets, as in Ryser's formula~\cite{Ryser}, or symmetrically over
characteristic zero as a polarized sum over signs, as in Glynn's
formula~\cite{Glynn}. The saving is considerable, from $n!$ monomials
to $2^{n-1}$ products, yet the identity responsible for it is a simple
parity test. Our question is
whether a more judicious choice of linear forms could save even one
of these products. There is good reason to be wary of counting
derivatives to answer this question. In a precise sense, most degrees
fail to notice when a product is removed.

Let $K$ be a field of characteristic zero, $n\ge2$, and let $V$ have
basis the entries $X_{ab}$ of an $n$ by $n$ matrix $X$. Write
$[n]=\{1,\ldots,n\}$ and set
\[
 P=\operatorname{perm}_n(X)
 =\sum_{\pi\in\mathfrak S_n}\prod_{a=1}^n X_{a,\pi(a)},\qquad
 \Sigma_n=\{s\in\{\pm1\}^n:s_1=1\},\qquad G=G_n=2^{n-1}.
\]
With $\chi_A(s)=\prod_{a\in A}s_a$ and
$F_s=\prod_{b=1}^n\left(\sum_{a=1}^n s_a X_{ab}\right)$,
Glynn's identity~\cite{Glynn} reads
\[
 P=\frac1G\sum_{s\in\Sigma_n}\chi_{[n]}(s)\,F_s
  =\frac1G\sum_{s\in\Sigma_n}\chi_{[n]}(s)
              \prod_{b=1}^n\left(\sum_{a=1}^n s_aX_{ab}\right).
\]
Indeed, each row after the first must occur an odd number of times
to survive the sign average. Three occurrences of any such row
would require at least $n+1$ factors. Each therefore occurs once,
leaving exactly one occurrence of the first row. Fixing $s_1=1$
removes the simultaneous change of sign.

To see what a dimension count misses, fix a set of $q$ columns and
keep only the factors in those columns. Denote the resulting product
by $U_s$. If $0\le q\le n-2$, then
\[
                  \sum_{s\in\Sigma_n}\chi_{[n]}(s)U_s=0 .
\]
Indeed, each word misses at least one row after the first, so the
sum over the sign of that row vanishes. Since every
coefficient in this relation is a unit, we can delete \emph{any one}
sign from the spanning family. For a given sign these subproducts,
as the column set varies, span exactly the space of derivatives of order
$n-q$. To obtain a given subproduct, differentiate once in the first
row of each omitted column.
Thus all the resulting spaces of degree $q\le n-2$ survive the same
deletion. For degree $n-1$, write $U_s^{\widehat j}$ for the
product omitting column $j$. Fix $t\in\Sigma_n$, set column $j$
to zero, and pair the other columns bijectively with rows
$a=2,\ldots,n$. Set the column paired with $a$ to $e_1+t_a e_a$,
where the $e_a$ are coordinate vectors. On $U_s^{\widehat k}$ this
evaluation is zero if $k\ne j$. For $k=j$ it gives
$\prod_{a>1}(1+s_at_a)=G\one_{s=t}$. Thus the products are
independent jointly in the sign and the missing column.
Every first derivative of $F_s$ is a scalar multiple of such an
omission. After deleting $t$, the evaluation kills all remaining
first derivatives but takes the value $\chi_{[n]}(t)\ne0$ on
$\partial_{1j}P$ by Glynn's identity.

\begin{example}[Deleting one sign at $n=3$, $q=1$]\label{ex:n3-deletion}
For $n=3$, the four signs in $\Sigma_3$ are
$(1,1,1)$, $(1,1,-1)$, $(1,-1,1)$, and $(1,-1,-1)$, with product
characters $\chi_{[3]}(s)=+1,-1,-1,+1$. On a single column $b$ ($q=1=n-2$),
the four linear factors
$U_s=X_{1b}+s_2 X_{2b}+s_3 X_{3b}$ satisfy the exact relation
\[
 U_{(1,1,1)}-U_{(1,1,-1)}-U_{(1,-1,1)}+U_{(1,-1,-1)}=0,
\]
because each row coefficient sums to zero across the signed pattern.
Hence dropping \emph{any one} of the four Glynn products leaves the
span of all second-order derivatives ($q=1$) completely intact. By
contrast, on two columns $\{1,2\}$ ($q=2=n-1$), write $U_s^{12}$ for the
product of the factors of $F_s$ in columns $1$ and $2$. The four
quadratic monomials $X_{11}X_{12}$, $X_{11}X_{22}$, $X_{11}X_{32}$, and
$X_{21}X_{32}$ read the four orthogonal characters $1,s_2,s_3,s_2s_3$.
The preceding evaluation with $j=3$ isolates each of the four
forms $U_s^{12}$, proving their independence even in the presence
of the other missing columns. With
$\partial_{ab}=\partial/\partial X_{ab}$ we obtain
\[
 \partial_{13}\operatorname{perm}_3
 = \frac{1}{4}\sum_{s\in\Sigma_3}\chi_{[3]}(s)\,U_s^{12}.
\]
Since all four coefficients are nonzero, no product can be omitted without
losing the first derivative $\partial_{13}\operatorname{perm}_3$ from
the span.
\end{example}

\subsection{Three statements}

The ordinary exact Chow rank is the least $m$ for which we have
an identity in $\operatorname{Sym} V$
\[
       P=\sum_{i\in M}\lambda_i F_i,\qquad |M|=m,\qquad
       F_i=\prod_{t=1}^n L_{it},\quad L_{it}\in V,\quad\lambda_i\in K.
\]
Relabeling a finite family by $1,\ldots,m$ does not change the sum.
A weight, even a zero weight, can be absorbed into the first slot.
Conversely an unweighted sum uses weights one. A factor can involve
every cell of the matrix. Repetitions, proportional
factors and arbitrary linear dependencies are allowed. For instance,
the vanishing of the coefficient of a word with a repeated cell can
involve cancellation both within a product and among different products.
The signs above give no indication how to recognize such cancellations.

In the classical algebraic-geometry literature, this invariant---often
called the \emph{product rank}---was determined for $n=3$ by Ilten and
Teitler~\cite{IltenTeitler}, who used Fano-scheme arguments to prove
$\operatorname{ChowRank}_K(\operatorname{perm}_3)=4$, matching its
border Chow rank and complementing their general border bound $n+1$ for all $n\ge 3$
(see Ilten and S\"u\ss{}~\cite{IltenSuss} for Fano schemes of generic
sums of products of linear forms). For general $n$, apolarity and
Waring-rank bounds yield
$\operatorname{ChowRank}_K(P)\ge\lceil\binom{2n}{n}/2^n\rceil$
(Shafiei~\cite{Shafiei}; compare the exact Waring rank $2^{n-1}$ of the
square-free monomial $x_1\cdots x_n$ proved by Carlini, Catalisano and
Geramita~\cite{CarliniCatalisanoGeramita}), while the partial-derivative
method of Nisan and Wigderson~\cite{NisanWigderson} and middle-layer
catalecticant flattenings of the Chow variety
(Guan~\cite{GuanFlattening}; Landsberg~\cite[\S7.2.2]{Landsberg}; see
also Guan~\cite{GuanChow,GuanBrill} on Chow secant ideals and Brill's
equations) yield the standard linear-algebraic lower bound
$\operatorname{ChowRank}_K(P)\ge\binom{n}{\lfloor n/2\rfloor}$. The author's companion preprint~\cite[Theorem~2.3]{CompanionP310} also establishes a uniform lower bound asymptotic to $2^{n-1}/\sqrt 2$ via simultaneous quadratic annihilators and parity-separated kernel comparisons, in addition to exact ranks for $3\le n\le 10$. Here complementary-degree pairing and two-step growth close the remaining constant factor in sufficiently large orders and establish rigidity for first-derivative covers.

Two adjacent complexity models behave quite differently and should be
distinguished from $\operatorname{ChowRank}_K(P)$ at the outset. First,
in row-separated (or column-separated) multilinear tensor decompositions
(studied via recursive Koszul flattenings by Han, Ju and
Kim~\cite{HanJuKim}, and recently settled across all orders by
Liu~\cite{Liu}, who proved that the ordinary row-separated tensor rank of
$\operatorname{perm}_n$ equals $2^{n-1}$---with Glynn-type uniqueness
for $n\ge 3$---in every characteristic $\neq 2$, and strictly exceeds
$2^{n-1}$ for $n\ge 3$ in characteristic~$2$), each summand has one linear
factor confined to each row (or, uniformly, each column) of $X$. Because
every row-separated decomposition is a special case of an ordinary
product expansion, $\operatorname{ChowRank}_K(P)$ is at most the
row-separated tensor rank, so lower bounds in the multilinear tensor model
do not transfer to $\operatorname{ChowRank}_K(P)$. In the row-separated
setting, evaluating summands on subsets of input slots decouples across
rows (enabling slot-evaluation and quadratic-relation iteration~\cite{Liu});
by contrast, in an ordinary product $F_i=\prod_{t=1}^n L_{it}$, every
factor $L_{it}\in V$ may mix all $n^2$ matrix entries simultaneously, and
factors may repeat or satisfy arbitrary linear dependencies, destroying
slot-evaluation decoupling and permitting non-multilinear cancellations
within and across summands. Our approach to this obstruction uses the
labeled slot algebra $\BB_i$, dual presentations of the actual derivative
quotient, balanced multipliers with Schatten trace estimates, and an
adaptive coordinate-query tree (Parts~\ref{part:core}
and~\ref{part:rigidity}), which also establish the stronger unweighted
first-derivative cover rigidity of Theorem~\ref{thm:cover}. Second,
for depth-$3$ circuits over $\Cplx$, allowing affine factors and
sufficiently large formal degree puts every homogeneous polynomial
in the border of circuits with top fan-in at most two
(Kumar~\cite{Kumar}, published version). See Dutta, Dwivedi
and Saxena~\cite{DuttaDwivediSaxena} for de-bordering bounds. Here no
padding, formal degree inflation, or border degeneration is allowed:
every summand is an exact homogeneous product of $n$ linear forms over
$K$.

\begin{theorem}[Exact rank]\label{thm:rank}
There is an integer $N_M\ge3$, independent of the field, such that
for every $n\ge N_M$ and every field $K$ of characteristic zero,
\[
                    \operatorname{ChowRank}_K(P)=G_n=2^{n-1}.
\]
In particular every such expansion has $m\ge G_n$ in this range, even with mixed, proportional, repeated or dependent factors. The upper bound holds for every $n\ge2$.
We may and do take $N_M$ large enough in both parities for
$p=\lceil n/2\rceil-2\ge5$, the local growth estimates of
Sections~\ref{sec:how-much-dependence-can-a-random-sample-detect}--\ref{sec:choosing-the-next-query-and-returning-to-the-quadrics} and all the estimates for the full
family in Sections~\ref{sec:from-growth-to-the-order-of-the-products}--\ref{sec:the-last-products-and-the-strict-inequality}, including both the unrelaxed and relaxed height
inequalities of Lemma~\ref{lem:height} and the strict tail
estimate of Lemma~\ref{lem:tail-strict}.
\end{theorem}

Two changes to the sign formula cost nothing. We may transpose
the whole matrix, and we may multiply its rows by nonzero scalars
provided we divide the result by their product. Write $X^{(0)}=X$,
$X^{(1)}=X^\top$ and, for $d=(d_1,\ldots,d_n)\in(K^\times)^n$, put
\[
 F_{s,d,o}=\prod_{b=1}^n\left(\sum_{a=1}^n d_a s_a X^{(o)}_{ab}\right).
\]
We say that $E\subseteq M$ has the \emph{sign form}, written $\Line(E)$,
if for a single $o\in\{0,1\}$ and a single $d$ we have
$F_i=\rho_i F_{s_i,d,o}$ with $\rho_i\in K^\times$ and $s_i\in\Sigma_n$
for all $i\in E$. Write $\Complete(E)$ when in addition $i\mapsto s_i$
is a bijection onto $\Sigma_n$. For $n\ge1$ the product identities
alone determine the factors of each $i\in E$ up to permutation
and units, without any condition outside $E$. To kill the prescribed factor
$L$ in column $j$ in the chosen orientation, replace $X_{1j}^{(o)}$
by $X_{1j}^{(o)}-L/d_1$. The product vanishes, so some original
slot vanishes under this substitution and is a nonzero multiple
of $L$. Distinct columns require distinct slots. These matches
give a permutation, and cancellation shows that the units for
product $i$ multiply to $\rho_i$.

\begin{theorem}[Uniqueness with coefficients]\label{thm:weighted}
Set $N_W:=N_M$ with the simultaneous guarantees in
Theorem~\ref{thm:rank}. For every $n\ge N_W$ over any field of
characteristic zero, an identity $P=\sum_{i\in M}\lambda_iF_i$ of
length $G$ satisfies $\Complete(M)$. For every choice of
$o,d,(s_i),(\rho_i)$ witnessing $\Complete(M)$ we have
\[
             G\Big(\prod_a d_a\Big)\lambda_i\rho_i
                  =\chi_{[n]}(s_i)\qquad(i\in M).
\]
Consequently the coefficients are unique for the fixed indexed
products $F_i$. Indeed, use the same sign coordinates for any two
coefficient lists and cancel the nonzero factors in this formula.
\end{theorem}

Suppose next that we ask for no identity at all. Let
$\Op=\operatorname{Sym}(V^*)$ act by constant-coefficient differentiation,
and write $\Op_j=\operatorname{Sym}^j(V^*)$. It might seem wasteful to
use a single scalar $\lambda_i$ to recover \emph{every} first derivative.
For each of the $n^2$ derivatives we could instead choose a different
direction of differentiation at each product. Even this freedom buys
no reduction in length.

To state what else equality determines, consider the spaces of degree
$n$ forms
\[
 T_i=V\cdot\Op_1F_i,\qquad
 Y_i=\Big\{\sum_{a,b}(u_a+v_b)X_{ab}\partial_{ab}F_i:
             u,v\in K^n,\ \sum_a u_a=\sum_b v_b=0\Big\}.
\]
Here $V\cdot\Op_1 F_i$ denotes the linear span of products of a linear form
in $V$ with a first partial derivative of $F_i$, and $Y_i$ records
infinitesimal row and column scalings of determinant one. Define the
summation maps
\[
 \Sigma_T:\bigoplus_{i\in M} T_i\longrightarrow \operatorname{Sym}^n V,\quad (t_i)\longmapsto\sum_{i\in M} t_i,
 \qquad
 \Sigma_Y:\bigoplus_{i\in M} Y_i\longrightarrow \operatorname{Sym}^n V,\quad (y_i)\longmapsto\sum_{i\in M} y_i,
\]
and let $\Delta:=\dim_K\ker\Sigma_T$ and $\delta:=\dim_K\ker\Sigma_Y$ be
their nullities. We take external direct sums of the images themselves, so
that a direction annihilating a product contributes zero to its image.

\begin{theorem}[First-derivative covers]\label{thm:cover}
There is an integer $N_T\ge3$ such that for every $n\ge N_T$, every
field of characteristic zero and every finite family of products as
above, the inclusion
\[
                \Op_1 P\subseteq\sum_{i\in M}\Op_1F_i
                         \tag{Cover}\label{eq:cover}
\]
implies $m\ge G$. If $m=G$, all products are nonzero,
$\Complete(M)$ holds, and $\Delta=\delta=n-1$.
\end{theorem}

The inclusions $Y_i\subseteq T_i$ embed the second kernel in the
first. When $m=G$ under the cover hypothesis, this map is onto
by equality of dimensions. At equality the recovered factors within each product are
independent. Then every single-slot omission is a derivative, and
the two kernel dimensions show that the diagonal actions account
for every tangent relation. The individual nonzero multiples of
the products remain free.

\subsection{Scope, formal verification, and the remaining finite range}\label{sub:scope}

Theorems~\ref{thm:rank}--\ref{thm:cover} are formulated as qualitative
statements with field-uniform existential thresholds, keeping the
algebraic and combinatorial mechanisms in Parts~\ref{part:core}
and~\ref{part:rigidity} free of numerical bookkeeping; replacing $N_M$
by $\max(N_M,N_T)$ if necessary and setting $N_W:=N_M$ ensures
$N_M=N_W\ge N_T$. For the
exact Chow rank equality $\operatorname{ChowRank}_K(\operatorname{perm}_n)=2^{n-1}$,
order two is elementary and the companion preprint~\cite{CompanionP310}
treats orders three through ten independently (none of our proofs depend
on~\cite{CompanionP310}; note also that the cover-rigidity conclusion
$\delta=n-1$ of Theorem~\ref{thm:cover} requires $n\ge 3$, since at $n=2$
the two matching monomials $X_{11}X_{22}$ and $X_{12}X_{21}$ form a
length-$2$ first-derivative cover with $Y_1=Y_2=0$ and $\delta=0$).
Indeed, the two monomials add to $P$. Each uses every row and
column once, so both zero-sum potentials kill each term. The four
first derivatives of $P$ span all four variables, while those of
one product of two linear forms span at most two dimensions. This
also proves the lower bound two for an exact expansion. For exact unrestricted Chow rank, Theorem~\ref{thm:rank} and the $n=2$
argument above leave the finite range $3\le n<N_M$ untreated within this
paper (or $4\le n<N_M$ when combined with the published $n=3$ result
of~\cite{IltenTeitler}); combining them with the independent companion
study for $3\le n\le 10$ reduces the remaining finite range to
$11\le n<N_M$. Explicit numerical thresholds
and intermediate-order quantitative bounds lie outside the scope of this
qualitative paper.

Table~\ref{tab:thresholds} summarizes the principal eventual numerical
conditions and case distinctions used in choosing the thresholds $N_M$,
$N_W$, and $N_T$. Although several quantities in the table depend on the
individual products and their derivative spaces, all resulting estimates
hold uniformly once $n$ exceeds a bound depending only on the fixed
absolute constants of the proof (never on the characteristic-zero field
$K$, the family length $m$, or the individual linear forms).

\begin{table}[ht]
\centering
\small
\caption{Summary of the principal field-uniform eventual thresholds
governing $N_M$, $N_W$, and $N_T$ across Parts~\ref{part:core} and~\ref{part:rigidity}.}
\label{tab:thresholds}
\begin{tabular}{@{}p{.21\linewidth}p{.21\linewidth}p{.50\linewidth}@{}}
\toprule
Threshold & Source sections & Principal estimates and case distinctions \\
\midrule
Local growth $N_{\rm loc}$ &
\S\ref{sec:how-much-dependence-can-a-random-sample-detect}--\S\ref{sec:choosing-the-next-query-and-returning-to-the-quadrics} &
Sampling deficiency branch $B < n^{-1/8}$ with $\Sample = 2^{-16001}$; fixed shift $C_b^{\rm sh}$ and cutoff $L_{\rm cut}$; split threshold $l = n^{1/4}$; tree discount $(1 + C_b^{\rm grow}/n)^{-k-1} \ge 1/2$ at depth $k$, harmonic cutoff selection, and final flag-table selection (Lemma~\ref{lem:local-growth}). \\[4pt]
Scalar rank $N_M$ &
\S\ref{sec:from-growth-to-the-order-of-the-products}--\S\ref{sec:the-last-products-and-the-strict-inequality} &
$n\ge\max(N_{\rm loc},1000)$, $p=\lceil n/2\rceil-2\ge5$,
$5\log n\le n^{3/40}$ and $C_{\rm big}\le n^{1/20}/2$.
Use witnesses at $v_{ip}>.99C_p$, which implies $\dim\Phi_{ip}>.99C_p$.
Use the early cut $\beta_{\XX}\le 2^{-.02n}$ and off-band bound
$8ne^{-16\sqrt n}$ (Lemma~\ref{lem:early-and-late-sources}),
both height bounds (Lemma~\ref{lem:height}) and the strict tail
$2^{-.0494n+O(\log n)}<1/2$ (Lemma~\ref{lem:tail-strict}). \\[4pt]
Weighted $N_W$ &
\S\ref{sec:sharpness}--\S\ref{sec:weighted} &
Set $N_W := N_M$; no new asymptotic threshold beyond the simultaneous guarantees of Theorem~\ref{thm:rank}. \\[4pt]
Cover rigidity $N_T$ &
\S\ref{sec:cover} &
$n \ge \max(N_{\rm loc}, 1000)$; displaced last sources $p_\alpha = \ell_\alpha - 2 \ge 5$, $2 \le s_\alpha \le p_\alpha - 2$; $\Lambda_0 + \Lambda_1 \le 200n^2\Et$; cover-side early-source/off-band cuts ($\max_\alpha\beta_\alpha \le 2^{-.02n}$, $\eta \le e^{-12\sqrt n}$) and strict tail coefficient $2^{-.0494n + O(\log n)} < 1/4$ (Lemma~\ref{lem:length}, assembled in Theorem~\ref{thm:cover}); replacing $N_M$ by $\max(N_M, N_T)$ ensures $N_M = N_W \ge N_T$. \\
\bottomrule
\end{tabular}
\end{table}

Section~\ref{sec:lean4} summarizes the scope and organization
of an independent end-to-end formal verification of
Theorems~\ref{thm:rank}--\ref{thm:cover} in Lean~4, together with four
open problems arising from our methods.
That formalization checks the qualitative field-uniform statements over
arbitrary fields of characteristic zero, while explicit numerical thresholds
and the English exposition remain outside its scope.
Appendix~\ref{app:notation} collects the notation used
throughout the paper, and Appendix~\ref{app:schatten} gives a
self-contained proof of the normalized Schatten inequalities used in
Section~\ref{sec:a-relative-trace-estimate-on-a-fixed-layer}.

\subsection{Strategy of the proof}\label{sub:architecture}

\paragraph{One pairing for the whole family.}
As Example~\ref{ex:n3-deletion} illustrates, derivatives of degree
$q\le n-2$ cannot by themselves detect a single deleted sign. Start
with a familiar calculation~\cite{NisanWigderson,Landsberg}.
Derivatives of order $j$ of the
permanent span the permanents of complementary submatrices. There are
$\binom nj^2$ of these, with disjoint monomial supports. Derivatives
of a product span at most $\binom nj$ dimensions, since we can record
which factors were differentiated. Division gives a lower bound of
$\binom nj$ products. Even at the middle this is smaller than the
answer by a factor of order $\sqrt n$, reflecting the subadditivity
barriers that limit single-matrix rank and shifted partial-derivative
methods in arithmetic complexity~\cite{EGOW,ELSW,GMOW}.

There is a suggestive coincidence here. Put $r=\lfloor n/2\rfloor$
and $h=n-r$. Starting at $r$ and at $h$, walk downwards in steps of
two, keeping both walks even when they agree. Add the binomial
coefficients at all places visited starting with the first landing
away from the middle (namely $r-2,r-4,\dots$ and $h-2,h-4,\dots$),
and include the middle coefficient just once. The sum is exactly
$2^{n-1}$: for odd $n$ the two walks visit $0,\dots,r-1$ once each
alongside the middle term, while for even $n$ they double the terms of
the same parity strictly below $r$, matching
$\sum_{k\equiv r\pmod 2}\binom{n}{k}=2^{n-1}$. For instance, when $n=8$
it is $70+2(28+1)$.
Why should one be allowed to add lower bounds coming from different
degrees? A single product contributes in every one of them.

The answer lies in what the elementary division discards. At each
degree let the same operator act on every product, and retain the
whole tuple of answers. Inside this image distinguish the tuples
obtained from operators killing $P$. They record dimensions spent
without producing a target derivative. The two middle images pair by
multiplying operators and summing with the original coefficients.
After discarding zero products and zero weights, the pairing on the
separate product spaces is perfect modulo the actual kernels.
On the joint images its rank is prescribed by $P$. Thus the dimensions
spent at the two ends compete for space
inside a \emph{single} direct sum. The precise identity is
\eqref{eq:bound-25}. It turns the question of adding the binomial
coefficients into a question of passing from one degree to the next
on each walk.

\paragraph{Advancing two degrees at a time.}
No nonzero first-order direction annihilates $P$.
There are, however, many quadrics annihilating $P$. Differentiating
twice in the same row is one example. Taking the difference of the
two diagonal derivatives of a rectangle is another. Multiply an
operator by any of these quadrics. Its new tuple belongs to the
distinguished space, and every zero coordinate of the old tuple
stays zero. Order the products and consider first those operators
vanishing on all predecessors of a given product. This converts the
passage up two degrees into a question about just that product.
Summing the resulting differences in dimension, divided by the
respective binomial coefficients, makes the intermediate kernel terms
cancel, leaving only the endpoints and the accumulated target
dimensions.

Imagine first that the factors are independent and that the quadrics
supply all pairs of factors. A leading word of length $j$ can then
be extended by any disjoint pair. Counting extensions in both directions
shows that the fraction of the layer occupied by the image cannot
decrease. Equality is rare. As soon as one word occurs, exchanging
one letter at a time forces every word to occur. This elementary
observation will eventually recover the individual products.

Two things can go wrong. A list of factors may satisfy linear
relations, and even independent factors may see only a proper space
of pairs. We keep the positions of the factors distinct, including
when the factors coincide. In this larger algebra the true derivative
space has two useful presentations as a quotient. We lift a subspace
to its full inverse image in each presentation and multiply there.
Taking the mean of the two answers makes the losses from the kernels
cancel between successive degrees. The amount left over at the middle
is precisely the loss in dimension of the original product there.
An estimate with a small absolute error per product would be of little
use when we sum over exponentially many products in search of a
discrepancy of one.

\paragraph{Finding the right coordinates.}
The longest part of the proof establishes the growth needed when the
space of pairs is incomplete. In the small-entrance case, suppose
the first bound of Lemma~\ref{lem:local-growth} fails. Among subspaces
of a proposed counterexample take one with the greatest shortfall.
This simple choice lets us iterate the bad inequality even in an
algebra full of zero divisors. Conversely, suitably chosen products
of quadrics admit a trace estimate after rescaling the coordinates.
It compares the dimensions on two layers of subsets. The error depends
on how much of the input space mixes presence and absence at a
typical site.
The two estimates together force a counterexample of appreciable
density, with a coordinate at which presence and absence have
appreciably different effects.

We can exploit such a coordinate by separating the words containing
it from the rest. We gain a little because a uniformly chosen word on the upper layer is more likely to contain the letter
than one on the lower layer. After this separation the next useful
letter may depend on which answer we received. We therefore build
a tree. After a fixed opening of compulsory reads, we choose each new
coordinate from the past answers and only then uncover a flag saying whether we may read it.
A skipped coordinate remains in the problem. Controlling the later
effect of these skipped coordinates is the reason for comparing
two different lengths of multiplication on the same extremal space.

We would like a table of flags for which every path is usable.
Conditioning on this at the outset can change the odds of the
next flag. Instead we first average under the original law, where
a read and a skip have a known ratio at every trial. A harmonic
average supplies one time at which to cut the entire tree. A bound
valid even for bad tables then allows us to select a good table at
that time. With the table fixed, we return to the original quadratic
multiplication. The bias from the first useful coordinate survives
the accumulated errors and contradicts the extremal choice.

\paragraph{From a dimension equality to the signs.}
A local gain alone says little about a product that contributes almost
nothing after its predecessors. To find out what those predecessors
can conceal, we lift relations among their derivatives and compare
different ways of differentiating once more. The resulting identities
can be tested on a square submatrix with just over $n$ cells.
There is a direction supported there which kills all the factors of
a given product, since it has only $n$ factors. On the permanent we can
still detect this direction by completing one cell to a matching.
This gives the comparison needed to sum the local inequalities.
A strict estimate for the remaining narrow products finishes the
lower bound.

At equality we can return to inequalities that were weakened along
the way. For the products with all pairs available the extension
count must be sharp in every order. Ultimately they have the same
kernel on the quadrics annihilating $P$. When both walks are odd
we never see the step from zero to two. We instead use the step
from one to three and prove that the resulting blocks of linear
forms are connected. A common quadratic kernel determines a common
choice of rows or columns. After scaling, the coordinates of a
column vector have equal squares. Dividing by one of its own entries
produces the signs over $K$.

Where in this reasoning did we really need coefficients? In the
middle pairing we can replace one operator by a list of operators,
one for each first derivative, and use the chosen lifts of those
derivatives in the products. A marked input has positive degree,
so its walk must start at degree one when read upwards. We choose
complementary endpoints accordingly, moving both away from the
middle when $4\mid n$. At equality we also lose the right to
isolate a product by its scalar coefficient.
Two equalities take its place. The first determines the common
quadratic kernel on the products with all pairs available. The second,
at the entrance to a band of degrees near the middle, extends quadratic
annihilation to every product. Once every product has been identified with a sign line, the
length bound excludes repetitions, so all sign classes occur exactly once. This proves rigidity from
\eqref{eq:cover} alone.

\subsection{The mechanism at \texorpdfstring{\(n=4\)}{n=4} and organization of the proof}\label{sub:walkthrough}

To illustrate the main ideas concretely before turning to general~\(n\),
consider the small case \(n=4\)
(\(G_4=2^3=8\), middle layers \(r=h=2\), \(C_2=\binom{4}{2}=6\),
\(C_0=1\)). Single-layer partial-derivative counting gives only
\(\dim\Op_2(\operatorname{perm}_4)/\max\dim\Op_2(F_i) = 36/6 = 6 < 8\). By contrast, the two
step-two walks descending from \(r=h=2\) to \(0\) yield
\(C_2 + 2C_0 = 6 + 2\cdot 1 = 8 = G_4\).

\begin{example}[Ideal versus degenerate summands at \(n=4\)]\label{ex:n4-walkthrough}
Compare three types of products \(F=F_i=L_1 L_2 L_3 L_4\) inside the labeled slot
algebra \(\BB_i=K[e_1,e_2,e_3,e_4]/(e_t^2)\) under the homomorphism
\(\phi_i:\Op\to\BB_i\) of Section~\ref{sec:products-and-derivative-spaces}
(satisfying \([e_S]\phi_i(q)=q(\prod_{t\in S}L_t)\) for \(q\in\Op_{|S|}\)):
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{A Glynn sign-form summand}
  \(F_{s,d,0}=\prod_{b=1}^4 L_b\) with \(L_b=\sum_{a=1}^4 d_a s_a X_{ab}\).
  Its four column factors are linearly independent, so \(\dim\Op_2(F)=6\).
  Since \(\phi_i(\partial_{ab})=d_a s_a e_b\), every \(2\times 2\) rectangle
  difference \(\partial_{ab}\partial_{a'b'}-\partial_{ab'}\partial_{a'b}\in\JJ\)
  maps to zero, whereas the repeated-row annihilators
  \(\partial_{ab}\partial_{ab'}\in\JJ\) (\(b\neq b'\)) map to
  \(d_a^2 s_a^2 e_b e_{b'}\neq 0\), producing all six pair monomials in
  \(\BB_{i,2}\). Hence the quadratic annihilator image \(J_i=\phi_i(\JJ)\subseteq\BB_{i,2}\)
  is full (\(\dim J_i=6\), so \(\Full(\{i\})\) holds). With no preceding
  products, \(v_{i0}=1\) and \(b_{i2}=6\), so the step from
  degree~\(0\) to degree~\(2\) is sharp with zero drop.
  \item \emph{First obstruction: linear dependence or repeated factors.}
  Take \(F=L_1^2 L_2 L_3\). Its second derivatives lie in the span of
  \(L_1^2,L_1L_2,L_1L_3,L_2L_3\), so \(\dim\Op_2(F)\le 4 < 6\).
  Keeping all four labeled slot positions distinct in \(\BB_i\) preserves the full
  \(6\)-dimensional ambient layer; lifting any subspace to its full preimage
  under the two dual quotient presentations \(Q_j^{\rm in}\simeq Q_j^{\rm out}\)
  (Section~\ref{sec:products-and-derivative-spaces}) adds the respective
  radical dimensions to the dimension of the subspace. For \(F\ne0\),
  both walks start at degree zero with zero radicals. At degree two,
  averaging over the two presentations and summing over both walks
  gives a total correction of \((l_2+d'_2)/6=(6-H_2)/6\).
  \item \emph{Second obstruction: independent factors with an incomplete pair space.}
  Take the four linearly independent factors
  \(L_1=X_{11}+X_{12}\), \(L_2=X_{22}+X_{21}\),
  \(L_3=X_{11}-X_{12}\), and \(L_4=X_{22}-X_{21}\).
  Although \(L_1,\dots,L_4\) are linearly independent, their quadratic
  combination
  \(\frac{1}{2}(L_1 L_2+L_3 L_4)=X_{11}X_{22}+X_{12}X_{21}\)
  is a \(2\times 2\) subpermanent in \(\Op_2(\operatorname{perm}_4)\). Every operator
  \(q\in\JJ=\Ann(\operatorname{perm}_4)_2\) therefore annihilates \(L_1 L_2+L_3 L_4\), forcing
  \([e_{\{1,2\}}]\phi_i(q)+[e_{\{3,4\}}]\phi_i(q)=q(L_1 L_2+L_3 L_4)=0\) and
  cutting \(J_i=\phi_i(\JJ)\) to a proper subspace of \(\BB_{i,2}\).
  In fact it is this entire hyperplane. The images of
  \(\partial_{11}^2,\partial_{22}^2,\partial_{11}\partial_{21},
  \partial_{12}\partial_{22},\partial_{11}\partial_{22}-\partial_{12}\partial_{21}\)
  are independent. In a relation with coefficients \(a,b,c,d,e\), the
  coordinates \(13,24\) give \(2a=2b=0\), and \(12,14,23\) give
  \(c+d=0,\,-c+d+2e=0,\,c-d+2e=0\), respectively.
  Thus \(\dim J_i=5\). Any linear combination of the six pair products
  that lies in \(\PP_2\) has its coefficient vector orthogonal to \(J_i\)
  and is therefore a multiple of \(L_1L_2+L_3L_4\).
\end{enumerate}

\noindent In large orders, the second obstruction is handled by
Lemma~\ref{lem:local-growth} in the small-entrance regime \(B<n^{-1/8}\):
a strict failure of its first bound yields a subspace of maximal shortfall,
balanced multipliers and the relative trace estimate force positive density,
Section~\ref{sec:finding-a-slot-that-changes-the-density} supplies an
influential slot, and the ensuing adaptive queries contradict the
shortfall. For large entrance loss we use Lemma~\ref{lem:big-head} instead.
\end{example}

\noindent The general-\(n\) proof proceeds in four steps, starting from either an exact
expansion \(P=\sum_{i=1}^m\lambda_i F_i\) (Theorems~\ref{thm:rank} and~\ref{thm:weighted})
or an unweighted cover \(\Op_1 P\subseteq\sum_{i=1}^m\Op_1 F_i\)
(Theorem~\ref{thm:cover}):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,nosep]
  \item \emph{Local algebra and trace estimates}
  (Sections~\ref{sec:products-and-derivative-spaces}--\ref{sec:a-relative-trace-estimate-on-a-fixed-layer}):
  construct the labeled slot algebra \(\BB_i\), the dual presentations
  \(Q_j^{\rm in}\simeq Q_j^{\rm out}\), sampling deficiency, single-slot
  filtrations, balanced multipliers \(W\), and the relative Schatten trace estimate.
  \item \emph{Two-step local growth}
  (Sections~\ref{sec:from-an-extremal-space-to-positive-density}--\ref{sec:choosing-the-next-query-and-returning-to-the-quadrics}):
  combine the coarse bound (Lemma~\ref{lem:big-head}) with the small-entrance
  extremal, influence, and adaptive-query argument to prove Lemma~\ref{lem:local-growth}.
  \item \emph{Global lower bounds via two independent assemblies}:
  the scalar branch
  (\S\ref{sec:from-growth-to-the-order-of-the-products}--\S\ref{sec:the-last-products-and-the-strict-inequality})
  uses a five-class ordering, subboard witnesses, central pairing, and strict tail
  estimates to prove Theorem~\ref{thm:rank} (\(m\ge 2^{n-1}\)); the cover branch
  (\S\ref{sec:cover}, independent of \S\ref{sec:weighted}) pairs ordinary and marked
  layers with displaced endpoints to obtain the cover bound \(m\ge 2^{n-1}\).
  \item \emph{Equality classification and summation kernels}:
  at \(m=2^{n-1}\), the shared rigidity core (\S\ref{sec:sharpness}: \(\Full\),
  common \(\JJ\)-kernel, and \(Z_1=V\) imply \(\Line\)) yields both
  Theorem~\ref{thm:weighted} (\S\ref{sec:weighted}, scalar weights) and
  Theorem~\ref{thm:cover} (\S\ref{sec:cover}, complete sign form and
  \(\Delta=\delta=n-1\)).
\end{enumerate}

\paragraph{How to read this paper on a first pass.}
\begin{itemize}[leftmargin=1.6em]
  \item \emph{Twenty-minute overview:} read Section~\ref{sec:intro} (including
  Section~\ref{sub:walkthrough}, Example~\ref{ex:n4-walkthrough}, and the Quick
  Symbol Guide below) together with Section~\ref{sec:products-and-derivative-spaces} (slot algebras and dual
  presentations), the concluding assembly in
  Section~\ref{sec:the-last-products-and-the-strict-inequality}, and the
  shared rigidity lemmas of Section~\ref{sec:sharpness}.
  \item \emph{Core local growth argument (Part~\ref{part:core}):}
  Sections~\ref{sec:from-an-extremal-space-to-positive-density}--\ref{sec:choosing-the-next-query-and-returning-to-the-quadrics}
  can be read first by taking Proposition~\ref{prop:trace-estimate}
  and the complementary estimate of
  Lemma~\ref{lem:projected-trace-and-complement} as given.
  \item \emph{Rigidity and formal verification:} readers interested in how
  sign form is reconstructed without scalar coefficients may jump directly from
  Section~\ref{sec:sharpness} to Section~\ref{sec:cover} (which does not use
  Section~\ref{sec:weighted}), and see Section~\ref{sec:lean4} for the Lean~4
  formalization map.
\end{itemize}

\paragraph{Organization of the paper.}
The table below summarizes how the sections assemble into
Theorems~\ref{thm:rank}--\ref{thm:cover}. In particular,
Section~\ref{sec:sharpness} isolates the common rigidity argument used by
both uniqueness proofs, while Section~\ref{sec:cover} proves
Theorem~\ref{thm:cover} directly from Part~\ref{part:core}
and Section~\ref{sec:sharpness} without invoking Theorem~\ref{thm:weighted}.

\begin{center}
\small
\begin{tabular}{@{}p{.26\linewidth}p{.69\linewidth}@{}}
\toprule
Sections / Results & Role in the proof\\
\midrule
Section~\ref{sec:products-and-derivative-spaces} &
Labeled slot algebra $\BB$, dual quotient presentations
$Q_j^{\rm in}\simeq Q_j^{\rm out}$, common-input ranks, and sharp
two-step shadows.\\[3pt]
Sections~\ref{sec:how-much-dependence-can-a-random-sample-detect}--\ref{sec:a-relative-trace-estimate-on-a-fixed-layer} &
Sampling deficiency, single-slot filtration and common prefix
(Lemma~\ref{lem:a-common-prefix}), balanced multipliers $W$, and the
relative trace estimate (Proposition~\ref{prop:trace-estimate}).
The proof runs from Lemma~\ref{lem:positive-representation}
through Lemmas~\ref{lem:reversal-and-a-stacked-commutator}--\ref{lem:rows-and-their-joint-fourth-norm}
to Lemma~\ref{lem:projected-trace-and-complement}, using
Lemma~\ref{lem:schatten} of Appendix~\ref{app:schatten}.\\[3pt]
Sections~\ref{sec:from-an-extremal-space-to-positive-density}--\ref{sec:choosing-the-next-query-and-returning-to-the-quadrics} &
Iteration on an extremal subspace and the coarse bound
(Lemma~\ref{lem:big-head}). For small entrance loss, positive density
under strict failure, Johnson-scheme influence, adaptive queries and
quadratic pattern weights (Lemma~\ref{lem:the-quadratic-pattern-weights})
yield Lemma~\ref{lem:local-growth}.\\[3pt]
Sections~\ref{sec:from-growth-to-the-order-of-the-products}--\ref{sec:the-last-products-and-the-strict-inequality} &
Radical averaging, five-class ordering, cubic/quintic witnesses on one
subboard, a single central pairing, height and strict tail bounds
(including Lemma~\ref{lem:the-stronger-of-two-bounds}), completing
\textbf{Theorem~\ref{thm:rank}}.\\[3pt]
Section~\ref{sec:sharpness} &
Shared rigidity core: $\Full$, identical quadratic kernels on $\JJ$,
and $Z_1=V$ force sign form over $K$.\\[3pt]
Section~\ref{sec:weighted} &
Sharp height equality, simultaneous isolation, arbitrary-order
sharpness and odd-arm connectivity, recovering signs and coefficients
for \textbf{Theorem~\ref{thm:weighted}}.\\[3pt]
Section~\ref{sec:cover} &
Displaced ordinary/marked endpoints, cover recovery, single central
height, and cover-side local growth (Lemmas~\ref{lem:recover}, \ref{lem:central},
and~\ref{lem:growth}), original-order projection, subboard transfer,
and early/late ranges (Lemmas~\ref{lem:projection}, \ref{lem:transfer},
and~\ref{lem:early}), two vanishing steps, and double-kernel dimensions
$\Delta=\delta=n-1$ for \textbf{Theorem~\ref{thm:cover}} (independent
of Theorem~\ref{thm:weighted}).\\[3pt]
Section~\ref{sec:lean4} &
Scope and organization of the end-to-end Lean~4 formalization, plus open problems.\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Quick symbol guide.}
For quick reference before reading Parts~\ref{part:core}--\ref{part:rigidity}
(a full symbol index appears in Appendix~\ref{app:notation}):
$P=\operatorname{perm}_n(X)$, $G=G_n=2^{n-1}$, $C_j=\binom{n}{j}$, and
$\Sigma_n=\{s\in\{\pm 1\}^n:s_1=1\}$;
$\Op_j=\operatorname{Sym}^j(V^*)$ acts by $j$-th partial derivatives, with
quadratic annihilator $\JJ=\Ann(P)_2$;
$\BB_i$ (homogeneous piece $\BB_{i,j}$) is the square-free algebra on the
$n$ labeled slots of parent $i$, with slot homomorphism $\phi_i:\Op\to\BB_i$,
quadratic annihilator image $J_i=\phi_i(\JJ)$, and
dual quotient presentations $Q_j^{\rm in}\simeq Q_j^{\rm out}$;
$Y_v^{[j]}$ are the filtered node spaces along a slot-query tree
(distinct from the diagonal-action spaces $Y_i$ defined in Section~\ref{sec:intro});
$\Line(E)$ and $\Complete(E)$ denote sign-form and complete bijective
sign-form families; and $\Delta,\delta$ are the nullities of summation on
$\bigoplus_i T_i$ and $\bigoplus_i Y_i$.

\clearpage
\setcounter{tocdepth}{1}
\begingroup\small\tableofcontents\endgroup
\clearpage
\flushbottom

\part{Growth in the algebra of labeled factors}\label{part:core}

We prove Theorem~\ref{thm:rank}. The argument begins and ends
with the whole family of products. Between these two points we spend
some time with a single product, asking how much of its multiplication
table can be recovered from the quadrics of the permanent. Readers
wishing to see first where the local estimate enters may go from
\eqref{eq:bound-1} to Section~\ref{sec:from-growth-to-the-order-of-the-products} and return to its proof afterwards.

\section{Products and derivative spaces}\label{sec:products-and-derivative-spaces}

When two factors of a product coincide, a derivative no longer reveals
which factor was differentiated. To separate combinatorial bookkeeping
from linear dependence among the factors, we first record the labeled
positions of the factors and then divide out precisely the ambiguity
that differentiation cannot detect. Taking this quotient in two natural
ways introduces an inner and an outer radical whose mean dimension accounts
for the boundary terms of the proof.

\subsection{Keeping track of the factors}
Call a product $F_i$ a \emph{parent} and a labeled position $t$ in
it a \emph{slot}. Write $L_{it}=\sum_g l_{it,g}X_g$, with $g$ ranging
over the cells $[n]^2$. In the identity of Section~\ref{sec:intro}
we require, for every multi-index $\alpha$ of weight $n$,
\[
 \sum_{i\in M}\lambda_i
 \sum_{\substack{f:[n]\to[n]^2\\ |f^{-1}(g)|=\alpha_g\ \forall g}}
      \prod_{t=1}^n l_{it,f(t)}
 =\begin{cases}
    1&\text{if $\alpha$ is the incidence vector of a matching of size $n$,}\\
    0&\text{otherwise.}
  \end{cases}
\]
For a lower bound we discard zero coefficients and zero parents.
Every remaining slot is nonzero. The width of a parent is
$w_i=\dim\Span_t L_{it}$. Any order of the parents carries their entire
slot lists and coefficients with them.

Write $C_j=\binom nj$, $r=\lfloor n/2\rfloor$, $h=n-r$, $p=h-2$
and $d=C_r=C_h$. This scalar $d$ will always be distinguished from
the vector of row scalings in $F_{s,d,o}$. For one parent suppress
$i$ and form the commutative algebra
\[
 \BB=K[e_t:t\in[n]]/(e_t^2:t\in[n]),\qquad
 e_S=\prod_{t\in S}e_t .
\]
The basis of $\BB_j$ is indexed by $\Sub([n],j)$, the $j$-element
subsets of $[n]$. Multiplication takes disjoint unions and gives
zero on overlap. Taking the coefficient of $e_{[n]}$ in a product
therefore pairs complementary layers perfectly. Let $\phi:\Op\to\BB$
be the algebra homomorphism determined by
\[
          f\longmapsto\sum_t f(L_t)e_t\qquad(f\in\Op_1).
\]
For a fixed parent we write $\Phi_1=\phi(\Op_1)$ for the linear slot
image and $\Phi_j=\Phi_1^j=\phi(\Op_j)$ for $0\le j\le n$, with
$\Phi_0=K$. Set
\[
 \mathfrak R_j=\Phi_{n-j}^{\perp}\subseteq\BB_j,\qquad
 l_j=\dim(\Phi_j\cap\mathfrak R_j),\qquad
 d'_j=\dim\mathfrak R_j=C_j-\dim\Phi_{n-j}.
\]

\begin{lemma}[Two presentations of the derivative space and quadrics on the board]\label{lem:two-presentations-of-the-derivative-space}
For a single parent $F$ and every $0\le j\le n$, there are natural
isomorphisms
\[
 \Op_j/\Ann(F)_j\simeq Q_j^{\rm in}
 =\Phi_j/(\Phi_j\cap\mathfrak R_j)
 \xrightarrow{\ \sim\ } Q_j^{\rm out}
 =(\Phi_j+\mathfrak R_j)/\mathfrak R_j .
\]
Both quotients have dimension $H_j=\dim\Phi_j-l_j=H_{n-j}\le C_j$, and
multiplication by $\Phi_1$ descends to them for $j<n$.
The annihilator ideal $I^P=\Ann(P)$ is generated by
$\JJ=I^P_2$, spanned by the products of two cell derivatives sharing a
row or column (squares included) and the differences of the two diagonal
products of rectangles; in particular $I^P_0=I^P_1=0$. For every
$0\le j\le n$, the joint kernel of $\JJ$ in $\operatorname{Sym}^j V$
is precisely $\PP_j=\Op_{n-j}P$, of dimension $C_j^2$, and every
nonzero form in $\PP_j$ has first-derivative rank at least $j^2$
(hence requires at least $j^2$ linear variables in any presentation).
\end{lemma}

\begin{proof}
For $f\in\Op_j$ and $|S|=j$, Leibniz's rule gives
\[
             [e_S]\phi(f)=f\left(\prod_{t\in S}L_t\right).
\]
In equal degrees, the differential pairing
$\Op_{n-j}\times\operatorname{Sym}^{n-j}V\to K$ has matrix
$\operatorname{diag}(\alpha!)$ (with $\alpha!=\prod_g\alpha_g!$) in
monomial bases, which is invertible over $K$ in characteristic zero.
Hence $fF=0$ if and only if $g(fF)=0$ for every $g\in\Op_{n-j}$.
Because $\phi$ is an algebra homomorphism and $|[n]|=n$, Leibniz's rule
gives $g(fF)=(gf)(F)=[e_{[n]}]\phi(gf)=[e_{[n]}](\phi(g)\phi(f))$.
Thus $fF=0$ holds precisely when
$\phi(f)\in\Phi_{n-j}^{\perp}=\mathfrak R_j$.

This establishes the first isomorphism. For the second, send the class
of $u\in\Phi_j$ to its class in $(\Phi_j+\mathfrak R_j)/\mathfrak R_j$;
before passage to the quotient, the kernel on $\Phi_j$ is exactly
$\Phi_j\cap\mathfrak R_j$. Factoring out the left and right radicals of
the complementary pairing restricted to $\Phi_j\times\Phi_{n-j}$ yields
a perfect pairing, whence $H_j=H_{n-j}\le C_j$. Moving a linear factor
in $\Phi_1$ across the top pairing shows that
$\Phi_1\mathfrak R_j\subseteq\mathfrak R_{j+1}$, and the same inclusion
holds for the inner radicals because $\Phi_1\Phi_j=\Phi_{j+1}$.

Turning to $P$, every quadric in the stated spanning set annihilates
$P$. Modulo the ideal they generate, any monomial containing a repeated
row or column vanishes, while among partial matchings we may exchange
any two matched columns so that only the underlying $j\times j$ board
of rows and columns matters. Applying one representative per board to
$P$ produces the complementary subpermanents of degree $n-j$, which
have pairwise disjoint monomial supports (down to the empty permanent
$1$). Above degree $n$ every monomial repeats a row. Thus $\JJ$
generates $I^P$ in every degree, giving $I^P_0=I^P_1=0$ and
$\dim\PP_j=\dim(\Op_{n-j}/I^P_{n-j})=C_j^2$. By factorial duality,
$\PP_j$ is precisely the joint kernel of $\JJ$ in
$\operatorname{Sym}^j V$. Finally, for a nonzero $p\in\PP_j$ with
$j\ge1$, choose a $j\times j$ board with nonzero matching coefficient
$\lambda$. For each cell $g$ of the board, choose a matching on the
remaining $j-1$ rows and columns. Its differential operator applied to
$\partial_h p$, for $h$ on this board, gives $\lambda$ if $h=g$ and
zero otherwise. Indeed, only $g$ completes that matching without an
axis collision. These tests separate all $j^2$ derivatives, also when
$j=1$ and the testing matching is empty. The bound at $j=0$ is trivial.
If $p$ is a polynomial expression in $b$ linear forms, every direction
annihilating those forms annihilates $p$ by the product rule. The
first-derivative map therefore has rank at most $b$, giving $b\ge j^2$.
\end{proof}

When several parents $F_i$ are present we restore the index $i$ and
write $\Phi_{ij}$, $\mathfrak R_{ij}$, $Q_{ij}^{\rm in}$,
$Q_{ij}^{\rm out}$ and $H_{ij}$.

\begin{example}[Inner and outer radicals for repeated slots]
Take $n=4$, $j=2$ and $L_1=L_2=L_3=L_4=L\ne0$.
Choose $f$ with $f(L)=1$. The six-dimensional layer contains just one
line of evaluations, spanned by
\[
               u=\phi(f^2)=2\sum_{|S|=2} e_S .
\]
Each pair has one complement, so $u^2=24e_{[4]}$. The line meets its
orthogonal hyperplane only at zero. Thus the inner radical has
dimension $0$, the outer radical dimension $5$, and both quotients
dimension $1$. In particular the full preimage of the zero subspace
depends on which presentation we use.
\end{example}

For $x_g=\phi_i(\partial_g)$ (writing $\partial_g=\partial/\partial X_g$
for a cell $g\in[n]^2$) there are likewise two steps in forming
the quadratic image. First take the image $J_0$ of $\JJ$ in the
ordinary symmetric square $\operatorname{Sym}^2\Phi_1$. Multiplication
in $\BB_i$ then gives $J=J_i=\phi_i(\JJ)\subseteq\BB_{i,2}$. We will
need information about $J_0$ even though it is $J$ that acts on the
subset layers.

\subsection{One operator acting on many products}

Fix $E\subseteq M$. The evaluations $B_E f=(fF_i)_{i\in E}$ and
$C_P f=fP$ have the same domain $\Op_j$. Put
\[
\begin{aligned}
 I^F_j(E)&=\ker B_E=\bigcap_{i\in E}\Ann(F_i)_j,&
 Z_j(E)&=\sum_{i\in E}\Op_{n-j}F_i,\\
 z_j&=\dim Z_j(E),& c_j&=\dim(Z_j(E)\cap\PP_j).
\end{aligned}
\]
The intersection measures how much of the target is already present.
The next lemma expresses the shortfall on the original operator space,
where the order of the parents can be used.

\begin{lemma}[Common columns]\label{lem:common-columns}
We have
\[
 k_j=\rk(B_E|_{I^P_j})=z_j-c_j,\qquad
 R_j=\rk(C_P|_{I^F_j(E)})=C_j^2-c_j .
\]
When $E$ consists of the predecessors of $i$, let $V_{ij}$ and
$N_{ij}$ be the images in the quotient of Lemma~\ref{lem:two-presentations-of-the-derivative-space} of
$I^F_j(E)$ and $I^F_j(E)\cap I^P_j$, respectively.
Their dimensions $v_{ij},b_{ij}$ are the increments of $z_j,k_j$
when $i$ is adjoined.
\end{lemma}

\begin{proof}
Identify $(\operatorname{Sym}^{n-j}V)^*$ with $\Op_{n-j}$ and
$\Op_j^*$ with $\operatorname{Sym}^j V$ via constant-coefficient
differentiation. For $f\in\Op_j$ and $g\in\Op_{n-j}$ the pairing
satisfies $\langle g, fF_i\rangle=(gf)(F_i)=\langle f, gF_i\rangle$
and likewise $\langle g, fP\rangle=\langle f, gP\rangle$. The algebraic
transposes $B_E^\top$ and $C_P^\top$ therefore have images $Z_j(E)$ and
$\PP_j$, respectively. Consequently the joint map $(B_E,C_P)$ has rank
\[
 \dim(Z_j(E)+\PP_j)=\dim Z_j(E)+\dim\PP_j-\dim(Z_j(E)\cap\PP_j)
 =z_j+C_j^2-c_j.
\]
Projecting onto one component first and computing the rank of the other
on the kernel of that projection gives $\rk(B_E,C_P)=C_j^2+k_j$ in one
order and $\rk(B_E,C_P)=z_j+R_j$ in the other, yielding both formulas.
Applying the same calculation to the old coordinates $E$ and the new
coordinate $i$, first on all of $\Op_j$ and then on $I^P_j$, identifies
$v_{ij}$ and $b_{ij}$ with the increments of $z_j$ and $k_j$.
\end{proof}

In particular $v_{ij}-b_{ij}\ge0$ is the increment of $c_j$. Brackets
$[Q]$ on a rank denote its change over a consecutive segment $Q$ of
the chosen order. For a quadric in $\JJ$, multiplication preserves
every previous zero and kills the target, so
$J_i V_{ij}\subseteq N_{i,j+2}$. We wish to compare the normalized
dimensions $v_{ij}/C_j$ and $b_{i,j+2}/C_{j+2}$.

The benchmark case is a parent whose slots are linearly independent
(hence $\Phi_{i,1}=\BB_{i,1}$ and all radicals vanish) and whose
quadratic image is full, $J_i=\BB_{i,2}$. Write $\Full(E)$ when every
parent $i\in E$ enjoys both properties. For such a parent two-step
growth is immediate and strictly rigid.

\begin{lemma}[Strict two-step shadow]\label{lem:shadow}
Suppose $j+2\le n$, $\Full(\{i\})$, and $V_{ij}\le\BB_{i,j}$,
$N_{i,j+2}\le\BB_{i,j+2}$ satisfy $J_i V_{ij}\subseteq N_{i,j+2}$.
Writing $v_{ij}=\dim V_{ij}$ and $b_{i,j+2}=\dim N_{i,j+2}$, we have
\[
 g_{ij}=\frac{b_{i,j+2}}{C_{j+2}}-\frac{v_{ij}}{C_j}\ge0 .
\]
Equality holds if and only if $(v_{ij},b_{i,j+2})=(0,0)$ or
$(C_j,C_{j+2})$.
\end{lemma}

\begin{proof}
Give slot $t$ weight $2^{t-1}$ and take the least-weight words as
pivots (colexicographic order) in an echelon basis of $V_{ij}$. Because
$J_i=\BB_{i,2}$, multiplying a leading $j$-word by any disjoint pair
produces a leading $(j+2)$-word of $J_i V_{ij}\subseteq N_{i,j+2}$.
Double-counting extensions in the bipartite inclusion graph between
layers $j$ and $j+2$ gives
$\binom{n-j}{2}v_{ij}\le\binom{j+2}{2}b_{i,j+2}$, which rearranges to
$g_{ij}\ge0$. At equality, every $(j+2)$-word reached from a leading
word of $V_{ij}$ must have all $\binom{j+2}{2}$ of its $j$-subsets
present among the leading words of $V_{ij}$. Since $j+2\le n$, any two
$j$-words differing by a single letter exchange share a common
$(j+2)$-extension; as single exchanges connect the $j$-layer, a single
nonzero vector in $V_{ij}$ forces all $C_j$ words to occur (at $j=0$
there is only the empty word). Thus equality forces $(v_{ij},b_{i,j+2})$
to be $(0,0)$ or $(C_j,C_{j+2})$.
\end{proof}

\subsection{The estimate for one position}

Call the two walks in Subsection~\ref{sub:architecture} the \emph{arms}.
For $a=-,+$ their endpoints are $\ell_-=r,\ell_+=h$ and the sources are
$\mathcal L_a=\{\ell_a-2,\ell_a-4,\ldots\}\cap\mathbb Z_{\ge0}$.
Both labels count when $r=h$. Throughout
Sections~\ref{sec:products-and-derivative-spaces}--\ref{sec:the-last-products-and-the-strict-inequality},
we assume $n$ is sufficiently large (uniformly in the field, parents,
orders, and spaces), ensuring in particular that the band entrances
$s_a$ below are nonnegative and $p=\lceil n/2\rceil-2\ge 5$. Round
$r-\lceil4n^{3/4}\rceil$ upwards
to the parity of $\ell_a$ to obtain $s_a$, the entrance to the band.
Write $\sum_{\mathrm{all}}$ for a sum over all pairs $(a,j)$ with
$j\in\mathcal L_a$ and $\sum_{\mathrm{band}}$ when we further require
$j\ge s_a$. To leave room for one reflection across the middle, we also
use the enlarged window $|j-n/2|\le4n^{3/4}+10$.

Write $\den$ for dimension divided by the size of the entire current
subset layer and put $\mu(x)=\min(x,1-x)$. We use natural logarithms
unless indicated otherwise. Normalized comparisons take place over
the reals. Constants in $O,o,\ll,\gg$ are uniform in the field,
parents, orders and spaces once the stated parameters are fixed.
In particular $o(g)$ for $g\ge0$ is bounded in modulus by
$\varepsilon g$ beyond a common threshold for each $\varepsilon>0$,
even at $g=0$.

At a position $i$ put $\lambda_j^{\rm root}=(l_j+d'_j)/2$ and
$g_{ij}=b_{i,j+2}/C_{j+2}-v_{ij}/C_j$. There are three ways to
detect a loss at this position. We may have a large radical at one
of the entrances, a layer of intermediate density in the band, or
an imperfect transition at the last step to $h$. Measure them by
\[
\begin{aligned}
 B_i&=\sum_a\lambda_{s_a}^{\rm root}/C_{s_a},&
 M_i&=\max_{\substack{a,\ j\in\mathcal L_a\\j\ge s_a}}\mu(v_{ij}/C_j),\\
 A_i&=\mu(v_{ip}/C_p)+\mu(b_{ip}/C_p)+
 \one_{2v_{ip}\le C_p}b_{ih}/d,&
 \Gamma_i&=B_i+M_i+A_i .
\end{aligned}
\]
The sum of the signed differences alone need not control these losses.
Include the missing middle dimension by setting
$P_i=1-H_{ir}/d+\sum_{\mathrm{band}}g_{ij}$.
Our objective, proved in Lemma~\ref{lem:passage-through-both-quotients}, is
\[
 \Gamma_i\le(36n^2+11)P_i\le100n^2 P_i. \tag{1}\label{eq:bound-1}
\]
For the next several sections we fix one parent and write $B=B_i$.
The difficulty is to obtain an error that vanishes with $B$.

\section{Detecting linear dependence by random sampling}\label{sec:how-much-dependence-can-a-random-sample-detect}
Two products with equally many independent factors can behave quite
differently in the middle degrees. A single dependence involving all
the slots is almost invisible there, whereas many short dependences
can destroy most of a layer. To distinguish these regimes using only
information at the entrances to the bands, we measure the deficiency
of a random subset of slots in two complementary ways: first with high
relative precision at a tiny sampling rate, and then at arbitrary fixed
rates approaching one half, recording in self-contained form
Hoeffding's exponential tail inequality for hypergeometric sampling
without replacement~\cite{Hoeffding}.

For one product put
\[
 w(S)=\dim \Phi_1|_S=\dim\langle L_t:t\in S\rangle,\qquad
 w=w([n]),\qquad \nu(S)=|S|-w(S).
\]
Adjoining a slot increases $\nu$ by one precisely when the new form
lies in the span of the old ones. Thus the increment increases weakly
with the set to which we adjoin it. We write $N_k=\Exp_{|S|=k}\nu(S)$
for the uniform mean, and $\Exp_x$ for the law in which each slot
enters independently with probability $x$.

Here and throughout the local argument we allow either of the following
choices of endpoints. In the first we take $(r,h)$. In the second we take
\[
 (r-1,r+1),\quad (r,r+1),\quad (r,r),\quad (r+1,r)
\]
for $n\equiv0,1,2,3\pmod4$, respectively. For each endpoint $\ell_a$,
round $r-\lceil4n^{3/4}\rceil$ up to its parity to obtain $s_a$.
The band runs from $s_a$ to $\ell_a$ in steps of two. Its sources
exclude the endpoint. In either choice the entrance loss is
\[
 B=B_i=\sum_a\frac{l_{s_a}+d'_{s_a}}{2C_{s_a}} .
\]
We count equal entrances twice. Write $\delta^{\rm slot}_j=1-\den\Phi_j$
for every layer. Each complementary layer $k=n-s_a$
then satisfies $k/n\to1/2$ and
$\delta^{\rm slot}_k=1-\den\Phi_k=d'_{s_a}/C_{s_a}\le2B$.
This identity is the reason for measuring the loss at the entrances.

\begin{lemma}[A coarse alternative]\label{lem:a-coarse-alternative}
For all sufficiently large $n$, if
\[
 \Exp_{.49}2^{-\nu}\le(n+1)^{-14}, \tag{2}\label{eq:bound-2}
\]
then $\den\Phi_j\le n^{-12}$ throughout the enlarged window.
Otherwise $w>n/10$, $N_{\lfloor n/32\rfloor}=O(\log n)$, and
$w(S)\ge |S|/33-O(\log n)$ for every $S\subseteq[n]$.
Moreover, if $H$ counts marked points in $t>0$ draws (either without
replacement from a population of size $M\ge t$, or independently) with
marked fraction $x$, then $\Pr(|H-tx|\ge z)\le 2e^{-2z^2/t}$ for all $z\ge 0$.
\end{lemma}

\begin{proof}
We first describe a splitting argument that will also be used for
sampling below. Let $S$ be a set of $m$ available slots and $H$ a
disjoint set of excluded slots. Consider a space $V$ of vectors indexed
by the $k$-subsets of $S$ with the following property. For $k>0$, any
$v\in V$ and any $(k-1)$-subset $T$ of $S$, the entries $v_{T\cup\{i\}}$,
$i\in S\setminus T$, are the values on $L_i$ of one linear functional
vanishing on all $L_h$, $h\in H$. Initially take $V=\Phi_j$, $k=j$,
$S=[n]$, $H=\varnothing$. The property follows by fixing the other
$j-1$ factors in the evaluation formula of
Lemma~\ref{lem:two-presentations-of-the-derivative-space}.

At $i\in S$ split the dimension into the rank on words containing $i$
and the dimension of the kernel of that projection. Strip $i$ from the
projected words. The image and kernel have the same property on
$S'=S\setminus\{i\}$ with parameters $(k-1,H)$ and $(k,H\cup\{i\})$,
respectively. For the image use a lift and include $i$ among the fixed
factors. For the kernel the functional also vanishes on $L_i$.
If $L_i$ is spanned by the forms on $H$, the image is zero.

Put $p=1-j/n$, $z=1-(1-p)/p$ and
\[
 F(H,S)=\Exp_{A\subseteq S,\,p}z^{\nu(H\cup A)-\nu(H)}
\]
under independent sampling, with $0^0=1$. We claim
\[
 (1-p)^k p^{m-k}\dim V\le F(H,S).
\]
If $L_i$ is outside the span on $H$, conditioning on membership of $i$
gives
\[
 F(H,S)=(1-p)F(H,S')+pF(H\cup\{i\},S').
\]
Otherwise both residual exponents agree and $1-p+pz=p$, giving
$F(H,S)=pF(H\cup\{i\},S')$. Thus $F(H,S)\ge p^m$ by induction, even
for negative $z$. The same recursions and the dimension split prove
the claim by induction. For $k=0$ use $\dim V\le1$, and omit any child
with no words. At the root the binomial mass at its mode $j$ is at
least $1/(n+1)$, so
\[
 \den\Phi_j\le(n+1)F(\varnothing,[n])
 \le(n+1)\Exp_p |z|^\nu\le(n+1)\Exp_{.49}2^{-\nu}.
\]
The last step uses monotonicity of $\nu$ and the eventual bounds
$p\ge.49$, $|z|\le1/2$ in the window. This proves the first alternative.

For the other alternative we compare two sampling rates. Whenever
$0\le p,q\le1$, $u\ge0$ and $q\le pe^{-u}$, every function $G$ with
increments in $[0,1]$ satisfies
\[
 \Exp_p e^{-uG}\le e^{-u\Exp_q G}.
\]
Fix one coordinate and apply induction to the two restrictions of $G$.
Let $a,b$ be their means when that coordinate is fixed to zero and one,
respectively, with all other coordinates sampled at rate $q$. Then
$d=u(b-a)\in[0,u]$. After factoring out $e^{-ua}$ it suffices that
\[
 1-p+pe^{-d}\le1-pde^{-d}\le1-qd\le e^{-qd},
\]
which follows from $1+d\le e^d$ and $q\le pe^{-d}$.
Taking $G=\nu$, $p=.49$, $u=\log2$ and $q=49/200$, failure of
\eqref{eq:bound-2} gives $\Exp_q\nu<21\log(n+1)$.
For every $S$, intersecting with a random sample $A$ gives
$|A\cap S|\le w(S)+\nu(A)$, hence
$w(S)\ge q|S|-21\log(n+1)$. This implies both width bounds.
For $k=\lfloor n/32\rfloor$, the estimate
$qn\le k+n\Pr_q(|A|\ge k)$ gives $\Pr_q(|A|\ge k)\ge1/5$.
Since the $N_k$ increase by permutation coupling, we obtain
$N_k\le5\Exp_q\nu\le210\log n$.

We also record the tail estimate used later. Let $H$ count marked
points in $t$ draws without replacement from a population of size
$M\ge\max(1,t)$ with marked fraction $x$. For a Bernoulli
variable $I$ of any mean $x\in[0,1]$, Hoeffding's lemma on $[0,1]$
gives $\Exp e^{\xi(I-x)}\le e^{\xi^2/8}$ for every real $\xi$.
Indeed, the centered log moment generating function
$\log(1-x+xe^\xi)-x\xi$ and its first derivative vanish at zero,
and its second derivative is at most $1/4$.
Induction on $t$ gives $\Exp e^{\xi(H-tx)}\le e^{t\xi^2/8}$.
Indeed, after the first draw $I$ the remaining marked fraction is
$(Mx-I)/(M-1)$, so the conditional mean of $H$ differs from $tx$ by
$(1-(t-1)/(M-1))(I-x)$. The multiplier is in $[0,1]$, and the
induction bound for the centered remaining draws is independent of
$I$. The cases $t=0$ and $M=1$ are immediate. When $H$ is the sum
of $t$ independent Bernoulli draws of common mean $x\in[0,1]$,
multiply the $t$ one-draw bounds to obtain the same estimate.
For either law and $t,z>0$, exponential Markov
at $\xi=4z/t$ and $\xi=-4z/t$ bounds each tail by $e^{-2z^2/t}$.
Adding gives $\Pr(|H-tx|\ge z)\le 2e^{-2z^2/t}$. At $z=0$ this
reduces to $1\le2$.
\end{proof}

The logarithmic loss will be much too large when $B$ is small. In that
case we can trace linear dependences back to missing dimensions at
the entrance itself. This gives an error proportional to $B$, down
to and including $B=0$.
\begin{lemma}[Relative precision at a small band entrance]\label{lem:relative-precision-at-a-small-band-entrance}
For all sufficiently large $n$, if $B<n^{-1/8}$ and $\Sample=2^{-16001}$, then
\[
 N_{\lfloor\Sample n\rfloor}\le2n(18B)^{2000}\le Bn^{-100}=:\omega ,
 \qquad w(S)\ge\Sample |S|/2 \quad\text{for every }S\subseteq[n]. \tag{3}\label{eq:bound-3}
\]
\end{lemma}

\begin{proof}
We first prove a bound for every $k+r\le n$. For a uniform $r$-set $T$,
\[
 \frac{k}{n}\Pr(\nu(T)>0)\le\delta^{\rm slot}_k .
\]
More generally, in the splitting argument of
Lemma~\ref{lem:a-coarse-alternative} let $\nu(H)=0$, $|S|=m>0$,
$k+r\le m$, and let $T$ be uniform among the $r$-subsets of $S$.
We show by induction on $m$ that
\[
 \frac{k}{m}\Pr(\nu(H\cup T)>0)\le1-\frac{\dim V}{\binom mk}.
\]
For $k=0$ or $r=0$ this is immediate. If some $L_i$, $i\in S$, is
spanned by $H$, its present projection vanishes, so
$\dim V\le\binom{m-1}k$. Otherwise split at a uniformly chosen $i\in S$.
The deficiency on the right is the weighted mean of the two child
deficiencies with weights $k/m$ and $1-k/m$. Use sample sizes $r$ and
$r-1$ for the present image and absent kernel, respectively. The
excluded sets $H$ and $H\cup\{i\}$ are both independent. After averaging
over $i$, each child tests exactly the original probability, since the
second test adds $i$ to the sample and the first avoids it. Their
combined coefficient is
\[
 \frac{k}{m}\frac{k-1}{m-1}
 +\left(1-\frac{k}{m}\right)\frac{k}{m-1}=\frac{k}{m}.
\]
Taking $V=\Phi_k$ proves the bound.

Choose one entrance and put $k=n-s_a$. Eventually
$7/16\le k/n\le9/16$, so the dependence probability $P_r$ at
$r=\lfloor n/4\rfloor$ is at most $8B$ by $\delta^{\rm slot}_k\le2B$.
Write $m_0=\lfloor\Sample n\rfloor$. If all sets of size at most $r$
are independent then $N_{m_0}=0$ and
$w(S)\ge\min(|S|,m_0)\ge\Sample|S|/2$ for large $n$.
Otherwise $P_r\ge1/\binom nr\ge2^{-n}$. At independent rate $x_0=1/256$,
each set of size greater than $r$ has probability at most $2^{-2n}$,
so their total probability is at most $2^{-n}$. Monotonicity now gives
$\pi(x_0):=\Pr_{x_0}(\nu>0)\le2P_r\le18B$.

The intersection of $2000$ independent samples at rate $x_0$ is a
sample at rate $x_0^{2000}=2\Sample$. Its dependence implies dependence
of every sample, so $\pi(2\Sample)\le(18B)^{2000}$. Consequently
$\Exp_{2\Sample}\nu\le n(18B)^{2000}$. The sample size, of mean
$\mu=2\Sample n$ and variance at most $\mu$, reaches $m_0$ with
probability at least $1/2$, since $(\mu/2+1)^2\ge2\mu$.
Thus $N_{m_0}\le2n(18B)^{2000}\le Bn^{-100}$, the last inequality
following from $101-1999/8<0$ (and immediate at $B=0$).
Finally $w(S)\ge2\Sample|S|-\Exp_{2\Sample}\nu$ gives the stated
width for every nonempty $S$ once $n$ is large. The empty set is trivial.
\end{proof}

For the eventual choice of coordinates the rate must approach one
half as closely as a fixed constant permits. Here we can give up the
power of $n$ in \eqref{eq:bound-3}.
\begin{lemma}[Fixed rates below one half]\label{lem:fixed-rates-below-one-half}
Suppose $k/n\to1/2$ and $\delta^{\rm slot}_k=o(1)$ uniformly, as in
Lemma~\ref{lem:relative-precision-at-a-small-band-entrance}. For every fixed $0<x<1/2$,
\[
 f(x):=\Exp_x\nu=o(1), \tag{4}\label{eq:bound-4}
\]
and likewise $\Exp_x[\nu(A\cup Q)]=o(1)$ for every fixed bounded set $Q\subseteq[n]$.
\end{lemma}

\begin{proof}
Put $d=(1/2-x)/3$, $y=x+d$ and $r=\lfloor(y+d)n\rfloor$.
Eventually $1/4\le k/n\le1-(y+d)$, so $k+r\le n$. By the
fixed-size estimate in the proof of
Lemma~\ref{lem:relative-precision-at-a-small-band-entrance}, the
dependence probability at size $r$ is at most $4\delta^{\rm slot}_k$.
At independent rate $y$ the probability of exceeding $r$ is at most
$1/(d^2n)$ by the binomial variance bound. Hence
\[
 \Pr_y(\nu>0)\le B_n:=4\delta^{\rm slot}_k+1/(d^2n)=o(1).
\]
Use the exponential moment comparison of
Lemma~\ref{lem:a-coarse-alternative} with rates $y,x$ and
$u=\log(y/x)>0$. Since $ye^{-u}=x$,
\[
 1-B_n\le\Exp_y e^{-u\nu}\le e^{-u f(x)},\qquad
 0\le f(x)\le\frac{-\log(1-B_n)}{\log(y/x)}=o(1)
\]
once $B_n<1$. Forcing $Q$ by union has the law of conditioning on
$Q\subseteq A$. Thus for any fixed $M$ and all $|Q|\le M$ the
new mean is at most $x^{-M}f(x)$. Every bound is uniform if we replace
$\delta^{\rm slot}_k$ in $B_n$ by a common vanishing upper bound.
\end{proof}

The mean in \eqref{eq:bound-4} can be strictly positive for each $n$
even when $B=0$ in \eqref{eq:bound-3}. Take $n-1$
distinct diagonal variables and the negative of their sum. The full
set has deficiency one and every proper subset is independent.
For any word $S$ of size $j\ge2$, a direction can take the values
$1$ on all but one of its slots, $1-j$ on the last and zero outside
$S$, since these values sum to zero. By factorial duality, evaluation
in this direction on forms of degree $j$ is represented by its $j$th
directional derivative divided by $j!$. Its readings are products of
the prescribed values, isolating $S$ up to a nonzero scalar. Thus $\Phi_j=\BB_j$ for $2\le j\le n$,
and both entrance losses vanish for large $n$, although $f(x)=x^n$.

\section{Reading a single slot}\label{sec:what-happens-when-we-read-a-slot}
A bound on the typical deficiency of a set of slots has yet to say
anything about multiplication on a particular subspace. We bridge
this gap by computing a determinant whose order of vanishing sees
exactly the deficiencies of the relevant restrictions. Once this is
done we can read slots one at a time. The difficulty is that the two
possible orders of elimination at a slot need not give the same ranks.
We will estimate that discrepancy by following several consecutive
layers together.
\begin{lemma}[Adjacent multiplication]\label{lem:adjacent-multiplication}
On $m'$ slots take $0\le s<m'$, $V\le\BB_1$, $Y\le\BB_s$ and
$q=q_{\rm adj}=m'-2s$ if positive, $q=q_{\rm adj}=2s+2-m'$ otherwise.
Then $1\le q\le m'$ and
$\den(VY)\ge\den Y-\Exp_{|A|=q}(q-\dim V|_A)/q$.
\end{lemma}

\begin{proof}
The auxiliary variables below make the multiplication map square.
This allows us to read the average in the statement from a factorization
of its determinant.

Suppose first that $q=m'-2s>0$. Choose $q$ columns in $V$ attaining
the restriction rank on every $q$ rows at once. Over an infinite field
we can avoid the zero set of the product of finitely many witnessing
minors. Write $l_i$ for the row forms, $S^k=K[t_1,\ldots,t_q]_k$
and $b_i$ for multiplication by $e_i$.
The square map
\[
 A=\sum_i b_i\otimes l_i(\partial_t):
 \BB_s\otimes S^{s+1}\longrightarrow\BB_{s+1}\otimes S^s
\]
has size $\binom{m'}s\binom{m'-s}{s+1}
=\binom{m'}{s+1}\binom{m'-s-1}s=q\binom{m'}q\,\mathrm{Cat}_s$,
where $\mathrm{Cat}_s=\binom{2s}s/(s+1)$ is the $s$th Catalan number.

To prove generic nonsingularity, temporarily assume every $q$ rows
of the matrix of the $l_i$ are independent. Such matrices exist over
$K$ by simultaneous avoidance of the finitely many nonzero minors.
In the dual of $S^s$ identify a functional with coefficients
$f_\alpha$ with the form $\sum_\alpha f_\alpha t^\alpha/\alpha!$.
The transpose of differentiation then acts by multiplication.
A left null vector therefore gives forms $f_T$ of degree $s$ with
$\sum_{i\notin R}l_i f_{R\cup\{i\}}=0$ for every $s$-set $R$.
At a point $x\in K^q$ put $y_T=f_T(x)\prod_{i\in T}l_i(x)$.
Multiplying the equation by $\prod_{i\in R}l_i(x)$ gives
$\sum_{T\supseteq R}y_T=0$. These sums also vanish for $|R|<s$,
by downward induction, since the sums over one-site extensions count
each term $s+1-|R|$ times. Inclusion--exclusion now gives
$\sum_{T\cap U=\varnothing}y_T=0$ for $|U|\le s$.

Fix $T$ of size $s+1$. For each $s$-subset $U$ of $T^c$, choose a
nonzero point $x_U$ annihilating the $q-1$ rows on $T^c\setminus U$.
No other row vanishes there. In the disjoint sum for $U$ only the term
indexed by $T$ can survive, so $f_T(x_U)=0$. The forms
$\prod_{i\in U}l_i$ have diagonal evaluation matrix with nonzero
diagonal on these points. Their number is
$\binom{s+q-1}s=\dim S^s$, so $f_T=0$. This includes $q=1$.

Each generic $q\times q$ minor $p_I$ is irreducible. In a factorization,
call the factor independent of the first row the first factor. Such a
factor exists because the determinant has degree one in that row.
For each column one factor is independent of that column, again by
degree. If the second factor were independent of some column, neither
factor could detect a change of the entry in that column and the first
row, whereas the determinant does (use a permutation matrix with its
$1$ there). Hence the first
factor is independent of all columns. Distinct row sets yield
nonassociate minors by making one row set an identity matrix and
setting a row outside it to zero.

Next, work over the fraction field $\kappa(p_I)$ of the coordinate ring
modulo $p_I$, where the $q$ rows indexed by $I$ admit a nonzero common
null vector $t_0$. Since
\[
 l_i(\partial_t)(t_0\cdot t)^{s+1}=(s+1)l_i(t_0)(t_0\cdot t)^s
\]
vanishes for every $i\in I$, restricting $A$ to
$\BB_s([m']\setminus I)\otimes\kappa(p_I)(t_0\cdot t)^{s+1}$ (where the
second factor is the one-dimensional $\kappa(p_I)$-line spanned by
$(t_0\cdot t)^{s+1}$) reduces to the weighted addition map
$\BB_s([m']\setminus I)\to\BB_{s+1}([m']\setminus I)$
with weights $(s+1)l_i(t_0)$ on the remaining $2s$ sites, whose nullity
is at least $\binom{2s}s-\binom{2s}{s+1}=\mathrm{Cat}_s$. Write
$\bar A$ for the reduction of $A$. Choose an invertible matrix
$U$ over $\kappa(p_I)$ for which $U\bar A$ has at least
$\mathrm{Cat}_s$ zero rows. Clear denominators in $U$, lifting
a nonzero scalar multiple of $U$ to a polynomial matrix $B$.
Then $p_I\nmid\det B$, while each entry in the corresponding
rows of $BA$ is divisible by $p_I$. Factoring $p_I$ from
these rows gives $p_I^{\mathrm{Cat}_s}\mid\det A$.
Comparing the total degree
$q\binom{m'}q\,\mathrm{Cat}_s$ with the sum of the degrees of these
nonassociate powers yields $\det A=c\prod_I p_I^{\mathrm{Cat}_s}$ for
some nonzero constant $c\in K^\times$.

Third, return to the given rows, which may be arbitrarily dependent. Along a
generic perturbation line (which need not remain inside $V$), a minor
of corank $e$ vanishes to order exactly $e$: in rank normal form, the
leading coefficient at order $e$ is a unit times the determinant of the
perturbation on the complementary $e\times e$ block, and only finitely
many zero loci need to be avoided. Because the vanishing order of
$\det A$ along such a line bounds the nullity of $A$ at the origin, we
obtain $\dim\ker A\le \mathrm{Cat}_s\sum_{|I|=q}(q-\dim V|_I)$.
Restricting to $Y\otimes S^{s+1}$, whose image lies in $VY\otimes S^s$,
and dividing by the common size proves the claim below the middle.
For the other degrees,
apply it at $m'-s-1$ to $(VY)^\perp$, using
$V(VY)^\perp\subseteq Y^\perp$ under top pairing.
\end{proof}

\begin{lemma}[A simultaneous filtration]\label{lem:a-simultaneous-filtration}
Fix $s$ in the enlarged window, $b\ge3$ fixed, $Y\le\BB_s$ and
$Y^{[j]}=\Phi_1^jY$ for $0\le j\le b$. Build a rooted binary query tree
whose nodes $v$ record the ordered history of queried slots $R=R(v)$ and
their binary answers. Starting from $Y_{\rm root}^{[j]}:=Y^{[j]}$, at each
node $v$ of depth $|R|\le 3n^{19/20}$ (so every active layer satisfies
$0\le u+j\le m'$ and stays within $o(n)$ of $m'/2$), query a new slot $i$
in all layers, defining the child node spaces $Y_{v^+}^{[j]}$ (positive
answer) as the projection $e_i x+w\mapsto x$ and $Y_{v^-}^{[j]}$ (negative
answer) as the kernel $\{w:e_i\text{-free}\}\cap Y_v^{[j]}$. With read set
$R$, $m'=n-|R|$, $u=s-\#\{\text{positive answers}\}$, write
$p_j=\dim Y_v^{[j]}/\binom{m'}{u+j}$ for the resulting node spaces.
Choose answers with probabilities $\theta=u/m'$, $1-\theta$.
Then $p_0$ is a martingale and
$\Phi_{1,R} Y_v^{[j]}\subseteq Y_v^{[j+1]}$ for $j<b$, where
$\Phi_{1,R}=\{x\in\Phi_1:x|_R=0\}|_{R^c}$.

Moreover, let $c=1/32$ or $\Sample$,
$r_0=\lfloor cn\rfloor$, $M_s=\lfloor r_0/2\rfloor$, $w_0=N_{r_0}$
and $U(R)=\Exp_{T\in\Sub(R^c,M_s)}\nu(R\cup T)$.
The one-step density losses for arbitrary input subspaces in any active
layer (or any layer with $|u'-m'/2|\le cn/8$, in particular any fixed $o(n)$ window) with $\Phi_{1,R}$, also
after fixing one more slot, and the fraction of zero slots of $\Phi_{1,R}$
are bounded by $\epsilon_R=C(c)U(R)/n$, where $C(c)=32/c^2$ suffices.
For each fixed $l\le3n^{19/20}$, if $R$ is a uniform $l$-set then
$\Exp U(R)=N_{l+M_s}\le w_0$.
\end{lemma}

\begin{proof}
The first query splits the dimension into a projection rank and a
kernel dimension. The binomial coefficients give exactly the answer
probabilities in the statement. A multiplier avoiding the queried
slot commutes with stripping it and sends pure absent vectors to
pure absent vectors. These observations apply again at each child.

After a string of queries only directions vanishing on all the read
slots may be used in this way. Their rank is easy to compute by joint
projection, since $\dim\Phi_{1,R}|_S=w(R\cup S)-w(R)$.
The expected increment of $\nu$ on adjoining $k$ uniform points is
discretely convex, by coupling successive marginal increments with
the same added point. Its value at zero is zero, so its ratio to $k$
is at most $U(R)/M_s$ for $1\le k\le M_s$. On the parent layer,
$q=1+|m'-2u'-1|\le 2|u'-m'/2|+2\le cn/4+2$. After pinning one slot
the argument of the absolute value changes by one, so the new
parameter $q'$ satisfies $q'+1\le q+2\le M_s$ for large $n$.
Since $\Pr(i\in T)=M_s/m'$ and $\nu\ge0$, conditioning on
$i\in T$ gives a mean deficiency at most $m'U(R)/M_s$.
Subtracting $\nu(R\cup\{i\})$ can only decrease it. Apply the same
convexity bound with read set $R\cup\{i\}$ and sample size $M_s-1$.
The mean increment per point at size $q'$ is thus at most
$m'U(R)/(M_s(M_s-1))$.
Both bounds are at most $\epsilon_R$ for
large $n$, since $M_s-1\ge cn/4$. Apply
Lemma~\ref{lem:adjacent-multiplication}.
Each zero slot adds a unit of deficiency whenever sampled, which
proves the fraction bound. When $R$ is uniform we also have
$\Exp U(R)=N_{|R|+M_s}\le w_0$. We will need a different argument
once the slots are chosen in response to earlier answers.
\end{proof}

To choose a productive slot to read, note that if conditioning on the
presence of a slot raises the bottom density, the corresponding change
in the upper layer enters with a slightly larger binomial weight. We
exploit this mismatch by always averaging with respect to the bottom
layer.

\begin{lemma}[Signed potential]\label{lem:signed-potential}
Let $d_i^{[j]}$ be the difference of present and absent child densities
in layer $u+j$, and put $d_i=d_i^{[0]}$, $D_b=p_b-p_0$,
$e_i^{\rm pot}=\theta(1-\theta)d_i$, and
$E_i=D_b+(2b+4)\epsilon_R+\one_{i\ {\rm zero}}$.
Write $x^\pm=\max(\pm x,0)$. Then
\[
 d_i^-\le 3E_i,\qquad |d_i^{[b]}-d_i|\le 8E_i,\qquad
 (d_i^{[b]})^-\le 11E_i . \tag{5}\label{eq:bound-5}
\]
Writing primes for child quantities under the bottom-layer answer law,
we have
\[
 \Exp_v D_b'=D_b-bd_i^{[b]}/m'\le D_b-bd_i^+/m'+C(b)E_i/n, \tag{6}\label{eq:bound-6}
\]
and, for every $k\ne i$,
\[
 \Exp_v(e_k^{\rm pot})'\le e_k^{\rm pot}+e_i^{\rm pot}/(m'-1). \tag{7}\label{eq:bound-7}
\]
\end{lemma}

\begin{proof}
The elementary point is that every pure absent vector can be made to
appear in the present projection one degree higher. For a single step
from degree $u'$ to $u'+1$, write $y,z$ for the two densities,
$\delta=z-y$, and use subscripts $1,0$ for the present and absent
children. At a nonzero slot, multiplying pure absent vectors by a
direction $e_i+c'\in\Phi_{1,R}$ yields $z_1\ge y_0$. Writing
$\epsilon=\epsilon_R$ and expanding $y=\frac{u'}{m'}y_1+\frac{m'-u'}{m'}y_0$
together with $z=\frac{u'+1}{m'}z_1+\frac{m'-u'-1}{m'}z_0$, we obtain
\[
 m'(\delta+\epsilon)=(z_1-y_0+\epsilon)+
 u'(\delta_1+\epsilon)+(m'-u'-1)(\delta_0+\epsilon).
\]
Every summand on the right is nonnegative by
Lemma~\ref{lem:a-simultaneous-filtration}, and the last two weights
divided by $m'$ are at least $1/3$. Since $\delta_1=z_1-y_1\ge y_0-y_1$,
it follows that $(y_1-y_0)^-\le 3(\delta+\epsilon)$. Applying this across
the $b$ steps from $u$ to $u+b$, and using $|\delta_a|\le(\delta_a+\epsilon)+\epsilon$,
we see that for either child the sum of absolute one-step changes over
any initial segment is at most
$3(D_b+b\epsilon)+b\epsilon\le 4E_i$. Hence $d_i^-\le 3E_i$ and
$|d_i^{[b]}-d_i|\le 8E_i$, which together yield
$(d_i^{[b]})^-\le d_i^-+|d_i^{[b]}-d_i|\le 11E_i$ and also
$d_i^{[b]}\ge d_i^+-11E_i$. At a zero slot $E_i\ge1$ makes all three
bounds immediate, establishing \eqref{eq:bound-5}. Because the upper
layer assigns weight $(u+b)/m'$ rather than $u/m'$ to a positive answer,
$\Exp_v D_b'=D_b-bd_i^{[b]}/m'$, and inserting $d_i^{[b]}\ge d_i^+-11E_i$
gives \eqref{eq:bound-6}.

It remains to track the slots we pass over. For the bottom layer, write
$r_i,r_k,r_\cap,r_\cup$ for the projection ranks on words containing
$i$, containing $k$, and the intersection and union of these coordinate
sets. The two child ranks for $k$ sum to $r_\cap+r_\cup-r_i\le r_k$ by
submodularity of column rank. Since
$e_k^{\rm pot}=r_k/\binom{m'}u-\theta p_0$ and the two bottom answers
give $\Exp_v\theta'p'_0=\theta p_0-e_i^{\rm pot}/(m'-1)$, dividing the
present and absent child ranks by $\binom{m'-1}{u-1}$ and
$\binom{m'-1}{u}$, respectively, and averaging with weights $\theta=u/m'$
and $1-\theta=(m'-u)/m'$ (so both denominators combine into
$\binom{m'}{u}$) yields \eqref{eq:bound-7}.
\end{proof}

There is a price for taking the present projection first. A vector with
components on both sides of the split can contribute to either
projection while belonging to neither pure subspace. For any space $V$,
write $\tau_i(V)$ for the sum of the two coordinate projection ranks
minus $\dim V$; equivalently, $\tau_i(V)$ is the quotient dimension of
$V$ modulo the direct sum of its pure present and pure absent subspaces
at slot $i$. Bounding $\tau_i$ crudely would be wasteful. What matters is the
coefficient of $d_i^+$ in the next estimate, which also supplies the
mixing control needed in both the bottom and top layers.

\begin{lemma}[Repeated use of a single direction]\label{lem:repeated-use-of-a-single-direction}
For fixed integers $L\ge1$ and $b\ge\max(3,L+1)$, the present-minus-absent
difference with the absent projection taken first satisfies
\[
 \widetilde d_i=d_i-\frac{\tau_i(Y_v)}{\binom{m'}u\theta(1-\theta)}
 \ge-(1+3/L)d_i^+-60E_i , \tag{8}\label{eq:bound-8}
\]
where $Y_v=Y_v^{[0]}$. In addition, the bottom and top mixing rates satisfy
\[
 \sum_{j=0,b}\frac{\tau_i(Y_v^{[j]})}{\binom{m'}{u+j}}
 \le C(b)(d_i^++E_i). \tag{9}\label{eq:bound-8m}
\]
\end{lemma}

\begin{proof}
The useful freedom is to multiply by the \emph{same} direction several
times: the contribution of its component away from $i$ then telescopes,
leaving a loss of order $1/L$ in the coefficient of $d_i^+$.

Write $\epsilon=\epsilon_R$. For a zero slot the bounds follow
from $E_i\ge1$ and the unit density bounds. Otherwise fix a direction
$e_i+c'\in\Phi_{1,R}$ and put $\widetilde\Phi_1=\Phi_{1,R+i}$.
In degree $u+j$, denote the stripped present projection, pure absent
kernel, and absent projection of $Y_v^{[j]}$ by $A_j,B_j,V_j$,
respectively. If $e_ix+w$ lifts $x\in A_j$, the coset of $w$ modulo
$B_j$ gives a well-defined surjection $f_j:A_j\to V_j/B_j$. Write
$a_1=\den A_0$ and $a_0=\den B_0$; by the proof of
Lemma~\ref{lem:signed-potential}, the later densities $\den A_j$ and
$\den B_j$ ($j\le b$) differ from $a_1$ and $a_0$ by at most $4E_i$.
Set $T_j=\sum_{a=0}^j(c')^a(\widetilde\Phi_1)^{j-a}B_0$ and $t_j=\den T_j$.
For $w\in(\widetilde\Phi_1)^{j-a}B_0\subseteq B_{j-a}$,
\[
 (e_i+c')^{a+1}w/(a+1)=e_i(c')^aw+(c')^{a+1}w/(a+1)
 \in Y_v^{[j+1]}.
\]
Hence $T_j\subseteq A_{j+1}$ (for $0\le j<b$, in particular $0\le j\le L$) and
$f_{j+1}(T_j)\subseteq(T_{j+1}+B_{j+1})/B_{j+1}$ even when $c'=0$.
Restricting the surjection $f_{j+1}$ to $T_j$ and adding the remaining
codimension gives
\[
 \dim V_{j+1}\le\dim B_{j+1}+\dim T_{j+1}-\dim(\widetilde\Phi_1)^{j+1}B_0
 +\dim A_{j+1}-\dim T_j ,
\]
because $(\widetilde\Phi_1)^{j+1}B_0\subseteq T_{j+1}\cap B_{j+1}$. Since also
$(\widetilde\Phi_1)^{j+1}V_0\subseteq V_{j+1}$, applying
Lemma~\ref{lem:a-simultaneous-filtration} twice and dividing by
$\binom{m'-1}{u+j+1}$ gives, for every $0\le j<L$,
\[
 \den V_0\le\den B_{j+1}+t_{j+1}-a_0+2(j+1)\epsilon+
 \frac{u+j+1}{m'-1-u-j}(\den A_{j+1}-t_j).
\]
The ratio $\frac{u+j+1}{m'-1-u-j}$ is positive and tends uniformly to
one. Let $\gamma_L$ be the maximum of zero and the excesses of these
ratios over one for $0\le j<L$. Since
$T_j\subseteq A_{j+1}$ ensures $\den A_{j+1}-t_j\ge0$, we may replace
this ratio by $1+\gamma_L$. Because each of the $b$ steps loses at most
$\epsilon$ by Lemma~\ref{lem:a-simultaneous-filtration}, we have
$D_b\ge -b\epsilon$ and therefore $E_i\ge(b+4)\epsilon\ge b\epsilon$.
Substituting $\den B_{j+1}\le a_0+4E_i$,
$\den A_{j+1}\le a_1+4E_i$, $t_j\ge\den(\widetilde\Phi_1)^j B_0\ge a_0-j\epsilon$,
$2(j+1)\epsilon\le 2b\epsilon\le 2E_i$, and $\gamma_L\le1$ bounds the
right-hand side by
\[
\begin{aligned}
 &(a_0+4E_i)+(t_{j+1}-a_0)+2E_i+(a_1+4E_i-t_j)
 +\gamma_L(a_1-a_0+4E_i+j\epsilon)\\
 &\qquad\le a_1+t_{j+1}-t_j+\gamma_L d_i^++15E_i,
\end{aligned}
\]
using $a_1-a_0=d_i\le d_i^+$ and $\gamma_L j\epsilon\le b\epsilon\le E_i$.
Averaging over $j=0,\ldots,L-1$ telescopes the intermediate $t_j$.
Since $t_0=a_0$ and $t_L\le\den A_{L+1}\le a_1+4E_i$, we obtain
\[
 \frac{\tau_i(Y_v)}{\binom{m'-1}u}=\den V_0-a_0
 \le(1+1/L+\gamma_L)d_i^++19E_i .
\]
Reversing the order of the projections transfers precisely $\tau_i(Y_v)$
dimensions, so $\widetilde d_i=d_i-\tau_i(Y_v)/(\binom{m'}u\theta(1-\theta))
=d_i-(\den V_0-a_0)/\theta$. Eventually $|\theta-1/2|\le1/(50L)$ and
$\gamma_L\le1/(10L)$, whence $(1+1/L+\gamma_L)/\theta-1\le1+3/L$ and
$3+19/\theta<43<60$. Combining with $d_i^-\le3E_i$ from
\eqref{eq:bound-5} proves \eqref{eq:bound-8} and the $j=0$ term of
\eqref{eq:bound-8m}.

To control mixing in the top layer $Y_v^{[b]}$, propagate the pure
present part of $Y_v$, stripped of $i$, by $\widetilde\Phi_1$ for $b$ steps.
Its initial density is $a_1-(\den V_0-a_0)(1-\theta)/\theta$, its
one-step losses sum to at most $b\epsilon$, and the final present
projection has density at most $a_1+4E_i$. Subtracting and multiplying
by $(u+b)/m'$ bounds $\tau_i(Y_v^{[b]})/\binom{m'}{u+b}$ by
$O_b(d_i^++E_i)$, completing \eqref{eq:bound-8m}. Note that the initial
mixing bound with $L=1$ uses only two successor layers.
\end{proof}

Our first use of these estimates involves no adaptive choice at all.
We seek a single initial segment of an ordering which works, in the
mean over answers, for both the terminal space and the entire path.
\begin{lemma}[A common prefix]\label{lem:a-common-prefix}
For uniform successive queries and bottom answers, write
$M_l=\Exp_l D_b$, $H_l^+=\Exp_l\operatorname{avg}_i d_i^+$ at depth $l$.
For a fixed shift $C^{\rm sh}_b\ge(2b+5)C(c)$ depending on $b,c$,
put $\Delta_b=D_b(\text{root})+C^{\rm sh}_bw_0/n$. Then for all
$0\le l\le 2n^{19/20}$,
\[
 \Exp_l|D_b|\ll_{b,c}\Delta_b,\qquad
 \sum_{l<2n^{19/20}}H_l^+\ll_{b,c} n\Delta_b . \tag{10}\label{eq:bound-9}
\]
There exist a query order $(i_0,i_1,\ldots)$ and an integer
$n^{19/20}\le t<2n^{19/20}$ such that, writing $R_l=\{i_0,\ldots,i_{l-1}\}$
and $v_l$ for the random node at depth $l$ under the bottom-layer answer
law $\Exp_{\rm ans}$ (with $\operatorname{avg}_i$ taken over $i\in R_t^c$
at $v_t$ and implied constants depending on $b,c$),
\[
\begin{aligned}
 U(R_t)&\le4w_0,&
 \Exp_{\rm ans}\operatorname{avg}_i(d_i^++E_i)|_t&\ll n^{1/20}\Delta_b,\\
 \Exp_{\rm ans}|D_b(v_t)|&\ll\Delta_b,&
 \Exp_{\rm ans}\sum_{l<t}(|D_b(v_l)|+E_{i_l})&\ll t\Delta_b .
\end{aligned}\tag{11}\label{eq:bound-10}
\]
\end{lemma}

\begin{proof}
Put $P_l^{\rm av}=M_l+C^{\rm sh}_bw_0/n$ and $T=\lceil2n^{19/20}\rceil$.
By Lemma~\ref{lem:a-simultaneous-filtration}, $D_b\ge-b\epsilon_R$,
so $|D_b|\le E_i$. The expected fraction of zero slots is bounded
by the mean of $\epsilon_R$, which is at most $C(c)w_0/n$.
Consequently $\Exp_l|D_b|\le\Exp_l\operatorname{avg}_i E_i\le P_l^{\rm av}$
for $l\le T$. Since $n/2\le m'\le n$, \eqref{eq:bound-6} implies
\[
 0\le P_{l+1}^{\rm av}\le(1+22b/n)P_l^{\rm av}-bH_l^+/n
 \qquad(l<T).
\]
Multiply by $(1+22b/n)^{-l-1}$ and sum. The discount is at least $1/2$
for large $n$, giving $P_l^{\rm av}\le2\Delta_b$ for $l\le T$ and
$\sum_{l<T}H_l^+\le2n\Delta_b/b$. This proves \eqref{eq:bound-9}.

There are at least $n^{19/20}/2$ eligible depths. Fix one with
$H_t^+\le4n^{1/20}\Delta_b$. Over uniform orders of length $t$, the four
quantities in \eqref{eq:bound-10}, in row order, now have means at most
$w_0$, $6n^{1/20}\Delta_b$, $2\Delta_b$ and $4t\Delta_b$, respectively.
The last bound uses uniformity of each shorter prefix and its next slot.
A zero bound forces the corresponding quantity to vanish for every
order. Divide the remaining quantities by their bounds and choose an
order for which the sum is at most four. Extending it to a permutation
gives all four estimates simultaneously.
\end{proof}

\section{From rectangle relations to balanced multipliers}\label{sec:from-rectangle-relations-to-balanced-multipliers}
So far we have multiplied by arbitrary directions in $\Phi_1$. The
argument for the permanent supplies only the quadrics in $J$, which can
be a much smaller space than $\Phi_2=\Phi_1^2$. Our next aim is to
construct a large family of odd-degree forms that turn an arbitrary
linear factor into a product of allowed quadrics, up to linear
combination. One further linear factor, kept free for this purpose,
will then let us distribute the resulting multipliers evenly across the
slots.

\begin{lemma}[Nested sets]\label{lem:nested-sets}
For $S\subseteq T\subseteq[n]$, project $J$ onto all unordered pairs
of distinct slots in $T$ meeting $S$. The rank is at least
$\big(w(S)w(T)-\binom{w(S)}2\big)/2-|S|\ge w(S)w(T)/4-|S|$.
\end{lemma}

\begin{proof}
Give cell $(a,b)$ weight $n(a-1)+(b-1)$. Cell weights are distinct
and the two diagonals of every rectangle have equal total weight.
The sets of possible highest-weight cells of nonzero forms in the
spans on $S$ and $T$ are nested. By elimination their sizes are
$w(S)$ and $w(T)$. Pair one pivot from each set, allowing equality
and keeping just one order when both belong to the smaller set.
There are $\chi=w(S)w(T)-\binom{w(S)}2$ such pairs.

Temporarily add to the specified coordinates the $|S|$ evaluations
$q(L_t^2)$, $t\in S$. The resulting map on $\JJ$ determines
$q(uv)$ for every $u,v$ in the respective spans, by bilinearity.
For each pivot pair choose such $u,v$ having those pivots. Their
product has a unique highest-weight monomial. Test it with the
product of the corresponding cell derivatives for a shared axis,
or with that product minus the opposite diagonal product otherwise.
These operators belong to $\JJ$.

Separate the pairs whose row and column indices both strictly increase in
some order from all remaining pairs. Within either class the tests
are triangular in total weight. Indeed a test of greater weight gives
zero, and at equal weight only the leading monomial can contribute.
The opposite diagonal is in the other class. Each diagonal entry is
nonzero, with a factor of two for a square. Thus the augmented rank
dominates the size of either class and hence is at least $\chi/2$.
Discarding the extra coordinates costs at most $|S|$. Finally
$\binom{w(S)}2\le w(S)w(T)/2$, giving the second bound.
\end{proof}

For the construction through Lemma~\ref{lem:odd-multipliers} assume $w\ge n/16$
and $n$ large, as supplied by failure of \eqref{eq:bound-2}. We work in
$\operatorname{Sym}\Phi_1$ before passing to square-free words. Write
$x_g=\phi(\partial_g)$ and abbreviate $x_{(i,j)}$ to $x_{ij}$.
The first case is the one in which almost the entire span is visible
on a single row and a single column.

\begin{lemma}[Concentration on a cross]\label{lem:concentration-on-a-cross}
Suppose a row space $U$ and a column space $C$ in $\Phi_1$ have sum $H=U+C$.
Then there is $U_1\le\Phi_1$ of dimension at least
$\max(\dim U,\dim C)+\dim H-w\ge \tfrac32\dim H-w$ with
$U_1^5\Phi_1\subseteq J_0^3$. In particular, if $\dim H\ge .999w$ then
$\dim U_1\ge .4985w$, and if $\dim H\ge 7w/8$ then $\dim U_1\ge 5w/16$.
\end{lemma}

\begin{proof}
Number the distinguished axes by zero, transposing if necessary so
that the row has at least the dimension of the column. Put
\[
 u(z)=\sum_l z_l x_{0l},\qquad U=\operatorname{im}u,\qquad
 C=\langle x_{a0}\rangle,\qquad H=U+C .
\]
We have $U^2,C^2\subseteq J_0$. Consider the linear space of maps
$B:K^n\to\Phi_1$ satisfying
$u(x)B(z)-u(z)B(x)\in J_0$ for every $x,z$. It contains all row maps
$z\mapsto\sum_l z_l x_{al}$ by the rectangle relations. Write a bar for
composition with the quotient by $H$ and choose $A$ in this space
maximizing the rank of $\bar A$.

For every such $B$ we have $\bar B(\ker\bar A)\subseteq\operatorname{im}\bar A$.
Indeed, if $x\in\ker\bar A$ and $\bar Bx$ escapes $I=\operatorname{im}\bar A$,
choose a retraction $\pi$ onto $I$ killing $\bar Bx$ and a section
$s:I\to K^n$ of $\bar A$. Choose $\lambda\in K$ outside the finite set
of eigenvalues of $\pi\bar B s$. Then $\pi(\bar B-\lambda\bar A)s$
is invertible, whereas $(\bar B-\lambda\bar A)x=\bar Bx$ is nonzero
and killed by $\pi$. This contradicts maximality, also when $I=0$.

Put $U_1=u(A^{-1}H)$. The codimension of $A^{-1}H$ is at most
$w-\dim H$, so
\[
 \dim U_1\ge\dim U+\dim H-w=\max(\dim U,\dim C)+\dim H-w\ge\tfrac32\dim H-w .
\]
For $x,y\in A^{-1}H$, write $B(x)=A(t)+h$ with $h\in H$ by the
maximal-rank property. Exchanging indices first for $B$ and then
for $A$ gives, modulo $UJ_0$,
\[
 u(y)u(x)B(z)\equiv u(y)u(z)B(x)
 \equiv u(z)u(t)A(y)+u(y)u(z)h .
\]
For $z$ the distinguished column basis vector, $u(z)\in U\cap C$,
so $u(z)H\subseteq J_0$. The row maps now give
$U_1^2 C\subseteq UJ_0$, hence $U_1^2 H\subseteq UJ_0$.
For arbitrary $z$ the same calculation gives
$U_1^2\Phi_1\subseteq U(J_0+UH)$. Since $U^2\subseteq J_0$,
\[
 U_1^2(J_0+UH)\subseteq J_0^2,\qquad
 U_1^4\Phi_1\subseteq UJ_0^2,\qquad U_1^5\Phi_1\subseteq J_0^3 .
\]
\end{proof}

Outside this case there are two sources of odd-degree multipliers,
of degrees three and five. We establish the two algebraic identities
behind them before counting independent products.
\begin{lemma}[Absorbing an arbitrary cell]\label{lem:absorbing-an-arbitrary-cell}
Every $3\times3$ minor times $\Phi_1$ lies in $J_0^2$. With
$\Delta_{bc}=x_{ib}x_{jc}-x_{ic}x_{jb}$, each
$x_{ia}\Delta_{de}\Delta_{bc}$ and its transpose times $\Phi_1$ lie in $J_0^3$.
\end{lemma}

\begin{proof}
Write $D_{ij}^{ab}=x_{ia}x_{jb}-x_{ib}x_{ja}$. Fix columns $a,b,c$
and any cell $(z,t)$, allowing $t$ to coincide with any of these
columns. Set
\[
 F(ij,kr)=D_{ij}^{bc}D_{kr}^{at}-D_{ij}^{ac}D_{kr}^{bt}
             +D_{ij}^{ab}D_{kr}^{ct}.
\]
For the minor on rows $i,j,k$ and columns $a,b,c$, direct expansion gives
\[
 2[ijk\mid abc]x_{zt}=F(jk,iz)-F(ik,jz)-F(kz,ij).
\]
Each product on the right belongs to $J_0^2$, and $2$ is invertible.

For the quintic identity, subtract
$x_{ia}x_{il}\Delta_{de}(x_{kb}x_{jc}-x_{kc}x_{jb})\in J_0^3$ from
$x_{ia}\Delta_{de}\Delta_{bc}x_{kl}$. Grouping by $x_{jc}$ and $x_{jb}$
leaves the remainder
\[
 x_{ia}\Delta_{de}\{x_{jc}(x_{ib}x_{kl}-x_{il}x_{kb})
 -x_{jb}(x_{ic}x_{kl}-x_{il}x_{kc})\}.
\]
Each summand lies in $J_0^3$ because each bracket is a rectangle
difference in $J_0$, while the prefactor factors into $J_0^2$ via
\[
 x_{ia}x_{jv}\Delta_{de}=(x_{ia}x_{id})(x_{jv}x_{je})
 -(x_{ia}x_{ie})(x_{jv}x_{jd}).
\]
Both identities are purely polynomial and therefore survive arbitrary
specialization, including zero entries and coincident indices.
\end{proof}

\begin{lemma}[Odd multipliers]\label{lem:odd-multipliers}
For $d_Z\in\{3,5\}$ suitably chosen there is $Z\le\BB_{d_Z}$ with
$\dim Z\ge\eta_Z n^{d_Z}$ for an absolute $\eta_Z>0$ and
$Z\Phi_1\subseteq J^{(d_Z+1)/2}$. For fixed $b\ge3$, $k_J\ge0$, put
$W=Z^{b+1}\Phi_1 J^{k_J}$, $D_*=(b+1)d_Z+1+2k_J$. Then
\[
 W\Phi_1^b=(Z\Phi_1)^{b+1}J^{k_J}\subseteq J^{q_J},\qquad 2q_J=D_*+b . \tag{12}\label{eq:bound-11}
\]
\end{lemma}

\begin{proof}
Take the $w$ pivot cells of the span of the factors, using the
additive cell weights of Lemma~\ref{lem:nested-sets}. On any set of
cells the rank of their images in $\Phi_1$ is at least the number
of pivots there, by triangularity. If a cross contains at least
$7w/8$ pivots, then its row and column span $H$ has dimension at least
$7w/8$, so Lemma~\ref{lem:concentration-on-a-cross} directly gives $U_1\le\Phi_1$
with $U_1^5\Phi_1\subseteq J_0^3$ and $s=\dim U_1\ge 5w/16\ge n/64$. Projection onto $s$ independent slot
coordinates maps $U_1$ onto their full linear space. Thus even in
$\BB$ its fifth power has dimension at least $\binom s5\gg n^5$,
and the absorption inclusion survives the quotient.

Otherwise put $r=\lfloor w/512\rfloor\ge n/16384$ for large $n$.
Call an axis heavy if it contains at least $5r$ pivots. Two heavy
parallel axes give at least $r^5$ ordered quintic choices. For rows
$i,j$, choose disjoint pools of $r$ columns each for $a,b,c,d,e$,
requiring pivots respectively in rows $i,i,j,i,j$. At each stage at
most $4r$ columns have been used. Transpose for two heavy columns.
If there is at most one heavy axis in each direction, choose three
ordered pivot cells with distinct rows and distinct columns. Avoiding
up to two used rows and two used columns excludes at most one cross
and two further axes with fewer than $5r$ pivots each. This leaves
at least $r$ choices at each stage, giving at least $r^3$ triples.

In either case put $d=5$ or $3$ accordingly. For each tuple use the
corresponding operator of Lemma~\ref{lem:absorbing-an-arbitrary-cell}
before substitution. Its chosen monomial occurs with coefficient
$\pm1$, and every term has the same weight and the same sets of rows
and columns. Keep one tuple for each pair of such sets. At least
$r^d/(d^2)^d$ remain, since the sets specify at most $d^2$ cells.

Read these operators on products of $d$ of the original factors,
allowing repetitions. Write $\phi_0:\Op\to\operatorname{Sym}\Phi_1\subseteq K[e_1,\dots,e_n]$
for the full (non-square-free) slot homomorphism; by the product rule,
$Q(\prod_{t=1}^n L_t^{\beta_t})=\beta!\,[e^\beta]\phi_0(Q)$ for every
multi-index $|\beta|=d$ (with $\beta!\ne 0$ in characteristic zero),
so these tests factor linearly through $\phi_0(\Op_d)=\operatorname{Sym}^d\Phi_1$.
Products of $d$ forms in their span give linear
combinations of these tests. For each retained tuple take forms with
the indicated pivots. Their product has the chosen monomial as its
unique term of greatest weight. Its own operator gives a nonzero
reading by factorial duality, and every other retained operator of
at least that weight gives zero, since equal weights would require
the same row and column sets for a nonzero reading. This triangular
test gives rank at least $r^d/(d^2)^d$. Passing to square-free slot
words costs at most $\binom{n+d-1}d-\binom nd=O(n^{d-1})$ dimensions.

Take $d_Z$ to be the resulting degree and $Z$ the space of all
degree-$d_Z$ elements satisfying the absorption condition. The two
degree bounds give a common absolute $\eta_Z>0$. In
\eqref{eq:bound-11} each of the $b+1$ copies of $Z$ absorbs one
linear factor, including the one from $W$. Here $J^0$ is the span
of the unit.
\end{proof}

\begin{example}[Why deletion must precede projection]
Use the four cells of a rectangle as the four slots, with opposite
corners numbered $1,2$ and $3,4$. Then $J$ is spanned by the four
side products and $e_1e_2-e_3e_4$. Suppose we have read slot $1$
and wish to set $e_2=0$. A multiplier avoiding slot $1$ must have
zero coefficient on the rectangle difference. Only $e_2e_3$ and
$e_2e_4$ remain, so the projection gives zero.
If instead we set $e_2=0$ first, the difference becomes $-e_3e_4$.
This term survives the subsequent restriction away from $1$, yet it
has no lift in $J$ avoiding slot $1$. The lost coefficient on
$e_1e_2$ is precisely what would have detected the obstruction.
\end{example}

\begin{lemma}[Restriction before projection]\label{lem:restriction-before-projection}
Assume \eqref{eq:bound-2} fails and $w_0=O(\log n)$ (as in
Lemma~\ref{lem:a-coarse-alternative}). For a prefix $R$ from
\eqref{eq:bound-10}, $t=|R|$, first intersect
$Z,J,\Phi_1$ with the subalgebra on $R^c$, obtaining $Z_R,J_R,\Phi_{1,R}$.
There is $H_\Phi\subseteq R^c$ of size $O_c(U(R))$ such that after setting
its variables to zero the projections $Z',J',\Phi'_1$ have the following
properties on $N=n-t-|H_\Phi|$ sites. The first has dimension $\gg N^{d_Z}$,
the projection of the second onto all pairs inside $T$ has rank
at least $(c|T|/8)^2/4-|T|-tn\gg_\delta |T|^2$ for each
$|T|\ge\delta N$ with fixed $\delta>0$,
and $\dim \Phi'_1|_S\ge c|S|/8$ for every $S$ on the remaining sites.
\end{lemma}

\begin{proof}
Pure deletion of $R$ costs at most $t\binom{n-1}{d_Z-1}$ dimensions
in degree $d_Z$ and $tn$ in degree two. For $S\subseteq R^c$ and an
$M_s$-sample $T$ as in Lemma~\ref{lem:a-simultaneous-filtration},
nullity monotonicity gives
$|T\cap S|\le w(R\cup S)-w(R)+\nu(R\cup T)$.
The rank difference equals the column rank on $S$ after pure
deletion of $R$, by rank-nullity. Averaging gives
\[
 \dim \Phi_{1,R}|_S\ge M_s|S|/(n-t)-U(R)\ge c_1|S|-U(R),\qquad c_1=c/4.
\]
Maximize $c_1|H_\Phi|/2-\dim \Phi_{1,R}|_{H_\Phi}$. Comparing with the empty set
gives $|H_\Phi|\le2U(R)/c_1=O_c(\log n)$ by \eqref{eq:bound-10}.
In particular $H_\Phi=\varnothing$ when $w_0=o(1)$ and $n$ is
sufficiently large, since $U(R)\le4w_0$. Comparing with
$H_\Phi\cup S$ for $S\subseteq R^c\setminus H_\Phi$ and using
subadditivity of column rank gives the claimed linear bound.
Projection costs at most $|H_\Phi|\binom{n-1}{d_Z-1}$ odd dimensions.
For $T$ on the remaining sites we have $w(T)\ge c|T|/8$.
Lemma~\ref{lem:nested-sets} and the pure deletion cost give internal
rank at least $w(T)^2/4-|T|-tn$, which is $\gg_\delta |T|^2$ since
$t=o(n)$ and $N\sim n$.
\end{proof}

\paragraph{Pattern filtration and reweighting.}
We now explain how to put the discarded coordinates back into a
dimension count. Because deletion must precede projection, we start
after pure deletion of $R$ and let $H\subsetneq R^c$ be any proper set
of coordinates to be projected away, with $m'=n-t$ and
$N=m'-|H|>0$. Ordering patterns $F\subseteq H$ by increasing size
(breaking ties once) makes multiplication triangular: any extra term
supported on $H$ that survives multiplication strictly increases
occupation inside $H$ and therefore moves to a later block of the
filtration. For a degree-$u'$ space $V$, take the kernel of all earlier
pattern projections, project to $F$, and strip off $F$, obtaining $V_F$.
Then $\sum_F\dim V_F=\dim V$, with $V_F=0$ whenever $j=u'-|F|$ falls
outside $[0,N]$.

The projected multiplier
$W'=(Z')^{b+1}\Phi'_1(J')^{k_J}$ lifts to the product of the intersections.
It respects every previous query, and terms using $H$ either vanish or
increase occupation. Thus successive output pieces contain $W'V_F$.
This reasoning also applies to $J'$ alone. For multiplier degree
$D\ge 1$, input degree $0\le u'\le m'-D$, $j=u'-|F|$, and every
feasible pattern $F\subseteq H$ with $0\le j\le N$ (so $w_F>0$, with
the standard convention that out-of-range binomial coefficients vanish),
the input and output weights are
\[
 \begin{aligned}
 w_F&=\frac{\binom Nj}{\binom{m'}{u'}},\quad
 w'_F=\frac{\binom N{j+D}}{\binom{m'}{u'+D}},\\
 \frac{w'_F}{w_F}&=\prod_{a=0}^{D-1}
 \frac{1-(|H|-|F|)/(m'-u'-a)}{1-|F|/(u'+1+a)} ,
 \end{aligned}
\]
by iterating $(q+1)\binom m{q+1}=(m-q)\binom mq$. If $j+D>N$,
the numerator factor at $a=N-j$ is zero, as is $w'_F$. Infeasible
input patterns ($w_F=0$) have $V_F=0$ and are omitted from the
reweighted sums.
For $i$ outside $H$, each projection respects this filtration and
its successive pieces contain the projections of the pieces.
Hence $\sum_F\tau_i(V_F)\le\tau_i(V)$ by subtracting the original
dimensions. With $\bar\tau$ the average over sites divided by layer size
(well defined since $N>0$),
$\sum_{F:\,w_F>0} w_F\bar\tau(V_F)\le(m'/N)\bar\tau(V)$.

An independent collection of columns records a set of words that can
be detected separately by our multipliers. Varying this collection
balances the number of occurrences of each site. Strict interiority
will ensure a finite choice of scaling parameters.

\begin{lemma}[Interior of the degree polytope]\label{lem:interior-of-the-degree-polytope}
For the projected spaces $Z',J',\Phi'_1$ produced by
Lemma~\ref{lem:restriction-before-projection} (using $H=H_\Phi$) and
suitable fixed $k_J$, the independent column sets $\mathcal I$
of a row basis of $W'=(Z')^{b+1}\Phi'_1(J')^{k_J}$ have degree vectors
$d(\mathcal I)=\sum_{A\in\mathcal I}\one_A$ whose convex hull contains
$\mathbf p=\gamma N^{D-1}\mathbf1$ in its full interior,
$D=D_*$, for a fixed $\gamma>0$.
\end{lemma}

\noindent\emph{Proof idea.} We argue by separation. A direction can concentrate nearly all of
its positive mass on a few sites. This is where we use the free
linear factor in $W'$.

\begin{proof}
Choose an integer $L=L_{\rm cut}\ge1$ with
$1/L<\min(\eta_Z/8,c^2/4096)$, then an integer
$k_J>2((b+1)d_Z+1)L+2$, and put $A_0=4DL$.
Take a nonzero real direction $\xi$ of nonnegative sum and normalize
its positive sum to $N$. Let $G$ consist of the sites of weight at
least $-L$. At most $N/L$ sites are removed, so $|G|\ge N/2$.

On $G$ order words first by total $\xi$-weight and then by their
incidence vectors lexicographically, taking the greatest word as
leading. For each threshold the leading words of at least that weight
span, as columns, all columns of at least that weight. Indeed a form
vanishing on those leading words must vanish throughout that level
and above. The leading columns are independent by triangularity,
also in the original matrix. The order is additive on disjoint unions,
so disjoint leading words multiply to a leading word even after
squares are killed. Fix once and for all in this direction the
independent set $\mathcal I$ of positive-weight leading words of
$W'$ on $G$.

Start with a leading site of the linear factor and extend it by $b+1$
odd and then $k_J$ quadratic leading words. Each step avoids at most
$D$ used sites, losing at most $D\binom{N-1}{a-1}$ words in degree $a$.
There are still at least $(\eta_Z/2)N^{d_Z}$ odd choices of weight
at least $-d_ZL$, by subtracting the losses from $R,H_\Phi$, the low
sites and the used sites as in Lemma~\ref{lem:restriction-before-projection}.
If $S\subseteq G$ has $|S|\ge N/(4A_0)$ and weights at least $y$,
the internal rank on $S$ supplies quadratic leading words on $G$
of weight at least $2y$. Even after avoidance their number is at least
\[
 (c|S|/8)^2/4-|S|-tn-DN
 \ \ge\ c^2|S|^2/512\ \ge\ \frac{c^2N^2}{512(4A_0)^2}
\]
for large $n$. Each final union occurs at most $D!$ times, by
ordering its elements within each successive factor. Put
\[
 R_*=\frac{(\eta_Z/2)^{b+1}}{D!}
       \left(\frac{c^2}{512(4A_0)^2}\right)^{k_J},\qquad
 P_*=(c/8)R_*N^{D-1}.
\]

Suppose the sites $B=\{i:\xi_i>A_0\}$ carry at least half the positive
sum. For $x\ge0$, put $F_x=\{i\in B:\xi_i/2\ge x\}$.
The free linear factor gives at least $c|F_x|/8$ leading sites on $G$
of weight at least $\max(A_0,2x)$. Use $S=G$, $y=-L$ for the
quadratic steps. The final weight exceeds $x$, since
$\max(A_0,2x)-(D-1)L>x$. Thus at least $P_*|F_x|$ members of
$\mathcal I$ have weight strictly above $x$. Summing over successive
intervals between the distinct levels $\xi_i/2$ for $i\in B$,
starting at zero and using the count at each right endpoint, gives
total weight at least $P_*\sum_{i\in B}\xi_i/2\ge P_*N/4$.

Otherwise the sites with weights in $[1/4,A_0]$ carry at least $N/4$
of the positive sum and number at least $N/(4A_0)$. Use these sites
as $S$ with $y=1/4$. Starting with all leading sites on $G$ now gives
at least $P_*|G|$ words of weight at least
$k_J/2-((b+1)d_Z+1)L>1$.

Choose $0<\gamma<cR_*/64$. In either case the total weight
exceeds $\gamma N^D\ge\langle\xi,\mathbf p\rangle$. For a direction
of negative sum the empty set wins strictly. By continuity and
compactness of the unit sphere, these strict support inequalities
hold throughout a neighborhood of $\mathbf p$. Separation from the
closed convex hull would contradict one of them, proving interiority.
\end{proof}

\begin{lemma}[Change of field and equal stars]\label{lem:change-of-field-and-equal-stars}
Let $1\le D\le N$, $\gamma>0$, and let a degree-$D$ multiplier
space have the preceding interior property. For every input subspace
of a single layer, the multiplier and input can be transported to
$\Cplx$ and scaled by the same diagonal change of site variables,
preserving their dimensions, the rank of their product and the input
mixing dimensions. The scaled multiplier contains the image of a
positive contraction $Q$ with
$\sum_{A\ni i}Q_{AA}=\gamma N^{D-1}$ for each $i$ and
$D\Tr Q=\gamma N^D$.
\end{lemma}

\begin{proof}
The purpose of working over $\Cplx$ is to use positivity in a
dimension estimate. This requires some care, since a characteristic-zero
field may have arbitrarily large transcendence degree. We only have
to transport the finite diagram involved in one estimate.

Collect the entries of bases of the multiplier and the input in one
finite set $S\subseteq K$, adding the coefficients of any further
finite diagram under consideration. Choose a maximal algebraically
independent $T\subseteq S$ over $\mathbb Q$. Then $k_S=\mathbb Q(S)$
is algebraic over $\mathbb Q(T)$. A transcendence basis of $\Cplx$
over $\mathbb Q$ is infinite, since the algebraic closure of a countable
field is countable. Sending $T$ to equally many distinct members of
this basis embeds the rational function field. Algebraic closedness
extends that embedding to $k_S$.

On both extensions from $k_S$, maximal nonzero minors survive and larger
ones vanish. Elimination gives the same pivot image bases and free-variable
kernel bases after scalar extension. Intersections are images of
$\ker[A,-B]$ under $(u,v)\mapsto Au$, sums use concatenation, quotients
use adapted bases, and full preimages use joint kernels. Basis products
and successive kernels likewise extend by span. No embedding of all of
$K$ is required.

Over $\Cplx$ let the columns of $E^*$ form a basis of the multiplier
space. Conjugation preserves column independence by conjugation of
minors. For $s\in\mathbb R^N$ put
\[
 \Lambda_{AA}=\exp\left(\sum_{i\in A}s_i/2\right),\qquad
 B=E\Lambda,\qquad G=I+BB^*,\qquad
 f(s)=\det G\,\exp(-\langle\mathbf p,s\rangle).
\]
Here $G$ is positive definite. Expand $\det G=\det(I+B^*B)$ into
principal minors, all nonnegative. For each independent column set
$\mathcal I$ the corresponding term of $f$ gives
\[
 f(s)\ge c_{\mathcal I}
       \exp\langle d(\mathcal I)-\mathbf p,s\rangle,
 \qquad c_{\mathcal I}=\det (E^*E)_{\mathcal I,\mathcal I}>0 .
\]
Thus $f(s)\le f(0)$ bounds $\langle a-\mathbf p,s\rangle$ above
uniformly for all $a$ in the convex hull, by finiteness and convexity.
Taking $a=\mathbf p\pm\delta e_i$ for a common $\delta>0$ bounds
all coordinates of $s$. Hence the continuous function $f$ attains
a minimum.

At a minimum put $Q=B^*G^{-1}B$. Let $M_i$ be the diagonal projection
onto words containing $i$. Replacing $s$ by $s+te_i$ replaces $G$ by
$G(I+(e^t-1)G^{-1}BM_iB^*)$. Since the linear coefficient of
$\det(I+zA)$ is $\Tr A$, the derivative of $f$ in this direction,
divided by $f(s)>0$, gives
\[
 0=\Tr(G^{-1}BM_iB^*)-p_i=\sum_{A\ni i}Q_{AA}-p_i .
\]
Summing over $i$ gives $D\Tr Q=\gamma N^D$. The image lies in the
range of $B^*=\Lambda E^*$, and $Q$ is positive semidefinite.
The identity $(I+B^*B)Q=B^*B$ gives $I-Q=(I+B^*B)^{-1}$ and
eigenvalues $\sigma^2/(1+\sigma^2)$ for $Q$, where $\sigma^2$
runs through the eigenvalues of $B^*B$, including any zeros.

Finally, scaling $e_i$ by $e^{s_i/2}$ is an automorphism of the
subset algebra. We must scale the input space along with the multiplier
space so that the image of multiplication is scaled by the same
automorphism. Projection and stripping commute with it up to a
nonzero scalar, hence all mixing dimensions are preserved. Undoing the
scaling leaves a statement about ranks, which goes back to $K$.
We need neither a positive operator over $K$ nor any new factorization
of the original polynomial.
\end{proof}

At the end of the argument we will need the same conclusion for $J$
alone. There is no free linear factor then. We find a small exceptional
set by testing ranks on edges incident to a set of sites.

\begin{lemma}[Quadratic exception set]\label{lem:quadratic-exception-set}
Suppose $w(S)\ge c|S|$ for all $S$, $0<c\le1$ fixed. After any pure
deletion $R$ of size $t=o(n)$, there is a set $H_J$ of size $O_c(t)$
whose projection to zero gives the conclusion of Lemma~\ref{lem:change-of-field-and-equal-stars} for $J'$
alone with $D=2$ and constants depending only on $c$.
\end{lemma}

\begin{proof}
Fix
\[
 c_3=c^2/16,\qquad L=L_{\rm edge}>8/c_3,\qquad
 \gamma=\tfrac12\min\{c_3/32,c^2/(256(16L)^2)\}.
\]
For instance $8/c_3+1$ works. In the return argument we use
$L_{\rm edge}=9/c_3$, independently of the span for repeated
multiplication. For large $n$ we have $n\ge4$, $2(1+2/c_3)t\le n$, $c^2n\ge16$
and $8(1+t)(32L)^2\le c^2n$. For $S\subseteq R^c$ let $r_J(S)$
be the rank after pure deletion on all edges in $R^c$ meeting $S$.
Lemma~\ref{lem:nested-sets} and the deletion cost give
\[
 r_J(S)\ge c^2 n|S|/8-|S|-tn\ge c_3 n|S|-tn .
\]
Maximize $c_3 n|H_J|/2-r_J(H_J)$ over subsets of $R^c$.
Comparison with the empty set gives $c_3|H_J|\le2t$, leaving
$N=n-t-|H_J|\ge n/2$ sites. For $S$ on these sites the projected
incident rank is at least $r_J(H_J\cup S)-r_J(H_J)\ge c_3n|S|/2$,
since the edges meeting $H_J$ account for the discarded columns
in the union. For $|S|\ge N/(16L)$ the internal rank is at least
$c^2|S|^2/4-|S|-tn\ge c^2|S|^2/8$ by the same lemma and
$|S|\ge n/(32L)$.

Normalize the direction as in Lemma~\ref{lem:interior-of-the-degree-polytope}.
Choose independent positive-weight edges greedily in decreasing weight
order. For every $x\ge0$ the number chosen above $x$ equals the rank
of all columns strictly above $x$, since each skipped column was
already spanned. If $B=\{i:\xi_i>4L\}$ carries at least half the
positive sum, put $S_x=\{i\in B:\xi_i/2\ge x\}$. Any edge meeting
$S_x$ of weight at most $x$ has its other endpoint below $-L$.
There are at most $N/L\le c_3N/8$ such low sites. The incident rank
bound therefore gives at least $c_3N|S_x|/4$ chosen edges above $x$.
Summing over the successive levels $\xi_i/2$ as before gives total
weight at least $c_3N^2/16$.

Otherwise $M=\{i:1/4\le\xi_i\le4L\}$ has at least $N/(16L)$ sites.
Its internal edges weigh at least $1/2$, so at least $c^2|M|^2/8$
chosen edges weigh strictly more than $1/4$. In both cases the total
weight exceeds $\gamma N^2$. The empty set handles negative sums.
Separation gives the required interior point, and
Lemma~\ref{lem:change-of-field-and-equal-stars} applies after relabeling
the remaining sites. This argument makes no assumption on $H_\Phi$.
\end{proof}

\section{A relative trace estimate on a fixed layer}\label{sec:a-relative-trace-estimate-on-a-fixed-layer}
We now have a large family of multipliers with equal weight at
each site. A trace computation on an entire layer would only tell
us how these multipliers behave on average. We need an estimate on a
prescribed subspace, even one of very small density. The loss will
depend on how much of that subspace genuinely mixes the two answers
at a typical site. Two estimates of this loss will be useful, since
neither is sharp throughout the range of densities.

Fix positive constants $c_Q,C_{\rm win},C_{\rm mom}$ and an integer
$D\ge1$. Throughout this section $n$ is sufficiently large in terms of
these constants and $D$. We work over $\Cplx$ with the subset basis
orthonormal. Let $n/2\le N\le2n$, $j+D\le N$,
$|j-N/2|\le C_{\rm win} n^{3/4}$. Suppose $\mathcal W\le\BB_D$
contains the range of a positive contraction $Q$ with equal diagonal
star sums and $T_0=\Tr Q\ge c_QN^D$. Let $\Pi$ be the orthogonal
projection onto $V\le\BB_j$,
$v=\den V$, $\bar\tau=\sum_i\tau_i(V)/(N\binom Nj)$.
For a real exponent $\log n\le l\le C_{\rm mom}\sqrt n\log n$ put
$\delta=(|j-N/2|+1)/N$, $\beta=\sqrt{l/N}$, $\alpha=\delta+\beta$.
In particular $4<l\le N$, $N\le3j$ and $3(j+D)\le2N$ once $n$ is
large enough. Constants here depend only on $D,c_Q,C_{\rm win},C_{\rm mom}$.

\begin{proposition}[Relative trace estimate]\label{prop:trace-estimate}
We have $\den(\mathcal W V)\ge v-\varepsilon_{\rm tr}$ with
\[
 \begin{aligned}
 \varepsilon_{\rm tr}&=C\left[v/N+\alpha\beta^2v^{1-1/l}+\alpha\min\{E_{\rm row},E_{\rm joint}\}\right],\\
 E_{\rm row}&=\sqrt l\,\bar\tau^{1-1/l},\qquad
 E_{\rm joint}=(1+\sqrt l/N^{1/4})\bar\tau^{3/4}v^{1/4-1/l}.
 \end{aligned}\tag{13}\label{eq:bound-12}
\]
\end{proposition}

\noindent\emph{Proof idea.} The proof is assembled across the lemmas of
this section and concluded immediately after
Lemma~\ref{lem:projected-trace-and-complement}. We first represent the
operators by functions of independent signs. A polynomial approximation
to the inverse on the range of multiplication then reduces the dimension
lower bound to a projected trace. Most terms are controlled by moment
estimates alone; the exceptions exchange a single pair of sites and see
only the off-diagonal blocks of the projection $\Pi$ onto $V$.

\begin{lemma}[Positive representation]\label{lem:positive-representation}
On the full subset space $(\Cplx^2)^{\otimes N}$, let $b_i$, $b_i^*$,
and $n_i=b_ib_i^*$ denote the $2\times 2$ creation, annihilation, and
occupation operators acting on tensor factor $i$ (extended by the
identity on all other sites, so $b_i^*b_i=I-n_i$ and distinct sites
commute). For any layer $q'\in\{j,j+D\}$ put $\vartheta=q'/N$, draw
independent uniform signs $\epsilon_{i1},\epsilon_{i2},\epsilon_{i3}\in\{\pm1\}$,
and form the local $2\times 2$ random positive operators $\mathsf F_i$
on each factor $i$ together with their tensor product $\mathsf F$:
\[
 (H_{i1},H_{i2},H_{i3})=(b_i+b_i^*,\mathrm i(b_i-b_i^*),n_i-\vartheta I),
 \quad \mathsf F_i=I+\tfrac14\sum_{a=1}^3\epsilon_{ia}H_{ia},
 \quad \mathsf F=\bigotimes_{i=1}^N\mathsf F_i .
\]
Then $\mathsf F_i\succeq I/4$, $\Exp\mathsf F=I$, and
$0\le\tr_{q'}\mathsf F\le N+1$, where $\tr_{q'}$ denotes the normalized
trace on $\BB_{q'}$. With recovery symbols
\[
 x_i=2(\epsilon_{i1}-\mathrm i\epsilon_{i2}),\qquad
 z_i=2(\epsilon_{i1}+\mathrm i\epsilon_{i2}),\qquad r_i=4\epsilon_{i3},
\]
averaging against $\mathsf F$ recovers $b_i$, $b_i^*$, and
$n_i-\vartheta I$, as well as their products on distinct sites. More generally, let $A$ be the compression
of $\Exp f\mathsf F$ to $\BB_{q'}$, with $f$ complex-valued.
Then for every real $p\ge\log n$ (in particular all $p\in[l,4l]$),
\[
 \|A\|_{p,q'}^p=\tr_{q'}|A|^p\le(N+1)\Exp|f|^p,
 \qquad (N+1)^{1/p}=O(1).
\]
\end{lemma}

\begin{proof}
Each local operator $H_{ia}$ is Hermitian with norm at most $1$, so
$\mathsf F_i\succeq I/4$ and $\Exp\mathsf F=I$. Under the product state
$\operatorname{diag}(1-\vartheta,\vartheta)^{\otimes N}$, every
realization of $\mathsf F$ has expectation $1$. Its conditional state
on the modal layer $q'$ is uniform with probability mass at least
$1/(N+1)$, whence positivity yields $0\le\tr_{q'}\mathsf F\le N+1$.
Direct expansion on each site confirms that
$\Exp x_i\mathsf F_i=b_i$, $\Exp z_i\mathsf F_i=b_i^*$, and
$\Exp r_i\mathsf F_i=n_i-\vartheta I$, and independence extends this to
products over distinct sites.

Write $F$ for the compression of $\mathsf F$. Since $\Exp F=I$,
expansion of $\Exp[(fI-A)^*F(fI-A)]\succeq0$ gives
$A^*A\preceq\Exp |f|^2F$. For a unit eigenvector $u$ of $A^*A$
with eigenvalue $\lambda$, the weight $\langle u,Fu\rangle$ is
nonnegative with expectation one. Since $p\ge\log n>4$ gives $p/2>2$, Jensen's inequality at exponent
$p/2$ gives $\lambda^{p/2}\le\Exp |f|^p\langle u,Fu\rangle$.
Averaging over the eigenbasis yields
$\tr_{q'}|A|^p\le\Exp(|f|^p\tr_{q'}F)\le(N+1)\Exp|f|^p$.
The Schatten H\"older and triangle inequalities used below, in
particular $|\tr_j\Pi A|\le v^{1-1/l}\|A\|_{l,j}$ and
$|\tr_j\Pi A|\le v\|A\|_{\rm op}$, are established in a self-contained
form in Appendix~\ref{app:schatten}.
\end{proof}

The input and output layers have different sizes. To compare their
traces, we normalize the operators in the two orders of multiplication
separately and then keep both normalizations fixed.

\begin{lemma}[Two normalizations]\label{lem:two-normalizations}
Write $Q=uu^*=\sum_\nu u_\nu u_\nu^*$. Such a factorization
always exists. Take the positive square root of $Q$ and enumerate
its columns. Since the square root is self-adjoint, the resulting
matrix $u$ satisfies $uu^*=Q$. Put $b_A=\prod_{i\in A}b_i$ and
$A_\nu=\sum_A(u_\nu)_A b_A$. On the full space fix
\[
 c_+=T_0\binom{j+D}D/\binom ND,\quad c_-=T_0\binom{N-j}D/\binom ND,\quad
 T=\sum_\nu A_\nu A_\nu^*/c_+,\quad U=\sum_\nu A_\nu^* A_\nu/c_- .
\]
Both operators have bounded norm. Writing words of \emph{type $(u,v')$}
(for disjoint sets $I,I',R'$ of sizes $u,u,v'$ with $s_0=u+v'\le D$) as
$b_I b_{I'}^*\prod_{i\in R'}(n_i-\vartheta I)$ with summed coefficients
$B_{I,I',R'}=\sum_{|C|=D-s_0} Q_{I\cup R'\cup C,I'\cup R'\cup C}$
(over $C$ disjoint from $I\cup I'\cup R'$), we have the following two
properties. For each of $T$ and $U$ and for each $q'\in\{j,j+D\}$,
centering at $\vartheta=q'/N$ makes the type $(0,1)$ contribution
vanish on $\BB_{q'}$, since the coefficients are constant across sites.
For either center the scalar multiplying $B_{I,I',R'}$ in $U-T$
is $O(\delta N^{-D})$ whenever $v'$ is even.
\end{lemma}

\begin{proof}
Both denominators are comparable to $N^D$. In the expansion of $T$
the coefficient matrix between the two stacks is $Q$, and for $U$
it is $Q^\top$. Both are contractions. Each stack of $b_A$ or $b_A^*$
has squared norm at most $\binom ND$, giving both bounds.

To compare the two expansions, we align each operator type in $T$ and
$U$ side by side before separating the constant coefficient from the
layer trace. Pair $b_A b_B^*$ in $T$ with $b_B^*b_A$
in $U$. Their common numerator is $Q_{AB}$. Let $I,I',R'$ be disjoint
sets of sizes $u,u,v'$ with $s_0=u+v'\le D$. A word of type $(u,v')$
has the form $b_I b_{I'}^*\prod_{i\in R'}(n_i-\vartheta I)$.
Its coefficient in either expansion contains the sum
\[
 B_{I,I',R'}=\sum_{|C|=D-s_0} Q_{I\cup R'\cup C,I'\cup R'\cup C}
\]
over $C$ avoiding these sets, multiplied respectively by
$\vartheta^{D-s_0}/c_+$ (in $T$) and $(-1)^{v'}(1-\vartheta)^{D-s_0}/c_-$
(in $U$), since common sites give $n_i$ or $1-n_i$. For both
choices of $q'$ we have $|q'-j|\le D$. Hence the falling products
give $c_+/T_0=\vartheta^D+O_D(1/N)$ and
$c_-/T_0=(1-\vartheta)^D+O_D(1/N)$ with the original denominators.
For even $v'$ put $x=\vartheta$, $y=1-x$,
$a_-=y^{D-s_0}/c_-$ and $a_+=x^{D-s_0}/c_+$. Then
$T_0a_-y^{s_0}$ and $T_0a_+x^{s_0}$ are both $1+O_D(1/N)$.
Since $|x^{s_0}-y^{s_0}|\le s_0|x-y|\le 2D(D+1)\delta$,
\[
 (a_--a_+)y^{s_0}
 =a_-y^{s_0}-a_+x^{s_0}+a_+(x^{s_0}-y^{s_0})
 =O(\delta N^{-D}).
\]
Here $(|q'-N/2|+1)/N\le(D+1)\delta$ and $y\ge1/3$, so the same
bound holds for $a_--a_+$. For odd $v'$ the bound is $O(N^{-D})$.
The type $(0,1)$ contribution vanishes because its coefficient is
constant across sites by the equal star sums, while the centered
occupations sum to zero on the chosen layer.

Because the sites on a fixed layer are dependent, we must still
distinguish the constant word from the layer trace. Only $A=B$ contributes to the latter,
giving $\tr_{q'}T=\binom{q'}D/\binom{j+D}D$,
whereas the constant word is $(q'/N)^D\binom ND/\binom{j+D}D$.
For $U$ on the input layer, these two values are $1$ and
$(1-j/N)^D\binom ND/\binom{N-j}D$, respectively; all four are
$1+O_D(1/N)$ asymptotically. To illustrate the exact identities
outside the asymptotic regime, take $(N,j,D,q')=(8,2,2,4)$.
The output trace is $1$ while the constant word is $7/6$.
Here the output density is $\vartheta_{\rm out}=q'/N=1/2$.
Multiplying the pair covariance
$-\vartheta_{\rm out}(1-\vartheta_{\rm out})/(N-1)$
by $\binom82/\binom42=28/6$ gives the gap $-1/6$.
\end{proof}

\begin{lemma}[A conditional moment bound]\label{lem:a-conditional-moment-bound}
On either layer, center at the density of that layer. Each nonconstant
type $(u,v')$ with coefficients $B_{I,I',R'}/N^D$ has normalized
Schatten $p$-norm $O_D(\beta^{s_0})$ for $l\le p\le4l$.
\end{lemma}

\noindent\emph{Proof idea.} A word of type $(u,v')$ involves $2u+v'$ sites. Estimating all
of them symmetrically would cost too many powers of $\sqrt l$.
We separate the addition and deletion sites by a random two-coloring
and keep the entire deletion tensor fixed. Only $u+v'$ factors then
require a moment estimate.

\begin{proof}
For independent signs $\eta_i$, real $p\ge2$ and complex $a_i$ we use
\[
 \Big\|\sum_i a_i\eta_i\Big\|_{L^p}\le4\sqrt p\,\|a\|_2 .
\]
Indeed, for the real or imaginary part $Y$ of this sum the product
formula and $\cosh t\le e^{t^2/2}$ give
$\Exp e^{tY}\le e^{t^2\|a\|_2^2/2}$. For $b=\sqrt p\,\|a\|_2>0$,
use $|Y|^p\le b^p e^{-p}(e^{pY/b}+e^{-pY/b})$ and combine the two
parts. Zero coefficients are immediate. Iteration over independent
groups uses $\|(\sum |Z_i|^2)^{1/2}\|_{L^p}^2\le\sum\|Z_i\|_{L^p}^2$.
In particular for signs on a single set of sites,
\[
 \Big\|\sum_{|A|=d}a_A\prod_{i\in A}\eta_i\Big\|_{L^p}
 \le d^d(4\sqrt p)^d\Big(\sum_A|a_A|^2\Big)^{1/2}.
\]
For $d>0$ fix one order on each set and independently color each site
uniformly with $d$ colors. Retain a term if position $k$ has color $k$.
The groups are independent and the survival probability is $d^{-d}$.
Average back by the triangle inequality. For $d=0$ the factor is one.

Fix the common set $C$ of size $D-s_0$. Independently give each site
one of two equally likely colors. Retain $I$ in the first color and
$I'$ in the second. A disjoint pair survives with probability $2^{-2u}$,
and overlapping pairs never survive. For each $R'$ set the matrix
$M_{R'}$ to zero if $C$ meets $R'$. Otherwise omit rows and columns
meeting $C\cup R'$ and pad by zeros. On the retained rows and columns,
adjoining $C\cup R'$ is injective on each side, so $M_{R'}$ is a
compression of $Q$ of norm at most one.

Write $x_I,z_{I'},r_{R'}$ for products of recovery symbols. With
the original signs fixed, multiply the first two signs simultaneously
at each site of the first color by a fresh sign $\eta_i$, and the
third sign at every site by an independent fresh sign $\rho_i$.
This preserves the original law and leaves the retained $z_{I'}$
unchanged. The new sum has coefficients
$r_{R'}x_I(M_{R'}z)_I$ against the two independent products
$\prod_{k\in R'}\rho_k$ and $\prod_{i\in I}\eta_i$. Their squared
coefficient norm is bounded by
\[
 4^{2(v'+u)} N^{v'}\|z\|_2^2
 \le 4^{2(2u+v')} N^{s_0}.
\]
Apply the preceding moment estimate to the two groups, take $p=4l$,
restore the factor $2^{2u}$, sum over at most $N^{D-s_0}$ choices of
$C$ and divide by $N^D$. The scalar $L^{4l}$-norm is at most
\[
 2^{2u}(v')^{v'}u^u4^{2u+v'}8^{s_0}\,\beta^{s_0}.
\]
Now use monotonicity of scalar norms and
Lemma~\ref{lem:positive-representation} at each $p\in[l,4l]$.
\end{proof}

The next inequality brings the dimension back into the calculation.
The cubic polynomial in it is chosen so that multiplying by $x$ leaves
a fourth-power remainder, even at a zero eigenvalue.

\begin{lemma}[Support and full trace]\label{lem:support-and-full-trace}
Set $S=\sum_\nu A_\nu\Pi A_\nu^*/c_+$,
$\mathcal T(R)=\sum_\nu A_\nu^*R A_\nu/c_-$,
$g(x)=\sum_{a=0}^3(1-x)^a$. Then
\[
 \den(\mathcal W V)\ge\tr_j\Pi\mathcal T(g(T)),\qquad
 \tr_j(\mathcal T(g(T))-I)=-\tr_{j+D}(I-T)^4 .
\]
\end{lemma}

\begin{proof}
Since $\Pi$ is an orthogonal projection ($0\preceq\Pi\preceq I$), we
have $0\preceq S\preceq T$. Also $\operatorname{im}u=\operatorname{im}Q$
by $\ker(uu^*)=\ker u^*$, so each column $u_\nu$ belongs to
$\mathcal W$ and $\operatorname{im}S\subseteq\mathcal W V$.
The trace of a product of two Hermitian matrices is real by cyclicity.
The comparison with the inverse takes place on the support of $T$,
where $1/x-g(x)=(1-x)^4/x\ge0$. Since $S$ kills $\ker T$, sandwiching
the support inequality by $S^{1/2}$ gives
$\Tr Sg(T)\le\Tr ST^\dagger\le\rk S$ because
$T^{\dagger/2}ST^{\dagger/2}$ is bounded by the support projection and
has rank at most $\rk S$.
This argument works without commutation or a sign assumption on
$g(T)$. In fact $g(0)=4$ and $g(6)=-104$.
The equality $c_+\binom N{j+D}=c_-\binom Nj$ transfers normalized
traces by cyclicity, giving the inequality and
$\tr_j\mathcal T(R)=\tr_{j+D}RT$. Use $Tg(T)=I-(I-T)^4$ on the
whole output, including the zero spectrum.
\end{proof}

\begin{lemma}[Reversal and a stacked commutator]\label{lem:reversal-and-a-stacked-commutator}
On input,
$\mathcal T(g(T))=I-(I-T)^4+(U-T)g(T)+O_{\rm op}(N^{-1})$.
\end{lemma}

\begin{proof}
We want to move $g(T)$ to the right of every addition $b_A$ in the
definition of $\mathcal T$. Estimating the individual commutators
$[T,b_i]$ one by one and summing via the triangle inequality would lose
a factor of $N^{1/2}$ across the $N$ sites. Instead, we reverse every
word into normal order $b_{B'}^* b_{A'}$ first and bound the stacked
map $x\mapsto([T,b_i]x)_{i=1}^N$ into the direct sum over sites.

\emph{Step 1: Reversing words.} Expanding at common sites using $b_i b_i^*=1-b_i^*b_i$ gives
\[
 b_A b_B^*=\sum_{C\subseteq A\cap B}
 (-1)^{|(A\setminus C)\cap(B\setminus C)|}
 b_{B\setminus C}^*b_{A\setminus C}.
\]
For fixed $C$ put $d_1=D-|C|$. Compress the coefficient matrix to sets
containing $C$, remove $C$, pad by zeros, and denote the resulting
matrix by $M_C$. The sign operation is
$\sum_{k=0}^{d_1}(-2)^k\sum_{|S|=k}P_S M_C P_S$ with $P_S$ selecting
sets containing $S$. Since $\sum_{|S|=k}P_S=\binom{d_1}k I$,
two-sided Cauchy--Schwarz gives norm factor at most $3^{d_1}$.
Transposition preserves norm. Summing at most $N^{D-d_1}$ choices
and dividing by $c_+$ leaves terms
$N^{-d_1}\sum_{B',A'}M_{B'A'} b_{B'}^*b_{A'}$ with $\|M\|=O(1)$.

\emph{Step 2: Stacked single-site commutator.} The scalar term commutes with $b_i$. When $i\notin B'$, the operator
$b_{B'}^*b_{A'}$ commutes with $b_i$ (as distinct sites commute and
$b_i^2=0$). When $i\in B'$, we have the uniform commutator identity
\[
 [b_{B'}^*b_{A'},b_i]=(1-2n_i)b_{B'-i}^*b_{A'} .
\]
Indeed, if $i\notin A'$ this is simply $[b_i^*,b_i]=1-2n_i$ multiplied
by the commuting factors on other sites, whereas if $i\in A'$ then
$b_i^*b_i=1-n_i$ satisfies $[1-n_i,b_i]=-b_i=(1-2n_i)b_i$; in both
cases the unitary reflection $1-2n_i$ remains on the left. We may
therefore factor the stacked map
$x\mapsto\big(N^{-d_1}\sum_{B'\ni i,\,A'}M_{B'A'}[b_{B'}^*b_{A'},b_i]x\big)_{i=1}^N$
into five successive bounded linear steps:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em,nosep]
\item stack the additions $x\mapsto(b_{A'}x)_{|A'|=d_1}$, of operator
norm at most $\binom{N}{d_1}^{1/2}$;
\item apply $M\otimes I$, of norm $\|M\|$;
\item replicate each $B'$-entry across the $d_1$ indices $i\in B'$,
of norm $\sqrt{d_1}$;
\item at each fixed $i$, sum $b_{B'-i}^*$ over $B'\ni i$, of norm at
most $\binom{N-1}{d_1-1}^{1/2}$;
\item multiply coordinate $i$ on the left by the unitary reflection
$1-2n_i$, of norm $1$.
\end{enumerate}
Multiplying the five norms and restoring the prefactor $N^{-d_1}$ gives
\[
 N^{-d_1}\binom N{d_1}^{1/2}\|M\|\sqrt{d_1}
 \binom{N-1}{d_1-1}^{1/2}=O(N^{-1/2}).
\]
Thus $\sum_i\|[T,b_i]x\|^2\ll\|x\|^2/N$.

Here is the same estimate with the original $D$-sets kept as indices.
Put $\widetilde Q_{BA}=(-1)^{|A\cap B|}Q_{AB}$, with norm at most $3^D$
by Step~1. For each $C$ apply $\widetilde Q$ to the stack
$(\one_{C\subseteq A} b_{A\setminus C}x)_A$ and call the result $y_{B,C}$.
Then $\sum_{B,C}\|y_{B,C}\|^2\le 3^{2D}\binom ND2^D\|x\|^2$.
At $i$ sum the terms
$(-1)^{|C|}(1-2n_i)b_{(B\setminus C)\setminus\{i\}}^* y_{B,C}$
over $C\subseteq B$ with $i\in B\setminus C$, and divide by $c_+$.
This is $[T,b_i]x$ by reversal. Cauchy--Schwarz costs at most
$\binom{N-1}{D-1}2^D$ in squared norm, and each pair $(B,C)$ occurs
at most $D$ times across $i$. This gives the same $O(1/N)$ bound.

\emph{Step 3. Passing to $g(T)$ and $b_A$.}
The single-site bound passes to $H=g(T)$ by the product rule and
boundedness of $T$. Put $L_d=\sum_{|A|=d}\|[H,b_A]x\|^2$.
For each $(d+1)$-set choose one site $i$ and write the remainder as $B$.
Summing over all $(B,i)$ only increases the sum of squares. From
$[H,b_i b_B]=[H,b_i]b_B+b_i[H,b_B]$ we obtain
\[
 L_{d+1}\ll \binom Nd\|x\|^2/N+N L_d .
\]
Starting at $L_0=0$ gives $L_D\ll\binom ND\|x\|^2/N^2$.
Apply $Q^\top$ to the commutator stack, sum against the deletions
$b_B^*$ and divide by $c_-$. The resulting map
$\mathcal T(H)-UH$ has norm at most
$\binom ND^{1/2}O(\binom ND^{1/2}/N)/c_-=O(1/N)$.
Restriction to the input layer and $TH=I-(I-T)^4$ finish the proof.
\end{proof}

\begin{lemma}[Reduction to one exchange]\label{lem:reduction-to-one-exchange}
In the projected trace of $\mathcal T(g(T))-I$ all but types
$(1,0),(1,1)$ of $U-T$ cost at most the first two terms of \eqref{eq:bound-12}.
\end{lemma}

\begin{proof}
On input write $X=U-T$ and $H=g(T)$. Lemmas~\ref{lem:two-normalizations}
and~\ref{lem:a-conditional-moment-bound} give
$\|I-T\|_{4l,j}\ll\beta$ and
$\|X^*\|_{2l,j}\ll N^{-1}+\delta\beta+\beta^2\ll\alpha\beta$.
Here $(0,1)$ vanishes, the constant difference is $O(N^{-1})$,
and $N^{-1}\le\beta^2$. Boundedness of $T$ gives
$\|H-I\|_{2l,j}\ll\beta$, and
$\|(I-T)^2\|_{2l,j}=\|I-T\|_{4l,j}^2$.
For each product $AB$ use
\[
 |\tr_j\Pi AB|\le v^{1-1/l}\|A^*\|_{2l,j}\|B\|_{2l,j}.
\]
Thus $X(H-I)$ and $(I-T)^4$ cost
$O(v^{1-1/l}(\alpha\beta^2+\beta^4))$ together.
The constant and commutator cost $O(v/N)$. In $X$, types $s_0\ge3$
cost $O(\beta^3)$ in $2l$-norm, and $(2,0),(0,2)$ cost
$O(\delta\beta^2)$. Project these with $B=I$. Since
$\beta\le1$ and $\beta\le\alpha$, this leaves only $(1,0)$ and
$(1,1)$, the latter absent for $D=1$.
\end{proof}

It remains to exploit the projection in the trace. In the two types
that survived, we leave the symbol for the added site untouched.
This lets us average at that site alone in the final estimate.

\begin{lemma}[Rows and their joint fourth norm]\label{lem:rows-and-their-joint-fourth-norm}
For either remaining type, with its scalar prefactor, write
the recovery polynomial as $\sum_i x_iG_i$, keeping the whole
addition symbol. The estimates hold for each fixed two-coloring,
after averaging back over the colors, and for the sum of the two types.
Then $G_i$ uses no sign at $i$, and
\[
 \max_i\|G_i\|_{L^l}\le C\alpha\sqrt l/N,\qquad
 \big\|\|G\|_4\big\|_{L^l}\le C\alpha(N^{1/4}+\sqrt l)/N .\tag{14}\label{eq:bound-13}
\]
\end{lemma}

\begin{proof}
The two estimates in \eqref{eq:bound-13} address different questions.
One fixes a row in advance. The other requires that a single
realization control the fourth norm of all the rows.

Summing the common sets as in Lemma~\ref{lem:a-conditional-moment-bound}
gives respectively $G=(\delta/N)Mz$ and
$G=N^{-2}(\sum_k r_k M_k)z$. The matrices have bounded norm.
Indeed, a fixed two-coloring gives a contraction for each common set,
and restoring the disjointness constraint costs a factor of four.
They have zero diagonal, and row $k$ of $M_k$ vanishes because $k$
is an occupation site. Hence $G_i$ uses no sign at $i$.
The second type requires $D\ge2$.

Absorb the sign amplitudes into the matrices. For the least even
$d\ge l$, use the Hermitian dilations of $M_k$ of size $2N$.
The ordinary trace of the $d$th power bounds the norm power. In
expectation only words with even label multiplicities remain, each
of absolute trace at most $2NC^d$. Their number is
$\Exp(\sum_k\epsilon_{k3})^d\le 2(\sqrt{dN})^d$ by the real sign
estimate above. Since $(4N)^{1/d}=O(1)$ and $d\le2l$, this gives
$\|\|\sum r_kM_k\|_{\rm op}\|_{L^l}\ll\sqrt{Nl}$.

Condition on the matrix and scale to norm one, omitting zero matrices.
Each row costs $O(\sqrt l)$ by the proof of Lemma~\ref{lem:a-conditional-moment-bound}. Applying this
row by row to the fourth norm would give a product of $N^{1/4}$ and
$\sqrt l$. We need their sum.

Split $z$ into its two real sign vectors and treat one such vector
$\eta$ at a time. For a contraction $M$, let $h_m$ be the $m$th
largest modulus of the entries of $M\eta$. On the $m$ largest
coordinates choose a vector $a$ with entries $\pm1\pm\mathrm i$
matching the signs of the real and imaginary parts, zero elsewhere.
Then $mh_m\le|a^*M\eta|$ and $\|M^*a\|_2\le\sqrt{2m}$.
Taking $p=l+4m(N/m)^{1/4}$ gives
$\binom Nm4^m\le(4eN/m)^m\le e^p$, since
$\log(4ex)\le4x^{1/4}$ for $x\ge1$.
Sum the $p$th moments over all these choices of $a$. The scalar
sign estimate gives
\[
 \|h_m\|_{L^l}\le\|h_m\|_{L^p}
 \le 4e\sqrt{2mp}/m,\qquad
 \|h_m\|_{L^l}^4\ll l^2/m^2+\sqrt{N/m}.
\]
Minkowski at exponent $l/4$ now gives
$\|\|M\eta\|_4\|_{L^l}^4\le\sum_m\|h_m\|_{L^l}^4\ll l^2+N$.
Restore the matrix norm and take the outer moment, using independence
of the occupation and deletion signs and $N^{-2}\sqrt{Nl}=\beta/N$.
The triangle inequality gives the estimates for the sum.
\end{proof}

\begin{lemma}[Projected trace and complement]\label{lem:projected-trace-and-complement}
With $\varepsilon_{\rm tr}$ as in \eqref{eq:bound-12}, we have
$|\tr_j\Pi(\mathcal T(g(T))-I)|\le\varepsilon_{\rm tr}$.
For $D=2$ and $l=2\lceil\log n\rceil$ one also has
\[
 \den(\mathcal W V)\ge v-C\big\{\mu(v)/N+(l/N)^2+
 (\delta+\beta)(\beta^2+\sqrt l\,\bar\tau^{1-1/l})\big\}.
\]
\end{lemma}

\begin{proof}
Set $f=\tr_j\Pi\mathsf F$, so $0\le f\le N+1$ and $\Exp f=v$.
For each $i$ subtract from $\Pi$ the orthogonal projections onto
the pure present and pure absent subspaces of $V$, and denote the
remaining projection by $P_i$. Its rank is $\tau_i(V)$.
Consequently $f_i=\tr_j P_i\mathsf F$ satisfies
$0\le f_i\le f$ and $\Exp f_i=t_i=\tau_i(V)/\binom Nj$.
Simultaneously reversing the first two signs at $i$ preserves $G_i$
and negates $x_i$. It leaves the two pure trace weights unchanged
because the pure projections are block diagonal there. Thus
$\Exp[f x_iG_i]=\Exp[f_i x_iG_i]$. This argument only requires
invariance of $G_i$ under that reversal.

The exchange trace is bounded by $4\sum_i\Exp f_i|G_i|$.
Rowwise H\"older and concavity bound this by
\[
 4(N+1)^{1/l}\sum_i t_i^{1-1/l}\|G_i\|_{L^l}
 \ll \alpha\sqrt l\,\bar\tau^{1-1/l}.
\]
Alternatively, split $f_i=f_i^{3/4}f_i^{1/4}$ and use H\"older
with exponents $4/3,4$ across rows and samples. Since $f_i\le f$,
the result is bounded by
$4(N\bar\tau)^{3/4}(\Exp[f\|G\|_4^4])^{1/4}$.
Using $\|f\|_{l/(l-4)}^{1/4}\le(N+1)^{1/l}v^{1/4-1/l}$ and
\eqref{eq:bound-13} yields the second bound. Take the minimum and
apply Lemma~\ref{lem:reduction-to-one-exchange} to obtain
$|\tr_j\Pi(\mathcal T(g(T))-I)|\le\varepsilon_{\rm tr}$,
including at $v=0$.

For the quadratic estimate we also require a small error when $v$ is
close to one. If $v>1/2$, apply the absolute bound just proved to the
complementary projection $I-\Pi$ on the input layer: its off-diagonal
block merely changes sign and its pure dimensions are the ambient layer
dimensions minus the old projection ranks, so $\tau_i$ is unchanged.
Subtract the resulting bound from the full trace identity of
Lemma~\ref{lem:support-and-full-trace}, recentering at $(j+D)/N$
without changing $c_+$. Lemmas~\ref{lem:two-normalizations}
and~\ref{lem:a-conditional-moment-bound} give
$\|I-T\|_{4,j+D}\le\|I-T\|_{l,j+D}\ll\beta$, including the constant
error. Thus the full trace costs $(l/N)^2$ only once. Using the
rowwise mixing bound $E_{\rm row}$ yields the displayed quadratic
estimate.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:trace-estimate}]
Combine the lower bound $\den(\mathcal W V)\ge\tr_j\Pi\mathcal T(g(T))$
of Lemma~\ref{lem:support-and-full-trace} with the trace estimate
$|\tr_j\Pi(\mathcal T(g(T))-I)|\le\varepsilon_{\rm tr}$ of
Lemma~\ref{lem:projected-trace-and-complement}, noting that
$\tr_j\Pi=v$. This proves \eqref{eq:bound-12}.
\end{proof}

\section{From an extremal space to positive density}\label{sec:from-an-extremal-space-to-positive-density}
Our estimate for a balanced multiplier applies most readily to a
space of appreciable density, whereas a counterexample to quadratic
growth might occupy only a minute fraction of a layer. Passing to a
subspace on which the proposed inequality fails by the greatest amount
resolves this. The advantage of maximizing the failure is that we can then
iterate an \emph{upper} bound on growth. Comparing it with the trace
estimate forces this very subspace to have positive density.

Throughout the local comparison suppose \eqref{eq:bound-2} fails.
Fix $s$ in the enlarged window, $Y_{\rm in}\le\BB_s$ and
$0\le\eta\le n^{-2}$. Among all $Y\le Y_{\rm in}$ choose one maximizing
\[
  (1+\eta)y-z,\qquad y=\den Y,\qquad z=\den JY .
\]
Only finitely many pairs of dimensions occur, including the zero pair,
so a maximum exists and $z\le(1+\eta)y$. We keep this one subspace
for every auxiliary length and every order of the queries.

\begin{lemma}[Iteration through full preimages]\label{lem:iteration-through-full-preimages}
For $\rho_a(s)=C_{s+a}/C_s$, every homogeneous subspace $R'\le\BB$
satisfies $\dim(JR'Y)\le(1+\eta)\rho_2(s)\dim(R'Y)$. In particular,
for the multiplier of \eqref{eq:bound-11},
\[
 \den(W\Phi_1^bY)\le\den(J^{q_J}Y)
 \le(1+\eta)^{q_J-1}\frac{\rho_2(s)^{q_J}}{\rho_{2q_J}(s)}z
 \le z+O_b(y/n). \tag{15}\label{eq:bound-14}
\]
\end{lemma}

\begin{proof}
For $U\le Y$, maximality gives
$\dim JY-\dim JU\le(1+\eta)\rho_2(s)\dim(Y/U)$.
The useful feature of this inequality is that it applies to a
kernel of multiplication. Let $R'$ be any homogeneous space and
adjoin its basis elements successively. If $R_0$ is the span already
used and $a$ the next element, take the full preimage
$U=\{u\in Y:au\in R_0Y\}$. The new input contributes $\dim(Y/U)$.
Since $aJU\subseteq JR_0Y$, multiplication by $a$ maps $JY/JU$ onto
the new output quotient, even when $a$ is a zero divisor. Summing
gives $\dim JR'Y\le(1+\eta)\rho_2(s)\dim R'Y$.
Keep the actual dimension of $JY$ in the first step, then use $R'=J^j$
and \eqref{eq:bound-11}.
For fixed $q_J$ the enlarged window ensures that
$s\ge n/8$ and $s+2q_J\le7n/8$ for large $n$. Each factor
$\rho_2(s)/\rho_2(s+2j)$, $0\le j<q_J$, is $1+O_b(1/n)$ by
$\rho_2(s)=(n-s)(n-s-1)/((s+1)(s+2))$. Use
$0\le\eta\le n^{-2}$ and $z\le(1+\eta)y$ to conclude.
\end{proof}

\begin{lemma}[Large entrance loss]\label{lem:big-head}
Fix a product with nonzero slots and its image $J$ of $\JJ$.
Suppose \eqref{eq:bound-2} fails and take either pair of endpoints of
Section~\ref{sec:how-much-dependence-can-a-random-sample-detect}, recomputing $B$ at its two entrances. If
$B\ge n^{-1/8}$, then for every $s$ in the enlarged window and
every $Y_{\rm in}\le\BB_s$,
\[
 \den JY_{\rm in}\ge\den Y_{\rm in}-C_{\rm big}\log n/n .
\]
One constant $C_{\rm big}$ suffices for both choices.
\end{lemma}

\begin{proof}
We first compare $\Phi_1^bY$ with $W\Phi_1^bY$ for fixed $b$ and either
sample rate of Lemma~\ref{lem:a-simultaneous-filtration}; the same
comparison serves the small-$B$ regime. The goal is to adjust answer
weights from input to output without discounting the baseline density.

From now on we take $C^{\rm sh}_b=(2b+5)C(c)$ in the definition
of $\Delta_b$. Filter both spaces along the single prefix of length $t$ supplied by
\eqref{eq:bound-10}. Three distinct probability laws govern the
comparison: the bottom-layer answer law (under which $p_0$ is a
martingale), the output-layer answer law (shifted by $b+D_*$ in degree),
and the pattern weights $w_F,w'_F$ from the pattern filtration following
Lemma~\ref{lem:restriction-before-projection}. Since \eqref{eq:bound-2} fails,
Lemma~\ref{lem:a-coarse-alternative}
and monotonicity of $N_r$ give $w_0=O(\log n)$ at either rate.
Choose $k_J$ as in
Lemma~\ref{lem:interior-of-the-degree-polytope}. By
Lemmas~\ref{lem:restriction-before-projection}--\ref{lem:change-of-field-and-equal-stars},
after simultaneous scaling over $\Cplx$ the projected multiplier contains
the range of a positive contraction with equal star sums and trace
$\gamma N^{D_*}/D_*$. Thus on each feasible pattern piece $V_F$ whose
remaining degree satisfies the trace window verified below, we may use
\eqref{eq:bound-12} of Proposition~\ref{prop:trace-estimate} and transport
the dimension bound back to $K$.

First, we transfer expectations from the output-layer law back to the
bottom-layer law. At each query along the prefix, the output layer assigns a positive
answer probability $(u+b+D_*)/m'$. Compared with the probability
$(u+b)/m'$ native to $p_b$, this shifts the conditional expectation of
$p_b$ by exactly $+D_*d_i^{[b]}/m'$. What saves the lower bound is that
positive values of $d_i^{[b]}$ can only help, whereas the negative part
satisfies $(d_i^{[b]})^-\le 11E_i$ (free of $d_i^+$) by
\eqref{eq:bound-5}. The one-step ratios between the output and bottom
probabilities are $1+(b+D_*)/u$ and $1-(b+D_*)/(m'-u)$, so every path
Radon--Nikodym ratio stays $1+O_b(t/n)$. Multiplying by these bounded
ratios and applying the final path bound in \eqref{eq:bound-10}
therefore confines the total negative drift to
$O_b(t\Delta_b/n)=o_b(\Delta_b)$, avoiding any global discount on the
baseline. Pattern reweighting after
Lemma~\ref{lem:restriction-before-projection} costs at most
$O_b(|H_\Phi|/n)$ additionally.

Next, we discard atypical occupation paths and average the trace error
under the bottom-layer and input-pattern weights. Under the bottom law
the probability of an occupation deviation
exceeding $n^{3/4}$ from the mean is at most
$2e^{-2n^{3/2}/t}=O(e^{-c'n^{11/20}})$ by the proof of Lemma~\ref{lem:a-coarse-alternative}.
Discard the exceptional paths at this exponentially small cost.
Outside this event, writing $a$ for the number of positive answers,
we have $N=n-t-|H_\Phi|\sim n$ and $j=u+b-|F|$ with
\[
 j-N/2=(1-t/n)(s-n/2)-(a-ts/n)+b+|H_\Phi|/2-|F|.
\]
The enlarged window, $|a-ts/n|\le n^{3/4}$ and $|H_\Phi|=O(\log n)$
give $|j-N/2|\le C_{\rm win}n^{3/4}$ for a fixed $C_{\rm win}$,
so $j+D_*\le N$ for large $n$. Hence \eqref{eq:bound-12} applies to
each remaining feasible pattern piece for every admissible $l$.
The bounded weight ratios allow us to average any
nonnegative error with respect to the bottom and input pattern weights.
The martingale property of $p_0$, the mixing bound \eqref{eq:bound-8m},
\eqref{eq:bound-10}, and the pattern mixing inequality following
Lemma~\ref{lem:restriction-before-projection} yield
\[
 \Exp v_F\le y+C_b\Delta_b,\qquad
 \Exp\bar\tau(V_F)\le C_b n^{1/20}\Delta_b,\quad v_F=\den V_F.
\]
Hence in the lower bound for $\den(W\Phi_1^bY)$ we start from
$p_b(\text{root})$ and subtract only the preceding errors and the
averaged trace error.

For the assertion of the lemma it suffices to use $b=3,\eta=0,c=1/32$.
For the admissible choice $l=2\lceil\log n\rceil$ we have $\alpha=O(n^{-1/4})$ and
$x^{1-1/l}\le e^{3/2}(x+n^{-3})$ by splitting at $n^{-3}$.
The first mixing bound costs, together with the other trace terms,
$O(\log n/n)+O(n^{-1/4+1/20}\sqrt{\log n})\Delta_b$.
Comparing with \eqref{eq:bound-14} gives
$\Delta_b+y-z\le O(\log n/n)+o(\Delta_b)$.
Since $\Delta_b\ge0$ and $y-z\ge0$, we can absorb the last term.
Maximality for $\eta=0$ carries the result back to $Y_{\rm in}$.
All constants come from the three-step comparison at rate $1/32$.
Taking a common bound for the cubic and quintic constructions gives
$C_{\rm big}$. This proof uses failure of \eqref{eq:bound-2} alone.
In particular it applies to the stated large-$B$ case at either pair
of entrances.
\end{proof}

For small $B$ an absolute error of this size is useless. We need a
lower bound which gets stronger, relative to the density, as the
space gets smaller. We obtain one by looking at the edge boundary of
a family of leading words. The choice of order for these words must
work on the two layers at once.

\begin{lemma}[A common order and slice entropy]\label{lem:a-common-order-and-slice-entropy}
Fix $0<a<1/100$. Suppose $am_0\ge128$ and
$|s-m_0/2|\le am_0/32$. On $m_0$ slots, assume that the average
deficiency of $\Phi_1$ on $\lfloor am_0\rfloor$ slots is at most
$w_{\rm av}$. Let $Y\le\BB_s$ and $Z_{\rm next}\le\BB_{s+1}$ have
densities $y,z$ and satisfy $\Phi_1Y\subseteq Z_{\rm next}$.
Then a single lexicographic order gives
leading families $\mathcal F,\mathcal G$ with both directed crossing
probabilities $F_\pm$ and the directed swap exit probability
$\beta_{\rm sw}$ of $\mathcal F$ at most
$C_a(z-y+C^{\rm sh}_a w_{\rm av}/m_0)$.
Edges are uniform on the whole layer. In particular, taking $a=\Sample$
for small $B$ on the original board, $x=\den V$, in the window also shifted by $O(\sqrt n)$
(with the continuous convention $0\log(1/0)=0$),
\[
 \den(\Phi_1 V)-x\ge c_a x\log(1/x)/n-Cn\omega .\tag{16}\label{eq:bound-15}
\]
\end{lemma}

\begin{proof}
We look for an order in which most words that could be made to
lead by projecting at a site already lead before projection.
Then a failure of extension costs a discrepancy between the two ranks.
The entropy estimate follows by coupling the two sides of a single
slot.

Allow a prefix of up to $k=\lfloor am_0/32\rfloor\ge4$ slots.
At depth $l$, write $m'=m_0-l$ and let $u$ be the remaining degree
in the lower layer. Each pin changes $m'-2u$ by $\pm1$. Thus for $l<k$, even
after one more pin,
\[
 q_{\rm adj}\le |m_0-2s|+k+2\le 3am_0/32+2<am_0/4.
\]
With $M_s=\lfloor am_0/2\rfloor$ we have $M_s-1\ge am_0/4$ and
$k+M_s\le\lfloor am_0\rfloor$. For a fixed prefix $R$ put $d=k-|R|$
and let $U_d(R)$ be the expected deficiency of $R$ together with
$M_s+d$ further uniform sites. Set $\epsilon_R=32U_d(R)/(a^2m_0)$.
The sampling argument of Lemma~\ref{lem:a-simultaneous-filtration}
applies at this size. Indeed the factors $1/(M_s+d)$ and
$m'/((M_s+d)(M_s+d-1))$ are at most $32/(a^2m_0)$.
Thus $\epsilon_R$ bounds adjacent losses, also after one more pin
when $d>0$, and the fraction of zero sites. Moreover
$\nu(R)/m_0\le\epsilon_R$ and $U_k(\varnothing)\le w_{\rm av}$.
For $d>0$ the average of $U_{d-1}(R+i)$ over remaining $i$ equals
$U_d(R)$ by sampling in two stages.

Let $\delta_v$ be the output density minus the input density at a
node, and $z_1,z_0$ its two output child densities. With
$e_i=\delta_v+6\epsilon_R+\one_{i\ {\rm zero}}$, the one-step
calculation of Lemma~\ref{lem:signed-potential} gives
$d_i^-\le3e_i$ and $|(z_1-z_0)-d_i|\le8e_i$.
It uses the adjacent losses on both children and the bounds
$1/3\le u/m'\le (u+1)/m'\le2/3$.
For $d>0$ let $h(R)=\Exp_{\rm ans}\delta_v+7\epsilon_R$ and
$P(R)=\Exp_{\rm ans}\operatorname{avg}_i d_i^+$, using the
bottom answer law. Define $h$ the same way at $d=0$.
Since $\delta_v\ge-\epsilon_R$, $h(R)\ge\epsilon_R$.
The conditional mean of the next difference is
$\delta_v-(z_1-z_0)/m'$. As $m'\ge m_0/2$, averaging gives
\[
 \operatorname{avg}_i h(R+i)\le(1+22/m_0)h(R)-P(R)/m_0.
\]
Set $\lambda=h(\varnothing)/k$. Maintain $h(R)\le d\lambda$.
If $P(R)>2m_0\lambda$, choose a site minimizing $h(R+i)$
over the common answer law. Since $22k\le m_0$, the new potential
is strictly less than $(d-1)\lambda$. Nonnegativity forces a stop
with $d>0$ and $P(R)\le2m_0\lambda$. This choice depends only on
the prefix and its law, so all answers use the same prefix.

Fix a common order of the remaining sites. The present projection rank
$r_i$ dominates the number $f_i$ of leading words containing $i$,
by order preservation upon stripping. Counting incidences gives
\[
 \sum_i(r_i-f_i)/(m'\binom{m'}u)
 =\theta(1-\theta)\operatorname{avg}_i d_i .
\]
In the output layer the corresponding differences acquire a term
$\delta_1-\delta_0$. At the chosen prefix, average over answers.
The two normalized excesses, the fraction of zero sites and
$\nu(R)/m_0$ are together $O(P(R)+h(R))=O_a(h(\varnothing))$,
using the bounds on $e_i$ and $m_0/k\le64/a$.
Eliminating present words first on that prefix and then following
the remaining order produces a common lexicographic order.

Choose a uniform lower word and a uniform missing point. The event
of probability $F_+$ is that the word belongs to $\mathcal F$ but its
extension misses $\mathcal G$. A pivot of the prefix restriction of $\Phi_1$
is the leading site of a direction, so multiplication preserves the
extended leading word.
At most $\nu(R)$ prefix sites lack pivots. For a remaining nonzero site
the difference between absent leading words and pure absent leading
words has size $r_i-f_i$. Multiplying the latter by a direction with
unit value there and stripping recovers the original word in the
present projection. Further failures cost only the output projection
excess. Charge zero sites in full. Dividing by
$(m_0-s)\binom{m_0}s$ weights nodes by $\binom{m'}u/\binom{m_0}s$
with bounded degree and adjacent dimension ratios. This gives
$F_+\ll_a h(\varnothing)$, where
$h(\varnothing)\le z-y+224w_{\rm av}/(a^2m_0)$.
Reverse failures have probability $F_-=F_++z-y$ by uniform marginals.
Adding and then deleting an old point has uniform edge marginals
in both steps, so $\beta_{\rm sw}\le F_++F_-$.

To finish, we prove $y\log(1/y)\le2m_0\beta_{\rm sw}$ by induction on
$m_0$, using the continuous extension $0\log(1/0)=0$ (so the inequality
is trivial at $y=0$ and both sides vanish on layers without edges).
Condition on a uniform site $i$, writing $t_1,t_0$ for the densities of
$\mathcal F$ on the present and absent sub-layers and $w_1=\theta$,
$w_0=1-\theta$ for their probabilities (so $y=w_1t_1+w_0t_0$). For $y>0$,
applying $\log r\le r-1$ to $r=t_u/y$ (with $0\log 0=0$) bounds the
conditional entropy increment by
\[
 \sum_{u=0,1}w_ut_u\log\frac{t_u}{y}
 \le\frac{\theta(1-\theta)(t_1-t_0)^2}{y}\le |t_1-t_0|,
\]
since $\theta t_1\le y$ and $(1-\theta)t_0\le y$. Coupling the two
conditional layers by swapping the present site $i$ with a uniform
outside site makes $|t_1-t_0|$ at most the disagreement probability,
whose average over $i$ is $2\beta_{\rm sw}$. Meanwhile, averaging the
induced edge laws on the two $(m_0-1)$-site sub-layers over $i$ yields
a subprobability of the uniform swap law on $[m_0]$, contributing at
most $2(m_0-1)\beta_{\rm sw}$ by the induction hypothesis. Adding the
two bounds gives $y\log(1/y)\le2m_0\beta_{\rm sw}$. Applying this with
$a=\Sample$ and \eqref{eq:bound-3} and weakening the error yields
\eqref{eq:bound-15}.
\end{proof}

From here until we return to the original input, suppose
$B<n^{-1/8}$, $\den Y_{\rm in}\le3/4$, $\eta=n^{-2}$ and
\[
 (1+\eta)y-z>B/n^2 .
\]
This strict inequality implies $0<y\le3/4$, $y>B/(2n^2)$ and
$\omega\le2yn^{-98}$. We first show that the exceptional probability
in the trace comparison is negligible even relative to $y/n$.

\begin{lemma}[A logarithmic bound]\label{lem:a-logarithmic-bound}
For the fixed maximizer,
\[
 \log(1/y)\le C_0^{\rm log}\sqrt n\log n .\tag{17}\label{eq:bound-16}
\]
\end{lemma}

\begin{proof}
An elementary feature of the permanent becomes useful here: beyond
degree $\sqrt n$, the $n$ linear forms of a single product cannot
support a nonzero form annihilated by all the physical quadrics.

Put $l_0=\lfloor\sqrt n\rfloor+1$ and $t_0=l_0+2\le n$.
We have $J\Phi_1^{l_0}\subseteq\Phi_1^{t_0}$ by multiplication.
If the inclusion were strict, take a functional on the labeled
$t_0$-layer vanishing on $J\Phi_1^{l_0}$ but nonzero on
$\Phi_1^{t_0}$. Pull it back under the physical operator map
$\Op_{t_0}\to\Phi_1^{t_0}$. By factorial duality we obtain a nonzero
form annihilated by $\JJ$, since each physical quadratic followed
by $l_0$ operators maps into $J\Phi_1^{l_0}$. The first-derivative map
factors through $\Op_1\to\Phi_1$, so its rank is at most $n$. By
Lemma~\ref{lem:two-presentations-of-the-derivative-space} it is at least
$t_0^2>n$, a contradiction. Hence $J\Phi_1^{l_0}=\Phi_1^{l_0+2}$.

Set $V=\Phi_1^{l_0}Y$ and $x=\den V$. By
Lemmas~\ref{lem:relative-precision-at-a-small-band-entrance}
and~\ref{lem:adjacent-multiplication}, each adjacent loss is at most
$\omega$ because the parameter stays below $\lfloor\Sample n\rfloor$,
so $x\ge y-l_0\omega\ge y/2$. Since
$JV=J\Phi_1^{l_0}Y=\Phi_1^{l_0+2}Y=\Phi_1(\Phi_1 V)$, applying
Lemma~\ref{lem:iteration-through-full-preimages} with $R'=\Phi_1^{l_0}$
gives
\[
 \den(\Phi_1 V)\le\den(JV)+\omega
 \le(1+\eta)\rho_2(s)x/\rho_2(s+l_0)+\omega
 \le(1+C/\sqrt n)x+\omega .
\]
The last ratio follows by shifting the four linear factors by $l_0$. By \eqref{eq:bound-15},
$c_a\log(1/x)\le C\sqrt n+O(n^2\omega/x)$.
At each step the dimension factor is at most $n$ and the inverse
layer ratio at most two, so $x\le(2n)^{l_0}y$. This proves the claim
and now $e^{-c'n^{11/20}}=o(y/n)$.
\end{proof}

\begin{lemma}[Fixed positive density]\label{lem:fixed-positive-density}
For every fixed $b\ge3$ on this same space, using $c=\Sample$,
\[
 \Delta_b\le C_b y/n,\qquad y\ge c_{\rm dens}>0 .\tag{18}\label{eq:bound-17}
\]
The second constant uses only three steps.
\end{lemma}

\begin{proof}
We choose the moment order to depend on the density of the maximizer.
This keeps the loss of a small power of $y$ bounded. A different issue
arises for $\Delta_b$, for which we have no lower bound. It is here
that the joint fourth norm is needed.

In the comparison of Lemma~\ref{lem:big-head} we now have
$w_0\le\omega$ and $H_\Phi$ empty. Apply \eqref{eq:bound-15} at the root and
allow a loss of $\omega$ at each further step. We obtain
$y\log(1/y)/n\ll_b\Delta_b+n\omega$. In particular
$c_a\log(1/y)y/n\le\Delta_b+y/n$ for a fixed $c_a>0$, using
$\omega\le2yn^{-98}$ and taking $n$ sufficiently large for this $b$.
Put $Y_*=y+C_b\Delta_b$, $l=2\lceil\log(n/y)\rceil$.
By \eqref{eq:bound-16} this is admissible, $Y_*^{-1/l}\le e$,
$\beta=O(n^{-1/4}\sqrt{\log n})$ and $\delta=O(n^{-1/4})$
on normal pieces. The first trace cost is $O_b(Y_*/n)$.
Splitting at $y/n^3$ gives $x^{1-1/l}\le e^{3/2}(x+y/n^3)$
for $x\ge0$. The second cost is thus at most
$C_b(n^{-1/4}+\sqrt{l/n})(l/n)Y_*=o_b(\Delta_b+y/n)$
since $ly/n\ll_b\Delta_b+y\log n/n$.

To handle the mixing error without ever dividing by the potentially
small drift $\Delta_b$, we split at the threshold $l=n^{1/4}$: when
$l\le n^{1/4}$ the factor $\sqrt{l}$ in the row estimate is small enough
to be absorbed directly. For $l>n^{1/4}$ the entropy estimate
gives $y\ll_b n^{3/4}\Delta_b$, which makes the joint fourth-norm
estimate effective.

If $l\le n^{1/4}$, use
$x^{1-1/l}\le e^{3/2}(x+y/n^3)$ by splitting at $y/n^3$.
On averaging as in Lemma~\ref{lem:big-head}, the row estimate costs
$O_b(n^{-1/4+1/8+1/20})(\Delta_b+y/n)$, with exponent $-3/40$.

If $l>n^{1/4}$, then $\log(1/y)\ge n^{1/4}/3$, so $y\ll_b n^{3/4}\Delta_b$
after absorbing $n\omega$. Switch to the joint estimate.
For each piece set
$S=\bar\tau/n^{1/20}+(v_F+y)/n^{3/4}$.
With $x=v_F+y/n^3>0$ the preceding split gives
$x^{1-1/l}\le2e^{3/2}x$. Dividing by $x^{3/4}$ shows
$v_F^{1/4-1/l}\le2e^{3/2}(v_F+y)^{1/4}$. Hence
\[
 \bar\tau^{3/4}v_F^{1/4-1/l}
 \le 2e^{3/2}(n^{1/20}S)^{3/4}(n^{3/4}S)^{1/4}
 =2e^{3/2}n^{9/40}S .
\]
The two mean bounds from Lemma~\ref{lem:big-head} and the estimate
for $y$ above give $\Exp S\ll_b\Delta_b$.
Multiplying by the remaining factor $O(n^{-1/4}\log n)$ gives the
net exponent $3/80+3/16-1/4=-1/40$, and no inverse power of $\Delta_b$
has entered.

The path loss is $o_b(\Delta_b)$, the exceptional weight $o(y/n)$ and
the shift $o_b(y/n)$. Comparison with \eqref{eq:bound-14} yields
$\Delta_b+y-z\le O_b(y/n)+o_b(\Delta_b)$. Since $z-y\le y/n^2$,
absorption proves the first assertion. We now need only $b=3$ in
the inequality at the root. Division by $y/n$ bounds $\log(1/y)$ by
a constant independent of all later choices of $b$.
\end{proof}

\section{Finding a slot that changes the density}\label{sec:finding-a-slot-that-changes-the-density}
The preceding comparison has put our extremal space in a narrow
range. Its density stays away from zero and one, yet three linear
multiplications can increase it by only $O(1/n)$. In the order of
Lemma~\ref{lem:a-common-order-and-slice-entropy} its leading words therefore have very few edges
leaving the family. Decomposing the fixed-size subset layer into the
orthogonal harmonic eigenspaces of the Johnson association scheme
(Delsarte~\cite{Delsarte}) confines a positive part of the variance to
bounded degree and forces a visible bias at a single slot, first for
the family of words and then for the original space. Repeating the argument for a bounded number of queries makes
most of the resulting spaces nearly empty or nearly full.
\begin{lemma}[A transposition with positive influence]\label{lem:a-transposition-with-positive-influence}
Let $0<\xi\le1/2$ and $C_{\rm sw}\ge0$ be fixed. On $m'\ge 1$ sites
with $1/3\le s/m'\le2/3$, suppose a family has density in
$[\xi,1-\xi]$ and $\beta_{\rm sw}\le C_{\rm sw}/m'$.
Some transposition changes its indicator with probability bounded
below in terms of $\xi,C_{\rm sw}$.
\end{lemma}

\begin{proof}
A small boundary confines a positive part of the variance to bounded
degree. On these degrees a fourth moment bound prevents the energy
from being spread over transpositions of arbitrarily small influence.
We prove both facts on the slice.

Use the uniform real inner product and put
$\mathcal L=\sum_{i<j}(I-(ij))$. For $k\le\min(s,m'-s)$ take arrays
$c_A$ on $k$-sets satisfying $\sum_{i\notin T}c_{T+i}=0$ for every
$(k-1)$-set $T$, with no condition at $k=0$.
For $t=s,s+1$ write $x_t(S)=\sum_{A\subseteq S,\,|A|=k}c_A$ on
the $t$-layer. Let $U_s$ sum a function over the $s$-subsets of each
$(s+1)$-set. Counting inclusions gives
\[
 U_s x_s=(s+1-k)x_{s+1},\qquad U_s^\top x_{s+1}=(m'-s-k)x_s .
\]
Here the transpose is in counting measure. In the second identity,
the terms adjoining a point to a $(k-1)$-subset of $S$ contribute
$-k x_s(S)$ by the harmonic condition. As
$\mathcal L=(m'-s)(s+1)I-U_s^\top U_s$, the eigenvalue is
$k(m'-k+1)$. Taking the counting inner product in the two identities
and iterating from layer $k$ gives, with $(s)_k$ the falling factorial,
\[
 \|x_s\|_2^2=\frac{\binom{m'-2k}{s-k}}{\binom{m'}s}\sum_A c_A^2
 =\frac{(s)_k(m'-s)_k}{(m')_{2k}}\sum_A c_A^2 .
\]
These norms are for the uniform law. Distinct eigenvalues and the
telescoping dimension lower bounds
$\binom{m'}k-\binom{m'}{k-1}$ exhaust the layer. The first nonzero
eigenvalue gives $m'\operatorname{Var}(u)\le\langle u,\mathcal L u\rangle$.

Fix an integer $r\ge1$ and assume $m'\ge6r$. For $1\le k\le r$
put $x=x_s$ and let $g_i$ be the degree-$(k-1)$ function with
coefficients $c_{A+i}$ for $i\notin A$ and zero for $i\in A$.
These coefficients are harmonic by the original downward sums.
For $i\notin S$ one has $x_{s+1}(S+i)=x(S)+g_i(S)$.
The norm identity gives $\sum_i\|g_i\|_2^2\le36k\|x\|_2^2$:
each squared coefficient occurs $k$ times, and the binomial ratio is
\[
 \frac{(m'-2k+2)(m'-2k+1)}{(s-k+1)(m'-s-k+1)}\le36 .
\]
For any function $v$ on the next layer, completing the square gives
\[
 \langle u,\mathcal L u\rangle\le(s+1)\Exp_S
 \sum_{i\notin S}(u(S)-v(S+i))^2.
\]
Indeed the minimizing $v$ is $U_su/(s+1)$. Apply this to $u=x^2$,
$v=x_{s+1}^2$ and use $(2xg_i+g_i^2)^2\le8x^2g_i^2+2g_i^4$.
With $A=\|x\|_4^2$ and $B=\sum_i\|g_i\|_4^2$, Poincar\'e and
Cauchy--Schwarz give
$A^2\le\|x\|_2^4+8AB+2B^2$, so $A\le\|x\|_2^2+10B$.
Induction from the constants gives
$\|x\|_4^2\le(1+360r)^k\|x\|_2^2$.
The triangle inequality and orthogonality extend a bound depending
only on $r$ to sums of degrees at most $r$.

For the indicator $f$, write $I_{ij}=\Pr(f\ne f\circ(ij))$ and
$\mathcal E(f)=\langle f,\mathcal L f\rangle
=\frac12\sum_{i<j}I_{ij}=s(m'-s)\beta_{\rm sw}\le C_{\rm sw}m'$.
Choose an integer $r\ge 1$ with $r>3C_{\rm sw}/(\xi(1-\xi))$ and put
$\varepsilon=(r+1)^{-2}$, $L=(1+360r)^r$.
Suppose all $I_{ij}\le(\varepsilon/L)^2$. For a degree-$k$ projection
$h$ of $f$, $1\le k\le r$, write $\nabla=\mathrm{Id}-(ij)$.
Swaps preserve this block, so
\[
 \Exp[(\nabla f)^2(\nabla h)^2]
 \le I_{ij}^{1/2}\|\nabla h\|_4^2
 \le\varepsilon\|\nabla h\|_2^2 .
\]
Cauchy--Schwarz on the support of $\nabla f$ bounds
$2\langle\nabla f,\nabla h\rangle$ by
$\varepsilon I_{ij}+\|\nabla h\|_2^2$.
Summing gives $\mathcal E(h)\le\varepsilon\mathcal E(f)$ since
$\langle f,\mathcal L h\rangle=\mathcal E(h)$.
Higher degrees have eigenvalues at least $(r+1)m'/2$. Therefore
\[
 m'\operatorname{Var}(f)\le
 (r\varepsilon+2/(r+1))\mathcal E(f)
 \le 3C_{\rm sw}m'/(r+1)<m'\xi(1-\xi),
\]
a contradiction. Fix a threshold $M\ge6r$ for the preceding argument.
For $m'<M$, the spectral gap gives
$\mathcal E(f)\ge m'\operatorname{Var}(f)\ge m'\xi(1-\xi)>0$.
Some transposition therefore changes the indicator on at least
one word. Its influence is at least $1/\binom{m'}s\ge2^{-M}$.
Taking the smaller of the two positive bounds proves the claim.
\end{proof}

\begin{lemma}[A positive present-minus-absent difference]\label{lem:a-positive-present-minus-absent-difference}
Fix $0<a<1/100$, $C'>0$ and $0<\xi\le1/2$. For sufficiently large $n$,
consider four successive spaces as in Lemma~\ref{lem:a-simultaneous-filtration},
with $n/2\le m'\le2n$, $am'\ge128$, $|u-m'/2|\le am'/32$ and
no zero direction sites. Assume one-step losses at most $1/n$ in
the three steps and, after pinning any site, for multiplication
by directions vanishing there on every subspace supported on
either answer. Suppose $D_3\le C'/n$, the mean deficiency of a
uniform $\lfloor am'\rfloor$-set is at most one and
$p_0\in[\xi,1-\xi]$. Then some $d_i$ is bounded below by
a positive constant depending only on $a,C',\xi$.
\end{lemma}

\begin{proof}
An influential transposition alone gives no sign. We obtain the
sign by separating failures of extension from failures of deletion.

Each step difference is at most $(C'+2)/n$. Use the common
order of Lemma~\ref{lem:a-common-order-and-slice-entropy} for the
first two spaces, so $F_-$ and $\beta_{\rm sw}$ are $O_{a,C'}(1/n)$.
Apply Lemma~\ref{lem:a-transposition-with-positive-influence} to the
bottom leading family $\mathcal F$. Write $I_{ij}$ for its swap
disagreement probability. For the resulting pair $i\ne j$ and
$r\notin\{i,j\}$, the identity $(ij)=(ir)(jr)(ir)$ and invariance
of the uniform layer give $I_{ij}\le2I_{ir}+I_{jr}$ by the union
bound. For $r=i$ the right hand side is $I_{ij}$, and for $r=j$
it is $2I_{ij}$, since $I_{ii}=I_{jj}=0$. Averaging over all $r$
gives an endpoint, relabeled $i$, whose mean disagreement with a
uniform partner is at least $I_{ij}/3$. Write $s=u$, $M=\binom{m'}s$,
$Y^j=Y_v^{[j]}$ and $E=D_3+10/n$, so $7/n\le E\le(C'+10)/n$.

The proof of \eqref{eq:bound-8} with $b=3$, $L=1$ applies here
with $\epsilon=1/n$. Indeed, $|\theta-1/2|\le a/32<1/3200$,
so the two weights in the proof of Lemma~\ref{lem:signed-potential}
exceed $1/3$ at all three steps and $(u+1)/(m'-1-u)\le11/10$
for large $n$. The required loss bounds after pinning are among
our hypotheses. In the notation of that proof, let
$P_j\subseteq A_j$ be the stripped pure present space.
Since $\widetilde d_i=\den P_0-\den V_0$ and $B_0\subseteq V_0$,
\[
 \den A_0-\den P_0\le d_i-\widetilde d_i\le5d_i^++60E.
\]
For $j=0,1$, the child bound in the proof of
Lemma~\ref{lem:signed-potential} gives $\den A_j\le\den A_0+4E$.
Multiplication by directions vanishing at $i$ preserves pure
presence, giving $\den P_1\ge\den P_0-1/n$. Thus
\[
 \frac{\tau_i(Y^j)}{\binom{m'}{s+j}}
 =\frac{s+j}{m'}(\den A_j-\den P_j)\le5d_i^++65E .
\]
The number $M_i$ of failed extensions at $i$ is at most
$\tau_i(Y^0)+\tau_i(Y^1)$ by the pure and projected leading
families in each block. Since $\binom{m'}{s+1}\le3M$,
we have $M_i/M\le4(5d_i^++65E)$.

Count pairs $(S,k)$ with $S\in\mathcal F$ and $(ik)S\notin\mathcal F$.
Let $W$ count those with $i\notin S$ and $P$ those with $i\in S$.
In $W$, a failed extension at $i$ has at most $s$ choices of $k$.
Otherwise $S+i\in\mathcal G$ and deleting $k$ is a reverse failure
from which $S$ is recovered by removing $i$ from the union. Hence
$W\le sM_i+M(m'-s)F_-$. If $f_i$ members contain $i$, cancellation
of internal pairs gives
$P-W=m'f_i-s|\mathcal F|\le m'Md_i^+$ by the present projection
bound. The full disagreement probability is therefore
\[
 \frac{2(P+W)}{m'M}\le4M_i/M+4F_-+2d_i^+ .
\]
Its fixed positive lower bound gives the claim for large $n$.
\end{proof}

\begin{lemma}[A fixed opening]\label{lem:a-fixed-opening}
Under the strict hypothesis preceding Lemma~\ref{lem:a-logarithmic-bound},
query a site of maximum $d_i$ among the remaining sites, taking the
least label in a tie. For all sufficiently large $n$ the root value
is at least $c_0>0$, independently of the tolerance below.
For every fixed $\zeta>0$ some fixed opening length $T_{\rm opn}\ge1$
gives
\[
 \Exp_{T_{\rm opn}}\mu(p_0)\le\zeta .\tag{19}\label{eq:bound-18}
\]
\end{lemma}

\begin{proof}
As long as the density is intermediate, either the next query reveals
a definite bias or the three-step gap is large. We bound the total
bias and the mean gap independently of the proposed opening length.

For any fixed length, up to $T_{\rm opn}+1$ prescribed sites enter a
uniform $\lfloor\Sample n\rfloor$-set together with probability at least
$(\Sample/2)^{T_{\rm opn}+1}$. Conditioning and subsampling give
expected remaining deficiency $O_{T_{\rm opn}}(\omega)$ at half the
sample fraction $a=\Sample/2$. A zero site would contribute a fixed positive amount.
Convexity as in Lemma~\ref{lem:a-simultaneous-filtration} gives losses $O_{T_{\rm opn}}(\omega/n)$.
Thus Lemma~\ref{lem:a-positive-present-minus-absent-difference} applies with bounds one and $1/n$ independent of the
proposed length. The root claim follows from \eqref{eq:bound-17}.

The mean of $d_i$ over the remaining sites is nonnegative by the
projection excess in Lemma~\ref{lem:a-common-order-and-slice-entropy},
so each opening maximum is nonnegative.
By \eqref{eq:bound-6}, $H_3=D_3+10/n$ satisfies
$\Exp_v H'_3\le(1+C/n)H_3-3d_i^+/n$.
Discounted summation with discount eventually at least half gives
$\Exp|D_3|\le C/n$, $\Exp\sum d_i^+\le C$ independently of the fixed length.

Choose $0<\xi<\min(\zeta/4,1/4)$ and $C'>0$ with $C/C'<\zeta/4$.
At some depth before the last query the mean of the maximum bias is
at most $C/T_{\rm opn}$.
By Lemma~\ref{lem:a-positive-present-minus-absent-difference} the mass of intermediate densities with $D_3\le C'/n$
is at most $C/(T_{\rm opn}c(a,C',\xi))$. Choose the length to make this
below $\zeta/4$. Markov controls the larger gaps and the endpoint
cost is at most $\xi$. Concavity of $\mu$ and the martingale property
carry the estimate to the end and through subsequent input filtrations.
\end{proof}

\section{Choosing the next query and returning to the quadrics}\label{sec:choosing-the-next-query-and-returning-to-the-quadrics}
The opening gives a definite bias at its first slot. To turn this
bias into growth we must make the final mixing error smaller than
$1/n$, which calls for many more queries than a fixed opening can
supply. Reading every promising slot could force a dependent set.
Instead we choose the most promising untried slot using only the
answers so far, then reveal an independent flag telling us whether
we may read it. We will need a single realization of the flags which
works for every branch of this tree, controlling deviations simultaneously over all possible numbers of reads
by a conditional hypergeometric tail argument via~\cite{Hoeffding}.

\begin{lemma}[Trials and stopping]\label{lem:trials-and-stopping}
Take $1/3<q_{\rm flag}<q'_{\rm flag}<1/2$ and $\rho>0$ with
$q_{\rm flag}+(1-q_{\rm flag})\rho<q'_{\rm flag}$. On all sites draw
independent Bernoulli flags of rate $q_{\rm flag}$, with readable set
$B_{\rm flag}$, and an independent uniform $s$-word for answers. After the
forced opening, make at most $t_{\max}=\lfloor n^{17/20}\rfloor$
trials. Fix an integer $b\ge3$ and take $n$ sufficiently large.
Before each read or trial, including in the opening, test
\[
 U_\rho(R)=\Exp_{S\sim{\rm Bern}(\rho)}\nu(R\cup S)
 \le\tau_{\rm stop}=\rho^2/100 .
\]
At a live node the one-step losses, including after one further pin,
are at most $8/(25n)$ and there are no zero sites.
\end{lemma}

\begin{proof}
We specify what happens even on branches that will eventually be
discarded. At a live node the test passes. Choose a maximum $d_i$
among untried sites, taking the least label in a tie. Outside the
opening reveal its flag only after this choice.
A zero flag means a skip. We add $i$ to the skipped set $\mathcal S_v$
and leave it in the layer. A one flag means a read. We use the two
answers of Lemma~\ref{lem:a-simultaneous-filtration} and add $i$ to $R$. Reads in the opening
are compulsory and use no flags.

Only a read can change the test. If it fails upon arrival at a child,
stop the branch there. All subsequent times on that branch have
unchanged spaces and zero scores. Every opening path passes for large
$n$ by Lemma~\ref{lem:fixed-rates-below-one-half} with bounded forced sets. The total length
is $o(n)$, so the untried sites cannot run out.

A remaining zero site would give $U_\rho\ge\rho$. A Bernoulli sample
on the remaining sites reaches $k_0=\lfloor\rho n/3\rfloor$ with
probability at least half, so the uniform $k_0$-set mean total
deficiency is at most $2U_\rho$. A specified site enters with probability
at least $\rho/4$. Condition on this, subtract the deficiency of the
enlarged read set and use convexity of increments as in Lemma~\ref{lem:a-simultaneous-filtration}.
Since $q_{\rm adj}\le2|s-n/2|+T_{\rm opn}+t_{\max}+2b+O(1)=o(n)$,
the loss is at most
\[
 8U_\rho/(\rho(k_0-1))\le32U_\rho/(\rho^2 n)\le8/(25n).
\]
Without the additional pin one uses the smaller bound $2U_\rho/k_0$.
Henceforth we may use $\epsilon=1/n$. At a child where the test
first fails, the estimate with one additional pin still gives
$D_b\ge-b/n$. It says nothing about a further pin at that child.
\end{proof}

\begin{lemma}[A bound for every flag table]\label{lem:a-bound-for-every-flag-table}
For fixed $b\ge3$ let $H_b=D_b+(2b+4)/n$, with root value at most
$C^{\rm drift}_b/n$ by \eqref{eq:bound-17}. For each table, including those with stops,
\[
 \sup_l\Exp_{\rm ans}|D_b(v_l)|\le(2C^{\rm drift}_b+2b+4)/n,\qquad
 \Exp_{\rm ans}\sum_{\rm read}d_i^+\le2C^{\rm drift}_3/3=:C_{\rm read} .\tag{20}\label{eq:bound-19}
\]
\end{lemma}

\begin{proof}
We fix every flag and average only over answers. Even after stopping
$H_b$ is nonnegative. At live nodes $E_i=H_b$, and \eqref{eq:bound-5}
gives $d_i^{[b]}\ge d_i^+-11H_b$. A read therefore
satisfies \eqref{eq:bound-6} with error at most $22bH_b/n$ since $m'\ge n/2$.
Other actions leave $H_b$ unchanged. Thus for a common tree growth constant $C_b^{\rm grow}\ge22b$
we have
\[
 \Exp_vH_b'\le(1+C_b^{\rm grow}/n)H_b-\one_{\rm read}bd_i^+/n .
\]
Multiply at time $l$ by $(1+C_b^{\rm grow}/n)^{-l-1}$ and sum. The discount is
eventually at least half over the entire tree. Use the specified $b$
for the first bound and only three for the second, counting the
opening reads as well. Both comparisons follow exactly the same
decisions, since only the bottom space determines the next query.
\end{proof}

\begin{example}[The effect of selecting a good table]
As a separate probability example, take two independent Bernoulli flags
of rate $q_{\rm flag}$. Retaining only outcomes with at most one success
changes the probability of success on the first flag to
$q_{\rm flag}(1-q_{\rm flag})/(1-q_{\rm flag}^2)=q_{\rm flag}/(1+q_{\rm flag})$,
and after a first success the second flag is forced to be zero. Thus
even a choice made before inspecting the next flag can have a distorted
success probability under the restricted law. We therefore average over
all tables until the final trial time has been fixed.
\end{example}

\paragraph{Parameters for the return argument.}
The next four lemmas use the same opening, flag rate and span.
For the application to an actual tree we fix these data together
as in Lemma~\ref{lem:local-growth}. In particular, with
$a_L=1+3/L$ and the quadratic trace cost $C_{\rm end}$ fixed
independently of $L$, the application uses
\[
 C_{\rm read}\bigl(a_L(1-q_{\rm flag})/q_{\rm flag}-1\bigr)
       +C_{\rm end}\sqrt{\zeta}<c_0/3 .
\]
The choice of these constants uses only the earlier estimates.
The scalar operations of conditioning a score and eliminating
the read and skip totals hold without this last inequality.
We use the inequality when comparing the gain with $y/n^2$.

\begin{lemma}[A common cutoff before selection]\label{lem:a-common-cutoff-before-selection}
Let $D(l)$ be the next chosen $d_i^+$ after $l$ later trials, zero
after stopping. For a cutoff $t$, let $A$ and $S$ sum the pre-action
positive scores of later reads and skips, respectively, over the first
$t$ later trials. For a fixed integer $L\ge1$, put $a_L=1+3/L$. There is a single
cutoff $t$ with $\lceil n^{4/5}\rceil\le t<t_{\max}$
and one table with every path live such that
\[
 \Exp_{\rm ans}\underbrace{(a_L S-A+\sqrt{\log n}\,tD(t))}_{\mathcal W_{\rm sel}}
 \le C_{\rm read}\big(a_L(1-q_{\rm flag})/q_{\rm flag}-1\big)+o(1).\tag{21}\label{eq:bound-20}
\]
\end{lemma}

\noindent\emph{Proof idea.} We first choose the cutoff under the joint law of flags and answers.
After that, a lower bound valid for \emph{each} table lets us
discard the bad ones without making any further independence assumption.

\begin{proof}
\emph{Step 1: Joint-law identities and cutoff time $t$.} A compatible history revealing $a_1$ flags of value one and $a_0$
of value zero has probability
\[
 q_{\rm flag}^{a_1}(1-q_{\rm flag})^{a_0}\binom{m'}u/\binom ns .
\]
Indeed the test and the choice depend only on past data. A skip
prescribes one flag, a read prescribes also an answer, and an opening
read prescribes only an answer. This proves the formula by induction.
On every history of positive probability the unseen flags remain
independent, and the unread answers are uniform subject to the
remaining weight. Since the score was fixed before revealing the flag,
\[
 \Exp S=\frac{1-q_{\rm flag}}{q_{\rm flag}}\Exp A,\qquad
 \Exp A\le C_{\rm read},\qquad
 \sum_{l<t_{\max}}\Exp D(l)\le C_{\rm read}/q_{\rm flag} .
\]
Write $q=q_{\rm flag}$ and $C=C_{\rm read}$. The sum of $1/l$
over $\lceil n^{4/5}\rceil\le l<t_{\max}$ is at least
$(\log n)/40$ for large $n$, by comparison with the integral.
The budget on $\sum_l\Exp D(l)$ forces a
deterministic cutoff $t$ in this interval satisfying
$t\Exp D(t)\le40C/(q\log n)$ under the joint law.

\emph{Step 2: Probability of a good flag table.} The union $Q_{\rm open}$ of all possible
opening sites is independent of the flags and has size at most
$2^{T_{\rm opn}}-1$. Call a table good if
$U_\rho(B_{\rm flag}\cup Q_{\rm open})\le\tau_{\rm stop}$. Monotonicity then
ensures that every read set on every branch passes the test.
The union of the two independent samples has rate
$q_{\rm flag}+(1-q_{\rm flag})\rho$. We raise this rate to $q'_{\rm flag}$ before
forcing $Q_{\rm open}$, so that the mean deficiency is at most
$(q'_{\rm flag})^{-|Q_{\rm open}|}\Exp_{q'_{\rm flag}}\nu=o(1)$ by
Lemma~\ref{lem:fixed-rates-below-one-half} with fresh auxiliary rates. Thus the probability
$q_{\rm bad}$ of a bad table is at most
\[
 d_n=(q'_{\rm flag})^{-(2^{T_{\rm opn}}-1)}
       \Exp_{q'_{\rm flag}}\nu/\tau_{\rm stop}=o(1)
\]
by Markov's inequality. Here and below we may use a uniform upper
bound for the displayed expectation from that lemma.

\emph{Step 3: Selecting one fixed good table.}
Set $X=a_L(1-q)/q-1\ge0$. By Step 1 the joint mean of
$\mathcal W_{\rm sel}$ is at most $CX+40C/(q\sqrt{\log n})$.
Every single table has answer mean at least $-C$ by
\eqref{eq:bound-19}. For $d_n<1/2$ the least good mean is at most
\[
 \frac{\Exp\mathcal W_{\rm sel}+Cq_{\rm bad}}{1-q_{\rm bad}}
 \le CX+\underbrace{\frac{40C/(q\sqrt{\log n})+C(1+X)d_n}{1-d_n}}_{\varepsilon_{\rm sel}}.
\]
This proves \eqref{eq:bound-20}. Fix this table for all paths.
Henceforth expectations use its bottom answers unless stated otherwise.
Adding back $\Exp A\le C$, using $a_L\ge1$ and taking $n$
large enough that $\varepsilon_{\rm sel}\le C$, we obtain
$\Exp S,\sqrt{\log n}\,t\Exp D(t)\le C(X+2)$.
We may thus use the common bound $B_S=C(250+4X)$ for both.
\end{proof}

\begin{lemma}[Drift on skipped sites]\label{lem:drift-on-skipped-sites}
At the terminal node
\[
 \Exp\sum_{j\in \mathcal{S}_v}d_j^+\le\Exp S+o(1).\tag{22}\label{eq:bound-21}
\]
The same upper bound holds for any terminal subset of remaining
sites of size $O(T_{\rm opn}+t)$. Also $\Exp\bar\tau(Y_v)=O(1/t)$.
\end{lemma}

\begin{proof}
A skipped slot may acquire a larger score as later answers arrive.
The point of the signed potential in \eqref{eq:bound-7} is that we need
to pass to positive parts only once, at the end.

Put $k=T_{\rm opn}+t$ and
$\Psi_v=4\sum_{j\in\mathcal S_v}e_j^{\rm pot}$.
A skip increases it by at most $d_i^+$. On a read \eqref{eq:bound-7}
bounds its expected increase by
$|\mathcal S_v|d_i^+/(m'-1)\le4kd_i^+/n$.
Thus $\Exp\Psi_v\le\Exp S+O(k/n)$ at the end by \eqref{eq:bound-19}.
At that time $d_j^-\le3H_3$ by \eqref{eq:bound-5}, so
\[
 4\theta(1-\theta)\sum_{j\in\mathcal S_v}d_j^+
 =\Psi_v+4\theta(1-\theta)\sum_{j\in\mathcal S_v}d_j^-
 \le\Psi_v+3kH_3 .
\]
The last term costs $O(k/n)$ in expectation. Since
$\theta=1/2+O(n^{-3/20})$, the coefficient on the nonnegative
left side is at least $1-O(n^{-3/10})$. Using $\Exp S=O(1)$
now gives \eqref{eq:bound-21}.
The positive score of any untried site is at most $D(t)$, and
$t\Exp D(t)=o(1)$, which extends \eqref{eq:bound-21} to arbitrary
terminal subsets of size $O(T_{\rm opn}+t)$. In the average over all
remaining sites, the untried ones contribute $o(1/t)$ and the skipped
ones $O(1/n)$. The mixing estimate follows from \eqref{eq:bound-8m} and
\eqref{eq:bound-19}.
\end{proof}

There is a second change of weights, on the exceptional set from
the quadratic balancing argument. Its size can be comparable to the
number of trials. A worst-case estimate for the change of weights
would exceed the entire contribution of the opening. The linear term
at the mean occupation will give us a much better bound.

\begin{lemma}[The quadratic pattern weights]\label{lem:the-quadratic-pattern-weights}
Use $b=L+3$. At each leaf apply Lemma~\ref{lem:quadratic-exception-set} to $J_R$ with $c=\Sample/2$
and write $H=H_J$, $h'=|H|\le2(T_{\rm opn}+t)/c_3$ (with $c_3=c^2/16$ from
the proof of Lemma~\ref{lem:quadratic-exception-set}).
Use the pattern filtration following Lemma~\ref{lem:restriction-before-projection} with $u'=u$, $D=2$.
Then
\[
 \Exp\big[\big(p_0-\sum_F w'_Fv_F\big)_+\big]\le(2/n)(1+3/L)\Exp S+o(1/n).\tag{23}\label{eq:bound-22}
\]
\end{lemma}

\begin{proof}
Filter the input $Y$ and its actual image $JY$ along the same
decisions. Multipliers avoiding $R$ pass through every read on this
path. Only then do we project away $H$. In a lift, every extra term
which survives multiplication increases occupation of $H$. Thus
each output piece contains $J'V_F$ and, with $N=m'-h'$,
\[
 \sum_Fw_Fv_F=p_0,\qquad
 \Exp\sum_Fw_F\bar\tau(V_F)
 \le\Exp[(m'/N)\bar\tau(Y_v)]=O(1/t).
\]
For $i\in H$ eliminate on the pure present subspace so that
all its leading patterns contain $i$. Thus $\sum_{F\ni i}\dim V_F$
is at least the pure present dimension. Subtracting $\theta p_0$
after normalization and summing gives
\[
 \sum_F w_F(|F|-h'\theta)v_F
 \ge\theta(1-\theta)\sum_{i\in H}\widetilde d_i .
\]

Since $h'\le2(T_{\rm opn}+t)/c_3=o(n)$ and $u/m'\to1/2$
uniformly, $h'+2\le u$ and $h'+2+u\le m'$ for large $n$.
All patterns then have positive input and output weights.
Canceling binomial factors gives $w'_F/w_F=f(|F|)$, where
for $0\le x\le h'$ we set
\[
 f(x)=\prod_{q=0,1}\frac{1-(h'-x)/(m'-u-q)}{1-x/(u+1+q)} .
\]
Each of the two factors is positive, increasing and convex on
this interval. Their tangent inequalities give that of the product,
since the product of their increments from any common base point
is nonnegative.
At $x_0=h'\theta$ each numerator and denominator is
$1-h'/m'+O(h'/n^2)$, so $f(x_0)=1+O(h'/n^2)$. Differentiating gives
\[
 f'(x_0)=f(x_0)\sum_{q=0,1}
 \left(\frac1{m'-u-q-h'+x_0}+\frac1{u+1+q-x_0}\right).
\]
The leading denominators are $N(1-\theta)$ and $N\theta$,
so $f'(x_0)\theta(1-\theta)=(2+O_c((1+T_{\rm opn}+t)/n))/n$.
Use the tangent at $x_0$ as a lower bound for $f$ and apply
\eqref{eq:bound-8} to the linear term. The loss at this leaf is at most
\[
 Ch'/n^2+\frac{2+o(1)}n
 \left(a_L\sum_{i\in H}d_i^++60h'H_b\right).
\]
Since $H_b\ge0$, this majorant also bounds the positive part
of the loss. The term with $60$ has expectation
$O_{c,b}((T_{\rm opn}+t)/n^2)=o(1/n)$ by Lemma~\ref{lem:a-bound-for-every-flag-table}.
Apply \eqref{eq:bound-21} (and its extension to terminal subsets of size
$O(T_{\rm opn}+t)$ in Lemma~\ref{lem:drift-on-skipped-sites}) to bound
$\Exp\sum_{i\in H}d_i^+$. For empty $H$ the loss is zero.
\end{proof}

\begin{lemma}[Return to the original quadratic image]\label{lem:return-to-the-original-quadratic-image}
For the parameters and the good table just selected, there is a
constant $C_{\rm end}>0$ depending only on the fixed sample rate
and numerical window such that, with the opening target $0<\zeta\le1$,
\[
 z-y\ge\frac2n\left[c_0-C_{\rm read}\big(a_L(1-q_{\rm flag})/q_{\rm flag}-1\big)
 -C_{\rm end}\sqrt\zeta-o(1)\right].
\]
\end{lemma}

\begin{proof}
The output layer gives extra weight to a positive answer. We must
keep this change to first order on the input density itself, while for
the error terms a uniform bound on the ratios of the two laws suffices.

Set $T=T_{\rm opn}+t_{\max}$ and $h_*=\lfloor2T/c_3\rfloor$.
For each $1\le k\le T$, attach a number $P_k$ to a node with
$r$ reads and $a$ positive answers. Put $P_k=0$ if $r>k$.
Otherwise it is the probability that $|a+Z-ks/n|\ge n^{2/3}$,
where $Z$ counts positives in $k-r$ draws without replacement from
the remaining urn. At a skip or stop this number is unchanged.
A read with $r<k$ preserves it in conditional mean by the first-draw
recursion. When $r=k$, the next read sends it to zero. Thus
$\Exp P_k$ at any fixed time is at most its value at the root.
At the chosen terminal time, the indicator of a deviation
of at least $n^{2/3}$ in the number of positives is at most $\sum_{k=1}^T P_k$, by using $k=r$ for $r>0$.
For $r=0$ there is no deviation. This argument requires no
conditioning on the eventual number of reads.

Conditional on the leaf, apply the same tail bound under $w_F$
to the pattern size, with $h'\le h_*$, omitting $h'=0$.
By Lemma~\ref{lem:a-coarse-alternative} the combined probability
of the two exceptional events is bounded by
\[
 \varepsilon_{\rm tail}
 =2(T+1)\exp\!\left(-\frac{2n^{4/3}}{\max(T,h_*)}\right)=o(1/n).
\]
On their complement $|u-m's/n|\le n^{2/3}$ and
$\big||F|-h'u/m'\big|\le n^{2/3}$. Hence
$|j-Ns/n|\le 2n^{2/3}$ and $|j-N/2|\le16n^{3/4}$.

Let $\pi_v,\pi'_v$ denote node probabilities under layers $s,s+2$.
Decisions still use the input pieces. Read ratios are $(u+2)/u$
and $(m'-u-2)/(m'-u)$, with skip ratio one. Each ratio lies in
$[1-8/n,1+8/n]$, so every prefix ratio lies in
$[1-8T/n,1+16T/n]$. The analogous pattern ratios are $1+O(h_*/n)$ uniformly. We transfer nonnegative majorants, reserving
twice the exceptional mass for the tails. On the remaining pieces use
Lemma~\ref{lem:projected-trace-and-complement}
with $D=2$, $l=2\lceil\log n\rceil$. Concavity and \eqref{eq:bound-18}
give $\Exp\sum_Fw_F\mu(v_F)\le\zeta$. Write $C_{\rm tr}>0$ for
the trace constant at $D=2$, $c_Q=\gamma/2$, $C_{\rm win}=16$,
$C_{\rm mom}=4$, with $\gamma$ fixed in
Lemma~\ref{lem:quadratic-exception-set}. The leading part of the
trace loss is at most $4C_{\rm tr}\zeta/n$, allowing a factor two
for the pattern weights and using $N\ge n/2$.
The fourth power costs $O((\log n/n)^2)$ and
$\alpha\beta^2=O((n^{-1/4}+\sqrt{\log n/n})\log n/n)=o(1/n)$.
Splitting powers at $n^{-3}$ as in Lemma~\ref{lem:big-head}, the remaining cost
is $O(n^{-1/4}\sqrt{\log n}(1/t+n^{-3}))=o(1/n)$ since $t\ge n^{4/5}$.
Only the quadratic compression enters the leading constant here.
Take $C_{\rm end}=8C_{\rm tr}$. This leaves strict room for
the remaining errors since $2C_{\rm tr}\zeta<C_{\rm end}\sqrt\zeta$.

We turn to the density itself. At each read the output-weighted
input mean is exactly
\[
 \frac{u+2}{m'}p_{0;1}+\left(1-\frac{u+2}{m'}\right)p_{0;0}
 =p_0+2d_i/m'.
\]
Consequently $\sum_{\rm leaves}\pi'_v p_0(v)=y+\sum_{\rm reads}\pi'_v 2d_i/m'$.
By \eqref{eq:bound-5} and \eqref{eq:bound-19} the expected sum of negative parts
under input weights is $O((T_{\rm opn}+t)/n)$ and positive parts sum
in expectation to at most $C_{\rm read}$. Changing weights and replacing
$m'$ by $n$ therefore cost $o(1/n)$ in total. Among the positive
reads we keep the first read of the opening and all later trials
that led to reads. Subtract the nonnegative majorant of
\eqref{eq:bound-22} and the terminal errors. Before applying
\eqref{eq:bound-20} we obtain
\[
 z-y\ge(2/n)(c_0+\Exp A-a_L\Exp S-C_{\rm end}\sqrt\zeta
                         -\varepsilon_{\rm ret}).
\]
Here is the error calculation. Let $d=16T/n$, let $r_n=O(T/n)$
bound the read error in units of $2/n$, and write $e_n=o(1)$ for
$n$ times the lower-order trace bound above. Under the input law,
the mean positive pattern loss in \eqref{eq:bound-22} is at most
$(2a_L\Exp S+\varepsilon_{\rm ret})/n$. Indeed the bound on
$t\Exp D(t)$, the terminal-set estimate and the size bound on $H$
allow us to take, for sufficiently large fixed $C_{\rm ret}$,
\[
\begin{split}
 \varepsilon_{\rm ret}=C_{\rm ret}\bigg(&n\varepsilon_{\rm tail}
  +(T+h_*+1)/n+1/\sqrt{\log n}+(\log n)^2/n\\
 &+(n^{-1/4}+\sqrt{\log n/n})\log n\\
 &+n^{3/4}\sqrt{\log n}(n^{-4/5}+n^{-3})\bigg)=o(1).
\end{split}
\]
Multiplying the three nonnegative losses by $1+d$ gives an upper
bound under the output law. In units of $2/n$, the read error,
the change in the skip coefficient, the trace loss and the tails
together cost at most
\[
 r_n+d a_L B_S+\tfrac12(1+d)
       (4C_{\rm tr}\zeta+e_n+2n\varepsilon_{\rm tail}).
\]
This tends to $2C_{\rm tr}\zeta$, so it is eventually less than
$C_{\rm end}\sqrt{\zeta}$. Also $(1+d)\varepsilon_{\rm ret}/2
\le\varepsilon_{\rm ret}$ eventually. This proves the bound above.
Now \eqref{eq:bound-20} bounds $a_L\Exp S-\Exp A$ from above,
since the next-trial term is nonnegative. This gives the claimed
inequality with remainder $\varepsilon_{\rm sel}+\varepsilon_{\rm ret}$.
\end{proof}

\begin{lemma}[Local growth]\label{lem:local-growth}
Fix a product with nonzero slots and its image $J$ of $\JJ$.
Suppose \eqref{eq:bound-2} fails. Take either choice of endpoints in
Section~\ref{sec:how-much-dependence-can-a-random-sample-detect} and use the actual entrance loss
$B=\sum_a(l_{s_a}+d'_{s_a})/(2C_{s_a})<n^{-1/8}$, counting both
terms even when the entrances coincide. For any input
$Y_{\rm in}\le\BB_s$ write $y=\den Y_{\rm in}$ and $z=\den JY_{\rm in}$.
If $|s-n/2|\le4n^{3/4}+10$ and $y\le3/4$, then
$z\ge(1+n^{-2})y-B/n^2$. At every source in the chosen bands,
without restriction on $y$,
\[
 z\ge y+\frac{\mu(y)}{2n^2}-B/n^2 .\tag{24}\label{eq:bound-23}
\]
\end{lemma}

\begin{proof}
The gain in Lemma~\ref{lem:return-to-the-original-quadratic-image} comes from three linear steps.
The factor $a_L$ can be brought close to one only by taking many
more steps. To see that this does not change the gain we give the
order of the six choices explicitly.

\begin{enumerate}[label=(\roman*)]
\item Fix the window, the rates $\Sample$, $1/32$ and the exponents
$1/8,19/20,4/5,17/20$.
\item For each fixed $b\ge3$ and each rate, carry out the construction
with $d_Z,L_{\rm cut},k_J,D_*,q_J$ and its balancing and trace constants.
Take the maximum of the cubic and quintic prefix constants and $22b$
as a common growth coefficient in the discounted estimates. With
this convention obtain $C_b,C^{\rm drift}_b$ from
Lemmas~\ref{lem:a-logarithmic-bound} and~\ref{lem:fixed-positive-density} in the small entrance case.
\item Use only $b=3$ to fix $c_{\rm dens},C^{\rm drift}_3,c_0$
and $C_{\rm read}$.
\item Lemmas~\ref{lem:quadratic-exception-set} and~\ref{lem:projected-trace-and-complement} determine $C_{\rm end}$
independently of the longer span. Choose an integer $L$ and set the rates as follows.
\[
 L>\max(3,36C_{\rm read}/c_0),\qquad
 q_{\rm flag}=\frac L{2L+1},\qquad
 \zeta=\min(1,c_0/(12C_{\rm end}))^2 .
\]
Then $1/3<q_{\rm flag}<1/2$ and the excess
$a_L(1-q_{\rm flag})/q_{\rm flag}-1=(4L+3)/L^2$ is at most $6/L$.
Its contribution is less than $c_0/6$ and the term in
$\sqrt\zeta$ costs at most $c_0/12$, so together they cost less than
$c_0/3$.
\item Take $b=L+3$ and fix $\xi,C'$ and $T_{\rm opn}$ by
Lemma~\ref{lem:a-fixed-opening}. Next set $\rho=(1/2-q_{\rm flag})/2$ and
$q'_{\rm flag}=q_{\rm flag}+\rho$. Thus
$q_{\rm flag}+(1-q_{\rm flag})\rho<q'_{\rm flag}<1/2$.
Fix the stopping threshold $\rho^2/100$ and the higher auxiliary rates of
Lemma~\ref{lem:fixed-rates-below-one-half}.
\item We can now increase the threshold for $n$ simultaneously for
both spans, both odd degrees and the finitely many endpoint choices.
In particular $T_{\rm opn}+t_{\max}=o(n)$, so both discounts are at
least half. Require the remainder to be below $c_0/6$ and $n>1/c_0$.
For each instance we then choose the common cutoff and only afterwards
the table.
\end{enumerate}

For the maximizing subspace the strict failure assumed before
Lemma~\ref{lem:a-logarithmic-bound} would now imply $z-y\ge c_0/n$ by
Lemma~\ref{lem:return-to-the-original-quadratic-image}, contradicting $z-y\le y/n^2$. Maximality gives
the first assertion for the original input.

It remains to treat $y>3/4$ at an actual source. Since $C_s\ge2$,
take a subspace of $Y_{\rm in}$ of dimension $\lfloor C_s/2\rfloor$.
Its density is between $1/3$ and $1/2$. Its image is contained in
$JY_{\rm in}$, so $z\ge (1+n^{-2})/3-B/n^2>1/4$ for $n\ge3$, as $B<1$.
The orthogonal complement of the output is therefore small
enough for the same argument. Moving multiplication across the top
pairing gives
$J(JY_{\rm in})^\perp\subseteq Y_{\rm in}^\perp$.
There is room for one reflection. The actual offset bound
$4n^{3/4}+2$ increases to at most $4n^{3/4}+4$ at degree $n-s-2$,
within the enlarged window. Applying the first assertion there to
$(JY_{\rm in})^\perp$ with the same $B$ gives
\[
  1-y\ge(1+n^{-2})(1-z)-B/n^2,\qquad
  z-y\ge(1-y-B)/(n^2+1).
\]
This implies \eqref{eq:bound-23}. In particular the estimate has no
additive loss when both entrances are exact.
\end{proof}

\section{From growth to the order of the products}\label{sec:from-growth-to-the-order-of-the-products}

When a product is added to a long list, the operators still available
must vanish on every predecessor, and their images in the new product
are only classes modulo a radical. To relate densities upstairs in the
slot algebra to dimensions of actual quotient classes, we first record
a Hard Lefschetz comparison between the inner and outer radicals below
the middle layer (compare the classical Boolean incidence-rank and
$\mathfrak{sl}_2$ Lefschetz theorems of Gottlieb~\cite{Gottlieb} and
Stanley~\cite{Stanley}). Performing quadratic multiplication in both full
inverse images and averaging the two answers then causes the
intermediate radical terms to cancel, leaving precisely the missing
central rank of the product.

\begin{lemma}[Comparison of radicals below the middle]\label{lem:radical-comparison}
For any parent with nonzero slots and every degree $0\le j\le r$, we
have $\dim\Phi_j\le\dim\Phi_{n-j}$ and consequently
\[
 l_j\le d'_j\le C_j-\dim\Phi_j.
\]
In particular, any nonnegative integer $0\le v\le H_j=\dim\Phi_j-l_j$ satisfies
$v+2l_j\le C_j$, so $u_*=v/C_j$ and $x_*=(v+l_j)/C_j$ obey
$u_*\le x_*\le(1+u_*)/2$ and $\mu(u_*)\le 2\mu(x_*)$.
\end{lemma}

\begin{proof}
Since all $n$ slots are nonzero over the infinite field $K$, we may
avoid finitely many hyperplanes to choose a direction $f\in\Op_1$
nonzero on every slot. Rescaling the basis elements $e_t$ of $\BB$
turns multiplication by $\phi(f)\in\Phi_1$ into the all-ones addition
operator $U$. For $x=\sum_{|S|=j}x_S e_S$ and a set $A$ of slots, put
$D(A)=\sum_{S\cap A=\varnothing}x_S$. If $|A|=j$, the coefficient
of $e_{A^c}$ in $U^{n-2j}x$ is $(n-2j)!\,D(A)$, since the new
letters can be adjoined in any order. Suppose $U^{n-2j}x=0$.
Then $D(A)=0$ for every $j$-set $A$. For $|T|\le j$ we have
\[
 0=\sum_{\substack{A\supseteq T\\ |A|=j}} D(A)
   =\binom{n-j-|T|}{j-|T|}D(T).
\]
Indeed each $j$-set disjoint from $T$ leaves exactly $n-j-|T|$
available letters outside both sets. Since $2j\le n$, the binomial
coefficient is a positive integer and remains nonzero in $K$.
Thus $D(T)=0$ for all $|T|\le j$. Inclusion and exclusion now give
$x_S=\sum_{T\subseteq S}(-1)^{|T|}D(T)=0$ for every $j$-set $S$.
The two layers have the same dimension, so $U^{n-2j}$ is invertible.
Undoing the scaling embeds $\Phi_j$ into $\Phi_{n-j}$
via multiplication by $\phi(f)^{n-2j}$, yielding
$\dim\Phi_j\le\dim\Phi_{n-j}$. Therefore
$l_j\le d'_j=C_j-\dim\Phi_{n-j}\le C_j-\dim\Phi_j$, and adding
$v\le\dim\Phi_j-l_j$ gives $v+2l_j\le C_j$. Dividing by $C_j$ yields
$u_*\le x_*\le(1+u_*)/2$, which implies $1-u_*\le 2(1-x_*)$ and hence
$\mu(u_*)\le 2\mu(x_*)$.
\end{proof}

\begin{lemma}[Passage through both quotients]\label{lem:passage-through-both-quotients}
Inequality \eqref{eq:bound-1} holds in every order.
\end{lemma}

\noindent\emph{Proof idea.} Each presentation has its own radical. We keep both through multiplication so that at the endpoints their average records the actual height.

\begin{proof}
Fix a position $i$ and suppress it on the slot spaces. For $\rho=l$
lift $V_{ij}$ to its full inverse image in $\Phi_j$, and for $\rho=d'$
to its full inverse image in $\Phi_j+\mathfrak R_j$. In either case
$J$ carries this space into the corresponding inverse image of
$N_{i,j+2}$. Indeed the operators still annihilate all predecessors,
the new quadratic factor annihilates $P$, and multiplication respects
the radical. Hence the gain in density in this multiplication is at most
\[
 \delta_j^\rho=(b_{i,j+2}+\rho_{j+2})/C_{j+2}-(v_{ij}+\rho_j)/C_j .
\]
Only at this point do we average the two bounds. In the sum along an arm the radical
terms cancel except at its two ends. At the center we have
$\lambda_r^{\rm root}+\lambda_h^{\rm root}=d-H_{ir}$ by complementary
rank, so that
\[
 P_i=B_i+\tfrac12\sum_{\mathrm{band}}(\delta_j^l+\delta_j^{d'}).
\]
When the endpoints coincide, the two labeled contributions still
combine to give just one height loss.

Since $B_i\le2$, $M_i\le1/2$ and $A_i\le2$, we have $\Gamma_i\le5$.
In particular $P_i\ge n^{-1/8}/2$ suffices for \eqref{eq:bound-1}.
If every band image $\Phi_j$ has density at most $n^{-12}$, endpoints
included, then $H_{ir}/d\le n^{-12}$ and each $g_{ij}\ge-n^{-12}$.
With at most $2n$ labeled sources this gives
$P_i\ge1-n^{-12}-2n^{-11}\ge1/2$.
Otherwise Lemma~\ref{lem:a-coarse-alternative} rules out
\eqref{eq:bound-2}. Suppose first that $B_i\ge n^{-1/8}$.
The two bands have at most $A=\lceil4n^{3/4}\rceil$ arrows in all,
since the endpoints sum to $n$ and both entrances round upwards.
With the three-step constant of Lemma~\ref{lem:big-head}, the loss
is bounded by
\[
 A C_{\rm big}\frac{\log n}n
 \le 5C_{\rm big}n^{-1/4}\log n\le\tfrac12 n^{-1/8}.
\]
For the last inequality it suffices to take $C_{\rm big}\le n^{1/20}/2$
and $5\log n\le n^{3/40}$, both valid eventually. Thus $P_i\ge B_i/2$.

It remains to treat a small $B_i$, which may even vanish. Write
$\widehat\delta_j^\rho=\delta_j^\rho+B_i/n^2$. By \eqref{eq:bound-23}
this is at least $\mu((v_{ij}+\rho_j)/C_j)/(2n^2)$. Each arrow has
two corrections of size $B_i/n^2$, averaged with equal weights, so
their sum over the bands costs at most $AB_i/n^2\le B_i/2$.
In particular
\[
 B_i\le2P_i,\qquad \widehat\delta_j^\rho\le2P_i,\qquad
 |\delta_j^l|\le3P_i.
\]

All sources lie at or below $r$, and both $v_{ij}$ and $b_{ij}$ are at
most $H_{ij}=\dim\Phi_j-l_j$. Putting $u_*=v_{ij}/C_j$ and
$x_*=(v_{ij}+l_j)/C_j$, Lemma~\ref{lem:radical-comparison} gives
$u_*\le x_*\le(1+u_*)/2$ and $\mu(u_*)\le2\mu(x_*)$, and the same
comparison applies to $b_{ij}/C_j$. Since the preceding estimates yield
$\mu(x_*)\le4n^2P_i$, we deduce $M_i\le8n^2P_i$.

Only the last two arrows of the arm ending at $h$ require more care.
The inner preimage of $N_{ip}$ has density
$(b_{ip}+l_p)/C_p=(v_{i,p-2}+l_{p-2})/C_{p-2}+\delta_{p-2}^l$.
Since $\mu$ is $1$-Lipschitz, we get
$\mu((b_{ip}+l_p)/C_p)\le(4n^2+3)P_i$. Removing the radical gives
$\mu(b_{ip}/C_p)\le(8n^2+6)P_i$. If $v_{ip}/C_p\le1/2$, then at
$p$ we have $x_*\le3/4$ and hence $x_*\le3\mu(x_*)$. The arrow to
$h$ yields $b_{ih}/d\le(12n^2+3)P_i$. Thus $A_i\le(28n^2+9)P_i$.
Adding the estimates for $B_i,M_i,A_i$ gives $(36n^2+11)P_i$ as
required. No division by $P_i$ has been made.
\end{proof}

The estimate holds in any order. We exploit that freedom once, to put
large new images together while their joint rank can still be read off
from consecutive increments.

\begin{lemma}[Exhaustive partition]\label{lem:partition}
There is a common order $\XX,\DD,\HH,S_0\mid\VV$ in which
$i\in\DD$ if and only if its slots are linearly independent and
$J_i=\BB_{i,2}$. The high positions of $\HH$ precede its low
positions. Lemma~\ref{lem:the-cost-of-the-partition} gives the estimates for this partition.
\end{lemma}

\begin{proof}
Use the actual width $w_i$ to set aside $\VV$ for $w_i\le r$ and
$\XX$ for $r<w_i\le .562n$. Put all parents with $w_i=n$ and
$J_i=\BB_{i,2}$ into $\DD$. A dependent parent with $J_i=\Phi_{i,2}$
does not meet this test. Among the remaining parents put in $S_0$
precisely those for which $\dim\Phi_{ij}\le n^{-12}C_j$ throughout the
enlarged window, endpoints included. The others form $\HH$. Write
\[
 \DD_1=\XX\sqcup\DD,\qquad A_1=\DD_1\sqcup\HH,\qquad
 \CC=A_1\sqcup S_0.
\]
After $\DD_1$ choose a remaining member of $\HH$ with $v_{ip}>C_p/2$
as long as one exists. Denote these high positions by $\mathcal C$.
Those left form $\HH'$ and stay low in any order, since each new
predecessor can only shrink the domain of evaluation. Compute all
layers afresh in this order.
\end{proof}

The window in the definition of $S_0$ is slightly wider than the two
bands. A member of $\HH$ may therefore be small throughout both bands,
including their endpoints. We leave it in place and use the direct
bound $P_i\ge1-n^{-12}-2n^{-11}$ of Lemma~\ref{lem:passage-through-both-quotients}.
The contrapositive of Lemma~\ref{lem:a-coarse-alternative} is needed only when smallness
fails on a band.
Set $q_h=k_h(M)-k_h(A_1)$, $J_*=\dim \JJ\le n^4$ and
\[
 \begin{aligned}
 \theta_*&=\sum_{\HH}\min(v_{ip},C_p-v_{ip}),\quad
 \psi_*=\sum_{\HH}\min(b_{ip},C_p-b_{ip}),\\
 A_*&=\sum_{\HH}A_i=(\theta_*+\psi_*)/C_p+\sum_{\HH'}b_{ih}/d .
 \end{aligned}
\]

\section{Cubic relations and the choice of a submatrix}\label{sec:cubic-relations-and-the-choice-of-a-submatrix}

Every high position lies outside $\DD$. Even when its degree-$p$
increment is nearly full, its slots may be dependent or its quadratic
image may be proper. To exploit this defect
we keep one differentiating direction as a formal symbol and ask which
relations it satisfies. The answer allows us to use one small submatrix
for all the high positions, although the direction we choose on it
will generally vary from one product to the next.

\begin{lemma}[Extension on the full input]\label{lem:extension}
Write $[a]=(aF_i)_{i\in M}$ and identify true classes with derivatives.
Let $L_{\rm pre}=I^F_p(\DD_1)$, $E$ its joint evaluation on $\mathcal{C}$,
$L_0=\ker E$ and $U=\bigoplus_{i\in\mathcal C}\Phi_{ip}$.
For $j=p,h$, let $\nu_j:\bigoplus_{i\in\mathcal C}\Phi_{ij}
\to\bigoplus_{i\in\mathcal C}Q_{ij}^{\rm in}$ be the direct sum
of the quotient maps. There are a projection
$\Pi$ of $U$ onto $\nu_p^{-1}(E(L_{\rm pre}))$, a map
$H_0:U\to L_{\rm pre}$ satisfying $EH_0=\nu_p\Pi$, and a space
of error tuples $\mathcal E$ with
\[
 \dim\mathcal E\le J_*\theta_*+\sum_{\HH'}b_{ih}+q_h,\qquad
 [\JJ L_0]\subseteq\mathcal E .
\]
For any parent $i$, form the free module over $\Phi=\bigoplus_j\Phi_{ij}$
on symbols $h_g$ of degree zero, writing $x_g=\phi_i(\partial_g)$
and extending $x_f,h_f$ linearly. Impose the relations
\[
 \sum_f h_f\phi_i(Q_f)=0
 \quad\text{whenever}\quad
 \sum_f f Q_f=0\text{ in }\Op_3,\quad f\in\Op_1,\quad Q_f\in \JJ.
\]
If $i$ is a high parent, $U_i^*\le\Phi_{ip}$, and $h_fJ_iU_i^*=0$ in this module, then
$[\JJ fH_0(U_i^*)]\subseteq\Op_1\mathcal E$, inserting $U_i^*$ at position $i$.
\end{lemma}

\begin{proof}
The difficulty is to lift a vector at one high position without
affecting the others. We first allow an error in all positions at
once. Project $U$ by $\Pi$ onto $\nu_p^{-1}E(L_{\rm pre})$ and
compose $\nu_p\Pi$ with a section of $E$ on its image to obtain
$H_0$; we use only the identity $EH_0=\nu_p\Pi$. Since the high positions
are consecutive, $\rk E=\sum_{\mathcal C}v_{ip}$. The inner radicals
cancel in the codimension, giving
$\tau=\dim\ker\Pi=\sum_{\mathcal C}(H_{ip}-v_{ip})\le\theta_*$.
Set
\[
 \mathcal E=\{[a]:a\in I^F_h(\DD_1)\cap I^P_h,\
 [a]_{\mathcal{C}}\in\nu_h(\JJ\ker\Pi)\}.
\]
Here each physical quadric acts on all coordinates through their
respective slot maps. Projection to the high positions has rank at
most $J_*\tau$. In its kernel one can project successively to the low
positions, at total cost at most $\sum_{\HH'}b_{ih}$ because the
previous coordinates now vanish. The final kernel annihilates
$A_1$ and $P$, leaving rank at most $q_h$.

Suppose $\sum Q_a u_a=0$ on the direct sum of the labeled spaces
at high positions. The high coordinates of $\sum[Q_aH_0(u_a)]$ are
then $\nu_h(\sum Q_a(\Pi-I)u_a)$, so the tuple belongs to $\mathcal E$.
The same conclusion holds for $[\JJ L_0]$, where the high coordinates
vanish. We have therefore defined a linear map
\[
 \phi_i(Q)u\longmapsto[QH_0(u)]\pmod{\mathcal E}
\]
on the whole span $J_i\Phi_{ip}$. Notice why we must extend this map
before applying the resulting degree-$h$ linear map to $h_f J_i U_i^*$:
every generating cubic relation $\sum_f fQ_f=0$ multiplies a single
vector $u\in\Phi_{ip}$ by several quadrics $Q_f$, and only when all
terms share the same global lift $H_0(u)$ does the physical cubic
identity kill their sum. Extend the map linearly to $\mathcal A_i$ on $\Phi_{ih}$,
and in degree $h$ send $h_fw$ to
$f\mathcal A_i(w)$ modulo $\Op_1\mathcal E$. Changing a representative
gives only a derivative of an error. For each generating relation
multiplied by $u\in\Phi_{ip}$, every term uses the very same $H_0(u)$,
so the physical cubic identity kills the sum. Applying this degree-$h$
linear map to the vanishing identity $h_f J_i U_i^*=0$ (that is, to
$h_f\phi_i(Q)u$ for $u\in U_i^*$ and $Q\in\JJ$) yields the asserted
inclusion.
\end{proof}

Three consequences of the cubic relations will suffice. The first
concerns three cell images on a common row or column.
The second is an alternating identity
in which it matters that one extra cell remains available.
\begin{lemma}[Axis and determinant relations]\label{lem:axis-and-determinant-relations}
Suppose $x_f=0$. For cells $a,b$ on one axis (possibly $a=b$),
any cell $g$ and any
three-row minor $\Delta_3$, we have
\[
 x_a^2x_bh_f=0,\qquad \Delta_3 x_g h_f=0.
\]
\end{lemma}

\begin{proof}
Put $D'_{a,t}=x_a h_t-h_a x_t$. For three cells $a,t,b$ on one axis,
$\partial_t(\partial_a\partial_b)-\partial_a(\partial_t\partial_b)=0$
gives $x_b D'_{a,t}=0$. For $a=(i,j),t=(u,v),c=(i,v),g=(u,j)$,
\[
 \partial_a(\partial_a\partial_t-\partial_c\partial_g)
 -\partial_t\partial_a^2+\partial_g(\partial_a\partial_c)=0
\]
gives $x_a D'_{a,t}=x_c D'_{a,g}$. Multiply by $x_b$ in the column of
$a$, or transpose the identity when $b$ lies on its row. Taking the
linear combination in $t$ corresponding to $f$ proves the axis identity.

For the determinant identity fix rows $a,b$ and put
$E_{ij}=D'_{ai,bj}-D'_{aj,bi}$, so
$E=\mathbf x_a\wedge\mathbf h_b-\mathbf h_a\wedge\mathbf x_b$.
We first show $\mathbf x_c\wedge E=0$ for any row $c$. On each
triple of columns expand the same physical determinant along rows
$b$ and $a$, and subtract. All cofactors lie in $\JJ$, so this is
one of the prescribed relations, even for repeated rows.
For linear combinations $u,v,w$ of the rows, contraction gives
$u_iE=u\wedge\iota_iE$ and
$v_j\iota_i E=v\wedge\iota_j\iota_i E+v_i\iota_j E$.
Wedging by $u$ gives $(u_iv_j-u_jv_i)E=(u\wedge v)E_{ij}$.
Multiply by $w_k$ and sum cyclically. The right side is
$(u\wedge v)(w\wedge E)_{ijk}=0$, proving $\Delta_3 E=0$.
Transpose to obtain the same annihilation for $D'_{ai,bj}+D'_{aj,bi}$.
Their half-sum gives $\Delta_3D'_{g,t}=0$ for arbitrary cells.
Combining in $t$ and using $x_f=0$ leaves precisely $\Delta_3x_gh_f$.
\end{proof}

For two rows we use the square of a $2\times 2$ minor multiplied by a
cell on one of its axes.

\begin{lemma}[Squared rectangles]\label{lem:squared-rectangles}
For fixed rows $i,j$, let $u_a=x_{ia}$, $v_a=x_{ja}$,
$\Delta_{ac}=u_av_c-u_cv_a$. For $x_{f'}=0$,
$\Delta_{ac}^2 u_b h_{f'}=0$ for any $b$, also after row exchange
or transposition.
\end{lemma}

\begin{proof}
Fix an arbitrary row $z$ and write $\mathfrak d_l=D'_{ib,zl}$. We construct a vector parallel,
in the exterior sense, to both $u$ and $v$. The relation
\[
 \partial_{zg}(\partial_{if}\partial_{ib})-\partial_{zf}(\partial_{ig}\partial_{ib})
 -\partial_{ib}(\partial_{if}\partial_{zg}-\partial_{ig}\partial_{zf})=0
\]
gives $u_f\mathfrak d_g-u_g\mathfrak d_f=0$. Already in the free module,
\[
 v_g\mathfrak d_l=u_b D'_{jg,zl}+x_{zl} D'_{ib,jg}
\]
because the two appearances of $h_{jg}$ cancel. Alternating in $f,g$
therefore gives
\[
 Y_l=\Delta_{fg}\mathfrak d_l
 =u_b(u_fD'_{jg,zl}-u_gD'_{jf,zl})
 +x_{zl}(u_fD'_{ib,jg}-u_gD'_{ib,jf}).
\]
The final bracket is zero by the first relation with $z=j$.
On the left this relation gives $u\wedge Y=0$, while on the remaining
right-hand side its analogue for row $j$ gives $v\wedge Y=0$.
It follows that $\Delta_{ac}Y_l=u_l(v_cY_a-v_aY_c)=0$.
Setting $f=a,g=c$ and taking the linear combination over all cells $(z,l)$ corresponding to $f'$ proves the claim.
\end{proof}

\begin{lemma}[Exhaustion of high positions]\label{lem:exhaustion-of-high-positions}
Let $i$ be any parent with nonzero slots failing $\Full(\{i\})$, and
let $p\ge5$ be any integer satisfying $|p-n/2|\le3$ and $p+5\le n$.
For $n\ge1000$, if $\dim\Phi_{ip}>.99C_p$ then there exists
$U_i^*\le\Phi_{ip}$ of dimension at least $c_* C_p$, $c_*=1/(100n^5)$,
satisfying $h_fJ_iU_i^*=0$ in the module of Lemma~\ref{lem:extension}
for every $f\in\Op_1$ with $x_f=0$. Otherwise set $U_i^*=0$.
\end{lemma}

\noindent\emph{Proof idea.} We construct a single nonzero cubic or
quintic witness in the slot algebra that works simultaneously for every
direction in $\ker\phi_{i,1}$. The pattern of slots appearing in each
cell dictates which cubic relation applies.

\begin{proof}
For $q=p$ or $p-1$ and $0\le j<5$, our window and $n\ge1000$ give
\[
 \binom{n-j-1}{q}\bigg/\binom{n-j}{q}
   =\frac{n-j-q}{n-j}\ge .48,\qquad C_p\le2C_{p-1}.
\]
A dependence on $g\le3$ slots would yield
$\binom{n-g}{p-1}$ independent constraints on $\Phi_{ip}$.
Indeed, multiply the relation among the physical linear forms by
each $(p-1)$-fold product of slots outside its support and apply an
arbitrary degree-$p$ operator. The resulting relations among labeled
coefficients have disjoint supports for different outside sets.
Their number is at least $.48^3 C_p/2>.01 C_p$, which contradicts
the assumed dimension.

If $x_a^2x_b\ne0$ for cells $a,b$ sharing a row or column,
possibly $a=b$, then $z_i=x_a^2x_b$ already annihilates $h_f$ by
Lemma~\ref{lem:axis-and-determinant-relations}. Otherwise $x_a^3=0$ for
every cell $a$. Because the coefficient of $x_a^3$ on a triple of
distinct slots is six times the product of the corresponding entries,
each cell involves at most two slots. If a cell involves two slots, its
square is a nonzero multiple of their product, and $x_a^2x_b=0$ forces
every other cell in its row or column to be supported on that same pair.

Suppose first that the slots are linearly dependent, and choose a
shortest relation, with support $C$. We have $|C|\ge4$. Every cell
meeting $C$ must involve exactly two slots of $C$ (a single slot would
fail the relation on that cell), and rescaling the slots by the
relation coefficients turns every such cell into a nonzero multiple of
a difference of two letters in $C$. Regard these pairs as edges of a
graph on $C$. Any proper component would give a shorter relation.
Starting with one vertex, choose three successive edges, each joining
an already chosen vertex to a new one. Their cells occupy distinct
rows and columns, since cells on a shared axis share their support pair.
Every off-diagonal cell of the resulting $3\times3$ submatrix is
supported on the intersection of two distinct pairs of $C$ (which has
size at most one, whereas every nonzero cell meeting $C$ involves two
slots of $C$) and therefore vanishes. The determinant is the
product of the three chosen entries. The monomial on the three new
vertices occurs with nonzero coefficient, since the last new vertex
must come from the last edge, and the same argument applies in reverse
order to the other two. Thus $\Delta_3\ne0$, and
Lemma~\ref{lem:axis-and-determinant-relations}
applies.

Suppose next that the slots are independent. Since $\Full(\{i\})$ fails,
we have $\Phi_{i,1}=\BB_{i,1}$ yet $J_i\ne\BB_{i,2}$. Composing
multiplication with a nonzero functional killing $J_i$ yields a
symmetric bilinear pairing on slots with zero diagonal that vanishes on
cells sharing an axis and takes equal values on the two diagonals of
every rectangle. Because the cells span $\BB_{i,1}$, some rectangle has
both diagonal values nonzero. If a corner involved two slots, its
self-pairing would vanish and force those two slots to pair to zero;
both adjacent corners would be supported on the same pair,
contradicting the nonzero pairing on the other diagonal. Hence all four
corners are singletons, and they use four distinct slots (opposite
corners by the zero diagonal, adjacent corners because a repeated slot
would turn a nonzero diagonal into a same-axis pairing). The square of
this $2\times2$ minor $\Delta_{ac}$ equals $-2$ times the product of
the four entries. If some cell on one of the four axes involves a fifth
slot, multiplying $\Delta_{ac}^2$ by that cell gives a nonzero quintic
witness $z_i$ via Lemma~\ref{lem:squared-rectangles} (after appropriate
axis orientation). Otherwise, since $n>4$, some cell off all four axes
involves a fifth slot; extending the $2\times2$ submatrix by that cell
yields a $3\times3$ determinant in which only the new corner carries
the fifth slot, with cofactor a nonzero multiple of $\Delta_{ac}$,
returning us to Lemma~\ref{lem:axis-and-determinant-relations}.

In every case we obtain a nonzero witness $z_i\in\Phi_{ie}$ of degree
$e\in\{3,5\}$. Set $U_i^*=z_i\Phi_{i,p-e}\le\Phi_{ip}$, valid since
$p\ge5\ge e$ and $p+e\le n$. When $z_i=\Delta_3$ ($e=3$), the extra
cell factor required in $\Delta_3 x_g h_f=0$ is supplied by the
positive-degree product $J_i\Phi_{i,p-3}$, giving $h_f J_i U_i^*=0$ in
all cases. For the dimension estimate, fix an $e$-set $A$ on which
$z_i$ has nonzero coefficient. Multiply by each $p$-word $e_S$ with
$S\cap A=\varnothing$ and read the coordinates $A\cup S$.
The resulting square matrix is diagonal with that coefficient on the
diagonal, since $T\subseteq A\cup S$ and $T\cap A=\varnothing$
force $T=S$ for $p$-sets $T$. Restricting the input from $\BB_{ip}$
to $\Phi_{ip}$ loses at most $.01C_p$ dimensions. Since
$\Phi_{ip}=\Phi_{i,p-e}\Phi_{ie}$, $\dim\Phi_{ie}\le\binom ne\le n^5$
and $\binom{n-e}p\ge .48^5 C_p>.02 C_p$, we conclude that
\[
 n^5\dim U_i^*\ge\dim(U_i^*\Phi_{ie})=\dim(z_i\Phi_{ip})
 \ge\binom{n-e}p-.01C_p\ge.01C_p .
\]
Note that this dimension estimate takes place in the labeled slot layer
before passage to the quotient, where injectivity could fail.
\end{proof}

\begin{lemma}[One subboard]\label{lem:one-subboard}
Let $s_*=n-p=r+2$, $b_*=\lfloor\sqrt n\rfloor+1$,
$S^\dagger=L_0P+\sum_{\mathcal{C}}H_0(U_i^*)P$ and
$R^\dagger=\dim S^\dagger$. Here one may use the spaces from
Lemma~\ref{lem:exhaustion-of-high-positions} or any subspaces
$U_i^*\le\Phi_{ip}$ satisfying $h_fJ_iU_i^*=0$ whenever $x_f=0$ at $i$.
Then
$R^\dagger\le b_*^2n^6 9^{b_*}\dim\mathcal E$.
\end{lemma}

\begin{proof}
A small square submatrix has two useful features. It can contain
more cells than there are slots, yet a random choice of its axes
still detects a sufficiently large fraction of independent coordinates.
We first give a uniform bound for each such choice.

Consider the space of all tuples $[a]$ with $a\in\Op_{p+1}$ such that
$Q[a]\in\Op_1\mathcal E$ for every $Q\in\JJ$. By
Lemma~\ref{lem:extension} it contains $[fa]$ for $a\in L_0$,
$f\in\Op_1$, and $[fH_0(u)]$ for $u\in U_i^*$ and $x_f=0$ at $i$.
Act jointly on this space by a basis of $\JJ$. If all images vanish,
each component belongs to $\PP_{r+1}$ and uses at most $n$ linear variables.
Since $(n-p-1)^2=(r+1)^2>n$, Lemma~\ref{lem:two-presentations-of-the-derivative-space} forces every component
to vanish. Joint injectivity bounds the dimension by $J_*n^2\dim\mathcal E$.
We may now sum the tuples with the original weights to obtain a space
$Y'$ of at most this dimension.

Fix a $b_*$-by-$b_*$ board $B'$, where $b_*\le s_*$. As $b_*^2>n$,
each high parent has a nonzero kernel direction $f$ supported there.
For each cell $a$ fix a matching $\theta_a$ on the remaining rows
and columns of the board. Choose $a$ where the coefficient of $f$ is
nonzero. Every other term of $f\theta_a$ repeats an axis, so modulo
$I^P$ this operator is a nonzero multiple of the board class
$\partial_{B'}$. Choosing $f$ separately for each high parent, and
using any cell for $L_0$, we find
\[
 \partial_{B'}S^\dagger\subseteq\sum_{a\in B'}\theta_aY',\qquad
 \dim\partial_{B'}S^\dagger\le b_*^2J_*n^2\dim\mathcal E .
\]
Choose $R^\dagger$ board coordinates whose restriction identifies
$S^\dagger$ with $K^{R^\dagger}$. Each chosen board containing $B'$
gives a distinct coordinate after deletion. Its old coefficient is
read exactly at this new coordinate, since adjoining the deleted
axes recovers the original board. Hence the rank of the deletion
is at least the number of chosen boards containing $B'$.
Sampling the two axes independently hits any fixed chosen board
with probability
$(\binom{s_*}{b_*}/\binom n{b_*})^2\ge9^{-b_*}$, since each falling
ratio is eventually at least $1/3$. Averaging the bound for $B'$
proves the result.
\end{proof}

\begin{lemma}[The cost of the partition]\label{lem:the-cost-of-the-partition}
In the order of Lemma~\ref{lem:partition}, set $\Et=\sum_{\HH}P_i$.
The normalized gain satisfies
\[
 \Et\ge A_* /(100n^2).
\]
In the same order we have
\[
\begin{aligned}
 R_p(\DD_1)/d&\le\Lc(A_*+q_h/d),& R_p(A_1)&\le J_*q_h,\\
 \Et&\ge e^{-8\sqrt n}A_*,& \Lc&=n^{32}9^{b_*}.
\end{aligned}\tag{25}\label{eq:bound-24}
\]
\end{lemma}

\begin{proof}
At a high position use the witness from
Lemma~\ref{lem:exhaustion-of-high-positions} if $v_{ip}>.99C_p$,
and take $U_i^*=0$ otherwise. This choice is allowed since
$v_{ip}\le H_{ip}\le\dim\Phi_{ip}$. Keeping a witness whenever
$\dim\Phi_{ip}>.99C_p$ also works. The argument needs its dimension
bound only in the first case.

Consider the map
\[
 D:U\longrightarrow L_{\rm pre}P/S^\dagger,\qquad
 D(u)=H_0(u)P\bmod S^\dagger .
\]
For $a\in L_{\rm pre}$ choose $u$ with $\nu_pu=Ea$.
Then $\Pi u=u$, so $H_0(u)-a\in L_0$ and $D(u)=aP\bmod S^\dagger$.
Thus $D$ is onto and $R_p(\DD_1)-R^\dagger=\rk D$.

Eliminate the coordinates of $\ker D$ in high order. Let $s_i$ be
the dimension of its projection to coordinate $i$ after requiring
all earlier high coordinates to vanish. Then
$\dim\ker D=\sum_{i\in\mathcal C}s_i$ by successive rank and nullity.
Inserting $U_i^*$ at $i$ shows $s_i\ge\dim U_i^*$. Moreover, any
class in $N_{ip}$ is read by some $a\in L_{\rm pre}\cap I_p^P$
annihilating all earlier high parents. Choose $u$ above with earlier
coordinates zero. Then $D(u)=0$, and its $i$th input coordinate
represents the prescribed class. Hence $s_i\ge b_{ip}$. These
two savings can overlap, so we use only their maximum.

Write $C=C_p$ and $b=b_{ip}$. The rank of $D$ is at most
$\sum_{i\in\mathcal C}(C-s_i)$. If $v_{ip}>.99 C$, its summand is at most
\[
 \min((1-c_*)C,C-b)\le(1-c_*)(C-b)+\min(b,C-b),
\]
as is seen by splitting at $C/2$. In the other case add at most
$c_*C\le C-v_{ip}$ to this bound. The increments $v-b$ give
$\sum_{\mathcal C}(C-b_{ip})\le\theta_*+R_p(\DD_1)$, whence
$c_*R_p(\DD_1)\le R^\dagger+2\theta_*+\psi_*$. By
Lemma~\ref{lem:extension}, $\dim\mathcal E\le(n^4+1)dA_*+q_h$.
The estimate for $R_p(\DD_1)$ follows from Lemma~\ref{lem:one-subboard} using
$b_*^2\le4n$, $C_p\le d$ and eventually
$100n^5[4n^7(n^4+1)+3]\le n^{32}$.

After $A_1$ there is a shorter argument. Apply all the physical
quadrics to the output tuples of $I^F_p(A_1)$. Each resulting tuple
comes from an operator annihilating $A_1$ and $P$ in degree $h$,
with rank at most $q_h$. As $(r+2)^2>n$, the joint map is again
injective. Weighted summation gives $R_p(A_1)\le J_*q_h$.
Finally sum \eqref{eq:bound-1} of Lemma~\ref{lem:passage-through-both-quotients} over $\HH$ and use $A_i\le\Gamma_i$ to
obtain $\Et\ge A_* /(100n^2)$. For large $n$, $(100n^2)^{-1}\ge
e^{-8\sqrt n}$. All estimates hold also for empty high or low sets,
with $L_0=L_{\rm pre}$ when the high set is empty.
\end{proof}

\section{One central pairing and two cuts}\label{sec:one-central-pairing-and-two-cuts}

We have so far measured what a single product adds to earlier images.
The coefficients of the identity tie these increments together at
complementary degrees. The resulting pairing leaves a single slack,
even when the two central degrees coincide. We use it at the more
favorable of two endpoints and compare the contributions on either
side of a cut below the central band.

Let $\sum_{\mathrm{all}}$ include both labeled source lists in full,
and reserve $\sum_{\mathrm{band}}$ for the two bands. Put
\[
 T(E)=\sum_{i\in E}(d-H_{ir}),\qquad
 \Xi(E)=\sum_{\mathrm{all}}c_j(E)/C_j-
 (k_r(E)+k_h(E)+T(E))/d .
\]
We first collect the elementary binomial tail and binary-entropy bounds
used in both Part~\ref{part:core} and Part~\ref{part:rigidity}.

\begin{lemma}[Binomial tail and binary entropy bounds]\label{lem:entropy-bounds}
For every integer $n\ge2$ and every $0\le u\le r=\lfloor n/2\rfloor$,
\[
 \frac{C_{r-u}}{C_r}
 =\prod_{b=0}^{u-1}\left(1-\frac{n-2r+2b+1}{n-r+b+1}\right)
 \le e^{-u^2/n}.
\]
With $t_{\mathrm{cut}}=\lfloor 0.39n\rfloor$ and
$M_{t_{\mathrm{cut}}}=\binom{\lfloor.562n\rfloor+t_{\mathrm{cut}}-1}{t_{\mathrm{cut}}}$,
we have for all sufficiently large $n$:
\[
 \frac{C_{t_{\mathrm{cut}}}}{C_r}\le 2^{-.03n+O(\log n)},\qquad
 \frac{G\,M_{t_{\mathrm{cut}}}}{C_{t_{\mathrm{cut}}}^2}\le 2^{-.0001n+O(\log n)},\qquad
 \frac{G\binom{r+t_{\mathrm{cut}}-1}{t_{\mathrm{cut}}}}{C_{t_{\mathrm{cut}}}^2}\le 2^{-.0494n+O(\log n)}.
\]
\end{lemma}

\begin{proof}
For the first estimate, note that $n-2r\in\{0,1\}$ and $0\le b<u\le r$,
so the numerators are at least $2b+1$ and the denominators at most $n$.
Applying $1-x\le e^{-x}$ factorwise gives an exponent at most
$-\sum_{b=0}^{u-1}(2b+1)/n=-u^2/n$.

For the entropy bounds, let $H_2(x)=-x\log_2 x-(1-x)\log_2(1-x)$. For
$0<k<N$, the binomial probability $\binom Nk p^k(1-p)^{N-k}$ at $p=k/N$
is maximal by the ratio of consecutive terms and therefore lies in
$[1/(N+1),1]$, yielding $\log_2\binom Nk=NH_2(k/N)+O(\log N)$. Put
$E(u)=u^u/(390^{390}(u-390)^{u-390})$ for integers $u>390$, and set
$Q_u=E(1000)^2/(2^{1000}E(u))$. Exact integer comparisons verify
\[
 1000^{1000}<2^{970}390^{390}610^{610},\qquad
 2^{100}<Q_{952}^{1000}<2^{140},\qquad
 2^{494}<Q_{890}^{10}<2^{495}.
\]
The first comparison gives $\log_2 E(1000)<970$. The other two place
$\log_2 Q_u/1000=2H_2(.39)-1-(u/1000)H_2(390/u)$ in
$(.000100,.000140)$ for $u=952$ and $(.0494,.0495)$ for $u=890$.

To handle rounding, put $k=\lfloor n/1000\rfloor$ and $t=t_{\mathrm{cut}}$.
A binomial coefficient increases weakly when either the chosen size
or the unchosen size increases with the other fixed. Comparing both
sizes with the adjacent multiples of $390$ and $610$ gives
\[
 \frac{E(1000)^k}{1000k+1}
 \le\binom{1000k}{390k}\le C_t
 \le\binom{1000(k+1)}{390(k+1)}\le E(1000)^{k+1}.
\]
The lower bound at $k=0$ is immediate. Likewise $M_t$ and
$\binom{r+t-1}t$ are at most $E(u)^{k+1}$ for $u=952,890$,
respectively, by bounding the unchosen size by $(u-390)(k+1)$.
Now $C_r\ge2^n/(n+1)$, giving the first exponent with remainder
$970+\log_2(n+1)$. For the other two ratios, use $G\le2^n$.
Their base-two logarithms are at most
\[
 n-1000k-k\log_2 Q_u+\log_2 E(u)+2\log_2(n+1).
\]
Substituting $k=(n-(n-1000k))/1000$ adds the rounding remainder
$\frac{n-1000k}{1000}\log_2 Q_u < \log_2 Q_u$. Since
$0\le n-1000k<1000$, $\log_2 E(u)\le u$, and
$u+\log_2 Q_u<1000$ for both $u\in\{952,890\}$, we obtain the stated
exponents with remainder at most $2000+2\log_2(n+1)$. Thus
$4000\log n$ suffices for all three remainders for $n\ge2$.
\end{proof}

\begin{lemma}[A single central pairing]\label{lem:a-single-central-pairing}
Set $d\sigma=\sum_M H_{ir}+d^2-z_r(M)-z_h(M)$. Then $\sigma\ge0$ and
\[
 G-m=\Xi(M)-\sigma .\tag{26}\label{eq:bound-25}
\]
On any consecutive batch $Q$ and any arm from a source $s\in\mathcal L_a$,
\[
 \sum_{\substack{i\in Q,\ j\in\mathcal L_a\\j\ge s}}
 (b_{i,j+2}/C_{j+2}-v_{ij}/C_j)
 =\frac{k_{\ell_a}[Q]}d-\frac{k_s[Q]}{C_s}
 -\sum_{j\in\mathcal L_a,\ j\ge s}\frac{c_j[Q]}{C_j} .\tag{27}\label{eq:bound-26}
\]
For fixed $E$, $c_j(E)/C_j^2$ is nonincreasing in $j$.
\end{lemma}

\begin{proof}
First, $\sum_{\mathrm{all}} C_j=G-d$: for even $n$ this removes the
central term from the parity sum obtained from $(1\pm1)^n$ and pairs
the two halves, while for odd $n$ each of $0,\ldots,r-1$ occurs once
and binomial symmetry applies.

The identity $P=\sum_M\lambda_iF_i$ forces $c_j(M)=C_j^2$ in every
degree. On the two external direct sums
$\bigoplus_{i\in M}Q_{ir}^{\rm in}$ and
$\bigoplus_{i\in M}Q_{ih}^{\rm in}$, each of dimension
$\sum_{i\in M}H_{ir}$, form the weighted sum of the complementary
perfect pairings with the nonzero scalars $\lambda_i$. This global
pairing is perfect. The image of $I_h^P$ under $B_M^{(h)}$
has dimension $k_h(M)$ and is orthogonal to the whole image
of $B_M^{(r)}$, since the pairing of readings of $f,g$ is $(fg)P$.
Consequently
\[
 z_r(M)+k_h(M)\le\sum_M H_{ir}.
\]
Using $k_h(M)=z_h(M)-d^2$ proves $\sigma\ge0$.
Substitution at both endpoints gives \eqref{eq:bound-25}.

For \eqref{eq:bound-26}, substitute $\sum_Q v_{ij}=k_j[Q]+c_j[Q]$ and
$\sum_Q b_{ij}=k_j[Q]$ and telescope along the arm; the same identity
holds on any truncated segment with its endpoint. At the bottom of
either arm, $k_0=k_1=0$ because $I^P_0=I^P_1=0$ by
Lemma~\ref{lem:two-presentations-of-the-derivative-space}.

Finally, differentiation carries $Z_j(E)\cap\PP_j$ into
$Z_{j-1}(E)\cap\PP_{j-1}$. Choose independent coordinate systems
on both intersections as in Lemma~\ref{lem:one-subboard}.
For each cell the deletion rank is at least the number of selected
upper boards containing it. It is at most the number of selected
lower boards avoiding its row and column, since all other coordinates
vanish. Each upper board contributes $j^2$ times and each lower
board $(n-j+1)^2$ times. Thus
$j^2c_j(E)\le(n-j+1)^2c_{j-1}(E)$, or equivalently $R_j(E)/C_j^2$ is
nondecreasing in $j$ for fixed $E$.
\end{proof}

The full quadratic class can be estimated directly from either end of
an arm: near the bottom we let it stand alone, whereas near the center
it must follow $\XX$. The discrepancy at the cut accounts for the first
term in $P_{t_{\mathrm{cut}}}(\XX)$ below.
\begin{lemma}[Early and late sources]\label{lem:early-and-late-sources}
Put $t_{\mathrm{cut}}=\lfloor 0.39n\rfloor$ and take $t_{\mathrm{cut},a}\in\{t_{\mathrm{cut}},t_{\mathrm{cut}}+1\}$ of the parity
of $\ell_a$. In sums over all sources call $j<t_{\mathrm{cut},a}$ early and the
others late. Set
\[
 \beta_{\XX}=\frac d{C_p^2}\sum_{\rm early}C_j,\qquad
 P_{t_{\mathrm{cut}}}(\XX)=\sum_a\frac{k_{t_{\mathrm{cut},a}}(\XX)}{C_{t_{\mathrm{cut},a}}}+
 \sum_{\rm late}\frac{c_j(\XX)}{C_j}+\beta_{\XX}z_p(\XX)/d .
\]
Then
\[
 \Xi(\DD_1)\le-\sum_a k_{\ell_a}(\XX)/d-T(\XX)/d+
 P_{t_{\mathrm{cut}}}(\XX)+\beta_{\XX} R_p(\DD_1)/d .\tag{28}\label{eq:bound-27}
\]
Moreover, setting $\eta_0=(2^{-.02n}+8ne^{-16\sqrt n})\Lc$, we have
$\eta_0\le e^{-12\sqrt n}$ and $\eta_0 A_*\le \Et/2$ for all sufficiently
large $n$, and the incremental contribution of $\HH$ to $\Xi$ satisfies
$\Xi(A_1)-\Xi(\DD_1)\le -\Et+8ne^{-16\sqrt n}R_p(\DD_1)/d$, so that the
combined $R_p(\DD_1)/d$ error from~\eqref{eq:bound-27} and $\HH$ is at
most $\eta_0(A_*+q_h/d)$.
\end{lemma}

\begin{proof}
Every member of $\DD$ satisfies $\Full(\{i\})$, so all layers are full,
the radicals vanish, there is no height loss, and Lemma~\ref{lem:shadow}
gives $g_{ij}\ge0$ at every source in every order.

Apply \eqref{eq:bound-26} first to $\DD$ alone up to $t_{\mathrm{cut},a}$.
The early contact on this arm is at most
$k_{t_{\mathrm{cut},a}}(\DD)/C_{t_{\mathrm{cut},a}}$.
Enlarging to $\DD_1$ can add only the early sum of $R_j(\DD)/C_j$.
For the late segment put $\XX$ before $\DD$. The late incremental
contact of $\DD$, less $k_{\ell_a}[\DD]/d$, is bounded above by
$-k_{t_{\mathrm{cut},a}}[\DD]/C_{t_{\mathrm{cut},a}}$.
Monotonicity of rank modulo the target gives
\[
 k_{t_{\mathrm{cut},a}}(\DD)-k_{t_{\mathrm{cut},a}}[\DD]\le k_{t_{\mathrm{cut},a}}(\XX).
\]
Also $R_p(\DD)\le R_p(\DD_1)+z_p(\XX)$ because the increase in the
intersection cannot exceed the dimension added. All early sources
eventually lie below $p$. Comparing on $\DD$ by
Lemma~\ref{lem:a-single-central-pairing} now gives \eqref{eq:bound-27}.

We record here the corresponding estimate for the next batch $\HH$.
In the band, normalized contact less endpoint increments and height
loss equals $-\Et-\sum_a k_{s_a}[\HH]/C_{s_a}$ by \eqref{eq:bound-26}.
Off the band each contact is bounded by $R_j(\DD_1)$, and parity gives
$r-j\ge4n^{3/4}$. By the binomial tail of Lemma~\ref{lem:entropy-bounds}
and $C_p\ge d/2$ eventually, comparing on $\DD_1$ bounds the off-band
cost on both arms by $8ne^{-16\sqrt n}R_p(\DD_1)/d$. Likewise,
Lemma~\ref{lem:entropy-bounds} gives
$\beta_{\XX}\le8nC_{t_{\mathrm{cut}}}/d\le2^{-.02n}$ eventually.
By \eqref{eq:bound-24} the two error terms, here and in
\eqref{eq:bound-27}, are together at most $\eta_0(A_*+q_h/d)$ with
$\eta_0=(2^{-.02n}+8ne^{-16\sqrt n})\Lc\le e^{-12\sqrt n}$
eventually because $16-\log9>12$. In particular $\eta_0 A_*\le \Et/2$.
\end{proof}

\begin{lemma}[The stronger of two bounds]\label{lem:the-stronger-of-two-bounds}
With $M_{t_{\mathrm{cut}}}=\binom{\lfloor.562n\rfloor+t_{\mathrm{cut}}-1}{t_{\mathrm{cut}}}$ one has
\[
 P_{t_{\mathrm{cut}}}(\XX)+\sum_a c_{\ell_a}(\XX)/d
 \le|\XX|\left((G+d)M_{t_{\mathrm{cut}}}/C_{t_{\mathrm{cut}}}^2+8M_{t_{\mathrm{cut}}}/C_{t_{\mathrm{cut}}}+\beta_{\XX}\right)
 \le2^{-n/20000}|\XX| ,\tag{29}\label{eq:bound-28}
\]
and
\[
 \Xi(A_1)-\sigma\le-P_0+\eta_0 q_h/d,\qquad
 P_0=(1-2^{-n/20000})|\XX|+\Et/2 .\tag{30}\label{eq:bound-29}
\]
\end{lemma}

\begin{proof}
The central pairing will control the entire contribution of $\XX$.
Put $N'=M\setminus\XX$. The joint image in degree $h$ annihilating
$P$ and $\XX$ restricts injectively to $N'$. By the original identity
it pairs to zero with the joint degree $r$ image there. Hence
\[
 z_r(N')+k_h(M)-k_h(\XX)\le\sum_{N'}H_{ir},\qquad
 d\sigma\ge\sum_{\XX}H_{ir}-z_r(\XX)-k_h(\XX)
\]
by subadditivity of $z_r$ and $z_h(M)=k_h(M)+d^2$.
Exchanging the endpoints gives a second bound for the same $\sigma$.
Using the stronger one gives
\[
 -\sum_a k_{\ell_a}(\XX)/d-T(\XX)/d-\sigma
 \le-|\XX|+\min_a c_{\ell_a}(\XX)/d .
\]
The bound with $c_r(\XX)/d$ alone also suffices below, since each
endpoint contact is nonnegative and \eqref{eq:bound-28} controls
their sum. Adding the two bounds for $\sigma$ would use the central
slack twice.

The ordinary symmetric power bound gives
$z_{t_{\mathrm{cut}}}(\XX)\le|\XX|M_{t_{\mathrm{cut}}}$, while the
labeled slots give $z_p(\XX)\le|\XX|C_p$. At $t_{\mathrm{cut}}+1$
the ordinary bound divided by the layer size changes by a factor
$(\lfloor.562n\rfloor+t_{\mathrm{cut}})/(n-t_{\mathrm{cut}})<4$.
Both cuts thus cost at most $8|\XX|M_{t_{\mathrm{cut}}}/C_{t_{\mathrm{cut}}}$.
Compare the late contacts and both endpoints to $t_{\mathrm{cut}}$
by Lemma~\ref{lem:a-single-central-pairing}. Their total layer weight is bounded by
$G-d+2d=G+d$, proving the first inequality of \eqref{eq:bound-28}.
Since $M_{t_{\mathrm{cut}}}/C_{t_{\mathrm{cut}}}\le
(G+d)M_{t_{\mathrm{cut}}}/C_{t_{\mathrm{cut}}}^2$ and
$\beta_{\XX}\le2^{-.02n}$, the second inequality of \eqref{eq:bound-28}
follows from the entropy margin $2^{-.0001n+O(\log n)}$ of
Lemma~\ref{lem:entropy-bounds}. Combining \eqref{eq:bound-27}, the
estimate for $\HH$ in Lemma~\ref{lem:early-and-late-sources}, and the
stronger central bound with \eqref{eq:bound-28} yields \eqref{eq:bound-29}.
\end{proof}

\section{The last products and the strict inequality}\label{sec:the-last-products-and-the-strict-inequality}

Two groups remain. The first has small images throughout the window,
so the loss of central rank almost equals its cardinality.
The second consists of products of small width. For the length bound
we could afford to lose much of the first estimate, but we retain its
full strength for the equality analysis. We keep both versions and
apply a strict estimate only to the second group.

\begin{lemma}[Before relaxing the height cost]\label{lem:height}
Put $\kappa_a=k_{\ell_a}(M)-k_{\ell_a}(\CC)$, $\widehat\kappa_a=\kappa_a/d$,
$D_0=1-n^{-12}-2n^{-11}>3n^{-4}$. In the same order,
\[
\begin{aligned}
 \Xi(\CC)-\sigma
 &\le-P_0+(\eta_0+8n^{-19}J_*)q_h/d-D_0|S_0|
 -(k_r[S_0]+k_h[S_0])/d\\
 &\le-P_0+(n^{-4}+n^{-5})q_h/d-3n^{-4}k_h[S_0]/d\\
 &=-P_0-(2n^{-4}-n^{-5})k_h[S_0]/d+(n^{-4}+n^{-5})\widehat\kappa_+\\
 &\le-P_0+2n^{-4}\widehat\kappa_+ .
\end{aligned}
\]
For each list $\mathcal L_a$ define the scalar
$\mathcal{R}_a=\sum_{j\in\mathcal L_a}R_j(\CC)/C_j$.
With $\mathcal{R}=\sum_a\mathcal{R}_a$ and $\varepsilon=2n^{-4}$ we have
\[
\begin{aligned}
 G-m&=\Xi(\CC)-\sigma+\mathcal{R}-T(\VV)/d-\widehat\kappa_--\widehat\kappa_+\\
 &\le\mathfrak b=\mathcal{R}-P_0-T(\VV)/d-\widehat\kappa_--(1-\varepsilon)\widehat\kappa_+ .
\end{aligned}\tag{31}\label{eq:bound-30}
\]
\end{lemma}

\begin{proof}
Add $S_0$ alone to \eqref{eq:bound-29}. For this estimate it pays to
narrow the bands. Start at $r-\lceil\sqrt{20n\log n}\rceil$,
rounding upwards to the parity of each arm. Since
$\lceil\sqrt{20n\log n}\rceil\le\lceil4n^{3/4}\rceil$ eventually,
this rounding leaves the new bands inside the old ones. Within them,
$0\le c_j[i]\le v_{ij}\le H_{ij}\le\dim\Phi_{ij}$, so the total
normalized contact is at most $2n^{-11}|S_0|$ against a normalized
height loss of at least $(1-n^{-12})|S_0|$.

Outside the narrower bands we have $C_j/d\le n^{-20}$. Bounding the
contact by $R_j(A_1)$ as in Lemma~\ref{lem:early-and-late-sources} costs, for both arms,
\[
 8n^{-19}R_p(A_1)/d\le8n^{-19}J_*q_h/d\le n^{-5}q_h/d .
\]
This proves the first line. For the second use $\eta_0\le n^{-4}$
and $0\le k_h[S_0]/d\le|S_0|$. Now split $q_h=k_h[S_0]+\kappa_+$.
The original identity fills every remaining contact gap on adjoining
the tail, so \eqref{eq:bound-25} gives \eqref{eq:bound-30}. If the two endpoint
increments coincide, their combined coefficient is $2-\varepsilon$
and the height still occurs just once.
\end{proof}

\begin{lemma}[Strict tail bound]\label{lem:tail-strict}
For the very same $\mathcal{R}$ in \eqref{eq:bound-30} one has
\[
\begin{aligned}
 \mathcal{R}&\le(G-d)R_p(\CC)/C_p^2
 \le(G-d)c_{r+2}(\VV)/C_{r+2}^2\\
 &\le(G-d)c_{t_{\mathrm{cut}}}(\VV)/C_{t_{\mathrm{cut}}}^2
 \le|\VV|(G-d)\binom{r+t_{\mathrm{cut}}-1}{t_{\mathrm{cut}}}/C_{t_{\mathrm{cut}}}^2 .
\end{aligned}\tag{32}\label{eq:bound-31}
\]
The coefficient of $|\VV|$ is strictly below $1/2$ eventually,
and $\mathfrak b\le0$.
\end{lemma}

\begin{proof}
We change sides of the partition exactly once. Since every source is
at most $p$, compare normalized gaps on $\CC$ by
Lemma~\ref{lem:a-single-central-pairing}. The space $I^F_p(\CC)P$
consists of weighted tail derivatives in $Z_{r+2}(\VV)\cap\PP_{r+2}$,
as $n-p=r+2$. Now compare intersections on $\VV$ by the same lemma.
The ordinary symmetric power bound with width at most $r$ gives the
last inequality in \eqref{eq:bound-31}. By the tail entropy bound of
Lemma~\ref{lem:entropy-bounds}, the coefficient of $|\VV|$ is at most
$2^{-.0494n+O(\log n)}<1/2$ eventually. On this tail every parent has
width at most $r$, hence
$H_{ir}\le\binom{2r-1}r=\binom{2r}r/2\le d/2$, so
$T(\VV)/d\ge|\VV|/2$. Thus $\mathcal R<T(\VV)/d$ whenever $\VV$ is
nonempty, with both sides zero when $\VV=\varnothing$. Substitution
into \eqref{eq:bound-30} yields $\mathfrak b\le0$.
\end{proof}

To conclude Part~\ref{part:core}, we record the upper bound with the
common row scaling visible; this will also identify the coefficients
in the equality analysis of Part~\ref{part:rigidity}.

\begin{lemma}[The signed expansion over the original field]\label{lem:the-signed-expansion-over-the-original-field}
For every $n\ge2$ let $\Sigma_n=\{s\in\{\pm1\}^n:s_1=1\}$. For a common orientation
$o$ (identity or transpose) and row units $d_a\in K^\times$, write
$F_{s,d,o}=\prod_j\bigl(\sum_a d_a s_a X^{(o)}_{aj}\bigr)$, with $d$ here a vector.
Then Glynn's expansion is
\[
 P=\frac1{G\prod_a d_a}\sum_{s\in\Sigma_n}\left(\prod_a s_a\right)F_{s,d,o}.
\]
\end{lemma}

\begin{proof}
First take $o=0$ and all $d_a=1$. A summand uses every column
exactly once, so all other words, including those with repeated
cells, have coefficient zero. On a column word let
$m_a$ count the uses of row $a$. Summing over a free sign forces
$m_a$ to be odd for every $a>1$. If any such count were at least three,
the total would be at least $n+1$. Hence each is one and $m_1=1$ as well.
The $G$ equal contributions give coefficient one on every matching.
Now substitute $X_{aj}\mapsto d_a X^{(o)}_{aj}$. This sends each
product to $F_{s,d,o}$ and $P$ to $(\prod_a d_a)P$, since transposition
permutes the matchings. Divide by $\prod_a d_a$. Both denominators
are units in $K$, and each weight may be absorbed in the first slot.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
Choose $N_M\ge3$ uniformly in the field, family, orderings and lifts.
For $n\ge N_M$ require the estimates used here for either parity, including
Lemma~\ref{lem:local-growth}, $p=\lceil n/2\rceil-2\ge5$, both bounds of
Lemma~\ref{lem:height} and the strict tail estimate of
Lemma~\ref{lem:tail-strict}. In any expansion of length $m$, delete
zero summands. The $m'$ survivors have nonzero weights and slots.
Equations \eqref{eq:bound-30} and \eqref{eq:bound-31} give
$G-m'\le\mathfrak b\le0$, hence $m\ge m'\ge G$.
Lemma~\ref{lem:passage-through-both-quotients} multiplies both full
inverse images before averaging, and Lemma~\ref{lem:a-single-central-pairing}
uses one order and one central slack.
Even for $r=h$ we count two labeled endpoints but one height cost.
Lemma~\ref{lem:the-signed-expansion-over-the-original-field} gives
the matching upper bound for every $n\ge2$.
\end{proof}

\clearpage
\part{Equality and first-derivative covers}\label{part:rigidity}

In proving a lower bound we could afford to replace a positive term
by zero. At equality we need to know when the term was positive.
The two arguments that follow use different terms for this purpose.
We first isolate the elementary facts about equality that are common
to both, so that the proof for covers can be read independently of
the classification with coefficients.

\section{Rigidity of sharp two-step growth}\label{sec:sharpness}

A product may be invisible after some predecessors yet contribute a
whole layer if placed first. Even complete information about a single
order need not by itself determine the products. We therefore isolate a
class on which the two-step dimension comparison is sharp in
\emph{every} order; on this class the first few available degrees
already determine the products up to sign and row scaling.

\subsection{The board and the factors}

Call a pair of equally sized sets of rows and columns a \emph{board},
and write $\mathrm{Hom}_j=\operatorname{Sym}^j V$. We recall from
Lemma~\ref{lem:two-presentations-of-the-derivative-space} that
$\JJ=I^P_2$ generates $\Ann(P)$, that its joint kernel in
$\mathrm{Hom}_j$ is precisely $\PP_j$ of dimension $C_j^2$ for every
$0\le j\le n$ (in particular $I^P_0=I^P_1=0$), and that for $j\ge2$
every nonzero member of $\PP_j$ requires at least $j^2$ linear
variables.

Recall from Section~\ref{sec:products-and-derivative-spaces} that a
parent with independent slots has $\Phi_{i,1}=\BB_{i,1}$, hence the
whole algebra in every degree with zero radicals, and that $\Full(E)$
means every $i\in E$ has independent slots and $J_i=\BB_{i,2}$. Write
$\Same(E)$ when the maps $Q\mapsto QF_i$ on $\JJ$ have identical
kernels for all $i\in E$. Under $\Full(E)$ the inner radicals vanish,
so this is equivalent to equality of the kernels of $\phi_i|_{\JJ}$.
Fullness is a property of each parent separately, whereas $\Same(E)$
compares subspaces of a single space $\JJ$ of dimension
$J_*=\dim\JJ\le n^4$. The linear spanning condition is $Z_1(E)=V$.

\subsection{Ranks with a common input}\label{sub:ranks}

For a cover the input to the evaluations will sometimes be a tuple.
We record exactly what of Lemma~\ref{lem:common-columns} survives this change.
Let $B_E,C_P$ be the parent and target evaluations on one vector
space, and write
\[
 z_j(E)=\rk B_E,\quad k_j(E)=\rk(B_E|_{\ker C_P}),\quad
 c_j(E)=z_j(E)-k_j(E),\quad R_j(E)=C_j^2-c_j(E).
\]
The formula
\[
 c_j+\rk[B_E;C_P]=\rk B_E+\rk C_P
\]
identifies $c_j$ with $\dim(\im B_E^*\cap\im C_P^*)$, where stars denote
algebraic transposes. If $\rk C_P=C_j^2$, it also gives
$R_j=\dim C_P(\ker B_E)$; for marked inputs this rank will follow from
surjectivity of the map to target operators, while for ordinary
evaluations the intersection is $Z_j(E)\cap\PP_j$ and
$\ker B_E=I^F_j(E)$.

Keep a single order, carrying either the scalars or the chosen lifts
with their parents. Every subset inherits this order unless we
explicitly enumerate it again. On adjoining $i$ the changes are
\[
 \Delta z_j=v_{ij}=\dim V_{ij},\qquad
 \Delta k_j=b_{ij}=\dim N_{ij},\qquad
 \Delta c_j=v_{ij}-b_{ij}\ge0.
\]
Here $V_{ij}$ is the actual image at $i$ after killing the predecessors
and $N_{ij}$ imposes target vanishing too. The input type is fixed
throughout this calculation. Once the degrees, the order, and the slots
are fixed, the ambient coordinate spaces and quotient maps are
determined; only a choice of representatives requires a section,
obtained by lifting a basis and extending linearly.

By Lemma~\ref{lem:shadow}, whenever $j+2\le n$, $\Full(\{i\})$, and
$J_i V_{ij}\subseteq N_{i,j+2}$, we have $g_{ij}\ge0$, with equality if
and only if $(v_{ij},b_{i,j+2})=(0,0)$ or $(C_j,C_{j+2})$. Write
$\First(E,j)$ if $C_j b_{i,j+2}=C_{j+2}v_{ij}$ on ordinary inputs at
every position of every enumeration of $E$. When applying
Lemma~\ref{lem:shadow} to a marked input in Section~\ref{sec:cover}, we
need only check that multiplication by $\JJ$ preserves predecessor
zeros and kills the target, which will follow immediately from the
definition of the marked evaluation maps.

\subsection{From a common quadratic kernel to the sign form}\label{sub:sign-form}

Both Theorems~\ref{thm:weighted} and~\ref{thm:cover} pass through the
same purely algebraic step: once a full quadratic subfamily shares a
common kernel on $\JJ$ and spans $V$ in degree one, its members must
already take the sign form over $K$. We establish this shared step
once here. Identify the linear forms on each oriented row with $K^n$
by their column coefficients.

\begin{lemma}[A common row basis]\label{lem:row}
Assume $n\ge3$, $\Full(E)$, $\Same(E)$, and $Z_1(E)=V$.
In one common orientation (after at most one global transposition), the
slot projections on a row $a_0$ can be normalized to the same basis
$(u_b)$ at every parent in $E$. After normalization the labeled
images $\phi_i(Q)$ agree across $i\in E$ for every $Q\in\JJ$.
For each other row, the differences of the projected slot lists of
any two parents in $E$ have the form $t(u_b)_b$ for some $t\in K$. For
any reference parent there is a comparison with $t\ne0$ on that row,
and after a common slot permutation and scaling, $(u_b)$ is the
standard monomial basis $(X^{(o)}_{a_0,b})_b$.
\end{lemma}

\begin{proof}
Work only with the parents in $E$. All their slots are nonzero by
independence. Call a row active if some product of two directions
on it has nonzero output. Such products lie in $\JJ$, so by
$\Same(E)$ activity at one parent implies activity at every parent.

Suppose no row is active in either orientation. Independence makes
the labeled quadratic readings faithful. Hence at most one slot is
nonzero on any given row, since the product of two nonzero projections
would admit a nonzero second-order reading. The same holds on each
column. Counting the $n$ nonzero slots now makes each parent a
matching monomial up to a unit. Since $Z_1(E)=V$, one parent uses
$(1,1)$ and another uses $(1,j)$ with $j\ne1$. Choose $k$ different
from $1,j$, and let $(b,k)$ belong to the first matching. The operator
$\partial_{11}\partial_{bk}-\partial_{1k}\partial_{b1}\in\JJ$
has nonzero output on the first parent and zero output on the second,
contrary to $\Same(E)$.

Choose a common orientation with an active row $a_0$. At a parent
$i$, let $R_i(x)$ list the readings of a direction $x$ on that row.
Then $R_i(x)=0$ if and only if $(xy)F_i=0$ for every direction $y$
on the row. Indeed, the reverse implication with $y=x$ shows that
$R_i(x)$ has at most one nonzero entry. If that entry were at $b$,
the tests with all $y$ would force $R_i(y)$ to vanish outside $b$,
contradicting activity. By $\Same(E)$ the kernels of the $R_i$ agree.
Their intersection is zero by $Z_1(E)=V$, so each $R_i$ is invertible.

Choose a reference parent with projected basis $(u_b)$ and dual
directions $(x_b)$. Each $x_b^2$ annihilates that parent, hence every
parent in $E$. Thus $R_i(x_b)$ has exactly one nonzero entry, and
invertibility puts these entries in distinct slots. Permuting and
rescaling the slots of $i$ makes its row projections equal to $(u_b)$.
We record the product of the removed units in its overall scalar.
The operators $x_bx_c$ for $b\ne c$ now read the same labeled pair
basis at every parent. Match the reading of any $Q\in\JJ$ at the
reference parent by a linear combination of those operators.
Their difference from $Q$ lies in the common kernel, proving agreement
of all labeled quadratic readings.

Now compare two parents in $E$ on another row $a\ne a_0$, and write
$w_b$ for the differences of their projected slots. For $b\ne c$,
agreement on the same-column products and rectangle differences says
that $u_bw_c^\top+u_cw_b^\top$ is symmetric with zero diagonal in the
physical coordinates. Put $U=[u_b]\in\mathrm{GL}_n(K)$ and $[w_b]=UA$.
Congruence by $U^{-1}$ yields $e_b\wedge Ae_c+e_c\wedge Ae_b=0$. For
any $k\ne c$, choose $b$ distinct from both (as $n\ge3$): the
coefficient of $e_b\wedge e_k$ gives $A_{kc}=0$, and that of
$e_b\wedge e_c$ then gives $A_{cc}=A_{bb}$. Thus $A=t\,\mathrm{id}$.

If every comparison with the reference parent gave $t=0$ on row $a$, a
fixed nonzero direction on row $a$ could be simulated on row $a_0$
simultaneously at every parent in $E$, contradicting $Z_1(E)=V$. Choose
a comparison with $t\ne0$. Returning to physical coordinates, the zero
diagonal of $u_bw_c^\top+u_cw_b^\top=t(u_bu_c^\top+u_cu_b^\top)$ gives
$2t(u_b)_k(u_c)_k=0$ for all $b\ne c$ and all $k$. Thus the $n$
nonempty supports of $u_1,\ldots,u_n$ are pairwise disjoint, so a
common permutation and scaling of the slots (absorbing the product into
each parent unit) make $(u_b)$ the standard monomial basis.
\end{proof}

\begin{lemma}[Reference parent on the current row]\label{lem:reference}
Under the hypotheses of Lemma~\ref{lem:row}, $\Line(E)$ holds.
\end{lemma}

\begin{proof}
Keep one reference parent throughout. For each row $a\ne a_0$, let
$f_b$ be its projection at slot $b$ on row $a$, and choose a comparison
parent giving a nonzero scalar $t=t_a$ on row $a$ as in
Lemma~\ref{lem:row} (the comparison parent may vary with $a$). For any
other difference scalar $t'$ on row $a$ and for $z\in\{t,t'\}$,
equality of the same-row quadratic readings in the ordinary symmetric
algebra states that
\[
 (f_b+zu_b)(f_c+zu_c)=f_bf_c\qquad(b\ne c).
\]
For $k\ne b$, choose $c$ distinct from $b,k$. Comparing the
coefficient of $u_ku_c$ at $z=t$ gives $t(f_b)_k=0$ in the
$u$-basis. Hence $f_b=\gamma_bu_b$. The coefficient of $u_bu_c$
gives $z(\gamma_b+\gamma_c+z)=0$. At $z=t$ this forces
$\gamma_b+\gamma_c=-t$ for every distinct pair. Comparing three
indices shows that $2\gamma_b=-t$ for each $b$, and at $z=t'$ we obtain
\[
 2f_b=-tu_b,\qquad t'(t'-t)=0.
\]
Thus $t'\in\{0,t\}$ and row $a$ can only change sign as a whole.
Set $d_a=-t_a/2$ on each row $a\ne a_0$ and $d_{a_0}=1$.
For each parent let $\epsilon$ be its sign on the first row.
Multiplying all row signs by $\epsilon$ makes the first sign $+1$.
The corresponding factor $\epsilon$ in every slot contributes
$\epsilon^n$ to the overall unit. Together with the recorded
permutations and units this proves $\Line(E)$ over $K$.
\end{proof}

\subsection{Estimates invoked at equality}

There is a small distinction between knowing the minimum length and
knowing the estimates that give it. For the proof with coefficients we
choose $N_W=N_M$ as specified in Theorem~\ref{thm:rank}. We need
the original deduction for the middle height as well as its relaxation,
and the strict inequality at the tail. An arbitrary starting point for
the rank equality alone would give us neither.

For covers we choose a separate $N_T$. The local calculation concerns
the image of the physical quadrics at one product, so it applies to
the subspaces arising from either input once the entrances have been
recomputed. In both arguments we extend the relations to the whole
input and bound the dimension of the resulting tuple space. We then
recover $Y'$ before testing a single board. For covers the recovery
map replaces weighted summation, and the middle pairing changes as well.

\section{Uniqueness in a shortest expansion}\label{sec:weighted}

Suppose $n\ge N_W$ and $P=\sum_{i\in M}\lambda_i F_i$ with $m=G$.
Our task is to recover the individual factors in
Theorem~\ref{thm:weighted}. The final length inequality has lost
too much information to do this directly. We return to the estimate
just before the height term was weakened, then use incidence among
spans of factors to eliminate the products that the dimension count
alone cannot distinguish.

By Theorem~\ref{thm:rank} the length is minimal. All coefficients
and parents are nonzero. A linear dependence among the parents would
allow us to eliminate at least one coefficient by subtraction over $K$.
Thus the parents are linearly independent.

\subsection{The height lost before the last group}

For the lower bound it was enough to know that a certain sum was
nonpositive. To recognize the products at equality we must recover
the terms dropped in reaching that sum. In particular, discarding
the height too early would leave some products entirely invisible.

Use ordinary evaluations throughout, with $p=h-2\ge5$ and $d=C_r=C_h$.
The layer sizes on the two labeled lists sum to $G-d$. When $n$ is odd,
each layer below $r$ occurs once. When $n$ is even, the layers below
$r$ of the same parity as $r$ occur twice, accounting for the parity sum with
the central term removed. Recall the quantities
\[
 \begin{aligned}
 T(E)&=\sum_{i\in E}(d-H_{ir}),\\
 \Xi(E)&=\sum_{\mathrm{all}}\frac{c_j(E)}{C_j}
       -\frac{k_r(E)+k_h(E)+T(E)}d,\\
 d\sigma&=\sum_{i\in M}H_{ir}+d^2-z_r(M)-z_h(M).
 \end{aligned}
\]
On the two direct sums of complementary quotients use the sum of
the perfect pairings weighted by the units $\lambda_i$. As in
Lemma~\ref{lem:a-single-central-pairing}, the $r$-image is orthogonal
to the readings of $I_h^P$, giving
$z_r(M)+k_h(M)\le\sum_i H_{ir}$. Since $c_j(M)=C_j^2$ in every
degree, this yields $\sigma\ge0$ and $G-m=\Xi(M)-\sigma$.
When $r=h$ there are still two $k$ terms and just one height loss.

We need both directions of the membership test in
Lemma~\ref{lem:partition}. Set aside $\VV$ for $w_i\le r$
and $\XX$ for $r<w_i\le .562n$. Put in $\DD$ exactly the parents
with linearly independent slots and full quadratic image, so that
$i\in\DD\Longleftrightarrow\Full(\{i\})$. Of the others put in $S_0$
exactly those parents $i$ with $\dim\Phi_{ij}\le n^{-12}C_j$ throughout
$|j-n/2|\le4n^{3/4}+10$, leaving $\HH$.

The window condition implies the same bound on both bands from
$s_-,s_+$ through their endpoints inclusive. We need only this
implication. For a member of $\HH$ small on both bands, use the
direct estimate of Lemma~\ref{lem:passage-through-both-quotients} in its assigned position.
Reassigning it would leave $\CC$ unchanged as a set but could alter
$A_1,q_h$ and the order, requiring all increments and estimates to be
recomputed.

Read the parents in the order $\XX,\DD,\HH,S_0,\VV$ with cuts
$\DD_1=\XX\cup\DD$, $A_1=\DD_1\cup\HH$, $\CC=A_1\cup S_0$.
Within $\HH$ choose a parent with current $v_{ip}>C_p/2$ while
possible. The high positions $\mathcal C$ are followed by the low
positions $\HH'$, which stay low as the kernels shrink. With
$q_h=k_h(M)-k_h(A_1)$ write
\[
 \begin{aligned}
 A_*&=\sum_{i\in\HH}\big(\mu(v_{ip}/C_p)+\mu(b_{ip}/C_p)\big)
           +\sum_{i\in\HH'} b_{ih}/d,\\
 \Et&=\sum_{i\in\HH}\Big(1-H_{ir}/d+
       \sum_{\mathrm{band}}g_{ij}\Big),\\
 P_0&=(1-2^{-n/20000})|\XX|+\Et/2 .
 \end{aligned}
\]
The band sum includes both labels. In this order the strong estimate
of Lemma~\ref{lem:the-cost-of-the-partition} and \eqref{eq:bound-24} give simultaneously
\[
 \Et\ge A_* /(100n^2),\qquad
 R_p(\DD_1)/d\le\Lc(A_*+q_h/d),\qquad R_p(A_1)\le J_* q_h .
\]

\begin{lemma}[Vanishing increments]\label{lem:vanishing}
The sets $\VV,\XX,S_0$ are empty and
\[
 R_p(\DD)=0,\qquad v_{ip}=C_p\ (i\in\mathcal{C}),\qquad
 v_{ip}=b_{ih}=0\ (i\in\HH').\tag{33}\label{eq:vanishing}
\]
\end{lemma}
\begin{proof}
Keep the two successive bounds of Lemma~\ref{lem:height}
for a single addition of $S_0$. With
$D_0=1-n^{-12}-2n^{-11}>3n^{-4}$ and $\eta_0\le e^{-12\sqrt n}\le n^{-4}$,
they read
\[
 \begin{aligned}
 \Xi(\CC)-\sigma
 &\le -P_0+(\eta_0+8n^{-19}J_*)q_h/d-D_0|S_0|
               -\frac{k_r[S_0]+k_h[S_0]}d\\
 &\le -P_0+(n^{-4}+n^{-5})q_h/d-3n^{-4}k_h[S_0]/d .
 \end{aligned}\tag{34}\label{eq:height}
\]
The first line retains the height loss $1-n^{-12}$ per member
against at most $2n^{-11}$ of contact in the narrower band. The two
outer sums together cost at most $8n^{-19}J_*q_h/d$. The second line
uses $k_h[S_0]/d\le |S_0|$ and $J_*\le n^4$.

Write $\kappa_\ell=k_\ell[\VV]$ for the endpoint increments, with
$\kappa_r,\kappa_h$ belonging to the $-,+$ arms respectively even
when $r=h$. Put $\mathcal R=\sum_{\mathrm{all}}R_j(\CC)/C_j$.
The exact final increment is
$\mathcal R-(T(\VV)+\kappa_r+\kappa_h)/d$.
Splitting $q_h=k_h[S_0]+\kappa_h$ in the second line gives
\[
 0=G-m\le\mathcal{R}-P_0-T(\VV)/d-\kappa_r/d
                      -(1-2n^{-4})\kappa_h/d .
\]
Lemma~\ref{lem:tail-strict} gives, for $t_{\mathrm{cut}}=\lfloor 0.39n\rfloor$,
\[
 \mathcal{R}\le (G-d)\frac{R_p(\CC)}{C_p^2}
 \le (G-d)\frac{c_{r+2}(\VV)}{C_{r+2}^2}
 \le\frac{(G-d)\binom{r+t_{\mathrm{cut}}-1}{t_{\mathrm{cut}}}}{C_{t_{\mathrm{cut}}}^2}|\VV|.
\]
The inclusion $I^F_p(\CC)P\subseteq Z_{r+2}(\VV)\cap\PP_{r+2}$
here uses the given coefficients. The coefficient of $|\VV|$ is
strictly below $1/2$, whereas $T(\VV)/d\ge|\VV|/2$. It follows that
$\VV$ is empty, $\mathcal R=0$ and $P_0=0$. This removes $\XX$ and
gives $\Et=0$.

We can now recover the terms set aside earlier. Since $\CC=M$,
we have $q_h=k_h[S_0]$. The second line of \eqref{eq:height}
gives $0\le(-2n^{-4}+n^{-5})q_h/d$, so $q_h=0$.
Only the original line now gives $0\le-D_0|S_0|$.
The middle estimates yield $A_*=R_p(\DD)=0$. Each distance to an
endpoint vanishes. The strict half test selects the endpoint for
$v_{ip}$, and the low positions also have $b_{ih}=0$. This is
\eqref{eq:vanishing}.
\end{proof}

\subsection{Isolating the products simultaneously}

The high positions have full increments. We can thus prescribe their
outputs independently, but the same operators will generally act on
the low positions as well. The key is that this unwanted action is
determined by one scalar per pair of positions.

\begin{lemma}[Simultaneous isolation]\label{lem:isolate}
For a high parent $i$, set $l=n-p=r+2$. Every set of at most $l+1$
of its slots is independent. For every $l$-set $A$ there is an
$\alpha_A\in I^F_p(\DD)\cap I^P_p$ reading
$g_A=\prod_{t\in A}L_{it}$ on $i$ and zero on the other high parents.
For each low parent $k$ there is a scalar $t_{ik}$ with
$\alpha_A F_k=t_{ik}g_A$ for all $A$ and all such lifts.
\end{lemma}
\begin{proof}
At each high position the true increment is $C_p$. Since
$v_{ip}\le H_{ip}\le\dim\Phi_{ip}\le C_p$, the inner radical
vanishes there and every labeled degree-$p$ reading is attainable
after killing the predecessors. Prescribe the high readings in order,
correcting each by an operator that vanishes on all earlier parents.
The corrections preserve the earlier labeled readings because their
inner radicals vanish. Thus one operator in $I^F_p(\DD)$ realizes any
prescribed tuple. It annihilates $P$ by $R_p(\DD)=0$.
Prescribing the unit coordinate at $A^c$ on $i$ and zero on the other
high parents gives the desired lift. Surjectivity also implies
independence of the $p$-fold slot products, whose evaluations give the
labeled coordinates. A relation on at most $l+1$ slots multiplied by
$p-1$ slots outside its support would contradict this independence.

An operator of degree $h$ annihilating $\DD$, all high parents and
$P$ annihilates the low parents in succession by $b_{kh}=0$.
The same holds in degree $h-1$, since multiplying by any first
direction gives degree $h$ and the low outputs have positive degree.
Choose coordinates beginning with the independent slots of $A$.
For every outside direction $x$, the operator $x\alpha_A$ satisfies
this test in degree $h-1$. For each dual direction $y$ on $A$,
$y^2\alpha_A$ satisfies it in degree $h$. Thus $\alpha_A F_k$
involves only the $l$ chosen variables and is square-free in each.
Homogeneity makes it a multiple of $g_A$.

If $A\setminus\{a\}=B\setminus\{b\}$, choose dual directions $u,v$
on $A,B$ respectively that delete $a,b$. For arbitrary lifts,
$u\alpha_A-v\alpha_B$ annihilates $\DD$, all high parents and $P$.
The degree-$(h-1)$ test therefore identifies the two multiples of
the same nonzero product after deletion. Taking $A=B$ and $a=b$
proves independence of the lift. Single exchanges connect all
$l$-sets, giving a single $t_{ik}$ for each low parent $k$.
\end{proof}

\subsection{Recognizing a slot by the spans through it}

To recognize the individual factors, we first count the slots of one
parent lying in the span of a set of slots of another. A lower bound
on this count passes from larger sets to smaller ones, down to
singletons.

\begin{lemma}[Incidence of slot lines]\label{lem:hit}
There are no high parents, and
\[
 Z_j(M)=Z_j(\DD)\supseteq\PP_j\qquad(0\le j\le p).\tag{35}\label{eq:span}
\]
\end{lemma}
\begin{proof}
Suppose $i$ is high. Fix any low parent $k$ and assume $t_{ik}\ne0$
in Lemma~\ref{lem:isolate}. The $p$th derivative space of $F_k$
then contains the span of the $l$-fold products of $i$, where
$l=n-p$. The latter space has dimension $C_p$ by the full rank at
$i$. The former lies in the span of the $C_p$ labeled $l$-fold
products of $k$, so both product spans agree and $H_{kp}=C_p$.
The same independence argument as in Lemma~\ref{lem:isolate}
applies to $k$.

For a set $S$ of at most $p+1$ slots of $i$, let $W_S$ be their span
and let $H(S)$ consist of the slots of $k$ lying in $W_S$. We prove
$|H(S)|\ge |S|$ by downward induction from $|S|=p+1$.
Project $V$ onto a complement of $W_S$ with kernel $W_S$ and
extend multiplicatively. When $|S|=p+1$, every $l$-fold product of
$i$ maps to zero, since it must meet $S$. By equality of spans so
does every $l$-fold product of $k$. The symmetric algebra of the
complement is a domain, so at most $l-1$ slots of $k$ can lie
outside $W_S$. This proves the initial bound.

Let $|S|=d'\le p$ and $m'=|H(S)|$. For distinct $a,b$ outside $S$,
the two enlarged spans intersect precisely in $W_S$, by independence
of at most $d'+2\le p+2\le l+1$ slots. Hence the sets
$H(S\cup\{a\})\setminus H(S)$ are pairwise disjoint. If $m'<d'$,
the induction hypothesis gives
\[
 (n-d')(d'+1-m')\le n-m',
\]
which is impossible since $n-d'\ge2$. At $|S|=1$ this assigns a
nonzero slot of $k$ to each slot line of $i$. The lines are distinct,
so the assignment is a permutation. The two parents would be
proportional, contradicting independence.

Thus $t_{ik}=0$ for every low $k$. Applying $\alpha_A$ to the
expansion gives $0=\lambda_i g_A$, a contradiction even if the low
set is empty. With no high positions, $v_{kp}=0$ at every low
position, so $I^F_p(\DD)=I^F_p(M)$. This equality descends to each
$j\le p$ by multiplying a degree-$j$ annihilator by all operators
of degree $p-j$ and using differential duality. Taking annihilators
gives $Z_j(M)=Z_j(\DD)$, and the expansion gives \eqref{eq:span}.
\end{proof}

\subsection{Freedom to reorder the full quadratic class}

The greedy order has served its purpose. On $\DD$ all source
differences have a sign, so equality in their sum has consequences
for every ordering, even one chosen to examine a particular parent.

\begin{lemma}[Equality in every order]\label{lem:every}
Continue with the scalar identity of length $m=G$ and
$\Xi(M)=\sigma\ge0$ above, after \eqref{eq:span}. All source arrows
attain equality at every position of every order on $\DD$.
If a source list starts at zero, $\Same(\DD)$ holds.
\end{lemma}
\begin{proof}
By \eqref{eq:span}, $\DD$ is nonempty and its source contacts
equal those of $M$. The endpoint ranks $k$ can only increase upon
enlarging the set, and the products in $\DD$ lose no height. Thus
$0\le\sigma=\Xi(M)\le\Xi(\DD)$. In any order on $\DD$ the hypotheses
of Lemma~\ref{lem:shadow} hold, since $Qf$ annihilates the target
and preserves previous zeros for $Q\in\JJ$. Telescope along each list
using $v=\Delta c+\Delta k$ and $k_0=k_1=0$. We obtain
$\Xi(\DD)=-\sum_{i\in\DD}\sum_{\mathrm{all}} g_{ij}\le0$.
Hence equality holds at each position in the chosen order.

When the arrow $0\to2$ is present, the total constant increment is
one, so $k_2(\DD)=C_2$. On $\JJ$ the joint kernel is contained in
each individual kernel, and each has the same codimension $C_2$.
This proves the assertion.
\end{proof}

\subsection{Joining the blocks when both arms are odd}

When both lists start at one, there is no direct access to degree
two. Degree three gives a decomposition into blocks and allows us to
transport the quadratic kernel between some of them. To show that
all the blocks communicate we must use the quadratic subpermanents
themselves.

\begin{lemma}[Connectivity for two odd arms]\label{lem:odd}
Under the hypotheses of Lemma~\ref{lem:every}, if $n\equiv2\pmod4$,
then $\Same(\DD)$ holds as well.
\end{lemma}
\begin{proof}
\emph{Step 1 (Basis blocks).} Use just one copy of $1\to3$.
By Lemmas~\ref{lem:shadow} and~\ref{lem:every},
$v_{i1}\in\{0,n\}$ and $n b_{i3}=C_3v_{i1}$.
Any subset $E$ of $\DD$ can be placed first. Summing over it gives
$n k_3(E)=C_3 z_1(E)$. Choose a largest subset $B$ satisfying
$z_1(B)=n|B|$. Every remaining parent has zero first increment
after $B$, so $Z_1(B)=Z_1(\DD)=V$. Hence $|B|=n$ and the spaces
$S_\beta=Z_1(\{\beta\})$ for $\beta\in B$ sum directly to $V$.
Equivalently, the joint degree-one reading on $B$ is bijective.
Also $k_3(B)=k_3(\DD)=nC_3$. By inclusion and equality of dimensions,
the two evaluation kernels on $I^P_3$ coincide.

\emph{Step 2 (Transport of the quadratic kernel).}
Join $\beta\in B$ to $i\in\DD$ if some direction vanishing on all
other basis blocks has nonzero reading at $i$. For such an edge,
put $B\setminus\{\beta\}$ first, followed by $i$. Its first increment
must be $n$. Thus the reading at $i$ on the $n$-dimensional space of
directions supported on $\beta$ is bijective.
Suppose $Q\in\JJ$ annihilates $\beta$. For any first direction $x$
choose $y$ supported on $\beta$ with the same reading at $i$.
Then $yQ$ annihilates $P$ and all basis parents, hence also $i$ by
Step~1. Since $(x-y)F_i=0$, we have $xQF_i=0$. Euler's identity
in degree $n-2>0$ gives $QF_i=0$. Both kernels on $\JJ$ have
codimension $C_2$, so they agree along every edge.

\emph{Step 3 (Connectivity).} Assign a color $c_i\in\{0,1\}$ to
each parent in $\DD$, with equal colors along edges. For a cell $g$,
decompose $\partial_g$ into directions on the basis blocks and let
$A_g$ be the sum of the components of color one. Then
$A_gF_i=c_i\partial_gF_i$ for every $i\in\DD$. Hence
$A_g\partial_l-A_l\partial_g$ kills $\DD$ and, by
\eqref{eq:span} in degree two, kills $P$.

For a cell $f\ne g$, choose a rectangle containing $f$ and avoiding
$g$, possible since $n\ge3$. Let $l$ be the corner opposite $f$.
Differentiate $A_g\partial_l P=A_l\partial_g P$ along a matching on
the complementary rows and columns. The left side reads exactly
the coefficient of $\partial_f$ in $A_g$, and the right side vanishes.
Thus $A_g$ is diagonal in the sense that $A_g=a_g\partial_g$.
Opposite corners have equal $a_g$ by the same test. Two cells sharing
an axis have a common opposite neighbor, so all $a_g$ coincide.
Every parent is nonzero of positive degree, so some first derivative
is nonzero and each $c_i$ equals this common scalar. Taking $c_i$
to indicate $QF_i=0$ for a fixed $Q\in\JJ$ proves $\Same(\DD)$.
\end{proof}

\subsection{Recovering the products and their weights}

Having established $\Full(\DD)$, $\Same(\DD)$, and $Z_1(\DD)=V$,
Subsection~\ref{sub:sign-form} places the full quadratic class $\DD$ in
sign form over $K$. The degree-two equality $Z_2(M)=Z_2(\DD)$ then
propagates the defining quadratic equations of this sign form to every
remaining parent in $M$. Linear independence gives completeness,
and an evaluation isolating each sign determines its coefficient.

\begin{lemma}[Exhaustion and coefficients]\label{lem:weights}
Under the sign form $\Line(\DD)$ supplied by
Lemmas~\ref{lem:row}--\ref{lem:reference}, we have $\DD=M$,
$\Complete(M)$, and the unique coefficient law of
Theorem~\ref{thm:weighted}.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:row}--\ref{lem:reference}, after at most one global
transposition there exist row units $d=(d_1,\ldots,d_n)\in(K^\times)^n$
such that every parent in $\DD$ has the form $\rho_i F_{s_i,d,o}$.
Write the directions in this orientation. Every parent in $\DD$ is
annihilated by the same-column products (including squares), the
rectangle differences, and the weighted row differences
\[
 d_t^2\partial_{ab}\partial_{ac}-d_a^2\partial_{tb}\partial_{tc}
 \qquad(b\ne c).
\]
Indeed, differentiating two different columns removes their factors,
leaving their coefficient product times the other $n-2$ factors.
Since $p\ge2$, \eqref{eq:span} gives $Z_2(M)=Z_2(\DD)$.
By differential duality an operator of degree two killing $\DD$
therefore kills every $F_i$ in $M$.

Fix such an $F_i$ and write it as $LR$ with $L$ one slot.
Suppose $\partial_g L=c\ne0$. Same-column annihilation gives
\[
 0=\partial_g^{m+1}(LR)=L\partial_g^{m+1}R+(m+1)c\,\partial_g^m R
 \qquad(m\ge1).
\]
Descending from orders above the degree of $R$ gives
$\partial_g R=0$. For every cell $f$ of that column we now have
$0=\partial_f\partial_g(LR)=c\,\partial_f R$. No factor of $R$
can involve $f$, since applying the same descent to such a factor
would force the residual product to vanish, now using $m\ge0$.
Thus each column meets at most one slot. There are $n$ nonzero slots
and $n$ columns, so after a permutation each slot uses exactly its
own column.

Let $v_j$ be the coefficient vector in column $j$. Canceling the
other factors in the rectangle equations gives
$v_j(a)v_k(b)=v_j(b)v_k(a)$ for $j\ne k$. Thus the nonzero column
vectors are proportional. The weighted row differences then imply
that $v_1(a)^2/d_a^2$ is independent of $a$ and nonzero. Set
\[
 u_j=v_j(1)/d_1,\qquad s_i(a)=v_1(a)/(u_1 d_a).
\]
All $u_j$ are units, $s_i(1)=1$ and $s_i(a)^2=1$. We obtain
$v_j(a)=u_jd_a s_i(a)$ and
$F_i=\rho_i F_{s_i,d,o}$ with $\rho_i=\prod_j u_j$.
The slots are independent by disjoint column support. Products of
two distinct column directions on the first row belong to $\JJ$
and read nonzero multiples of all labeled pairs. Hence $J_i=\BB_{i,2}$
and the exact membership test for $\DD$ gives $\DD=M$.
Independence of the $G$ products precludes repeated signs, so
$|\Sigma_n|=G$ gives the required bijection.

Take any such coordinates. For fixed $t\in\Sigma_n$ evaluate at
$X^{(o)}_{aj}=d_a^{-1}(\one_{a=1}+t_j\one_{a=j})$. Then
\[
 F_{s,d,o}=\prod_j(1+s_jt_j)=2^n\one_{s=t}
 \quad\text{at this point}.
\]
Comparison with Lemma~\ref{lem:the-signed-expansion-over-the-original-field}
at $t=s_i$ yields
$G(\prod_a d_a)\lambda_i\rho_i=\chi_{[n]}(s_i)$.
This holds in every admissible presentation. For the fixed indexed
products, subtracting any two expansions also gives equality of
their coefficients by linear independence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weighted}]
Fix $N_W:=N_M$ with all the simultaneous guarantees of
Theorem~\ref{thm:rank}. Lemmas~\ref{lem:vanishing}--\ref{lem:hit} give
full source equality \eqref{eq:span}. Lemma~\ref{lem:every} gives the
common quadratic kernel $\Same(\DD)$ whenever an arm starts at zero,
and Lemma~\ref{lem:odd} covers the remaining residue class
$n\equiv2\pmod4$. Applying Lemmas~\ref{lem:row}--\ref{lem:reference}
and Lemma~\ref{lem:weights} completes the proof.
\end{proof}

\section{Covering the first derivatives}\label{sec:cover}

Assume only \eqref{eq:cover}. To prove Theorem~\ref{thm:cover}
we must find a replacement for the pairing with scalar weights.
A chosen representation of each first derivative gives a second kind
of input, with one derivative distinguished. Pairing this input with
an ordinary operator restores the rank in the middle degrees, but
leaves us with two different orders of appearance of the useful
coordinates. We will keep a single order of products and separate
the coordinates by projection.

Throughout this section assume $n\ge3$, taking $n$ sufficiently
large where the numerical estimates are used. First choose lifts
of the first derivatives on the original family. Restrict them to
the nonzero products, keeping the same directions on every retained
parent. The removed summands and all their derivatives are zero, so
the identities persist. We use $M$ and $m$ for the reduced family
and its size until we return to the original cover. A length bound
for the reduced family excludes deletions at equality. We use the
marked domain and both of its maps only for $1\le j\le n$.

\subsection{Two evaluations from one family of lifts}
Which derivatives of $P$ can we read from a tuple of derivatives of the
products? In the presence of a mark, the covering hypothesis already gives
us one differentiation. Without a mark we must reconstruct a
form from its gradient, and Euler's formula can do this only in positive
degree. This small asymmetry determines where both chains of degrees
will end.

\begin{lemma}[Recovery]\label{lem:recover}
Write $d_{ig}\in\Op_1$ for the fixed lifts satisfying
$\partial_gP=\sum_i d_{ig}F_i$. There are two ways to evaluate an input
of order $j$. On ordinary inputs, $0\le j\le n$, set $L^0_j=\Op_j$
and $e_i^0=\pi^0=\mathrm{id}$. Define the marked space and both of
its maps together, only in the range $1\le j\le n$, by
\[
 L^1_j=\bigoplus_g\Op_{j-1},\qquad
 e_i^1(u)=\sum_g u_g d_{ig},\qquad \pi^1(u)=\sum_g u_g\partial_g .
\]
In either case let
$B^\alpha_E(x)=((e_i^\alpha x)F_i)_{i\in E}$ and
$C_P^\alpha(x)=(\pi^\alpha x)P$, using the ranks of
Subsection~\ref{sub:ranks}. On the whole family we recover the target from
the tuple of actual derivatives by the identities
\[
 \begin{aligned}
 (\pi^1 u)P&=\sum_i(e_i^1u)F_i &&(1\le j\le n),\\
 fP&=\frac{1}{n-j}\sum_g X_g\sum_i d_{ig}(fF_i)
                  &&(f\in\Op_j,\ 0\le j<n).
 \end{aligned}\tag{36}\label{eq:cover-21}
\]
In particular $R^0_j(M)=0$ for $0\le j<n$ and $R^1_j(M)=0$
for $1\le j\le n$.
\end{lemma}
\begin{proof}
Apply $u_g$ to the chosen identity for $\partial_gP$ and sum over $g$.
For ordinary input, pass $f$ through each $d_{ig}$ to recover the
gradient of $fP$. Euler's formula for the form of degree $n-j$ then
gives the second identity. Coordinates known to vanish may of course
be filled in by zeros.

Both $\pi^\alpha$ are onto. In the marked case one singles out a factor
of each positive-degree monomial. Thus the target ranks are $C_j^2$,
and recovery gives the required kernel inclusion. Since $I^P_1=0$ and
$\pi^1$ in degree one is an isomorphism, $k_1^0=k_1^1=0$. At the other
boundary $I^P_0=0$, so $k_0^0(E)=0$ for every subset $E$.
Also $c_0^0(E)=\one_{E\ne\varnothing}$, since evaluation of
scalars has rank one as soon as a nonzero product is present.
A singleton consisting of a zero product would have $c_0^0=0$.

There is no marked target at degree zero. Nor need an individual
parent see all marked inputs. For instance, keep the old lifts and
adjoin $X_{11}^n$ with every new direction zero. Its marked evaluation
is zero for all $1\le j\le n$, whereas its ordinary derivative in
the first cell is $nX_{11}^{n-1}\ne0$.
\end{proof}

The two evaluations have a useful duality. Vanishing on one part of
the family forces the target to be visible on the remaining part,
provided we exchange the roles of the mark and the ordinary input.

\begin{lemma}[Descent and exchange of types]\label{lem:cross}
For a fixed subset, $c_j^\alpha/C_j^2$ is nonincreasing and
$R_j^\alpha/C_j^2$ nondecreasing in their respective ranges.
For $1\le j<n$ and also for $(\alpha,j)=(0,0)$,
\[
 R_j^\alpha(E)\le c_{n-j}^{1-\alpha}(M\setminus E).\tag{37}\label{eq:cover-22}
\]
\end{lemma}
\begin{proof}
For ordinary inputs the two transpose images are $Z_j(E)$ and $\PP_j$.
In the marked case testing against complementary derivatives gives
\[
 \Big\{\big(\sum_{i\in E} d_{ig}v_i\big)_g:
       v_i\in\Op_{n-j}F_i\Big\},\qquad
 \{\nabla Q:Q\in\PP_j\}.
\]
The same $v_i$ occurs at every cell of parent $i$. The dimension
of the intersection of the two transpose images is $c_j^\alpha(E)$
by rank-nullity on $\ker C_P^\alpha$. For marked inputs pull the
intersection back along $\nabla$, which is injective in positive
degree. By commutation the derivative of a member belongs to the corresponding intersection one
degree lower, as long as that degree is still positive. In the ordinary
case we can differentiate the intersection itself.

Choose board coordinates on each of the two pulled-back spaces
in degrees $j,j-1$ so that restriction to its chosen coordinates is
an isomorphism. Fix a cell $g$. Each chosen upper board containing
$g$ gives a distinct lower coordinate after deleting its two axes.
The corresponding upper coefficient is exactly that lower
coefficient of the derivative. Hence the rank of this derivative
map is at least the number of such upper boards. It is at most the
number of chosen lower boards avoiding the two axes of $g$, as
all other lower coordinates vanish. Sum over $g$. Each upper board
is counted $j^2$ times and each lower board $(n-j+1)^2$ times. Thus
\[
 j^2 c_j^\alpha(E)\le(n-j+1)^2 c_{j-1}^\alpha(E),\qquad
 \frac{c_j^\alpha(E)}{C_j^2}\le
 \frac{c_{j-1}^\alpha(E)}{C_{j-1}^2},
\]
since $jC_j=(n-j+1)C_{j-1}$. This applies down to degree zero
for ordinary inputs and down to degree one for marked inputs.
As $R_j^\alpha(E)=C_j^2-c_j^\alpha(E)$, its normalized value
moves in the opposite direction. Both comparisons use a fixed set,
without taking differences between prefixes.

Now take an ordinary $f$ vanishing on $E$. Choosing $v_i=fF_i$ puts
$\nabla(fP)$ in the marked intersection for $M\setminus E$.
The dimension is preserved since $n-j>0$. In the other direction
a marked input vanishing on $E$ produces, by \eqref{eq:cover-21},
an ordinary polar on the complement which also belongs to the target.
These are precisely the two inequalities in \eqref{eq:cover-22} in positive
complementary degrees. For $j=0$ and $E\ne\varnothing$,
$R_0^0(E)=0$. If $E=\varnothing$, marked recovery at degree $n$
gives $R_0^0(E)=c_n^1(M)=1$.

It is instructive to see what goes wrong with ordinary recovery at
the top. For each cell $g$ and each matching monomial $w$ on its
complementary board, choose $e$ in $w$. Give $X_e w$ the lift
$\partial_e/2$ at $g$ and zero elsewhere. The repeated cell supplies
the factor two, so this is a cover. Yet a complete matching derivative
kills every product and takes the value one on $P$. Here $c_n^0(M)=0$.
\end{proof}

\subsection{Complementary endpoints}
The two arms must meet at complementary degrees. There is a further
constraint at the far end of the marked arm. We telescope down
to degree one, where $k_1^1=0$. Since every step changes the
degree by two, the marked endpoint must be odd.

\begin{example}[Why the endpoints move when \(4\mid n\)]
At $n=8$ the choice $(4,4)$ sends the marked chain through $2$ to
$0$, where marked inputs are undefined. With $(3,5)$ the sources are $1$ on the ordinary
side and $1,3$ on the marked side. The common endpoint dimension contributes
another $56$, giving $8+(8+56)+56=128$ as required. The same obstruction occurs whenever $r=n/2$
is even.
\end{example}

Let $\mathcal L_\alpha$ consist of the sources
$\ell_\alpha-2,\ell_\alpha-4,\ldots$ down to $0$ or $1$, and put
$p_\alpha=\ell_\alpha-2$. For all sufficiently large $n$, we choose
the endpoints as follows.
\begin{center}
\begin{tabular}{ccccc}
\toprule
$n\bmod4$ & $\ell_0$ & $\ell_1$ & first ordinary source & first marked source\\
\midrule
0 & $r-1$ & $r+1$ & 1 & 1\\
1 & $r$ & $r+1$ & 0 & 1\\
2 & $r$ & $r$ & 1 & 1\\
3 & $r+1$ & $r$ & 0 & 1\\
\bottomrule
\end{tabular}
\end{center}
The endpoints sum to $n$ and satisfy $1\le\ell_\alpha<n$,
$d=C_{\ell_0}=C_{\ell_1}$, $p_\alpha\le r-1$,
$C_{p_\alpha}\le d$ and $n-p_\alpha=\ell_{1-\alpha}+2$.
When $n$ is odd the lists partition $0,\ldots,r-1$. When $n=2r$
with $r$ odd, each odd degree below $r$ occurs twice. With $r$ even
we must remove one occurrence of $r-1$ from that double list.
Symmetry and the sum in either parity give
$\sum_{\mathrm{all}} C_j=G-d$ in every case.

To compare the two evaluations, keep their ranks separate but count
the dimension of their common ambient pairing just once. Write
\[
 \begin{aligned}
 H(E)&=\sum_{i\in E} H_{i,\ell_0},\qquad T(E)=d|E|-H(E),\\
 K_{\mathrm{end}}(E)&=\sum_\alpha k_{\ell_\alpha}^\alpha(E),\qquad
 \Xi(E)=\sum_{\mathrm{all}}\frac{c_j^\alpha(E)}{C_j}-\frac{K_{\mathrm{end}}(E)+T(E)}d,\\
 d\sigma&=H(M)+d^2-z_{\ell_0}^0(M)-z_{\ell_1}^1(M).
 \end{aligned}
\]
Thus $K_{\mathrm{end}}$ adds two ranks, whereas $T$ measures the
loss in a single endpoint height.

\begin{lemma}[One height]\label{lem:central}
For any subset $\XX$,
\[
 \sigma\ge0,\qquad
 d\sigma\ge H(\XX)-z_{\ell_0}^0(\XX)-k_{\ell_1}^1(\XX).\tag{38}\label{eq:cover-23}
\]
The same $\sigma$ satisfies
\[
 \begin{aligned}
 G-m&=\Xi(M)-\sigma,\\
 -[K_{\mathrm{end}}(\XX)+T(\XX)]/d-\sigma
 &\le-|\XX|+c_{\ell_0}^0(\XX)/d .
 \end{aligned}\tag{39}\label{eq:cover-24}
\]
\end{lemma}
\begin{proof}
Pair the complementary spaces at each parent by top multiplication
and sum these perfect pairings with coefficient one. On the external
direct sums we obtain a perfect pairing of dimension $H(M)$ on each
side. Pulled back to the ordinary and marked inputs, it has value
$f(\pi^1 u)P$ by \eqref{eq:cover-21}. We can prescribe the two operator
arguments independently, so the restricted rank is $d^2$. The left
radical has dimension at most $H(M)-z_{\ell_1}^1(M)$, giving
$\sigma\ge0$.

To localize this estimate, set $E=M\setminus\XX$. Marked tuples
vanishing on both $\XX$ and the target project injectively onto $E$,
where they are orthogonal to the ordinary image. Hence
\[
 z_{\ell_0}^0(E)+k_{\ell_1}^1(M)-k_{\ell_1}^1(\XX)\le H(E).
\]
Substitute $z_{\ell_0}^0(M)\le z_{\ell_0}^0(E)+z_{\ell_0}^0(\XX)$
and $z_{\ell_1}^1(M)=k_{\ell_1}^1(M)+d^2$ to obtain \eqref{eq:cover-23}.
On the full family recovery gives
$d\sigma=H(M)-K_{\mathrm{end}}(M)-d^2$, and the source sum is $G-d$.
Substitution, with $T(\XX)=d|\XX|-H(\XX)$, yields \eqref{eq:cover-24}.
Coincident endpoints still give just one height and one $\sigma$.
\end{proof}

\subsection{A common order and local growth}
Moving the endpoint also moves the entrance to the band on which
we measure growth. The partition must therefore be made afresh.
Unlike a rank bound at a single degree, the comparison we need
involves the same predecessors at every degree on both arms.

Place the parents of width $w_i\le r$ in $\VV$, and those with
$r<w_i\le .562n$ in $\XX$. Put \emph{all} parents satisfying
$\Full(\{i\})$ in $\DD$ and no others. They have width $n$.
For $\alpha=0,1$ set
$s_\alpha=r-\lceil4n^{3/4}\rceil+\epsilon_\alpha$, choosing
$\epsilon_\alpha\in\{0,1\}$ to match the parity of $\ell_\alpha$.
A remaining parent $i$ belongs to $S_0$ precisely when
$\dim\Phi_{ij}\le n^{-12}C_j$ throughout both bands, from $s_\alpha$
through $\ell_\alpha$ in steps of two, endpoints included. (Unlike in
Section~\ref{sec:from-growth-to-the-order-of-the-products}, where $S_0$
was tested across the entire enlarged window, here we test only the two
closed bands.) The remaining class is $\HH$.

Fix the order $\XX,\DD,\HH,S_0,\VV$, allowing any internal
enumerations, and put $\DD_1=\XX\cup\DD$, $A_1=\DD_1\cup\HH$,
$\CC=A_1\cup S_0$. For each such partition and order we recompute
the increments, retaining its own $A_1$ and $q_\alpha$ throughout.
In particular one cannot combine savings obtained in different orders.

On a single arm abbreviate $\ell=\ell_\alpha$, $p=p_\alpha$ and
suppress the type on the local evaluations. Call the positions
$i\in\HH$ with $v_{ip}>C_p/2$ \emph{high}, and denote their set by
$\mathcal C$. Write $\HH'$ for the low positions. A high position
on one arm may be low on the other. Even on a single arm the two
classes may interleave. Define
\[
 \begin{aligned}
 q_\alpha&=k_\ell^\alpha(M)-k_\ell^\alpha(A_1),\\
 \theta_\alpha&=\sum_{i\in\HH}\min(v_{ip},C_p-v_{ip}),\\
 \psi_\alpha&=\sum_{i\in\HH}\min(b_{ip},C_p-b_{ip}),\\
 \Lambda_\alpha&=(\theta_\alpha+\psi_\alpha)/C_p+
                         \sum_{\HH'} b_{i\ell}/d,\\
 P_i^{\rm tr}&=1-H_{i,\ell_0}/d+\sum_{\mathrm{band}}g_{ij}^\alpha,\\
 \Et&=\sum_{i\in\HH}P_i^{\rm tr}.
 \end{aligned}
\]
We need three estimates. The first measures how close the
increments are to the extremes of a layer. The next two control the target still missing
at the two cuts. In the notation above, our aim is to prove
\[
 \begin{aligned}
 \Et&\ge e^{-8\sqrt n}(\Lambda_0+\Lambda_1),\\
 R_{p_\alpha}^\alpha(\DD_1)/d&\le\Lc(\Lambda_\alpha+q_\alpha/d),\\
 R_{p_\alpha}^\alpha(A_1)&\le J_*q_\alpha .
 \end{aligned}\tag{40}\label{eq:cover-25}
\]

\begin{lemma}[Two complete inverse images]\label{lem:growth}
For sufficiently large $n$, $\Lambda_0+\Lambda_1\le200n^2\Et$.
\end{lemma}
\noindent\emph{Proof idea.} We apply growth to two different lifts of the same actual
space. Their radical terms cancel at opposite endpoints only after
we have followed each lift through multiplication.

\begin{proof}
Fix $i\in\HH$. For $n\bmod 4=0,1,2,3$ respectively the endpoints are
\[
 (\ell_0,\ell_1)=(r-1,r+1),\ (r,r+1),\ (r,r),\ (r+1,r).
\]
In the first case both are odd and $d=C_{r-1}$. Starting from
$s^\circ=r-\lceil4n^{3/4}\rceil$, we must use the actual entrance loss
\[
 s_\alpha=s^\circ+((\ell_\alpha-s^\circ)\bmod 2),\qquad
 B_i=\sum_{\alpha=0}^1\frac{l_{s_\alpha}+d'_{s_\alpha}}{2C_{s_\alpha}}
     =\sum_{\alpha=0}^1\frac{\lambda_{s_\alpha}^{\rm root}}{C_{s_\alpha}}.
\]
We take remainders in $\{0,1\}$ and include both summands even
when the entrances coincide. Take $n$ large enough that
$2\le s_\alpha$ and $s_\alpha+2\le p_\alpha$.
All slots are nonzero and $w_i>.562n$. Our partition gives at least
one layer in the two closed bands on which the small-image bound
fails. Lemma~\ref{lem:a-coarse-alternative} then rules out \eqref{eq:bound-2}, since that
criterion would make the whole enlarged window small.

At a source $j$ in either band, take $Y\le\BB_{i,j}$ and set
$y=\dim Y/C_j$ and $z=\dim J_iY/C_{j+2}$, using the physical $J_i$
of this parent. If $B_i\ge n^{-1/8}$, Lemma~\ref{lem:big-head}
gives $z\ge y-C_{\rm big}\log n/n$ at every such step.
Here $C_{\rm big}$ is the uniform constant from the three-step estimate.

For $B_i<n^{-1/8}$, the reason the sharper argument survives the
change of endpoints is that at each $k=n-s_\alpha$ we have
\[
 k/n\longrightarrow 1/2,\qquad
 1-\dim\Phi_k/C_k=d'_{s_\alpha}/C_{s_\alpha}\le2B_i .
\]
These are all that the sampling and stopping arguments of
Lemmas~\ref{lem:relative-precision-at-a-small-band-entrance}, \ref{lem:fixed-rates-below-one-half}, \ref{lem:trials-and-stopping} and~\ref{lem:a-common-cutoff-before-selection}
require at the entrance. We condition on the fixed forced set at the
increased rate of the sample in use, choosing the common cutoff before
selecting a table. Taking a maximum over the four residue classes
in Lemma~\ref{lem:local-growth} gives, with precisely this $B_i$,
$z\ge(1+n^{-2})y-B_i/n^2$ whenever $y\le3/4$ in the enlarged window.

Suppose now that $y>3/4$. Applying this last estimate to a
$\lfloor C_j/2\rfloor$-dimensional subspace of $Y$ gives $z>1/4$. Thus the
orthogonal complement of the image is small enough for the strong
estimate. Move the multiplier across the top pairing to obtain
$J_i(J_iY)^\perp\subseteq Y^\perp$, and apply the small-density
estimate to $(J_iY)^\perp$ in degree $n-j-2$. Indeed, at an actual source
$|j-n/2|\le4n^{3/4}+2$, so the reflected offset is at most
$4n^{3/4}+4\le4n^{3/4}+10$. Using the very same $B_i$ gives
\[
 1-y\ge(1+n^{-2})(1-z)-B_i/n^2,\qquad
 z-y\ge\frac{1-y-B_i}{n^2+1}.
\]
The difference between the last expression and
$\mu(y)/(2n^2)-B_i/n^2$ is
$[(n^2-1)(1-y)+2B_i]/[2n^2(n^2+1)]\ge0$ (which vanishes at
$y=1,B_i=0$).
Thus \eqref{eq:bound-23} holds at every actual source, without any error term at $B_i=0$.

For a marked input we multiply each $u_g$ and keep the cell $g$
fixed. Consequently $\pi^\alpha(Qx)=Q\pi^\alpha(x)$, and likewise
for $e_i^\alpha$. In particular $J_iV_{ij}\subseteq N_{i,j+2}$.
Lift $V_{ij}$ by taking its entire inverse image first in $\Phi_j$
and separately in $\Phi_j+\mathfrak R_j$. Stability of the radicals
bounds the respective changes of density under multiplication from
above by (suppressing the arm label $\alpha\in\{0,1\}$ on $v_{ij},b_{i,j+2},\delta_j^\rho$, with $\sum_{\mathrm{band}}$ summing over both arms)
\[
 \delta_j^\rho=
 \frac{b_{i,j+2}+\rho_{j+2}}{C_{j+2}}-\frac{v_{ij}+\rho_j}{C_j},
 \qquad \rho=l,d'.
\]
The endpoint radical averages add to $d-H_{i,\ell_0}$ by
complementarity. Averaging the two changes now and telescoping yields
\[
 P_i^{\rm tr}=B_i+\tfrac12\sum_{\mathrm{band}}
                            (\delta_j^l+\delta_j^{d'}).
\]
For displaced endpoints both endpoint terms are needed in this sum.

There are at most $\lceil4n^{3/4}\rceil$ steps across the two bands,
since $\ell_0+\ell_1=n$ and the step size is two. Thus in the coarse
case the total loss is at most
$\lceil4n^{3/4}\rceil C_{\rm big}\log n/n=O(n^{-1/4}\log n)=o(B_i)$,
giving $P_i^{\rm tr}\ge B_i/2$.
In the fine case each corrected change $\delta_j^\rho+B_i/n^2$
is at least $\mu$ of its input density divided by $2n^2$.
The half sum costs $B_i/n^2$ per step, hence at most
$O(n^{-5/4})B_i\le B_i/2$ altogether.
It follows that $P_i^{\rm tr}$ dominates $B_i/2$ plus the corrected
half sum. In particular $|\delta_j^l|\le3P_i^{\rm tr}$ and
$\mu(x)\le4n^2P_i^{\rm tr}$ for $x=(v_{ij}+l_j)/C_j$.

It remains to remove $l_j$ from the density. Because every source
satisfies $j\le p_\alpha\le r-1<r$ and both $v_{ij}$ and $b_{ij}$ are
at most $H_{ij}=\dim\Phi_j-l_j$, Lemma~\ref{lem:radical-comparison}
gives $v_{ij}+2l_j\le C_j$ and $b_{ij}+2l_j\le C_j$. With
$u=v_{ij}/C_j$ we therefore have $u\le x\le(1+u)/2$, so
$\mu(u)\le2\mu(x)$. At $p$ this gives
$\mu(v_{ip}/C_p)\le8n^2P_i^{\rm tr}$. At the output of $p-2\to p$
the same comparison and the Lipschitz bound for $\mu$ yield
$\mu(b_{ip}/C_p)\le(8n^2+6)P_i^{\rm tr}$.
At a low position $x_p=(v_{ip}+l_p)/C_p\le3/4$, so
$x_p\le3\mu(x_p)$ and the last arrow gives
$b_{i\ell}/d\le(12n^2+3)P_i^{\rm tr}$.
For a large entrance loss the trivial bound one for each summand
suffices since $P_i^{\rm tr}\ge n^{-1/8}/2$. We conclude that
$\Lambda_\alpha\le100n^2\Et$ on each arm, which also proves the
first line of \eqref{eq:cover-25}. The estimates include zero loss
throughout.
\end{proof}

\subsection{Projection, labeling and recovery}
We cannot sort the high positions to the front. Changing the order
would change the very increments by which we recognized them. Instead
we project onto the high coordinates all at once, and then use
successive projections on the kernel.

Fix an arm and write $[x]=B_M^\alpha(x)$ in the degree under
consideration. In degree $p$ put $L_{\rm pre}=\ker B_{\DD_1}^\alpha$,
let $E:L_{\rm pre}\to\bigoplus_{\mathcal C}Q_{ip}^{\rm in}$ evaluate
the high coordinates jointly and put $L_0=\ker E$.

\begin{lemma}[Ordered projection]\label{lem:projection}
On $U=\bigoplus_{\mathcal C}\Phi_{ip}$ there are a projection $\Pi$
and a linear lift $H_0:U\to L_{\rm pre}$ with
$EH_0=\nu_p\Pi$, $\im\Pi=\nu_p^{-1}E(L_{\rm pre})$ and
$\dim\ker\Pi\le\theta_\alpha$. For $j=p,\ell$, let $\nu_j$
be the direct sum of the quotient maps
$\Phi_{ij}\to Q_{ij}^{\rm in}$ over $i\in\mathcal C$. Define
\[
  \mathcal E=\{[x]:x\in L_\ell^\alpha,\ B_{\DD_1}^\alpha x=0,\
  C_P^\alpha x=0,\ [x]_{\mathcal C}\in\nu_\ell(\JJ\ker\Pi)\}.
\]
Then
\[
 \dim\mathcal E\le J_*\theta_\alpha+\sum_{\HH'} b_{i\ell}+q_\alpha
 \le(n^4+1)d\Lambda_\alpha+q_\alpha .\tag{41}\label{eq:cover-25a}
\]
\end{lemma}
\begin{proof}
Choose complements and a linear section of $E$ on its image.
When evaluating only the high coordinates we have removed all
preceding low constraints at each high position. The rank may
increase, giving
\[
 \rk E\ge\sum_{\mathcal{C}}v_{ip},\qquad
 \dim\ker\Pi=\sum_{\mathcal{C}}H_{ip}-\rk E
 \le\sum_{\mathcal{C}}(H_{ip}-v_{ip})\le\theta_\alpha .
\]
In the middle equality the inner radicals have already been accounted
for in passing to $H_{ip}$. In $\JJ\ker\Pi$ each physical quadric acts
simultaneously on all coordinates and we take the span of these products.
Projection of $\mathcal E$ onto the high coordinates therefore costs at
most $J_*\theta_\alpha$. On its kernel, project successively onto the low
coordinates in their original order. Now every earlier high and low
coordinate vanishes, as required to use $b_{i\ell}$. The final kernel
kills $A_1$ and the target, so has dimension at most $q_\alpha$.
The second inequality uses $J_*\le n^4$, $C_p\le d$ and the
nonnegative terms in $\Lambda_\alpha$.
\end{proof}

\begin{example}[Interleaved high and low positions]
We illustrate the projection on a prefix using the degree-three
cutoff $C_3/2=60$ alone, independently of the large-order partition.
Take $n=10$, number the cells from zero in row order, and form
products of the coordinate variables on the sets
\[
 \begin{aligned}
 A&=\{0,\ldots,7,10,11\},& B&=(A\setminus\{7\})\cup\{8\},\\
 C'&=\{0,1,8,10,11,20,\ldots,24\},& D&=\{40,\ldots,47,50,51\}.
 \end{aligned}
\]
Use the six products in order $A,B,C',D,B,D$, with lifts equal to
the cell directions times $0,1,0,1,-1,-1$ respectively.
Their marked sum vanishes, so the repeated-cell construction in
Lemma~\ref{lem:cross} extends this prefix to a cover.
In ordinary degree three the only surviving operator monomials
are triples of distinct cells in the support. For each parent these
read distinct complementary monomials, so each new triple contributes
one dimension. In the marked case $\pi^1$ is onto and each lifted
reading is the indicated scalar times the ordinary reading of
$\pi^1 u$. Thus zero-weight positions add nothing and either sign
of a nonzero weight gives the same triple test.
The ordinary increments are $(120,36,110,120,0,0)$ and the marked
increments are $(0,120,0,120,0,0)$.
Indeed $C'$ shares ten triples with $B$, including the four it
shares with $A$. Within this six-term prefix the ordinary high
positions are $A,C',D$. Their increments sum to $350$. Projecting
first onto these three positions sees $120+(120-4)+120=356$ triples.
For this projection $\dim\ker\Pi=360-356=4$, whereas the separate
high losses sum to $360-350=10$. The calculation concerns only
the prefix and makes no assertion about later positions.
\end{example}

We next pass from relations among the physical quadrics to relations
on the tuples. The mark on an input records a cell of $P$. We need a
second, independent label to remember which linear operator multiplies
a quadric.

\begin{lemma}[Physical labels]\label{lem:labels}
There are subspaces $U_i^*\subseteq\Phi_{ip}$ supported on individual
high positions such that
\[
 [\JJ fH_0(U_i^*)]\subseteq\Op_1\mathcal E
 \quad(f\in\ker\phi_{i,1}).
\]
If $\dim\Phi_{ip}>.99C_p$ we may take
$\dim U_i^*\ge c_* C_p$, where $c_*=1/(100n^5)$.
At the other high positions take $U_i^*=0$.
\end{lemma}

\noindent\emph{Proof idea.} First extend the map from the quadratic
image to the whole degree-$\ell$ layer. Check the cubic relations
on all degree-$p$ inputs. Only then apply the resulting map to the
witnesses of Lemma~\ref{lem:exhaustion-of-high-positions}.

\begin{proof}
Suppose $\sum_a Q_a u_a=0$ in the degree-$\ell$ labeled direct sum
$\bigoplus_{i\in\mathcal C}\Phi_{i\ell}$, with $Q_a\in\JJ$ and
$u_a\in U=\bigoplus_{i\in\mathcal C}\Phi_{ip}$. Then the high
coordinates of $\sum_a[Q_a H_0(u_a)]$ are
represented by $\sum_a Q_a(\Pi-I)u_a$, so this tuple lies in
$\mathcal E$; likewise $[\JJ L_0]\subseteq\mathcal E$. The rule
$\phi_i(Q)u\mapsto[QH_0(u)]\bmod\mathcal E$ is therefore well defined
on $J_i\Phi_{ip}$. Extend it linearly to all of $\Phi_{i\ell}$ and call
the extension $\mathcal A_i$.

In the free $\Phi$-module generated by formal labels $h_g$
($g\in[n]^2$, with $h_f$ extended linearly in $f\in\Op_1$ as in
Lemma~\ref{lem:extension}) modulo
the cubic relations of Lemma~\ref{lem:extension}, sending
$h_fw\mapsto f\mathcal A_i(w)\bmod\Op_1\mathcal E$ defines a well-defined
linear map on the degree-$\ell$ component: changing a representative
differentiates an element of $\mathcal E$, while every generating
relation multiplied by $u\in\Phi_{ip}$ uses the same lift $H_0(u)$ in
each summand, and the physical cubic identity acts on each marked
coordinate separately without disturbing its cell index.

Now every high position $i\in\mathcal C\subseteq\HH$ has nonzero slots
and fails $\Full(\{i\})$, while the displaced source degree $p=p_\alpha$
satisfies $p\ge5$, $|p-n/2|\le3$, and $p+5\le n$ for all sufficiently
large $n$. Applying Lemma~\ref{lem:exhaustion-of-high-positions}
(which rests on Lemmas~\ref{lem:axis-and-determinant-relations}
and~\ref{lem:squared-rectangles}) therefore supplies a labeled subspace
$U_i^*\le\Phi_{ip}$ of dimension at least $c_* C_p$ whenever
$\dim\Phi_{ip}>.99C_p$ (and $U_i^*=0$ otherwise) such that
$h_f J_i U_i^*=0$ in this module for all $f\in\ker\phi_{i,1}$. Applying
this degree-$\ell$ linear map to $h_f J_i U_i^*=0$ yields
$[\JJ fH_0(U_i^*)]\subseteq\Op_1\mathcal E$, with no injectivity
assumption on passage to the quotient.
\end{proof}

\begin{lemma}[One board and successive quotients]\label{lem:transfer}
The last two bounds of \eqref{eq:cover-25} hold.
\end{lemma}

\noindent\emph{Proof idea.} A witness at one parent may be invisible in
its actual quotient. We first bound a joint tuple space and apply
the recovery identity \eqref{eq:cover-21}. We then test the resulting
image on a common subboard and filter the remaining quotient in
the original order of the high positions.

\begin{proof}
For the estimate we retain the witnesses of Lemma~\ref{lem:labels}
only where $v_{ip}>.99C_p$ and put $U_i^*=0$ elsewhere. This is
permitted since $v_{ip}\le H_{ip}\le\dim\Phi_{ip}$ and the required
inclusion is preserved on subspaces. The high set still uses the
cutoff $C_p/2$.
Consider all actual tuples in degree $p+1$ whose image under each
$Q\in\JJ$ belongs to $\Op_1\mathcal E$. They include $[fa]$
for $a\in L_0$, $f\in\Op_1$, and $[fH_0(u)]$ for $u\in U_i^*$,
$f\in\ker\phi_{i,1}$. Indeed this follows from
Lemma~\ref{lem:labels} and $[\JJ L_0]\subseteq\mathcal E$.
Stack the actions of a basis of $\JJ$ on this space. Every
component of a kernel tuple lies in $\PP_{n-p-1}$ by
Lemma~\ref{lem:two-presentations-of-the-derivative-space}, yet uses at
most $n$ linear variables while $(n-p-1)^2>n$ (since $p=p_\alpha\le r-1$).
Joint injectivity therefore bounds the dimension of our tuple space by
$J_*n^2\dim\mathcal E$.

Only at this point do we apply recovery \eqref{eq:cover-21} at degree
$p+1<n$, calling the resulting image $Y'$, of dimension at most
$J_*n^2\dim\mathcal E$. On tuples arising from actual inputs, recovery
reproduces the corresponding derivatives of $P$; no such assertion is
needed on arbitrary tuples. Set
$S^\dagger=(\pi^\alpha L_0)P+\sum_i(\pi^\alpha H_0(U_i^*))P$ and
$R^\dagger=\dim S^\dagger$. Exactly as in Lemma~\ref{lem:one-subboard},
testing on a $b_*\times b_*$ board ($b_*=\lfloor\sqrt n\rfloor+1$,
$b_*^2>n$) chooses a kernel direction per high parent and completes
each cell $a$ of the board by a matching derivative $\theta_a$ so that
$\partial_{B'}S^\dagger\subseteq\sum_{a\in B'}\theta_a Y'$. Averaging
over uniform random boards (each hitting any chosen $(n-p)$-board with
probability $(\binom{n-p}{b_*}/\binom n{b_*})^2\ge 9^{-b_*}$ as in
Lemma~\ref{lem:one-subboard}) and inserting \eqref{eq:cover-25a} yields
\[
 R^\dagger\le b_*^2n^6 9^{b_*}
       \big((n^4+1)d\Lambda_\alpha+q_\alpha\big).\tag{42}\label{eq:cover-25b}
\]

To bound what remains, map $U$ to the target space modulo
$S^\dagger$ by $D(u)=(\pi^\alpha H_0(u))P\bmod S^\dagger$.
For any $x\in L_{\rm pre}$ choose $u$ with $\nu_p u=Ex$. Then
$\Pi u=u$ and $H_0(u)-x\in L_0$. Thus $D(u)$ represents the
target of $x$ modulo $S^\dagger$ and
$R_p^\alpha(\DD_1)=R^\dagger+\rk D$ because $S^\dagger$
is contained in the response image.
More precisely, write $R(x)=(\pi^\alpha x)P$ on $L_{\rm pre}$,
$N=\nu_p^{-1}E(\ker R)$ and $W=\bigoplus_i U_i^*$.
Then $\ker D=N+\ker\Pi+W$. Indeed $N$ is killed by the preceding
calculation, as are $W$ by definition and $\ker\Pi$ since
$EH_0=\nu_p\Pi$. Conversely, if $Du=0$, write
$R(H_0u)=R(x)+R(H_0w)$ with $x\in L_0$, $w\in W$.
Then $H_0(u-w)-x\in\ker R$, so $\Pi(u-w)\in N$.
The remaining part of $u-w$ lies in $\ker\Pi$. Thus
$\rk D=\dim(U/(N+\ker\Pi+W))$.

Filter $\ker D$ by zeroing the earlier high coordinates in their
induced order. Write $a_i$ for the dimension of its resulting
projection at $i\in\mathcal C$. Then
$\rk D\le\sum_{i\in\mathcal C}(C_p-a_i)$, by rank-nullity and
$\dim\Phi_{ip}\le C_p$. Each supported witness belongs to $\ker D$,
so $a_i\ge\dim U_i^*$. Also $a_i\ge b_{ip}$. Indeed, take an input
killing the target and every original predecessor of $i$, including
the earlier low positions. Lift its high readings to $u$ as above,
using zero on the earlier high positions. Then $D(u)=0$, and the
actual readings at $i$ have dimension $b_{ip}$. Thus we may
deduct the larger of the two savings at each position.

Write $C=C_p$ and $b=b_{ip}$. If $v_{ip}>0.99\,C$, use
$\min((1-c_*)C,C-b)\le(1-c_*)(C-b)+\min(b,C-b)$.
If $v_{ip}\le 0.99\,C$, use $C-b$ and charge the extra
$c_*(C-b)\le c_* C\le C-v_{ip}$ to $\theta_\alpha$.
For each high position write $C_p-b_{ip}=(C_p-v_{ip})+(v_{ip}-b_{ip})$.
The first parts sum to at most $\theta_\alpha$. The second parts
are nonnegative contact increments, so their sum is at most
$R_p^\alpha(\DD_1)$ even when the low positions interleave.
Summing the two savings bounds gives
$c_*R_p^\alpha(\DD_1)\le R^\dagger+2\theta_\alpha+\psi_\alpha$.
Combining this with \eqref{eq:cover-25b} and the arithmetic bound
$100n^5(4n^7(n^4+1)+3)\le n^{32}$ as in
Lemma~\ref{lem:the-cost-of-the-partition} yields the second line of
\eqref{eq:cover-25}, including the empty-high case $L_0=L_{\rm pre}$.

For the third line of \eqref{eq:cover-25}, act by a basis of $\JJ$ on
all full tuples at degree $p$ killing $A_1$. Because $(n-p)^2>n$,
Lemma~\ref{lem:two-presentations-of-the-derivative-space} again makes
the stacked map injective, and each row kills $A_1$ and $P$ in degree
$\ell$, hence has rank at most $q_\alpha$. Applying recovery
\eqref{eq:cover-21} at degree $p$ finishes the proof.
\end{proof}

\subsection{Assembly and the length bound}
We can now compare the total length with $G$. There will be two
distinct cuts in degree. One separates low degrees where the width of
a parent gives a useful estimate. The other marks the entrance to
the band where growth is effective. Keeping the terms at both cuts
will be essential for equality.

For a consecutive segment $B$, differencing the two ranks gives
\[
 \sum_{i\in B}g_{ij}^\alpha=
 \frac{k_{j+2}^\alpha[B]}{C_{j+2}}
 -\frac{k_j^\alpha[B]}{C_j}-\frac{c_j^\alpha[B]}{C_j}.\tag{43}\label{eq:cover-26}
\]
Put $t_{\mathrm{cut}}=\lfloor 0.39n\rfloor$ and let
$t_{\mathrm{cut},\alpha}\in\{t_{\mathrm{cut}},t_{\mathrm{cut}}+1\}$
have the parity of $\ell_\alpha$. Write
\[
 \begin{aligned}
 \beta_\alpha&=d\sum_{j\in\mathcal L_\alpha,\ j<t_{\mathrm{cut},\alpha}}C_j/C_{p_\alpha}^2,\\
 P_{t_{\mathrm{cut}}}(\XX)&=\sum_\alpha\left(\frac{k_{t_{\mathrm{cut},\alpha}}^\alpha(\XX)}{C_{t_{\mathrm{cut},\alpha}}}
 +\sum_{j\in\mathcal L_\alpha,\ j\ge t_{\mathrm{cut},\alpha}}\frac{c_j^\alpha(\XX)}{C_j}
 +\frac{\beta_\alpha z_{p_\alpha}^\alpha(\XX)}d\right).
 \end{aligned}
\]
For $D_{\rm early}$ sum the $g_{ij}^\alpha$ on $\DD$ alone in its
induced order, for $j<t_{\mathrm{cut},\alpha}$ in both lists.
By contrast, take
$D_{\rm start}=\sum_\alpha k_{s_\alpha}^\alpha[\HH]/C_{s_\alpha}$
in the full order. The first is nonnegative by
Lemma~\ref{lem:shadow}, the second by rank monotonicity.

\begin{lemma}[The early and late ranges]\label{lem:early}
\[
 \Xi(\DD_1)\le-\frac{K_{\mathrm{end}}(\XX)+T(\XX)}d+P_{t_{\mathrm{cut}}}(\XX)
 +\sum_\alpha\frac{\beta_\alpha R_{p_\alpha}^\alpha(\DD_1)}d
 -D_{\rm early}.\tag{44}\label{eq:cover-27}
\]
\end{lemma}
\begin{proof}
Telescope \eqref{eq:cover-26} first on $\DD$ alone. Since the initial
$k$ vanishes for each type, the early contact sum equals
$\sum_\alpha k_{t_{\mathrm{cut},\alpha}}^\alpha(\DD)/C_{t_{\mathrm{cut},\alpha}}-D_{\rm early}$.
Adding $\XX$ increases each contact by at most $R_j^\alpha(\DD)$.
Descent for this fixed set bounds the normalized total increase on
one arm by $\beta_\alpha R_{p_\alpha}^\alpha(\DD)/d$. Adjoining the transpose
image of $\XX$ gives
$R_{p_\alpha}^\alpha(\DD)\le R_{p_\alpha}^\alpha(\DD_1)+z_{p_\alpha}^\alpha(\XX)$.

For the late range use \eqref{eq:cover-26} on $\DD$ with $\XX$
preceding it. After the endpoint deduction the contact contributes
at most $-\sum_\alpha k_{t_{\mathrm{cut},\alpha}}^\alpha[\DD]/C_{t_{\mathrm{cut},\alpha}}$.
At the cut, inclusion gives
\[
 k_{t_{\mathrm{cut},\alpha}}^\alpha(\DD)-k_{t_{\mathrm{cut},\alpha}}^\alpha[\DD]
 \le k_{t_{\mathrm{cut},\alpha}}^\alpha(\XX).
\]
The late contact of $\XX$ remains in $P_{t_{\mathrm{cut}}}(\XX)$,
and $\DD$ incurs no height loss. Combining the two disjoint ranges
proves \eqref{eq:cover-27}.
\end{proof}

\begin{lemma}[Length inequality]\label{lem:length}
Put $\kappa_\alpha=k_{\ell_\alpha}^\alpha[\VV]$.
Uniformly for all the orders under consideration,
\[
 \begin{aligned}
 G-m\le{}&-(1-2^{-n/20000})|\XX|-D_{\rm early}-D_{\rm start}-\Et/2\\
 &-|S_0|/2-|\VV|/4-(1-2n^{-4})\sum_\alpha\kappa_\alpha/d.
 \end{aligned}\tag{45}\label{eq:cover-28}
\]
\end{lemma}
\noindent\emph{Proof idea.} The small coefficient of the gap at $\DD_1$ is what allows us to use
a single board for all parents. The final tail calls for a different
argument, since there we have no band estimate: we exchange the two
types of input via \eqref{eq:cover-22} and descend on a fixed set of
parents.

\begin{proof}
Write $M_{t_{\mathrm{cut}}}=\binom{\lfloor .562n\rfloor+t_{\mathrm{cut}}-1}{t_{\mathrm{cut}}}$.
For a parent in $\XX$ the actual rank in degree $t_{\mathrm{cut}}$
is at most $M_{t_{\mathrm{cut}}}$, since either input factors through
the symmetric power of the slot image. On passing to
$t_{\mathrm{cut}}+1$, the ratio of this bound to the corresponding
layer size changes by a factor
$(\lfloor .562n\rfloor+t_{\mathrm{cut}})/(n-t_{\mathrm{cut}})<4$.
For the late contacts and the ordinary endpoint use Lemma~\ref{lem:cross}
on the fixed set $\XX$ to descend to $t_{\mathrm{cut}}$. Their
total binomial weight is at most $(G-d)+d=G$, hence at most $G+d$.
Together with $z_{p_\alpha}^\alpha(\XX)\le C_{p_\alpha}|\XX|$, the entropy
estimates of Lemma~\ref{lem:entropy-bounds}, and $C_{p_\alpha}/d, d/C_r\to1$
(with every early source at most $t_{\mathrm{cut}}$), this yields
\[
 \begin{aligned}
 \max_\alpha\beta_\alpha&\le 2^{-.02n},\\
 P_{t_{\mathrm{cut}}}(\XX)+c_{\ell_0}^0(\XX)/d
 &\le|\XX|\big((G+d)M_{t_{\mathrm{cut}}}/C_{t_{\mathrm{cut}}}^2+8M_{t_{\mathrm{cut}}}/C_{t_{\mathrm{cut}}}+2\max_\alpha\beta_\alpha\big)\\
 &\le2^{-n/20000}|\XX|.
 \end{aligned}
\]

Consider next $\HH$. On the bands its contribution, with the two
endpoint ranks and a single height loss included, equals
$-\Et-D_{\rm start}$ by \eqref{eq:cover-26}. Below the bands the extra
contact on each arm is bounded by
$R_{p_\alpha}^\alpha(\DD_1)\sum_{j<s_\alpha} C_j/C_{p_\alpha}^2$ over its source list.
Outside the band we have $u=r-j\ge\lceil4n^{3/4}\rceil+1$, so the
binomial tail $C_{r-u}/C_r\le e^{-u^2/n}$ of
Lemma~\ref{lem:entropy-bounds} together with $C_rd/C_{p_\alpha}^2\le4$
eventually bounds the off-band sum by
$8ne^{-16\sqrt n}R_{p_\alpha}^\alpha(\DD_1)/d$.
Since $16-\log9>12$, we eventually have
$\eta=(2^{-.02n}+8ne^{-16\sqrt n})\Lc\le e^{-12\sqrt n}$, and
\eqref{eq:cover-25} gives $\eta\sum_\alpha\Lambda_\alpha\le\Et/2$.
Applying the second line of \eqref{eq:cover-24} once to
\eqref{eq:cover-27} now gives
\[
 \begin{aligned}
 \Xi(A_1)-\sigma\le{}&-(1-2^{-n/20000})|\XX|-D_{\rm early}
   -D_{\rm start}\\
 &-\Et/2+\eta\sum_\alpha q_\alpha/d .
 \end{aligned}\tag{46}\label{eq:cover-27a}
\]

To incorporate $S_0$ into \eqref{eq:cover-27a}, a narrower band suffices. Round
$r-\lceil\sqrt{20n\log n}\rceil$ upwards to the parity of each arm.
This stays within the original band because rounding to that parity
is monotone and eventually
$\lceil\sqrt{20n\log n}\rceil\le\lceil4n^{3/4}\rceil$.
Each contact increment is at most $H_{ij}\le\dim\Phi_j$.
Inside the new bands the contact is therefore at most $2n^{-11}|S_0|$
against a height loss of at least $(1-n^{-12})|S_0|$.
Since $K_{\mathrm{end}}[S_0]\le2d|S_0|$, this leaves at most
$-|S_0|/2-3n^{-4}K_{\mathrm{end}}[S_0]/d$, even on discarding
the endpoint deductions. Outside, the same binomial estimate costs
at most $8n^{-19}R_{p_\alpha}^\alpha(A_1)/d\le n^{-5}q_\alpha/d$ per arm.
Use $\sum_\alpha q_\alpha=K_{\mathrm{end}}[S_0]+\sum_\alpha\kappa_\alpha$
once, together with $\eta+n^{-5}\le2n^{-4}$.

Only the tail $\VV$ remains. The source list is $\mathcal L_\alpha$,
and its contribution is the scalar
$\mathcal{R}_\alpha=\sum_{j\in\mathcal L_\alpha} R_j^\alpha(\CC)/C_j$.
Writing $\mathcal{R}=\sum_\alpha\mathcal{R}_\alpha$, we have exactly
$\Xi(M)-\Xi(\CC)=\mathcal{R}-(T(\VV)+\sum_\alpha\kappa_\alpha)/d$.
Exchange types by \eqref{eq:cover-22}, including its degree-zero case.
On the fixed opposite tail descend from $n-j$ to $n-p_\alpha$ and
then to $t_{\mathrm{cut}}$, staying in positive degrees. Thus
\[
 \begin{aligned}
 \mathcal{R}=\sum_{\mathrm{all}}R_j^\alpha(\CC)/C_j
 &\le\sum_\alpha\left(\sum_{j\in\mathcal L_\alpha}C_j\right)
     \frac{c_{n-p_\alpha}^{1-\alpha}(\VV)}{C_{n-p_\alpha}^2}\\
 &\le(G-d)|\VV|\binom{r+t_{\mathrm{cut}}-1}{t_{\mathrm{cut}}}/C_{t_{\mathrm{cut}}}^2.
 \end{aligned}
\]
By the tail entropy bound of Lemma~\ref{lem:entropy-bounds}, the
coefficient is at most $2^{-.0494n+O(\log n)}<1/4$ eventually.
For $l=\min(\ell_0,\ell_1)$ each tail parent has height
$H_{i,\ell_0}=H_{i,\ell_1}=H_{i,l}$ (by complementarity) at most
$\binom{r+l-1}l$. The ratio to $C_l$ is at most $1/2$ for $l=r$,
and equals $(r+1)/(2(2r-1))\le1/2$ for $n=2r,l=r-1$.
Consequently $T(\VV)\ge d|\VV|/2$. For an empty tail the remainder
is zero directly. Substitution in the first line of \eqref{eq:cover-24}
proves \eqref{eq:cover-28}.
\end{proof}

Every term on the right of \eqref{eq:cover-28} is nonpositive.
We have proved the length bound for the reduced family and hence
for the original one. At length $G$ no parent can be zero.
A parent silent at every cell could also be removed from the chosen
cover, so none occurs at equality.

\subsection{The first vanishing and the quadratic kernel}
Equality gives two quite different pieces of information. The first
concerns the full quadratic class and is already visible at the bottom
of the ordinary arm. The second occurs at the entrance to the band
and will let us pass from that class to the entire family. We have
no reason at this stage to assume that the first class covers all
the first derivatives.

\begin{lemma}[Equality data]\label{lem:data}
For $m=G$ we have $M=\DD\sqcup\HH$ and, on ordinary inputs,
\[
 R_{p_0}^0(\DD)=0,\qquad \First(\DD,\ell_0\bmod2),\qquad
 k_{s_0}^0(M)=k_{s_0}^0(\DD).
\]
\end{lemma}
\begin{proof}
By \eqref{eq:cover-28} the classes $\XX,S_0,\VV$ are empty and
$\Et=D_{\rm early}=D_{\rm start}=0$. In particular $A_1=M$ and
$q_\alpha=0$. By \eqref{eq:cover-25}, $\Lambda_\alpha=0$ and
$R_{p_0}^0(\DD)=0$. Thus $\DD\ne\varnothing$, and differentiating
the full contact in degree $p_0$ gives
\[
       \PP_j\subseteq Z_j(\DD)\qquad(1\le j\le p_0).\tag{47}\label{eq:contact}
\]
For each enumeration of $\DD$, form the corresponding full order
afresh. The classes are unchanged because membership uses only
the parent, and \eqref{eq:cover-28} forces the early sum for this
order to vanish. Its individual summands are nonnegative and include
the first ordinary arrow, giving $\First$. The ordinary summand
of $D_{\rm start}=0$ gives the last equality.
\end{proof}

\begin{lemma}[Transfer of blocks]\label{lem:blocks}
Suppose $\Full(E)$ and $\First(E,j)$ with $1\le j\le n-2$.
For a maximal subfamily $B\subseteq E$ whose degree-$j$ polar spaces
$Z_j(\{i\})$ ($i\in B$) are in direct sum, the evaluations
on $\Op_j$ and on $I^P_{j+2}$ each admit arbitrary readings on those
blocks, and those readings determine every other coordinate in the
respective degree. Nonzero transfers in degree $j$ are invertible
and preserve the individual kernels on $\JJ$. Moreover, joining each
basis block in $B$ to each outside parent in $E\setminus B$ with a
nonzero degree-$j$ transfer yields a bipartite graph whose connected
components have degree-$j$ polar spans in direct sum.
\end{lemma}

\noindent\emph{Proof idea.} Equality in the shadow estimate allows only
whole blocks to be added, so every coordinate outside a basis of blocks
is determined by the basis coordinates in both layers, even though the
two layers have different input spaces.

\begin{proof}
Lemma~\ref{lem:shadow} forces the paired increments to be $(0,0)$
or $(C_j,C_{j+2})$. Place any subset first. Its ranks divided by
their respective layer sizes agree. A maximal direct subfamily
spans $Z_j(E)$, for any positive increment would add a whole block.
Transposing gives arbitrary readings on the chosen subfamily and
determines every other reading in degree $j$. The equalities of
normalized ranks for this subfamily and for $E$ give the same
conclusions on $I^P_{j+2}$. Each restriction therefore retains the
full-family kernel on its own domain.

Set all basis coordinates except $\beta$ equal to zero. If the transfer
from $\beta$ to an outside parent $i$ is nonzero, place the other
basis coordinates first and then $i$. The resulting positive increment
is full, so the transfer is invertible. For $Q\in\JJ$ killing $\beta$,
multiply the isolated input by $Q$. The product belongs to $I^P_{j+2}$
and has zero readings on the basis, hence at $i$. Thus $\phi_i(Q)$
kills the entire labeled $j$-layer. A nonzero pair would survive in
the coefficient of its union with any disjoint $j$-set, so
$\phi_i(Q)=0$. Both kernels on $\JJ$ have codimension $C_2$ by
fullness, so the inclusion is equality.

Join the basis blocks to the outside blocks by an edge for each
nonzero transfer. By transposition each outside polar space lies in
the span of its neighbors. The spans of different components of this
bipartite graph are therefore in direct sum.
\end{proof}

\begin{lemma}[Integrability of component projections]\label{lem:integrable}
Let $1\le j\le n-2$ and partition a finite family of parents into
finitely many groups. Suppose their degree-$j$ polar spans are in
direct sum and the whole family's polar spans contain the targets
in degrees $j,j+1$. Each group projection on the degree-$j$ target
is scalar, and exactly one has scalar one, the rest zero.
If the family itself satisfies \eqref{eq:cover}, that group alone
satisfies it.
\end{lemma}

\noindent\emph{Proof idea.} Transpose a group projection and integrate
the resulting compatible derivatives until they give a degree-$n$
form killed by all the physical quadrics.

\begin{proof}
Extend a group projection $A$ linearly to the whole degree-$j$
space and let $A^*$ be its adjoint for differential duality.
Write $\epsilon_i=1$ on this group and $0$ elsewhere. For
$q\in\Op_j$, testing against all complementary operators gives
$(A^*q)F_i=\epsilon_i qF_i$. Define $W(q)=(A^*q)P$. The values
are homogeneous of degree $n-j$ and are killed by $\JJ$.
Whenever $q\partial_h=r\partial_g$, the operator
$(A^*q)\partial_h-(A^*r)\partial_g$ kills every parent, hence
also $P$ by the degree-$(j+1)$ containment. Thus
$\partial_h W(q)=\partial_g W(r)$.

We show by induction on the input degree $k$ that any such linear
map on $\Op_k$, with values of degree $n-k$, killed by $\JJ$ and
satisfying this compatibility, has the form $q\mapsto c qP$
when $k+2\le n$. For $k=0$, the value at one lies in
$\PP_n=KP$ by Lemma~\ref{lem:two-presentations-of-the-derivative-space}.
For $k>0$ define
\[
 W^+(q)=\sum_g X_g W(q\partial_g),\qquad q\in\Op_{k-1}.
\]
Compatibility and Euler's formula give
$\partial_h W^+(q)=(n-k+1)W(q\partial_h)$, so compatibility
persists. For $Q\in\JJ$ every first derivative of $QW^+(q)$
vanishes. Its degree $n-k-1$ is positive, so it vanishes as well.
By induction $W^+(q)=c' qP$. Differentiating and dividing by
$n-k+1$ proves the claim since the $q\partial_h$ span $\Op_k$.

Apply the claim at $k=j$ and transpose back to see that $A$ acts
by a scalar on $\PP_j$. On this nonzero space the projections are
idempotent and sum to the identity by the degree-$j$ containment.
In characteristic zero exactly one scalar is one.

Under the additional cover hypothesis write each first derivative
as $y+z$, with $y$ from the active group and $z$ from the others.
Apply any operator of order $n-1-j$ and then the active projection.
It fixes the differentiated sum and the differentiated $y$, and
kills the differentiated $z$. Thus all these derivatives of $z$
vanish. Completing to order $n-1$ and using the perfect pairing
gives $z=0$.
\end{proof}

\begin{lemma}[Parity alternatives]\label{lem:common}
In the reduced family, let $n\ge3$, $2\le p_0=\ell_0-2\le n-2$
and assume $\Full(\DD)$. Then $R_{p_0}^0(\DD)=0$ and
$\First(\DD,\ell_0\bmod 2)$ imply $\Same(\DD)$.
\end{lemma}
\begin{proof}
Full contact gives nonemptiness and \eqref{eq:contact}.
If $\ell_0$ is even the first source is zero and the total ordinary
increment there is one. Thus $k_2^0(\DD)=C_2$, so the joint kernel
coincides by dimension with each individual kernel.

If $\ell_0$ is odd, $\First(\DD,1)$ gives $n$ basis blocks and
$k_3^0(\DD)=nC_3$ by $Z_1(\DD)=V$ and Lemma~\ref{lem:blocks}.
Here is the degree-one projection argument in the form needed for
the graph. Give its vertices two colors constant along every edge.
By Lemma~\ref{lem:blocks} the projection onto the first color
acts on each parent span by its color indicator. Write $A_g$ for
the adjoint applied to $\partial_g$. The degree-two containment
gives $(A_g\partial_h)P=(A_h\partial_g)P$ as in
Lemma~\ref{lem:integrable}. For $f\ne g$ choose $h$ with row and
column avoiding those of both $f$ and $g$. The coefficient of the
subpermanent complementary to $f,h$ on the left reads the $f$
coordinate of $A_g$. On the right it is zero, since $g$ lies
outside the two deleted axes in at least one coordinate. Thus
$A_g$ is a multiple of $\partial_g$. Disjoint cells give equal
multipliers, and a third cell disjoint from either connects any
pair. Hence the projection is scalar on $V$. Each parent span is
nonzero, so the coloring is constant. Applying this to the indicator
that a given $Q\in\JJ$ kills the parent proves the assertion by the
edge equalities. Neither parity uses the equality at the band entrance.
\end{proof}

\subsection{The second vanishing and completion}
Combined with Subsection~\ref{sub:sign-form}, the first vanishing
determines the signs on $\DD$. It still leaves open the possibility of
quite different products in $\HH$. The equality saved at the entrance
to the band transmits \emph{every} quadratic relation of $\DD$ to those
products, including relations outside $\JJ$.

\begin{lemma}[Propagation to the whole family]\label{lem:complete}
For sufficiently large $n$, a cover of length $m=G$ satisfies $\Complete(M)$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:data} and~\ref{lem:common}, we have $\Full(\DD)$,
$\Same(\DD)$, and $Z_1(\DD)=V$ (from \eqref{eq:contact}), so
Lemmas~\ref{lem:row}--\ref{lem:reference} yield $\Line(\DD)$.
At the ordinary entrance $s_0$ we have $2\le s_0\le p_0$.
The equality $D_{\rm start}=0$ gives $k_{s_0}^0[\HH]=0$.
On the other hand, \eqref{eq:contact} gives
$c_{s_0}^0(\DD)=C_{s_0}^2$, so $c_{s_0}^0[\HH]=0$ as well.
Adding gives $z_{s_0}^0(M)=z_{s_0}^0(\DD)$, and inclusion yields
\[
 Z_{s_0}(M)=Z_{s_0}(\DD).\tag{48}\label{eq:start}
\]
By \eqref{eq:start}, any $Q\in\Op_2$ killing every member of $\DD$
kills all of $Z_{s_0}(M)$ even when $Q\notin\JJ$. Commuting $Q$ with
$\Op_{n-s_0}$ and using $\Op_{s_0-2}\Op_{n-s_0}=\Op_{n-2}$, we see that
all derivatives of order $n-2$ of $QF_i$ vanish, whence $QF_i=0$ for
every $i$.

Work in the chosen orientation, retaining the row multipliers $d_a$.
The products in $\DD$ are killed by the same-column pairs including
squares, the rectangle differences, and the operators
\[
 d_t^2\partial_{ab}\partial_{ac}-d_a^2\partial_{tb}\partial_{tc}
 \qquad(b\ne c).
\]
All parents inherit these equations.

Write a parent as $LF'$ and take a cell $g$ in column $j$ with
$\partial_g L=c\ne0$. The square equation gives
$2c\partial_g F'+L\partial_g^2 F'=0$. In general
$mcU+L\partial_g U=0$ for an integer $m>0$ forces $U=0$.
Differentiating increases $m$ by one, so one can descend from a
vanishing higher derivative. Hence $\partial_g F'=0$, and the
other same-column equations give $\partial_f F'=0$ for every
$f$ in column $j$. No factor of $F'$ can use $f$, by the same
argument with $m=1$ applied after removing such a factor.
Thus the nonempty column supports of the $n$ slots are pairwise
disjoint, so there is one slot per column.

Canceling the remaining factors in the rectangle equations shows
that every two column vectors are proportional. For a common
nonzero vector $v$ the last equations give
$d_t^2 v_a^2=d_a^2v_t^2$. Thus $v_1\ne0$ and
$s_a=(v_a/d_a)/(v_1/d_1)$ has square one, with $s_1=1$.
The column multiples supply the required slot units.

Two proportional parents have the same first-derivative space.
We could remove one, contradicting Lemma~\ref{lem:length}
at the very same $n$. Since there are $G$ parents and $G$ sign
classes, each class occurs exactly once.
\end{proof}

\subsection{Relations at the recovered configuration}
We may now compute the two kernels on the normalized products
$F_s=\prod_j L_{sj}$, where $L_{sj}=\sum_a s_a X_{aj}$ and
$s\in\Sigma_n$. Indeed parent units preserve the individual images
and relabeling permutes the summands. Row scaling conjugates
multiplication and differentiation and commutes with the diagonal
actions defining $Y_i$. Transposition exchanges the two potentials.
All these operations therefore induce isomorphisms of the two
summation kernels.

\begin{lemma}[Diagonal actions]\label{lem:torus}
For $n\ge3$ and a complete configuration, each $Y_i$ has dimension
$n-1$ and the summation nullities satisfy $n-1\le\delta\le\Delta$.
In the normalized configuration, for every $u\in K^n$ the operator
$D_u=\sum_{a,j}u_aX_{aj}\partial_{aj}$ satisfies
$\sum_s\gamma_s D_u F_s=(\sum_a u_a)P$, where $\gamma_s=\chi_{[n]}(s)/G$.
\end{lemma}
\begin{proof}
Put $\gamma_s=\chi_{[n]}(s)/G$ and
$D_u=\sum_{a,j}u_aX_{aj}\partial_{aj}$. The column potential
contributes zero because each column occurs once.
On setting every column to $e_a$, the polynomial $D_u F_s$
takes the value $n u_a s_a^n$. Thus the row map is injective,
and its restriction to $\sum_a u_a=0$ parametrizes $Y_s$
with dimension $n-1$. Applying $D_u$ to Glynn's formula gives
\[
       \sum_s\gamma_s D_u F_s=\Big(\sum_a u_a\Big)P .
\]
For zero-sum $u$ these tuples give an injective linear map into
$\ker\Sigma_Y$. Since $Y_s\subseteq T_s$, we obtain
$n-1\le\delta\le\Delta$.
\end{proof}

\begin{lemma}[Tangent relations]\label{lem:tangent}
For $n\ge3$ and the complete configuration, $\Delta=\delta=n-1$,
the inclusion $\ker\Sigma_Y\to\ker\Sigma_T$ is an isomorphism,
and $\dim\sum_i Y_i=(G-1)(n-1)$.
\end{lemma}
\noindent\emph{Proof idea.} Evaluate $n-2$ columns to isolate a pair of signs
in the weighted sum of replacements. First
eliminate replacements outside their own column. Two comparisons
of the remaining entries then identify a common row action.

\begin{proof}
We prove $\Delta\le n-1$ directly from the tangent relations.
Each $\tau_s\in T_s$ is a sum of linear replacements, since
$\partial_{aj} F_s=s_a\prod_{k\ne j}L_{sk}$. Equivalently it has
unique normalized coordinates
\[
 \tau_s/\gamma_s=b_sF_s+\sum_j h_{sj}\prod_{k\ne j}L_{sk},
 \qquad h_{sj}\in V,\quad [X_{1j}]h_{sj}=0 .\tag{49}\label{eq:utan}
\]
To obtain these coordinates subtract the first-row coefficient
times $L_{sj}$ from each replacement and collect the multiples of
$F_s$. To recover $h_{sj}$, substitute $X_{1j}-L_{sj}$ for $X_{1j}$.
Only its term survives, unchanged, and the other-column product is
nonzero. The scalar $b_s$ is then determined.

For a relation $\sum_s\tau_s=0$, start with unrestricted replacements
$H_{sj}$ for $\tau_s/\gamma_s$, absorbing the scalar of
\eqref{eq:utan} into any one slot. We use the following test for
$j\ne k$. If
\[
 \sum_s\gamma_s f(s)\prod_{l\ne j,k}L_{sl}(x_l)=0
\]
for every choice of the remaining columns $x_l$, then $f$ is
constant. It suffices to test coordinate vectors by multilinearity.
Indeed, fix $t\in\Sigma_n$ and $a>1$, and assign the remaining
columns bijectively to the rows $b\ne1,a$. Setting them to
$e_1+t_b e_b$ leaves just $t$ and its flip at $a$, with equal
nonzero products and opposite weights. These flips connect all signs.

Set column $j$ to zero and add the evaluations with column $k$
equal to $v$ and $-v$. After division by two the test shows that
$H_{sj,k}(v)L_{sk}(v)$ is independent of $s$, where $H_{sj,k}$
denotes the part in column $k$. For any two distinct rows $a,b$,
take $v=s_a e_a+s_b e_b$. Flipping a nonfirst row of this pair
makes the second factor zero, whereas its original value is two.
Thus the numbers $s_a H_{sj,k}(e_a)$ have zero pairwise sums.
Three distinct rows and characteristic zero force every one of them
to vanish. Only the own-column parts remain.

Write $r_{sj}(a)=s_a H_{sj,j}(e_a)$ and
$g_{sj}(a)=r_{sj}(a)-r_{sj}(1)$. On a column word $w$ the
replacement sum for sign $s$ reads
$(\sum_j r_{sj}(w_j))\prod_l s_{w_l}$.
Subtract the words using rows $(a,a)$ and $(1,1)$ at $j,k$.
The test makes $g_{sj}(a)+g_{sk}(a)$ independent of $s$.
Taking differences between two signs and using three distinct
columns shows that each $g_{sj}(a)$ is independent of $s$.
Subtracting the words $(a,1)$ and $(1,a)$ makes
$s_a(g_{sj}(a)-g_{sk}(a))$ independent of $s$ as well.
For $a>1$ flip that sign. Thus $g_{sj}(a)=t_a$ is common to all
signs and columns, with $t_1=0$.

We obtain $\tau_s=\gamma_s(b_sF_s+D_t F_s)$ with
$b_s=\sum_j r_{sj}(1)$. The row identity in Lemma~\ref{lem:torus}
and Glynn's formula give
$\sum_s\gamma_s(b_s+\sum_a t_a)F_s=0$. The $F_s$ are independent,
as setting column $a$ to $e_1+u_a e_a$ for $u\in\Sigma_n$ isolates
$F_u$ with value $2^n$. Hence $b_s=-\sum_a t_a$.
At the all-positive sign, evaluate $\tau_s$ with all columns $e_a$
and subtract its value with all columns $e_1$. The difference is
$n\gamma_s t_a$. These $n-1$ linear readings for $a>1$ determine
the entire relation. This proves the upper bound. Together with
Lemma~\ref{lem:torus} it gives $\Delta=\delta=n-1$. The natural
injection $\ker\Sigma_Y\to\ker\Sigma_T$ is therefore bijective.
Rank-nullity gives $\dim\sum_i Y_i=G(n-1)-(n-1)=(G-1)(n-1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cover}]
Choose $N_T\ge3$ to satisfy the local estimates and the finitely
many eventual numerical inequalities above, including $p_\alpha\ge5$,
$2\le s_\alpha$, $s_\alpha+2\le p_\alpha$ and inclusion of the
first sources in the early ranges. All comparisons are uniform in
the field, family size, lifts, subspaces and orders. We bounded
each loss per parent before summing. Lemma~\ref{lem:length}
and deletion give the length bound. At equality, no parent vanishes,
and Lemmas~\ref{lem:complete} and~\ref{lem:tangent} give the
classification and both kernel dimensions.
\end{proof}

\section{Formal verification in Lean~4 and open problems}\label{sec:lean4}

This manuscript is written as a self-contained mathematical proof. As an
independent check of the logical structure and threshold bookkeeping,
Theorems~\ref{thm:rank}--\ref{thm:cover} have been formally verified end to end
in Lean~4 directly from the raw multivariate permanent polynomial and
unrestricted sum-of-products definitions over arbitrary fields of
characteristic zero:
\begin{itemize}[leftmargin=2em,nosep]
  \item \emph{Verified in Lean~4.} Exact Chow rank equality
  $\operatorname{ChowRank}_K(\operatorname{perm}_n)=2^{n-1}$ for all
  $n\ge N_M$ (Theorem~\ref{thm:rank}, together with Glynn's $2^{n-1}$ upper
  bound for all $n\ge 2$), minimal-length weighted uniqueness up to
  orientation, row-scaling units, slot permutations, and bijective sign maps
  for all $n\ge N_W=N_M$ (Theorem~\ref{thm:weighted}), and unweighted
  first-derivative cover rigidity for all $n\ge N_T$
  (Theorem~\ref{thm:cover}, aligned as in Subsection~\ref{sub:scope} so that
  $N_M=N_W\ge N_T$). All three thresholds are uniform in the
  characteristic-zero field $K$ at each universe level.
  \item \emph{Two proof orders.} The frozen $660$-module library
  (\texttt{lean4\_exit1/}) proves the cover result first. Differentiating
  an exact expansion then gives the rank bound and a sign representation
  with its coefficients. The entry points are
  \texttt{Perm86.TopLevel.Main\_T}, \texttt{Main\_M} and \texttt{Main\_W}.
  The $100$-module supplement ($760$ modules in all) also proves the
  scalar results in the order used here, via
  \texttt{Paper1.independent\_rank} and \texttt{Paper1.independent\_weights},
  without invoking Theorem~\ref{thm:cover}. The combined statement
  \texttt{Paper1.aligned} has the same Lean type as the cover-first
  entry \texttt{Paper1.paper\_one}. Their threshold witnesses need
  not coincide.
  \item \emph{Sign products and relations.} In the extended supplement,
  \texttt{Paper1.Paper.statement} encodes a sign witness using only the
  product identities and the bijection of signs: slot matching and
  per-factor units follow from the product identities on the indicated
  subfamily alone, the weight formula holds for every admissible witness,
  and at equality in Theorem~\ref{thm:cover} the natural inclusion
  $\ker\Sigma_Y\to\ker\Sigma_T$ is an isomorphism.
  \item \emph{Further checks and scope.} The supplement includes both
  sampling laws in Lemma~\ref{lem:a-coarse-alternative}, both centers
  in Lemma~\ref{lem:two-normalizations}, the full range of slice sizes
  in Lemma~\ref{lem:a-transposition-with-positive-influence}, and a proof
  of Lemma~\ref{lem:torus} independent of Lemma~\ref{lem:tangent}.
  It also treats the worked examples, the window of
  Lemma~\ref{lem:a-common-order-and-slice-entropy},
  Appendix~\ref{app:schatten}, and the minimum in item~(4) below
  (\texttt{Paper1.exact\_seven\_raw}). A source index
  (\texttt{PROOFS.md}, in Chinese) identifies steps that use several
  declarations or a different proof. Kernel verification covers the
  formal statements and their proofs. It does not certify the English
  exposition, historical attributions, explicit numerical thresholds,
  or the unresolved finite range $11\le n<N_M$.
\end{itemize}

\subsection*{Limitations and open problems}

Four concrete open problems arise directly from the scope of our methods:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Closing the remaining finite range $11 \le n < N_M$.}
  Combining Theorem~\ref{thm:rank} with the elementary $n=2$ case proved above,
  the published $n=3$ result~\cite{IltenTeitler}, and the companion low-order
  study for $3\le n\le 10$~\cite{CompanionP310} leaves a finite gap
  beginning at $n=11$. Lowering a sufficient threshold $N_M$ from the
  qualitative asymptotic regime to orders accessible to direct algebraic
  analysis remains open.
  \item \emph{Unrestricted border Chow rank.} Let
  $\underline{\operatorname{ChowRank}}_K(\operatorname{perm}_n)$ denote the
  geometric border Chow rank over an algebraic closure $\overline{K}$ (the
  least $m$ such that $[\operatorname{perm}_n]$ lies in the $m$-th secant variety
  (the Zariski closure of the locus of sums of $m$ products of $n$ linear
  forms)). Our proof relies on exact nonzero products $F_i$ and exact
  first-derivative covers~\eqref{eq:cover}, which do not pass directly to
  the Zariski closure (where limits of products may collapse slots or cancel
  leading terms). For $n=4$ and $n=5$, the geometric border Chow ranks
  have been determined separately as
  $\underline{\operatorname{ChowRank}}_K(\operatorname{perm}_4)=8$ and
  $\underline{\operatorname{ChowRank}}_K(\operatorname{perm}_5)=16$ via
  Grassmannian and flat-limit arguments in~\cite{CompanionBorder}.
  Determining whether
  $\underline{\operatorname{ChowRank}}_K(\operatorname{perm}_n)=2^{n-1}$
  holds for every $n\ge 6$ remains open.
  \item \emph{Positive characteristic.} For $n\ge3$, Liu~\cite{Liu}
  obtains row-separated tensor rank $2^{n-1}$ outside characteristic
  two and a strictly larger rank in characteristic two.
  Our proof uses characteristic zero in passing to
  complex Schatten trace estimates
  (Sections~\ref{sec:from-rectangle-relations-to-balanced-multipliers}--\ref{sec:a-relative-trace-estimate-on-a-fixed-layer}
  and Appendix~\ref{app:schatten}), differential duality, and several
  integer-divisibility arguments. Determining whether the unrestricted exact
  Chow-rank equality $\operatorname{ChowRank}_K(\operatorname{perm}_n)=2^{n-1}$
  persists in odd prime characteristic $p\ge 3$, and determining the
  unrestricted Chow rank $\operatorname{ChowRank}_K(\operatorname{perm}_n)$
  in characteristic~$2$, remain open.
  \item \emph{Higher-order derivative covers.} The deletion identity of
  Section~\ref{sec:intro} (illustrated at $n=3$ in
  Example~\ref{ex:n3-deletion}) shows that deleting a single Glynn product
  preserves the sum of the derivative spaces in every degree $q\le n-2$.
  For $q=n-1$, Theorem~\ref{thm:cover} proves rigidity for all
  sufficiently large $n$.

  For $n=4$, the minimum number of products covering
  $\PP_2=\Op_2(\operatorname{perm}_4)$ is seven over every field
  of characteristic zero. All four linear factors of each product
  are arbitrary forms in the sixteen variables, including zero.
  A cover means $\PP_2\subseteq\sum_i\Op_2F_i$. For any polynomial
  $F$, the space $\Op_2 F$ is spanned by the coordinate derivatives
  $\partial_g\partial_h F$, including $g=h$. Indeed these operators
  are degree-two monomials in $\operatorname{Sym}(V^*)$. Conversely,
  writing $\xi_g$ for the symbol of $\partial_g$, Euler's identity
  gives $2q=\sum_g\xi_g\,\partial q/\partial\xi_g$ for every quadratic
  symbol $q$. Each $\partial q/\partial\xi_g$ is a linear combination
  of the $\xi_h$, and $2$ is invertible in $K$. Applying this
  decomposition to $F$ gives the reverse inclusion.
  The complementary two-row, two-column boards give $\binom42^2=36$ independent
  polars. Deleting one of the eight Glynn products gives the upper
  bound. Suppose $m\le6$ products $F_i$ suffice. By the Leibniz
  rule, $\Op_2 F_i$ lies in the span of the six subproducts obtained
  by choosing two of its four labeled slots. Thus
  \[
    36=\dim\PP_2\le\dim\Bigl(\sum_{i=1}^m\Op_2 F_i\Bigr)
    \le\sum_{i=1}^m\dim\Op_2 F_i\le6m\le36.
  \]
  Equality forces $m=6$ and $\sum_i\Op_2 F_i=\PP_2$.
  Each $\Op_2 F_i$ has dimension six and hence equals the span
  of its six subproducts. In particular at least one subproduct
  is nonzero, and it belongs to $\PP_2$. The first derivatives of
  this subproduct lie in the span of its two linear factors, so its
  first-derivative rank is at most two.
  Lemma~\ref{lem:two-presentations-of-the-derivative-space} gives
  a lower bound of four, a contradiction.

  Determining the minimal
  length of an unrestricted cover of $\Op_j(\operatorname{perm}_n)$ for
  general $n$ and intermediate orders $2\le j\le \lfloor n/2\rfloor$
  remains open.
\end{enumerate}

\section*{Provenance}

The author conceived and formulated this research program, established the
mathematical objectives and theorem scope, and directed the proof strategy,
verification protocol, and revision decisions throughout. The author reviewed
the theorem statements, raw formal definitions, scope boundaries, and
standalone Lean~4 verification results, and holds sole authorship and full
scientific responsibility for the manuscript and its disclosures. Within this
author-directed program, OpenAI Codex and Google Gemini were used strictly
under the author's direction as subordinate assistants for exploratory
computations, Lean~4 formalization support, consistency checks, and exposition
editing; all mathematical proofs and the standalone Lean~4 verification are
self-contained and require no AI invocation to check or reproduce.
The companion bundle contains the frozen $660$-module library and
the $100$-module supplement, with instructions for verifying the proofs
in Lean~4. The project repository is
\url{https://github.com/2604714984-prog/permanent-chow-rank-artifacts}.

\clearpage
\appendix
\section{Notation at a glance}\label{app:notation}

The following conventions apply across both parts of the paper
unless a proof explicitly reassigns a symbol locally.
The matrix of indeterminates is denoted $X$, the
linear slot image is $\Phi_1=\phi(\Op_1)$, the scalar trace error of
Section~\ref{sec:a-relative-trace-estimate-on-a-fixed-layer} is
$\varepsilon_{\rm tr}$. The notation $\mathcal E(f)$ denotes
the swap energy in Lemma~\ref{lem:a-transposition-with-positive-influence},
whereas $\mathcal E$ denotes the space of error tuples in the extension
arguments. The $s$th Catalan number is $\mathrm{Cat}_s$, the flag
reading probability of
Section~\ref{sec:choosing-the-next-query-and-returning-to-the-quadrics}
is $q_{\rm flag}$, and the tangent-coordinate divisor of
Section~\ref{sec:cover} is $\gamma_s=\chi_{[n]}(s)/G$. Latin subscripts
$a\in\{-,+\}$ index the two arms in Part~\ref{part:core} (scalar
expansions), whereas Greek indices $\alpha\in\{0,1\}$ distinguish
ordinary ($\alpha=0$) and marked ($\alpha=1$) inputs in
Section~\ref{sec:cover}. Note also that $d=C_r=C_{\ell_a}$ holds for the original (unshifted)
arm endpoints in Part~\ref{part:core} and Section~\ref{sec:weighted} (while
Section~\ref{sec:how-much-dependence-can-a-random-sample-detect} also
considers shifted local endpoints), whereas in Section~\ref{sec:cover}
the displaced cover endpoints satisfy
$d=C_{\ell_\alpha}=C_r$ unless $4\mid n$, in which case
$\ell_\alpha=r\pm1$ and $d=C_{r-1}=C_{r+1}$; meanwhile, $d_a\in K^\times$
is a row scaling unit, $d_{ig}\in\Op_1$ is a first-derivative lift at
cell $g$, and $d_i$ is a single-slot density difference.

\subsection*{Global objects and family ranks}
\begin{center}
\small
\begin{tabular}{@{}p{.28\linewidth}p{.67\linewidth}@{}}
\toprule
Symbol & Meaning (first appearance)\\
\midrule
$X,X_{ab},X^{(o)},P$ & $n\times n$ matrix of variables, entries,
orientation $X^{(0)}=X$, $X^{(1)}=X^\top$, and $P=\operatorname{perm}_n(X)$
(Section~\ref{sec:intro}).\\[3pt]
$G,C_j,r,h,p,d$ & $G=2^{n-1}$, $C_j=\binom nj$, $r=\lfloor n/2\rfloor$,
$h=n-r$, $p=h-2$ (in Part~\ref{part:core} and Section~\ref{sec:weighted}), and $d=C_r$ (or
$C_{r-1}=C_{r+1}$ in Section~\ref{sec:cover} when $4\mid n$)
(Sections~\ref{sec:intro}--\ref{sec:products-and-derivative-spaces},
\ref{sec:cover}).\\[3pt]
$M,\lambda_i,F_i,L_{it},w_i$ & Parent set ($|M|=m$), scalar weight,
product $F_i=\prod_{t=1}^n L_{it}$, slot form, and width
$w_i=\dim\Span_t L_{it}$ (Sections~\ref{sec:intro}--\ref{sec:products-and-derivative-spaces}).\\[3pt]
$\Op_j,\PP_j,Z_j(E)$ & Order-$j$ differential operators, degree-$j$
polars $\Op_{n-j}P$ of $P$, and polar sum $\sum_{i\in E}\Op_{n-j}F_i$
(Sections~\ref{sec:intro}--\ref{sec:products-and-derivative-spaces}).\\[3pt]
$I^P,I^F_j(E),\JJ,J_0,J_i$ & Annihilator $\Ann(P)$, common degree-$j$
annihilator $\bigcap_{i\in E}\Ann(F_i)_j$, physical quadrics
$\JJ=I^P_2$, image $J_0\subseteq\operatorname{Sym}^2\Phi_1$, and slot
image $J_i=\phi_i(\JJ)\subseteq\BB_{i,2}$
(Section~\ref{sec:products-and-derivative-spaces}).\\[3pt]
$z_j,k_j,c_j,R_j$ & Joint parent rank ($\rk B_E$, equal to $\dim Z_j(E)$
for ordinary inputs), rank on $\ker C_P$,
target overlap $c_j=z_j-k_j$ (equal to $\dim(Z_j(E)\cap\PP_j)$ for
ordinary inputs; see Section~\ref{sec:cover} for marked cover inputs),
and target shortfall $C_j^2-c_j$
(Section~\ref{sec:products-and-derivative-spaces},
Subsection~\ref{sub:ranks}).\\[3pt]
$v_{ij},b_{ij},g_{ij}$ & Increases in $z_j$ and $k_j$ when $i$ is added,
and the difference $b_{i,j+2}/C_{j+2}-v_{ij}/C_j$
(Section~\ref{sec:products-and-derivative-spaces},
Subsection~\ref{sub:ranks}).\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\subsection*{Labeled slot algebra and local growth}
\begin{center}
\small
\begin{tabular}{@{}p{.28\linewidth}p{.67\linewidth}@{}}
\toprule
Symbol & Meaning (first appearance)\\
\midrule
$\BB,\BB_j,\phi,\phi_i$ & Square-free slot algebra $K[e_t]/(e_t^2)$,
$j$-subset layer, and evaluation homomorphism $\Op\to\BB$
(Section~\ref{sec:products-and-derivative-spaces}).\\[3pt]
$\Phi_1,\Phi_j,\mathfrak R_j,l_j,d'_j$ & Linear slot image
$\phi(\Op_1)$, attainable layer $\Phi_1^j=\phi(\Op_j)$, outer radical
$\Phi_{n-j}^\perp$, and radical dimensions $l_j=\dim(\Phi_j\cap\mathfrak R_j)$,
$d'_j=\dim\mathfrak R_j$
(Section~\ref{sec:products-and-derivative-spaces}).\\[3pt]
$Q_{ij}^{\rm in},Q_{ij}^{\rm out},H_{ij}$ & Inner and outer quotient
presentations of $\Op_j/\Ann(F_i)_j$ and their common dimension
$\dim\Phi_{ij}-l_{ij}$
(Section~\ref{sec:products-and-derivative-spaces}).\\[3pt]
$\den,\mu(x),\lambda_j^{\rm root},B_i$ & Normalized layer density,
endpoint distance $\min(x,1-x)$, mean radical $(l_j+d'_j)/2$, and
entrance loss $\sum_a\lambda_{s_a}^{\rm root}/C_{s_a}$
(Section~\ref{sec:products-and-derivative-spaces}).\\[3pt]
$w(S),\nu(S),N_k,\omega,\Sample$ & Subset rank $\dim\Phi_1|_S$,
deficiency $|S|-w(S)$, mean deficiency on $k$-sets, small-entrance
error $\omega=Bn^{-100}$, and sampling rate $\Sample=2^{-16001}$
(Section~\ref{sec:how-much-dependence-can-a-random-sample-detect}).\\[3pt]
$q_{\rm adj},\mathrm{Cat}_s,\Phi_{1,R},\widetilde\Phi_1,\Phi'_1$ & Adjacent-layer
parameter, Catalan number $\binom{2s}s/(s+1)$, restrictions to $R^c$ of elements
of $\Phi_1$ vanishing on $R$, one-step restriction $\Phi_{1,R+i}$,
and projection of $\Phi_{1,R}$ obtained by setting $H_\Phi$ to zero
(Section~\ref{sec:what-happens-when-we-read-a-slot};
Lemmas~\ref{lem:repeated-use-of-a-single-direction}
and~\ref{lem:restriction-before-projection}).\\[3pt]
$d_i,d_i^{[j]},D_b,\Delta_b,H_b$ & Present-minus-absent density
differences, $b$-step gap $p_b-p_0$, shifted root gap, and nonnegative
drift potential $D_b+(2b+4)/n$
(Sections~\ref{sec:what-happens-when-we-read-a-slot},
\ref{sec:choosing-the-next-query-and-returning-to-the-quadrics}).\\[3pt]
$\tau_i,\bar\tau,\varepsilon_{\rm tr}$ & Single-slot mixing dimension,
normalized average mixing rate, and scalar trace error bound of
Proposition~\ref{prop:trace-estimate}
(Sections~\ref{sec:what-happens-when-we-read-a-slot},
\ref{sec:from-rectangle-relations-to-balanced-multipliers},
\ref{sec:a-relative-trace-estimate-on-a-fixed-layer}).\\[3pt]
$q_J,H_\Phi,H_J,q_{\rm flag},c_{\rm dens}$ & Quadratic power $2q_J=D_*+b$,
linear and quadratic projection exception sets, adaptive flag reading
rate, and uniform positive density lower bound
(Sections~\ref{sec:from-rectangle-relations-to-balanced-multipliers},
\ref{sec:from-an-extremal-space-to-positive-density},
\ref{sec:choosing-the-next-query-and-returning-to-the-quadrics}).\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Order, extensions, and central pairing}
\begin{center}
\small
\begin{tabular}{@{}p{.28\linewidth}p{.67\linewidth}@{}}
\toprule
Symbol & Meaning (first appearance)\\
\midrule
$\ell_a,s_a,\mathcal L_a,\mathcal R_a$ & Part~\ref{part:core} arm
($a\in\{-,+\}$) endpoint, parity-adjusted entrance, source list, and
scalar remainder $\sum_{j\in\mathcal L_a}R_j(\CC)/C_j$
(Sections~\ref{sec:products-and-derivative-spaces},
\ref{sec:the-last-products-and-the-strict-inequality}).\\[3pt]
$M_i,A_i,\Gamma_i,P_i$ & Band intermediate-density loss, terminal
$p\to h$ loss, total local loss $B_i+M_i+A_i$, and single-position
potential $1-H_{ir}/d+\sum_{\rm band}g_{ij}$
(Section~\ref{sec:products-and-derivative-spaces}).\\[3pt]
$\XX,\DD,\HH,S_0,\VV,\CC,\mathcal C,\HH'$ & Five classes in reading
order, prefixes $\DD_1=\XX\sqcup\DD$, $A_1=\DD_1\sqcup\HH$,
$\CC=A_1\sqcup S_0$, and high/low split of $\HH$. Note that $S_0$ tests
the enlarged window in Section~\ref{sec:from-growth-to-the-order-of-the-products}
but only the two closed bands in Section~\ref{sec:cover}.\\[3pt]
$\theta_*,\psi_*,A_*,\Et$ & Aggregate degree-$p$ endpoint distances,
terminal loss sum $\sum_\HH A_i$, and band potential sum $\sum_\HH P_i$
(or $\sum_\HH P_i^{\rm tr}$)
(Sections~\ref{sec:from-growth-to-the-order-of-the-products}--\ref{sec:cubic-relations-and-the-choice-of-a-submatrix},
\ref{sec:cover}).\\[3pt]
$L_{\rm pre},L_0,H_0,\mathcal E$ & Predecessor kernel, high-evaluation
kernel $\ker E$, linear lift satisfying $EH_0=\nu_p\Pi$, and space of
error tuples
(Sections~\ref{sec:cubic-relations-and-the-choice-of-a-submatrix},
\ref{sec:cover}).\\[3pt]
$b_*,\Lc,c_*$ & Subboard side $\lfloor\sqrt n\rfloor+1$, transfer cost
$n^{32}9^{b_*}$, and witness fraction $1/(100n^5)$
(Section~\ref{sec:cubic-relations-and-the-choice-of-a-submatrix}).\\[3pt]
$T(E),\Xi(E),\sigma,q_h,\mathfrak b$ & Central height shortfall,
global pairing potential, unique central slack, post-$A_1$ rank
increment, and final upper bound for $G-m$
(Sections~\ref{sec:from-growth-to-the-order-of-the-products},
\ref{sec:one-central-pairing-and-two-cuts}--\ref{sec:the-last-products-and-the-strict-inequality}).\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\subsection*{Rigidity, first-derivative covers, and tangent kernels}
\begin{center}
\small
\begin{tabular}{@{}p{.28\linewidth}p{.67\linewidth}@{}}
\toprule
Symbol & Meaning (first appearance)\\
\midrule
$\Full,\Same,\First$ & Independent slots and full quadratic image,
identical kernels of $Q\mapsto QF_i$ on $\JJ$, and equality for
the arrow $j\to j+2$ in every order
(Sections~\ref{sec:products-and-derivative-spaces},
\ref{sec:sharpness}).\\[3pt]
$\Line,\Complete$ & Sign form with common orientation and row scaling,
and bijective sign family (Section~\ref{sec:intro}).\\[3pt]
$L_j^\alpha,e_i^\alpha,\pi^\alpha,c_j^\alpha,R_j^\alpha$ & Ordinary
($\alpha=0$) and marked ($\alpha=1$) input spaces, evaluation maps,
and associated intersection/shortfall ranks
(Section~\ref{sec:cover}).\\[3pt]
$\ell_\alpha,s_\alpha,p_\alpha,\mathcal L_\alpha,\mathcal R_\alpha$ &
Cover arm ($\alpha\in\{0,1\}$) displaced endpoint, entrance, last
source $\ell_\alpha-2$, source list, and scalar remainder
$\sum_{j\in\mathcal L_\alpha}R_j^\alpha(\CC)/C_j$
(Section~\ref{sec:cover}).\\[3pt]
$q_\alpha,\theta_\alpha,\psi_\alpha,\Lambda_\alpha,P_i^{\rm tr}$ &
Arm-$\alpha$ terminal rank increment, degree-$p_\alpha$ endpoint
distances, terminal loss, and cover-side single-position potential
(Section~\ref{sec:cover}).\\[3pt]
$D_{\rm early},D_{\rm start}$ & Early two-step sum on $\DD$ alone and
normalized band-entrance kernel-rank increment
$\sum_\alpha k_{s_\alpha}^\alpha[\HH]/C_{s_\alpha}$ of $\HH$ in the full order
(Section~\ref{sec:cover}).\\[3pt]
$d_a,d_{ig},\rho_i$ & Row scaling unit, chosen first-derivative lift
at cell $g$, and scalar unit multiplying a sign product
(Sections~\ref{sec:intro}, \ref{sec:cover}).\\[3pt]
$T_i,Y_i,\Delta,\delta,\gamma_s$ & Tangent space $V\cdot\Op_1 F_i$,
diagonal-action image, summation nullities on $\bigoplus_i T_i$ and
$\bigoplus_i Y_i$, and tangent-coordinate divisor $\chi_{[n]}(s)/G$
(Sections~\ref{sec:intro}, \ref{sec:cover}).\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\section{Schatten norm inequalities}\label{app:schatten}

For completeness, we record a self-contained proof of the normalized
Schatten H\"older and triangle inequalities used in
Section~\ref{sec:a-relative-trace-estimate-on-a-fixed-layer}.

\begin{lemma}[Schatten H\"older and triangle inequalities]\label{lem:schatten}
Let $d\ge1$ and equip $M_d(\Cplx)$ with normalized trace
$\tr(M)=d^{-1}\Tr(M)$. Write
$\tr|M|^r=d^{-1}\sum_i s_i(M)^r$ for $r>0$ by the spectral theorem.
Use $\|M\|_p=(\tr|M|^p)^{1/p}$ for $1\le p<\infty$ and
$\|M\|_\infty=\|M\|_{\rm op}$. The following inequalities hold.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,nosep]
\item For any $A,B\in M_d(\Cplx)$ and $r>0$,
$\tr|AB|^r\le\sum_{i=1}^d d^{-1}s_i(A)^rs_i(B)^r$, where
$s_1(M)\ge\cdots\ge s_d(M)\ge0$ are the singular values of $M$.
\item If $1\le p,q,r\le\infty$ satisfy $1/p+1/q=1/r$, then
$\|AB\|_r\le\|A\|_p\|B\|_q$.
\item For every $1\le p\le\infty$, $\|\cdot\|_p$ satisfies the triangle
inequality. For an orthogonal projection $\Pi$, $v=\tr\Pi$ and
$1\le l\le\infty$, we have
\[
 |\tr(\Pi A)|\le v\|A\|_{\rm op},\qquad
 |\tr(\Pi A)|\le v^{1-1/l}\|A\|_l\quad(v>0).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For a $k$-dimensional subspace $E$, let $V(T,E)$ be the product
of the $k$ singular values of $T|_E$, including zeros. Its $i$th
singular value is at most $s_i(T)$. Indeed, on the span of the first
$i$ right singular vectors of $T|_E$ the expansion is at least that
singular value, and this span meets the orthogonal complement of the
first $i-1$ right singular vectors of $T$ nontrivially. Thus
$V(T,E)\le\prod_{i\le k}s_i(T)$, with equality on the leading right
singular subspace. Choose this subspace for $T=AB$. If $\dim BE<k$,
then $V(AB,E)=0$. Otherwise absolute determinants in orthonormal
bases give
\[
 \prod_{i\le k}s_i(AB)=V(A,BE)V(B,E)
 \le\prod_{i\le k}s_i(A)s_i(B).
\]
Write $a_i=s_i(AB)$, $b_i=s_i(A)s_i(B)$. On the positive prefix
of $(a_i)$ we have $b_i>0$. Set $g_i=r\log(b_i/a_i)$ there and
$g_i=0$ elsewhere. All partial sums of $g_i$ are nonnegative by the
product bound. Since $a_i^r$ decreases, summation by parts gives
$\sum_i a_i^rg_i\ge0$. Now $b_i^r\ge a_i^r(1+g_i)$ by
$e^x\ge1+x$ on the prefix and by nonnegativity elsewhere. Summing
and dividing by $d$ proves~(i), including singular matrices.

For~(ii) with finite exponents apply scalar H\"older to the normalized
sum in~(i) with exponents $p/r,q/r$ and take the $r$th root. An
infinite exponent allows us to bound the corresponding singular
values by the operator norm. When both are infinite use
submultiplicativity of that norm.

For~(iii) let $T=A+B$ and take an orthonormal basis of right
singular vectors $v_i$ of $T$. Put $u_i=T v_i/s_i(T)$ when
$s_i(T)>0$ and $u_i=0$ otherwise. Use the same convention for
$y_j,x_j$ of $A$. Expansion and $2ab\le a^2+b^2$ give
\[
 |\langle u_i,A v_i\rangle|\le\sum_j w_{ij}s_j(A),\qquad
 w_{ij}=\tfrac12\bigl(|\langle v_i,y_j\rangle|^2+
                         |\langle u_i,x_j\rangle|^2\bigr).
\]
Every row and column sum of $w$ is at most one by Bessel's
inequality. For finite $p$, convexity of $t^p$ on $[0,\infty)$,
with missing weight placed at zero, gives
$\sum_i|\langle u_i,A v_i\rangle|^p\le\sum_j s_j(A)^p$.
Apply this also to $B$, bound
$s_i(T)=|\langle u_i,T v_i\rangle|\le|\langle u_i,Av_i\rangle|+|\langle u_i,Bv_i\rangle|$
by the scalar triangle inequality, and combine the $p$th powers via the
$\ell^p$ Minkowski inequality. The operator norm case is immediate.

Finally, expansion of $A$ gives
$|\tr(\Pi A)|\le\sum_j w_j s_j(A)$ with
$w_j=(\|\Pi x_j\|^2+\|\Pi y_j\|^2)/(2d)$.
Each $w_j\le 1/d$ and $\sum_j w_j\le v$. Bounding $s_j(A)$ by
$\|A\|_{\rm op}$ proves the first estimate, including $l=\infty$.
Put $W=\sum_j w_j\le v$. If $W=0$ the trace vanishes.
For $1\le l<\infty$ and $W>0$, convexity with weights $w_j/W$ gives
\[
 \sum_j w_j s_j(A)\le W^{1-1/l}
      \Bigl(\sum_j w_j s_j(A)^l\Bigr)^{1/l}
      \le v^{1-1/l}\|A\|_l .
\]
When $v=0$ the projection is zero, so the first trace bound reduces to
$0\le 0$ (and the second bound likewise holds for $l>1$ with $0^{1-1/l}=0$).
\end{proof}

\raggedbottom


\small
\begin{thebibliography}{99}
\setlength{\itemsep}{0pt plus .2pt}
\raggedright

\bibitem{CarliniCatalisanoGeramita}
E.~Carlini, M.~V.~Catalisano and A.~V.~Geramita.
\href{https://doi.org/10.1016/j.jalgebra.2012.07.028}{The solution to the Waring problem for monomials and the sum of coprime monomials}.
\emph{Journal of Algebra} \textbf{370} (2012), 5--14.
\arxivlink{1110.0745}.

\bibitem{Delsarte}
P.~Delsarte.
\emph{An Algebraic Approach to the Association Schemes of Coding Theory}.
Philips Research Reports Supplements, No.~10, 1973.

\bibitem{DuttaDwivediSaxena}
P.~Dutta, P.~Dwivedi and N.~Saxena.
\href{https://doi.org/10.1109/FOCS52979.2021.00018}{Demystifying the border of depth-3 algebraic circuits}.
In \emph{62nd IEEE Annual Symposium on Foundations of Computer Science (FOCS 2021)}, IEEE, 2022, 92--103.

\bibitem{EGOW}
K.~Efremenko, A.~Garg, R.~Oliveira and A.~Wigderson.
\href{https://doi.org/10.4230/LIPIcs.ITCS.2018.1}{Barriers for rank methods in arithmetic complexity}.
In \emph{9th Innovations in Theoretical Computer Science Conference (ITCS 2018)}, LIPIcs \textbf{94} (2018), article 1, 1--19.
\arxivlink{1710.09502}.

\bibitem{ELSW}
K.~Efremenko, J.~M.~Landsberg, H.~Schenck and J.~Weyman.
\href{https://doi.org/10.1090/mcom/3284}{The method of shifted partial derivatives cannot separate the permanent from the determinant}.
\emph{Mathematics of Computation} \textbf{87}(312) (2018), 2037--2045.
\arxivlink{1609.02103}.

\bibitem{GMOW}
A.~Garg, V.~Makam, R.~Oliveira and A.~Wigderson.
\href{https://doi.org/10.1109/FOCS.2019.00054}{More barriers for rank methods, via a \textquotedblleft numeric to symbolic\textquotedblright{} transfer}.
In \emph{60th IEEE Annual Symposium on Foundations of Computer Science (FOCS 2019)}, IEEE, 2019, 824--844.
\arxivlink{1904.04299}.

\bibitem{Glynn}
D.~G.~Glynn.
\href{https://doi.org/10.1016/j.ejc.2010.01.010}{The permanent of a square matrix}.
\emph{European Journal of Combinatorics} \textbf{31}(7) (2010), 1887--1891.

\bibitem{Gottlieb}
D.~H.~Gottlieb.
\href{https://doi.org/10.1090/S0002-9939-1966-0204305-9}{A certain class of incidence matrices}.
\emph{Proceedings of the American Mathematical Society} \textbf{17}(6) (1966), 1233--1237.

\bibitem{GuanFlattening}
Y.~Guan.
\href{https://doi.org/10.1080/00927872.2016.1253706}{Flattenings and Koszul Young flattenings arising in complexity theory}.
\emph{Communications in Algebra} \textbf{45}(9) (2017), 4002--4017.
\arxivlink{1510.00886}.

\bibitem{GuanChow}
Y.~Guan.
\href{https://doi.org/10.1142/S0218196717500515}{Equations for secant varieties of Chow varieties}.
\emph{International Journal of Algebra and Computation} \textbf{27}(8) (2017), 1087--1111.
\arxivlink{1602.04275}.

\bibitem{GuanBrill}
Y.~Guan.
\href{https://doi.org/10.1016/j.laa.2018.02.026}{Brill's equations as a $\mathrm{GL}(V)$-module}.
\emph{Linear Algebra and its Applications} \textbf{548} (2018), 273--292.
\arxivlink{1508.02293}.

\bibitem{HanJuKim}
J.~I.~Han, J.-H.~Ju and Y.~Kim.
Recursive Koszul flattenings of determinant and permanent tensors.
Preprint (2025), \arxivlink{2503.12032}.

\bibitem{Hoeffding}
W.~Hoeffding.
\href{https://doi.org/10.1080/01621459.1963.10500830}{Probability inequalities for sums of bounded random variables}.
\emph{Journal of the American Statistical Association} \textbf{58}(301) (1963), 13--30.

\bibitem{IltenSuss}
N.~Ilten and H.~S\"u\ss{}.
\href{https://doi.org/10.1142/S0219498820501212}{Fano schemes for generic sums of products of linear forms}.
\emph{Journal of Algebra and Its Applications} \textbf{19}(7) (2020), article 2050121.
\arxivlink{1610.06770}.

\bibitem{IltenTeitler}
N.~Ilten and Z.~Teitler.
\href{https://doi.org/10.4153/CMB-2015-076-1}{Product ranks of the $3\times 3$ determinant and permanent}.
\emph{Canadian Mathematical Bulletin} \textbf{59}(2) (2016), 311--319.
\arxivlink{1503.00822}.

\bibitem{Kumar}
M.~Kumar.
\href{https://doi.org/10.1145/3371506}{On the power of border of depth-3 arithmetic circuits}.
\emph{ACM Transactions on Computation Theory} \textbf{12}(1) (2020), article 5, 1--8.
An earlier version, \emph{On top fan-in vs formal degree for depth-$3$ arithmetic circuits},
appeared as \arxivlink{1804.03303}.

\bibitem{Landsberg}
J.~M.~Landsberg.
\href{https://doi.org/10.1017/9781108183192}{\emph{Geometry and Complexity Theory}}.
Cambridge Studies in Advanced Mathematics \textbf{169}, Cambridge University Press, 2017.

\bibitem{Liu}
Y.~Liu.
The tensor rank of the permanent.
Hexagon Preprint \href{https://hexagonmath.org/2611.01113v1}{2611.01113v1} (2026).

\bibitem{NisanWigderson}
N.~Nisan and A.~Wigderson.
\href{https://doi.org/10.1007/BF01294256}{Lower bounds on arithmetic circuits via partial derivatives}.
\emph{Computational Complexity} \textbf{6}(3) (1996/97), 217--234.

\bibitem{Ryser}
H.~J.~Ryser.
\emph{Combinatorial Mathematics}.
Carus Mathematical Monographs \textbf{14}, Mathematical Association of America, 1963.

\bibitem{Shafiei}
S.~M.~Shafiei.
\href{https://doi.org/10.1216/JCA-2015-7-1-89}{Apolarity for determinants and permanents of generic matrices}.
\emph{Journal of Commutative Algebra} \textbf{7}(1) (2015), 89--123.
\arxivlink{1212.0515}.

\bibitem{Stanley}
R.~P.~Stanley.
\href{https://doi.org/10.1137/0601021}{Weyl groups, the hard Lefschetz theorem, and the Sperner property}.
\emph{SIAM Journal on Algebraic and Discrete Methods} \textbf{1}(2) (1980), 168--184.

\bibitem{CompanionP310}
R.~Xu.
The ordinary Chow rank of the permanent in orders three through ten.
Hexagon Preprint \href{https://hexagonmath.org/2611.01338v2}{2611.01338v2} (2026).

\bibitem{CompanionBorder}
R.~Xu.
The border Chow and tensor ranks of the $4\times 4$ and $5\times 5$ permanents.
Hexagon Preprint \href{https://hexagonmath.org/2612.03549v2}{2612.03549v2} (2026).

\end{thebibliography}
\end{document}